\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm]{geometry}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage{lmodern}
\fi
\usepackage{amsmath,amsthm,amssymb,microtype,booktabs,xcolor}
\ifPDFTeX\microtypesetup{expansion=false}\fi
\usepackage{tikz}
\usetikzlibrary{arrows.meta,fit}
\definecolor{arrowblue}{RGB}{14,57,90}
\definecolor{cutred}{RGB}{154,53,15}
\tikzset{
  vtx/.style={circle,draw=arrowblue,fill=white,text=black,line width=.6pt,inner sep=.5pt,minimum size=6.7mm,font=\small},
  arr/.style={draw=arrowblue,line width=.78pt,-{Stealth[length=2.05mm,width=1.6mm]},shorten >=.65pt,shorten <=.6pt},
  cut/.style={arr,draw=cutred,dash pattern=on 3.4pt off 1.75pt},
  mult/.style={fill=white,inner sep=1.6pt,font=\small,text=black},
  group/.style={draw=arrowblue,line width=.55pt,rounded corners=3pt,inner sep=2.4pt},
  rank/.style={vtx,minimum size=4.0mm,inner sep=.25pt,line width=.45pt,font=\footnotesize}
}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,
  urlcolor=blue!50!black,bookmarksdepth=2]{hyperref}
\usepackage{bookmark}
\usepackage{refcount}
\newcommand{\IndexPages}[2]{\pageref{#1}\ifnum\getpagerefnumber{#1}=\getpagerefnumber{#2}\relax\else, \pageref{#2}\fi}
\hypersetup{pdftitle={Attractor invariants and refined Donaldson-Thomas invariants of local del Pezzo surfaces},
  pdfauthor={Yexu Xing}}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{prop}{Proposition}[section]
\newtheorem{mainthm}{Theorem}
\newtheorem{lem}[prop]{Lemma}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\PP}{\mathbb P}
\newcommand{\cO}{\mathcal O}
\newcommand{\cA}{\mathcal A}
\newcommand{\cB}{\mathcal B}
\newcommand{\cD}{\mathcal D}
\newcommand{\cT}{\mathcal T}
\newcommand{\cN}{\mathcal N}
\newcommand{\cP}{\mathcal P}
\newcommand{\cF}{\mathcal F}
\newcommand{\cU}{\mathcal U}
\newcommand{\cV}{\mathcal V}
\newcommand{\cM}{\mathcal M}
\newcommand{\bal}{\overline\Omega}
\newcommand{\pr}{\mathsf P}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\HH}{\operatorname{RHom}}
\newcommand{\Ext}{\operatorname{Ext}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\Coh}{\operatorname{Coh}}
\newcommand{\Log}{\operatorname{Log}}
\newcommand{\Exp}{\operatorname{Exp}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\num}{\mathrm{num}}
\newcommand{\ssm}{\mathrm{ss}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\db}{D^{b}}
\newcommand{\mat}{\mathfrak m}
\newcommand{\tr}{\operatorname{Tr}}
\newcommand{\tot}{\operatorname{Tot}}
\newcommand{\vct}{\mathbf e}
\newcommand{\K}{K_{\num}(S)}
\newcommand{\dS}{\db(\Coh S)}
\theoremstyle{definition}
\newtheorem{defn}[prop]{Definition}

\theoremstyle{remark}

\theoremstyle{plain}
\newcommand{\aaQ}[3]{a_{#1,#2}^{(#3)}}
\newcommand{\ccQ}[3]{c_{#1,#2}^{(#3)}}
\newcommand{\rrQ}[3]{\rho_{#1,#2}^{(#3)}}
\newcommand{\ddim}{\underline{\dim}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\radR}{\operatorname{rad}}
\newcommand{\Rep}{\operatorname{Rep}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\DiagramCaption}[2]{\par\smallskip
  \refstepcounter{figure}\label{fig:#1}\small\noindent Figure~\thefigure.\enspace #2}
\newcommand{\modelhead}[2]{\subsection{#2}\label{model:#1}}

\newcommand{\Jac}{\mathsf J}
\newcommand{\Gm}{\mathbb G_m}
\newcommand{\ch}{\operatorname{ch}}
\newcommand{\IC}{\operatorname{IC}}
\newcommand{\IP}{\operatorname{IP}}
\newcommand{\ad}{\operatorname{ad}}
\newcommand{\lcm}{\operatorname{lcm}}
\newcommand{\st}{\mathrm{s}}
\newcommand{\om}{\Omega^{\mathrm{IC}}}
\newcommand{\ov}{\widehat{\Omega}}

\title{Attractor invariants and refined Donaldson--Thomas\\invariants of local del Pezzo surfaces}
\author{Yexu Xing}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We compute the refined attractor invariants of the quiver with potential associated to a geometric helix of vector bundles on a smooth complex del Pezzo surface. In the integer normalization, the contributing charges are precisely the vertex vectors and the positive multiples of the rank vector. A flow tree formula then gives the refined Donaldson--Thomas invariants in every generic quiver chamber. We use these invariants to count compactly supported pure sheaves of all three support dimensions on the total space of the canonical bundle, with respect to the anticanonical polarization. For any rational ample polarization and any class of positive rank, we show that a refinement of stability preserves the intersection complex of the closure of the stable locus under proper direct image. This identifies its intersection cohomology with a refined count in a single quiver chamber whenever the stable locus is nonempty. We also decompose the perverse cohomology of the original semistable stack over its moduli space and determine when strictly polystable strata contribute in the same degree as the stable locus.
\end{abstract}

\section{Introduction}\label{sec:intro}
We compute refined Donaldson--Thomas (DT) invariants of compactly supported pure sheaves on the total space of the canonical bundle of a smooth complex del Pezzo surface. We begin with the anticanonical polarization. The choice of quiver model and stability weight can depend on the class of the sheaves being counted. Once the quiver is fixed, the same attractor invariants determine the refined DT counts in every generic chamber.

To see which dimension vectors contribute, consider the quiver representation of the skyscraper sheaf of a point. Each vertex corresponds to a summand of a tilting bundle on the surface. The vector space at that vertex is the dual of the fiber of the summand at the point. The dimension vector of a point is therefore the list of ranks of the summands.

Theorem~\ref{thm:A} computes the attractor invariants in the integer normalization. They are nonzero precisely for the standard basis vectors indexed by the vertices and for positive multiples of the point vector. The flow tree formula of Theorem~\ref{thm:quiver} reconstructs the refined quiver DT invariants from these values. Theorem~\ref{thm:B} gives the dimension vectors and stability weights needed to count sheaves of support dimension zero, one or two.

What does a single quiver chamber compute when the polarization lies on a wall? A nonsplit extension of two stable sheaves with the same reduced Hilbert polynomial defines the same point of the coarse moduli space as their direct sum. The moduli stack distinguishes them.

For any rational ample polarization and any positive-rank class with nonempty stable locus, Theorem~\ref{compare} recovers the intersection cohomology polynomial of its closure from one chamber. Theorem~\ref{allwall} determines when strictly polystable strata contribute in the same perverse degree as the stable locus. In the rank-two example of Section~\ref{active}, the unrefined count is $63$ for intersection cohomology, $71$ for the Hall logarithm and $79$ for perverse degree one.

\subsection{The dimension vector of a point}
\phantomsection\label{par:surface}Let $S$ be a smooth connected projective surface over the complex numbers $\C$ with ample anticanonical divisor. Write $\cO=\cO_S$ for its structure sheaf and $\Omega^1_S$ for its cotangent bundle. We use additive notation for line bundles, write $\cdot$ for intersection, and set
\[
 K=K_S=\bigwedge^2\Omega^1_S,\qquad H=-K,\qquad
 d_S=H\cdot H,\qquad b_2=\dim_{\Q}H^2(S,\Q).
\]
Here $\Q$ denotes the rationals. Thus $S$ is a del Pezzo surface of degree $d_S$, and $b_2$ is its second Betti number in singular cohomology. Our local surface is the threefold $X$ with zero section $i$ and projection $\pi$ given by
\begin{equation*}
 X=\tot_S(K)=\Spec_S\left(\bigoplus_{m\ge0}\cO_S(mH)\right),\qquad
 S\xrightarrow{\ i\ }X\xrightarrow{\ \pi\ }S,\qquad
 i(x)=(x,0),\quad\pi(x,\xi)=x .
\end{equation*}

Here $\cO_S(A)$ is the line bundle of a divisor $A$. Unless another polarization is specified, we use $H$ on $S$ and test sheaves on $X$ by pushforward along $\pi$. We call $S$ toric if it contains $(\C^\times)^2$ as a dense open subset and multiplication extends to an action on $S$.
\paragraph{Notation.}
Write $\Z$ and $\R$ for the integers and the reals. On a smooth variety $Y$ let $K_Y=\det\Omega_Y^1$, where $\det U=\bigwedge^{\rk U}U$ for a vector bundle $U$. Write $U^\vee=\mathcal{H}om_Y(U,\cO_Y)$, $T_Y=(\Omega_Y^1)^\vee$ and $E(A)=E\otimes\cO_Y(A)$, so $\cO_Y(-A)=\cO_Y(A)^\vee$.

For a coherent sheaf~$F$ on a projective variety~$Y$ write~$H^j(Y,F)$ for sheaf cohomology and~$h^j(Y,F)=\dim_\C H^j(Y,F)$, abbreviated to~$h^j(F)$ when~$Y$ is clear.

We use the convention that $\PP V$ parametrizes lines in a finite-dimensional vector space $V$. Thus
\[
 \mathbb A^m=\Spec\C[x_1,\ldots,x_m],\qquad
 \PP V=(V\setminus\{0\})/\C^\times,\qquad \PP^m=\PP(\C^{m+1}).
\]
For a hyperplane $H_{\rm hyp}$ and the two projections $\pi_i$ on $\PP^1\times\PP^1$ write
\[
 \cO_{\PP^m}(a)=\cO_{\PP^m}(aH_{\rm hyp}),\qquad
 \cO(a,b)=\pi_1^*\cO_{\PP^1}(a)\otimes\pi_2^*\cO_{\PP^1}(b).
\]
We abbreviate $\cO_{\PP^m}(a)$ to $\cO(a)$. For a divisor $A$ on $S$ let $|A|=\PP H^0(S,\cO_S(A))$. Ampleness of $H$ means that $|mH|$ embeds $S$ for some positive integer $m$.

\paragraph{Tilting bundles.}\label{par:complex}
Let $\Coh Y$ be the category of coherent sheaves on $Y$. For an abelian category $\mathcal B$ write $\db(\mathcal B)$ for the category of bounded complexes $E=(E^j,d^j)$ with $d^{j+1}d^j=0$, localized at the maps inducing isomorphisms on all cohomology objects. Our conventions are
\begin{equation*}
 H^j(E)=\ker(d^j:E^j\to E^{j+1})/\operatorname{im}d^{j-1},\qquad
 H^j(E[k])=H^{j+k}(E).
\end{equation*}
We place objects of $\mathcal B$ in degree zero. Write $\mathbf L$ and $\mathbf R$ for derived functors and $\HH$ for the derived complex of maps. Thus
\[
 \Ext_Y^j(E,F)=H^j\HH_Y(E,F)=\Hom_{\db(\Coh Y)}(E,F[j]).
\]
In particular $\Hom=\Ext^0$ and $\End(E)=\Hom(E,E)$. We use $E^\vee=\mathbf R\mathcal{H}om_Y(E,\cO_Y)$ for the derived dual and $V^*=V^\vee=\HH_\C(V,\C)$ for a complex of vector spaces. The cone of $f$ occurs in the exact triangle
\begin{equation*}
 E\xrightarrow{f} F\longrightarrow\operatorname{Cone}(f)\longrightarrow E[1].
\end{equation*}
Use~$\operatorname{thick}(U_1,\ldots,U_N)$ for the smallest full subcategory containing these objects and closed under shifts, cones, finite direct sums, isomorphisms and direct summands.

\begin{defn}\label{def:tilting}
A vector bundle~$U$ on~$Y$ is a \emph{tilting bundle} if
\begin{equation}\label{eq:tilting}
 \operatorname{thick}(U)=\db(\Coh Y),\qquad
 \Ext^k_Y(U,U)=\Hom_{\db(\Coh Y)}(U,U[k])=0\quad(k>0).
\end{equation}
\end{defn}

Let $T=\bigoplus_{i=1}^N T_i$ be a tilting bundle on $S$ with pairwise nonisomorphic indecomposable summands. For a closed point $j_x\colon\{x\}\hookrightarrow S$, put $\cO_x=(j_x)_*\C$ and $T_i(x)=j_x^*T_i$. The ranks appear in the simplest calculation with $T$,
\begin{equation*}
 \Hom_S(T_i,\cO_x)=T_i(x)^\vee,\qquad
 \delta=(\dim_\C T_i(x))_{i=1}^N=(\rk T_i)_{i=1}^N.
\end{equation*}
In the five toric models of~\cite[Theorem 1.1]{XA}, all the $T_i$ are line bundles and $\delta=(1,\ldots,1)$. In degree one, the model of Section~\ref{model:1} has two rank-three bundles and nine line bundles~\cite[\S3.5 and Proposition 4.2, case (8.1)]{KN}. Here $\delta=(3,3,1,\ldots,1)$. Even on the plane one can change $\delta$ by changing the collection, as the two models in degree nine illustrate.

\begin{center}\small
\textbf{Quiver models by anticanonical degree}\par\smallskip
\hyperref[model:9]{9}\,/\,\hyperref[model:tangent]{9 (tangent)}\quad
\hyperref[model:8a]{8 (quadric)}\quad
\hyperref[model:8b]{8 (one blow-up)}\quad
\hyperref[model:7]{7}\quad
\hyperref[model:6]{6}\quad
\hyperref[model:5]{5}\quad
\hyperref[model:4]{4}\quad
\hyperref[model:3]{3}\quad
\hyperref[model:2]{2}\quad
\hyperref[model:1]{1}
\end{center}

\subsubsection{The numerical lattice}\label{sub:geometry}

Let~$K_0(\dS)$ be generated by isomorphism classes~$[E]$ with~$[B]=[A]+[C]$ for each exact triangle~$A\to B\to C\to A[1]$. In particular~$[E[k]]=(-1)^k[E]$. For a divisor~$A$ set~$[E](A)=[E(A)]$. The Euler form and numerical group are
\begin{align*}
 \chi_S(E,F)&=\sum_{j\in\Z}(-1)^j\dim_\C\Ext^j_S(E,F),\\
 \K&=K_0(\dS)/\{u:\chi_S(u,v)=0\text{ for all }v\in K_0(\dS)\}.
\end{align*}
Serre duality gives~$\chi_S(u,v)=\chi_S(v,u(K))$. Twisting satisfies~$\chi_S(u(A),v)=\chi_S(u,v(-A))$, so it descends to the quotient and the two radicals coincide. We also write an object for its numerical class. Use additive rank~$r$ and first Chern class~$c_1$, with~$c_1(U)=c_1(\det U)$ for bundles. Divisor classes are taken in
\begin{equation*}
 \operatorname{NS}(S)=\operatorname{Pic}(S)/{\equiv_{\rm num}},\qquad
 A\equiv_{\rm num} A'\iff (A-A')\cdot C=0\quad\text{for all integral curves }C\subset S.
\end{equation*}
Here~$\operatorname{Pic}(S)$ denotes line bundles up to isomorphism under tensor product. For~$u\in\K$ write its degree, Euler characteristic and Hilbert polynomial as
\begin{equation*}
 h(u)=H\cdot c_1(u),\qquad e(u)=\chi_S(\cO_S,u),\qquad
 P_u(m)=e(u(mH)).
\end{equation*}
To check descent to the quotient, first compute the rank at any closed point~$x$ by~$r(u)=\chi_S(u,\cO_x)$. Riemann--Roch gives
\begin{align}
 \chi_S(u,v)&=r(u)e(v)+r(v)\big(e(u)-h(u)-r(u)\big)-c_1(u)\cdot c_1(v),\label{eq:RRgeneral}\\
 P_u(m)&=\tfrac12 d_S r(u)(m^2+m)+h(u)m+e(u).\label{eq:hilbert}
\end{align}
Here~$e(\cO_S)=1$ by Kodaira vanishing. Pairing with~$\cO_S$ gives~$h(u)=e(u)-\chi_S(u,\cO_S)$, and varying the line bundle~$v$ in~\eqref{eq:RRgeneral} detects all intersections with~$c_1(u)$. Conversely~$(r,c_1,e)$ determines the numerical class. We also use subscripts for the numerical data of $u\in\K$, and integrate the degree-four component of the Chern character over $S$. Thus
\[
 (r_u,c_u,h_u,e_u)=(r(u),c_1(u),h(u),e(u)),\qquad
 \operatorname{ch}_2(u)=e_u-r_u-h_u/2 .
\]

\subsection{A quiver with potential from a geometric helix}
\subsubsection{Threads and the signed charge map}\label{sub:threads}
\begin{defn}\label{def:helix}
An object~$E$ is exceptional if~$\HH_S(E,E)\simeq\C[0]$. For an ordered list~$(E_1,\ldots,E_N)$ of exceptional objects we use the following conventions. Fullness and strength will refer to exceptional lists.
\begin{align*}
 &\text{exceptional} &&\HH_S(E_j,E_i)=0\quad(j>i),\\
 &\text{full} &&\operatorname{thick}(E_1,\ldots,E_N)=\dS,\\
 &\text{strong} &&\Ext^k_S(E_i,E_j)=0\quad(k\ne0,\ 1\le i,j\le N).
\end{align*}
Two terms are orthogonal if~$\HH_S(E_i,E_j)=\HH_S(E_j,E_i)=0$. A geometric helix of bundles is a sequence~$(E_j)_{j\in\Z}$ of nonzero vector bundles with an integer~$N\ge1$ satisfying
\begin{equation*}
 E_{j+N}\simeq E_j(H),\quad
 (E_j,\ldots,E_{j+N-1})\text{ full exceptional},\quad
 \Ext^k_S(E_i,E_j)=0\quad(i\le j,\ k>0).
\end{equation*}
The first two conditions hold for every~$j\in\Z$. Such a consecutive list is a \emph{thread}. It is strong by the last condition. We use~\cite[Definitions 4.4--4.5 and Proposition 4.7]{Bou}.
\end{defn}

\paragraph{Vertices and labels.}\label{par:vertices}
A finite quiver~$Q$ consists of a vertex set~$Q_0$, an arrow set~$Q_1$ and two maps giving the source and target of each arrow,
\begin{equation*}
 Q=(Q_0,Q_1,\mathrm{s},\mathrm{t}),\qquad
 \mathrm{s},\mathrm{t}:Q_1\longrightarrow Q_0,\qquad
 a:i\to j\iff(\mathrm{s}(a),\mathrm{t}(a))=(i,j).
\end{equation*}
Both sets are finite.

Fix a reference thread~$(E_1,\ldots,E_N)$. The vertex set~$Q_0$ indexes the summands. For the thread starting at~$j_0\in\Z$ and a line bundle~$L$ on~$S$, label the twisted terms by
\begin{equation}\label{eq:numbering}
 Q_0=\{1,\ldots,N\},\quad \operatorname{lab}(j)=1+((j-1)\bmod N),\quad
 T_{\operatorname{lab}(j)}=E_j\otimes L\quad(j_0\le j<j_0+N).
\end{equation}
Here the remainder lies in~$\{0,\ldots,N-1\}$. We call~$T_i$ the term at vertex~$i$. In the chosen thread the order runs from~$i_-=\operatorname{lab}(j_0)$ to~$i_+=\operatorname{lab}(j_0+N-1)$. Rotation replaces~$j_0$ by~$j_0+1$, moving~$T_{i_-}$ to the end as~$T_{i_-}(H)$. Its label stays~$i_-$. Every vector is written in vertex order~$1,\ldots,N$, also after rotation. The same convention applies to the rank vector $\delta$.

\paragraph{The surface tilting bundle.}
The twisted thread is full and strong. Its direct sum is therefore a tilting bundle by~\eqref{eq:tilting}. Define
\begin{equation}\label{eq:charge}
 T=\bigoplus_{i\in Q_0}T_i,\qquad R=\End_S(T)^{\op},\qquad
 d:\K\longrightarrow\Z^{Q_0},\quad d_i(u)=-\chi_S(T_i,u).
\end{equation}
We write~$d_T$ when several bundles occur. The opposite product is~$f^{\op}g^{\op}=(g\circ f)^{\op}$. Let~$\iota_i\in R$ be the idempotent given by projection onto~$T_i$ followed by inclusion in~$T$. For a finite-dimensional left~$R$-module~$M$ put~$M_i=\iota_i M$. Write~$R\text{-}\mathrm{mod}$ for the category of these modules. Precomposition~$f^{\op}\cdot u=u\circ f$ gives the left action in
\begin{equation*}
 \Psi=\HH_S(T,-),\qquad \Phi=\Psi[1]\colon\dS\longrightarrow\db(R\text{-}\mathrm{mod}).
\end{equation*}
For~$F\in\dS$, the degree~$k$ cohomology of~$\Phi F$ at vertex~$i$ is~$\Ext_S^{k+1}(T_i,F)$. Thus
\begin{equation}\label{eq:conc}
 \Phi F\in R\text{-}\mathrm{mod}
 \ \Longleftrightarrow\
 \Ext_S^j(T,F)=0\quad(j\ne1),\qquad
 (\Phi F)_i=\Ext_S^1(T_i,F)\quad\text{in this case}.
\end{equation}
The shift gives the minus sign in~\eqref{eq:charge}, so the dimension at~$i$ in~\eqref{eq:conc} is~$d_i([F])$. The map $d$ is an integral isomorphism by the full exceptional property. We give the lattice argument in Section~\ref{sec:rotation}.

\paragraph{Charges and dimension vectors.}\label{par:charges}
A charge is a vector in the lattice~$\Lambda_Q=\Z^{Q_0}$. Write~$\Lambda_Q^{\ge0}=\Z_{\ge0}^{Q_0}$ and order charges coordinatewise. In particular,
\begin{equation*}
 a\le b\iff b-a\in\Lambda_Q^{\ge0},\qquad a>0\iff a\in\Lambda_Q^{\ge0}\setminus\{0\}.
\end{equation*}
\phantomsection\label{par:basis}A dimension vector is an element of~$\Lambda_Q^{\ge0}$, and a positive charge is a nonzero dimension vector. Some coordinates may vanish. Let~$\mathbf1_P$ equal one if~$P$ holds and zero otherwise. For~$i\in Q_0$ and~$a\in\Lambda_Q$ set
\begin{equation*}
 (\vct_i)_j=\mathbf1_{i=j},\quad
 \supp(a)=\{j\in Q_0:a_j\ne0\},\quad
  (r_a,c_a,h_a,e_a)=(r,c_1,h,e)(d_T^{-1}a).
\end{equation*}
Subscripts on a class $u\in\K$ refer to the class itself. On a charge $a\in\Lambda_Q$ they always refer to the inverse image for the current thread. For $a\ge0$ set $|a|=\sum_{i\in Q_0}a_i$, its height. The vector of a point and its ray are
\begin{equation*}
 \delta=(\rk T_i)_{i\in Q_0}=-d([\cO_x])=d([\cO_x[-1]]),\qquad
 \Q_{\ge0}\delta.
\end{equation*}
Indeed $\Psi\cO_x=\Phi(\cO_x[-1])$ has fiber dual $T_i(x)^\vee$ at vertex $i$ and no higher cohomology. Rotation fixes $\delta$, but can change the class $d_T^{-1}a$ of a fixed charge $a$.

\subsubsection{Arrows, relations and the potential}\label{sub:quiver}
The two quivers attached to~$T$ have the same vertices,
$Q'_0=Q_0=\{1,\ldots,N\}$, with labels fixed by~\eqref{eq:numbering}. A path~$a_l\cdots a_1$ has~$\mathrm{t}(a_j)=\mathrm{s}(a_{j+1})$ for~$1\le j<l$. It is a cycle if~$\mathrm{t}(a_l)=\mathrm{s}(a_1)$, and a quiver is acyclic if there are no cycles of positive length. The ordinary path algebra~$\C Q$ has the paths as a basis, including the length-zero idempotents~$\iota_i$. We multiply by composition. For arrows~$a:i\to j$ and~$b:k\to l$,
\begin{equation}\label{eq:path}
 ba=\begin{cases}
 (i\xrightarrow{a}j\xrightarrow{b}l)&j=k,\\
 0&j\ne k.
 \end{cases}
 \qquad \iota_j a\iota_i=a .
\end{equation}
We use this order of composition throughout.

\begin{defn}\label{def:twoquivers}
Identify the length-zero paths with the projections~$\iota_i$ in~$R$. The Jacobson radical~$\radR R=\bigcap_{L\text{ maximal left ideal}} L$ consists of the strictly triangular entries in thread order. They form a nilpotent ideal with quotient~$\C^{Q_0}$. Choose a minimal presentation~$R=\C Q'/\mathfrak a$ as follows. The arrows~$i\to j$ of~$Q'$ lift a basis of
\begin{equation*}
 \iota_j(\radR R/(\radR R)^2)\iota_i,\qquad
 \iota_j R\iota_i=\Hom_S(T_j,T_i).
\end{equation*}
They run backwards in thread order by semiorthogonality. Since the radical is nilpotent, its successive powers are spanned modulo the next power by products of these lifts. Thus~$\mathfrak a=\ker(\C Q^\prime\to R)$ for the map sending each arrow to its lift. With~$\mat$ the ideal of paths of positive length in~$\C Q'$, one has~$\mathfrak a\subseteq\mat^2$. Choose minimal relations~$\mathcal R$ by lifting a basis at each pair of endpoints of
\begin{equation*}
 \iota_j\big(\mathfrak a/(\mat\mathfrak a+\mathfrak a\mat)\big)\iota_i .
\end{equation*}
These lifts generate~$\mathfrak a$ as an ideal. Indeed, successively substituting for the relations in~$\mat\mathfrak a+\mathfrak a\mat$ leaves only terms in higher powers of~$\mat$, and~$\mat^N=0$ by acyclicity. For each relation~$\rho:i\to j$ (a sum of paths with coefficients, $\mathrm{s}(\rho)=i$, $\mathrm{t}(\rho)=j$) adjoin one arrow~$c_\rho:j\to i$. The resulting quiver~$Q$ has arrow set~$Q_1=Q'_1\sqcup Q_1^{\rm cut}$, with~$Q_1^{\rm cut}=\{c_\rho:\rho\in\mathcal R\}$.
\end{defn}

\paragraph{Arrow conventions.}
Index parallel arrows separately within each family. Write~$m^a_{ij}$ and~$m^c_{ij}$ for their numbers from~$i$ to~$j$. The labels and their meanings are
\begin{equation}\label{eq:arrows}
\begin{array}{ccl}
 \aaQ{i}{j}{s}:i\to j & 1\le s\le m^a_{ij}&\text{solid, in }Q'_1,\\
 \ccQ{i}{j}{s}:i\to j & 1\le s\le m^c_{ij}&\text{dashed, dual to }\rrQ{j}{i}{s}:j\to i .
\end{array}
\end{equation}
We suppress~$(1)$ for a single arrow. A number on a line counts parallel arrows, and an unmarked line represents one arrow. A number in a circle is always a vertex label. Thus a solid line~$3\to2$ marked~$2$ denotes~$\aaQ{3}{2}{1},\aaQ{3}{2}{2}$, while a single dashed line~$1\to3$ denotes~$c_{1,3}$ with relation~$\rho_{3,1}$. In an extension quiver (Sections~\ref{sharp} and~\ref{active}), a solid arrow from $i$ to $j$ instead represents a basis element of $\Ext^1_S(F_i,F_j)$ for the indicated stable factors. The endpoint and multiplicity conventions apply also to loops.

A potential is a finite linear combination of cycles modulo cyclic permutation. For a cycle~$a_l\cdots a_1$ define its cyclic derivative at~$a$ by
\begin{equation*}
 \partial_a(a_l\cdots a_1)=\sum_{\substack{1\le j\le l\\a_j=a}}
 a_{j-1}\cdots a_1 a_l\cdots a_{j+1},
\end{equation*}
where an empty segment is the identity at its vertex. Set
\begin{equation}\label{eq:potentialdef}
 W=\sum_{\rho\in\mathcal R} c_\rho\rho,\qquad
 \Jac=\C Q/(\partial_a W:a\in Q_1).
\end{equation}
The algebra~$\Jac$ is the Jacobian algebra. A cut is a subset~$C\subseteq Q_1$ satisfying
\begin{equation*}
 \#_C(a_l\cdots a_1)=\sum_{j=1}^l\mathbf1_{a_j\in C}=1
 \quad\text{for every word of }W\text{ with nonzero coefficient}.
\end{equation*}
By construction~$Q_1^{\rm cut}$ is a cut. Changing the cut may change the family of an arrow but preserves its endpoints. When rotation changes the cut, retain the index of each arrow within its family of parallel arrows. For an arrow~$c$ in the new cut the corresponding relation in the new solid arrows is~$\partial_c W$. Since~$\partial_{c_\rho}W=\rho$, and each other derivative vanishes on setting all cut arrows to zero, we have maps~$R\hookrightarrow \Jac\twoheadrightarrow R$ with composite~$\mathrm{id}_R$.

\subsubsection{Representations and Euler forms}\label{sub:series}
Unless specified otherwise, we use left modules over the indicated~$\C$-algebra, of finite dimension over~$\C$. For a module~$M$ put~$M_i=\iota_iM$ and~$\ddim M=(\dim_\C M_i)_{i\in Q_0}$. An arrow~$a:i\to j$ acts by~$M_a:M_i\to M_j$, with~$M_{ba}=M_bM_a$. If~$a$ represents~$f:T_j\to T_i$ then its action on~$\Ext^k_S(T,E)$ is~$u\mapsto u\circ f$ in derived notation. The simple at~$i$ is~$\mathsf S_i$ with~$\ddim\mathsf S_i=\vct_i$ and all arrow maps zero.

For~$A=R$ or~$\Jac$ use the following presentations and evaluate relations by linearity,
\begin{equation*}
 (Q_R,\mathcal R_R)=(Q',\mathcal R),\quad (Q_\Jac,\mathcal R_\Jac)=(Q,\{\partial_a W:a\in Q_1\}),\quad
 \rho(M)=\sum_p b_p M_p\quad\text{if }\rho=\sum_p b_p p.
\end{equation*}
Here~$p$ runs over paths and~$M_{\iota_i}=\mathrm{id}_{M_i}$. Write~$\GL_m=\operatorname{Aut}_\C(\C^m)$ and~$\GL_0=1$. For a left action of a group~$G$ on~$Y$, the quotient stack~$[Y/G]$ assigns to a scheme~$U$ the groupoid of pairs
\begin{equation*}
 (P\to U,\ f:P\to Y),\qquad
 P\text{ a principal right }G\text{-bundle},\qquad f(pg)=g^{-1}f(p).
\end{equation*}
Morphisms are bundle isomorphisms respecting~$f$.

For~$u\ge0$\phantomsection\label{par:quotient} define
\begin{align*}
 \Rep_A(u)&=\left\{(M_a)\in\prod_{a:i\to j\text{ in }Q_A}\Hom_\C(\C^{u_i},\C^{u_j}):
             \rho(M)=0\ \text{for every }\rho\in\mathcal R_A\right\},\\
 G_u&=\prod_{i\in Q_0}\GL_{u_i}(\C),\qquad
 (gM)_a=g_jM_ag_i^{-1},\qquad \cM_A(u)=[\Rep_A(u)/G_u].
\end{align*}
Use the scheme defined by all matrix entries of the relations. Retaining the scheme structure records families over nonreduced bases. For~$\cM_A(u)$ this describes bundles of ranks~$u_i$ at the vertices and arrow maps satisfying the relations. For a group~$G$ write~$BG=[\Spec\C/G]$ for its classifying stack and~$\mathbb G_m=\GL_1$ for the multiplicative group. A submodule is a family of subspaces~$U_i\subseteq M_i$ with~$M_aU_i\subseteq U_j$ for every arrow~$a:i\to j$.

The vertex simples are the only simple $R$-modules, since $Q'$ is acyclic. Thus $[M]\mapsto\ddim M$ identifies the Grothendieck group for short exact sequences with $\Z^{Q_0}$. Write $\HH_R(M,N)=\mathbf R\operatorname{Hom}_R(M,N)$ and $\Ext_R^k(M,N)=H^k\HH_R(M,N)$. The global dimension of $R$ is finite by acyclicity, as we check in Section~\ref{sec:rotation}. Define
\begin{align*}
 \chi_R(\ddim M,\ddim N)&=\sum_{k\ge0}(-1)^k\dim\Ext_R^k(M,N),\\
 \chi_Q(u,v)&=\sum_{i\in Q_0}u_i v_i-\sum_{a:i\to j\text{ in }Q} u_i v_j,\qquad
 B(u,v)=\chi_Q(v,u)-\chi_Q(u,v).
\end{align*}
Here~$\chi_R$ extends bilinearly and~$\chi_Q$ counts all arrows with multiplicity. Write~$B(u,-)$ for the homomorphism~$a\mapsto B(u,a)$ on~$\Lambda_Q$. In particular
\begin{equation}\label{eq:skew}
 B(\vct_i,\vct_j)=m^a_{ij}+m^c_{ij}-m^a_{ji}-m^c_{ji}.
\end{equation}
With the signed map~\eqref{eq:charge}, Section~\ref{sec:rotation} proves the identity
\[
 B(a,b)=h_a r_b-r_a h_b \qquad(a,b\in\Lambda_Q).
\]
In particular $(r_\delta,h_\delta,e_\delta)=(0,0,-1)$, so $B(\delta,-)=0$. This is why the contribution of points cannot be inferred from a change of chamber.

\subsection{Attractor invariants}

\subsubsection{The series and its coefficients}\label{sub:coefficients}
\phantomsection\label{par:virtual}Fix an indeterminate~$y$. For a complex variety~$Y$ let~$W^{\rm wt}$ be the weight filtration on compactly supported rational cohomology~$V=H^k_c(Y,\Q)$. With~$\operatorname{Gr}^{W^{\rm wt}}_j V=W^{\rm wt}_j V/W^{\rm wt}_{j-1} V$, use the virtual Poincar\'e polynomial
\begin{equation*}
 P(Y;y)=\sum_{k,j}(-1)^k y^j\dim\operatorname{Gr}^{W^{\rm wt}}_j H^k_c(Y,\Q),
 \quad P(Y)=P(Y;y),\qquad P([Y/G])=\frac{P(Y)}{P(G)}
\end{equation*}
for products of general linear groups~$G$. For schemes use the reduction, and extend by addition over constructible strata. In particular,
\begin{equation*}
 q=y^2=P(\mathbb A^1),\qquad P(\GL_m)=\prod_{j=0}^{m-1}(q^m-q^j)\quad(m\ge0).
\end{equation*}

\paragraph{The quantum torus.}
Our sign and normalization conventions are
\begin{equation}\label{eq:scalar}
 t=-y,\qquad s=s(y)=t-t^{-1}=y^{-1}-y,\qquad s(y)\frac{t}{q-1}=1.
\end{equation}
\phantomsection\label{par:torusproduct}We work in the positive part of the quantum torus, completed by height. For formal basis elements~$x^u$ the space of series and its product are
\begin{equation*}
 \prod_{u\ge0}\Q(y)x^u,\qquad x^0=1,\qquad x^u\circ x^v=t^{-B(u,v)}x^{u+v}.
\end{equation*}
The completion allows every coefficient to be chosen independently. In each degree only finitely many pairs of nonnegative exponents contribute.

\paragraph{Extracting a coefficient.}
For a series~$G$ and a dimension vector~$D=(D_i)_{i\in Q_0}$, the brackets select the coefficient of the monomial~$x^D$. We then multiply that scalar by~$s(y)$. Explicitly,
\begin{equation}\label{eq:extract}
 G=\sum_{u\ge0}g_u(y)x^u,\qquad
 [x^D]G=g_D(y),\qquad
 s(y)\,[x^D]G=(y^{-1}-y)g_D(y).
\end{equation}
Write~$\supp(G)=\{u\ge0:[x^u]G\ne0\}$ for the support of a series. For example, the unframed Donaldson--Thomas (DT) series of our quiver with potential is
\begin{equation}\label{eq:total}
 \cA=\sum_{u\ge0}t^{\chi_R(u,u)}P(\cM_R(u))x^u .
\end{equation}
Section~\ref{sec:rotation} derives this expression from~$W$. At a single vertex~$i$ there is just the simple representation of dimension~$\vct_i$ with automorphism group~$\GL_1$. Acyclicity gives~$\chi_R(\vct_i,\vct_i)=1$ by the path resolution in Section~\ref{sec:rotation}. Thus
\begin{equation*}
 [x^{\vct_i}]\cA=\frac{t}{q-1},\qquad
 s(y)\,[x^{\vct_i}]\cA=1.
\end{equation*}
We will apply~\eqref{eq:extract} to three different logarithms.

\subsubsection{Semistability and the three logarithms}\label{sub:logs}
\begin{defn}\label{def:factor}
For the algebra~$A=R$ or~$\Jac$ a weight is a homomorphism~$\lambda:\Lambda_Q\to\R^m$ for a finite $m\ge1$ with the lexicographic order. For $x\ne y$ in $\R^m$, $x<y$ means $x_j<y_j$ for $j=\min\{i:x_i\ne y_i\}$. For $b$ in such an ordered group set $\operatorname{sgn}(b)=\mathbf1_{b>0}-\mathbf1_{b<0}$. Put~$\lambda(M)=\lambda(\ddim M)$. For a nonzero module define
\begin{equation*}
 M\text{ is }\lambda\text{-semistable}
 \quad\Longleftrightarrow\quad
 \lambda(M)=0\quad\text{and}\quad
 \lambda(U)\le0\quad(0\ne U\subsetneq M).
\end{equation*}
Stability requires strict inequality. Strictly semistable means semistable and not stable. Denote the corresponding semistable stack by~$\cM_A^{\lambda,\ssm}(u)\subseteq\cM_A(u)$. For a series~$F$ of constant term one define\phantomsection\label{par:middlefactor}~$\pr_\lambda(F)=F_0$ by
\begin{equation*}
 F=F_+\circ F_0\circ F_-,\qquad
 F_\diamond=1+\sum_{\substack{u>0\\\lambda(u)\in I_\diamond}} f_{\diamond,u}x^u
 \quad(\diamond\in\{+,0,-\}),
\end{equation*}
where~$I_+,I_0,I_-$ are the positive cone without zero, the singleton~$\{0\}$ and the negative cone without zero in the ordered target.
\end{defn}
Induction on height gives existence and uniqueness. In degree~$u>0$, subtract from~$[x^u]F$ the contributions involving two or three positive heights. All are known by induction. The sign of~$\lambda(u)$ determines which factor receives the remainder. The order puts subobjects first~\cite[Theorem 3.1 and (3.20)--(3.26)]{MP}.

\paragraph{Logarithms.}\label{par:logs}
For a series~$A$ of zero constant term let~$A^{\circ 1}=A$ and~$A^{\circ(k+1)}=A^{\circ k}\circ A$. Put
\begin{equation*}
 \log_\circ(1+A)=\sum_{k\ge1}\frac{(-1)^{k-1}}{k}A^{\circ k}.
\end{equation*}
On exponents with pairwise zero~$B$, the product is ordinary multiplication. We write~$\log$ for the same series with ordinary powers and~$\exp(A)=\sum_{k\ge0}A^k/k!$ for its inverse. The plethystic logarithm~$\Log$ is inverse to the map
\begin{equation*}
 \Exp(f)=\exp\left(\sum_{k\ge1}\frac{f(y^k,x^k)}{k}\right),\qquad
 x^u\mapsto x^{ku},\qquad t\mapsto-y^k,
\end{equation*}
with~$f$ of zero constant term. Thus~$\Log(\Exp f)=f$ and~$\Exp(\Log F)=F$ for~$F$ of constant term one. The substitution acts on~$y$, so a minus sign in~$t=-y$ remains a minus sign even for even~$k$. We use this convention for all commutative series.

For example, if~$\lambda(\vct_i)=0$, then~$[x^{\vct_i}]\pr_\lambda(\cA)=[x^{\vct_i}]\cA$. A product of two terms of positive height cannot contribute in height one, either to the factorization or to the logarithm. Hence~$s(y)\,[x^{\vct_i}]\log_\circ\pr_\lambda(\cA)=1$.

\phantomsection\label{par:radical}Set $\radR B=\{a\in\Lambda_Q:B(a,u)=0\text{ for all }u\in\Lambda_Q\}$. For $a\in\radR B\cap\Lambda_Q^{\ge0}$ the monomial $x^a$ is central, since $x^a\circ x^u=x^{a+u}=x^u\circ x^a$ for $u\ge0$.

\subsubsection{Self-stability}\label{sub:attractors}
\phantomsection\label{par:target}
Fix a dimension vector $D=(D_i)_{i\in Q_0}>0$. The exponent of the coefficient we seek determines both the \emph{self-stability weight} and the finite box of possible subdimensions,
\begin{equation*}
 \theta_D:\Lambda_Q\to\Z,\quad u\mapsto B(D,u),\qquad
 [0,D]=\{u\in\Lambda_Q:0\le u_i\le D_i\text{ for all }i\in Q_0\}.
\end{equation*}
With three vertices, for example,~$D=(0,1,2)$ has height three and~$[0,D]=\{0\}\times\{0,1\}\times\{0,1,2\}$. Skew symmetry gives~$\theta_D(D)=0$. Bridgeland uses the pairing~$\langle u,v\rangle=-B(u,v)$, so his self-stability weight~$\langle -,D\rangle$ is precisely~$\theta_D$~\cite[Definition~11.3]{Br}.

A generic perturbation of this self-stability weight is a real additive weight~$\lambda$ such that
\begin{equation*}
 \ker\lambda=\Lambda_Q\cap\Q D,\qquad
 \lambda(u)\theta_D(u)>0\quad(u\in[0,D],\ \theta_D(u)\ne0).
\end{equation*}
In the space of weights vanishing on~$D$, these sign conditions contain an open neighborhood of~$\theta_D$. Avoiding countably many proper hyperplanes gives the prescribed kernel. The resulting middle factor has support in~$\Q_{\ge0}D$, so both logarithms below are defined in a commutative algebra. To pass from that factor to a count, take its logarithm first, extract the coefficient of~$x^D$ and normalize as in~\eqref{eq:extract}. Following~\cite[Definitions 2.1--2.2]{XS}, set
\begin{equation}\label{eq:self}
 \bal_*(D;y)=s(y)\,[x^D]\log\pr_\lambda(\cA),\qquad
 \Omega_*(D;y)=s(y)\,[x^D]\Log\pr_\lambda(\cA).
\end{equation}
We call these the rational and integer normalizations of the refined attractor invariant. The distinction between the two logarithms is made explicit in Section~\ref{sub:covers}. Lemma~\ref{lem:trace} and the argument following it prove independence of the perturbation.

\bookmark[level=3,dest=mainthm.1]{Theorem 1}
\begin{mainthm}\label{thm:A}
For every smooth complex del Pezzo surface, geometric helix of bundles and twisted thread as in~\eqref{eq:numbering}, the quiver with potential~\eqref{eq:potentialdef} satisfies
\begin{equation}\label{eq:answer}
 \Omega_*(D;y)=
 \begin{cases}
 1&D=\vct_i\quad(i\in Q_0),\\
 -y^3-b_2y-y^{-1}&D=n\delta\quad(n\ge1),\\
 0&\text{otherwise}
 \end{cases}
 \qquad(D>0).
\end{equation}
For a fixed helix, rotation and common line bundle twists preserve both~$B$ and~$\cA$ in the fixed labels of~\eqref{eq:numbering}.
\end{mainthm}

Sections~\ref{sec:rotation}--\ref{sec:attractors} prove Theorem~\ref{thm:A}. Such helices exist on every smooth del Pezzo surface~\cite[Proposition 4.8]{Bou}. For the collections they studied, Beaujard, Manschot and Pioline predicted vanishing away from the vertex vectors and the point ray~\cite[before (2.59), \S6 and Appendix B]{BMP}. Mozgovoy and Pioline conjectured the values in~\eqref{eq:answer} for the plane, the quadric and the blow-ups of the plane at one or two points~\cite[Conjectures~6.2--6.5]{MP}.

For the plane quiver in Figure~\ref{fig:t9}, Bousseau, Descombes, Le Floch and Pioline proved~\eqref{eq:answer} with~$\delta=(1,1,1)$ and~$b_2=1$~\cite[Theorem~1 and \S5.2]{BDLP}. For the quadric quiver in Figure~\ref{fig:t8a}, Le Floch, Pioline and Raj give the same formula with~$\delta=(1,1,1,1)$ and~$b_2=2$~\cite[(1.4) and \S3.2]{LPR}.

The toric proof~\cite[Lemma 2.1 and \S\S3--8]{XA} uses paths in individual models. For a charge off the point ray supported at two or more vertices, Xing proved that arbitrarily close to self-stability there are generic perturbations with empty semistable locus~\cite[Theorem 7.1]{XC}. The choice of signs for rotating a thread occurs in~\cite[(7.3)--(7.4)]{XC}. Here the factorization at a slope also computes the contribution from its endpoint. At~$n\delta$ the invariant is a logarithmic coefficient. The stack of point representations is also studied in~\cite[Proposition 3.2 and (4.3)]{XC}.

\subsection{Quiver DT invariants in a generic chamber}\label{sub:chamber}
\subsubsection{Weights and chambers}
Keep~$D>0$ fixed. We now vary the stability weight independently of~$\theta_D=B(D,-)$. The charge need not come from a semistable sheaf. Unless otherwise specified, weights in this subsection are additive and take values in the real numbers. For a series~$F$ with constant term one put
\begin{equation}\label{eq:coef}
 \omega\in\Hom_\Z(\Lambda_Q,\R),\quad\omega(D)=0,\qquad C_F(D,\omega)=s(y)\,[x^D]\log_\circ\pr_\omega(F).
\end{equation}

\begin{defn}\label{def:chamber}
Write~$D^\perp=\{\theta\in\Hom_\Z(\Lambda_Q,\R):\theta(D)=0\}$. A weight~$\theta\in D^\perp$ is \emph{generic for~$D$} if
\begin{equation}\label{eq:generic}
 u\in[0,D],\qquad\theta(u)=0\qquad\Longrightarrow\qquad u\in\Q D.
\end{equation}
For~$u\in[0,D]\setminus\Q D$ call~$H_u=\{\theta\in D^\perp:\theta(u)=0\}$ a wall. A chamber for~$D$ is a connected component of~$D^\perp\setminus\bigcup_u H_u$. A weight~$\omega\in D^\perp$ is \emph{admissible for~$D$} if
\begin{equation}\label{eq:admissible}
 \omega(D)=0,\qquad\omega(u)=0\ \Longrightarrow\ B(u,D-u)=0
 \qquad (u\in[0,D]).
\end{equation}
A \emph{generic refinement} of~$\omega$ at~$D$ is a weight~$\theta$ generic for~$D$ for which~$\theta(u)\omega(u)>0$ whenever~$u\in[0,D]$ and~$\omega(u)\ne0$. For a lexicographic weight the same definition means $\operatorname{sgn}\theta(u)=\operatorname{sgn}\omega(u)$ at each nonzero value of $\omega$ in the box, where the first nonzero coordinate gives the sign.
\end{defn}

Generic weights are admissible by skew symmetry. For a lexicographic $\omega=(\omega_1,\ldots,\omega_m)$ with $\omega(D)=0$, the weight $\sum_{j=1}^m\epsilon^{j-1}\omega_j$ preserves every strict sign on the finite box for all sufficiently small $\epsilon>0$. Perturbing slightly in $D^\perp$ away from the finitely many remaining hyperplanes gives a generic refinement. Genericity allows strictly semistable representations when $D=kD'$ for a dimension vector $D'$ and an integer $k>1$. The perturbation in~\eqref{eq:self} is a generic refinement of $\theta_D$. There we imposed a kernel condition on the entire lattice so that we could take logarithms before truncation. For a coefficient of degree $D$ it suffices to control the kernel in $[0,D]$.

\paragraph{The semistable series.}
In the convention of~\cite[(2.41), (2.43)--(2.44) and Theorem 3.1]{MP} the integrated semistable series for $\theta\in D^\perp$ is
\begin{equation*}
 \cA_\theta=\pr_\theta(\cA).
\end{equation*}
Section~\ref{sub:tracefactor} derives this identity from the fibers of the trace of $W$. Reduction along the cut gives~\eqref{eq:total} for the total series. To compute a semistable coefficient using ordinary weights of $R$-modules one needs a separate comparison.

\paragraph{Two normalizations.}
For~$\theta$ generic for~$D$, discard monomials of degrees outside~$[0,D]$. Their closed span is a two-sided ideal. By~\eqref{eq:generic} the image~$\cA_{\theta,\le D}$ of~$\cA_\theta$ is supported on the ray~$\Q_{\ge0}D$. Put~$g=\gcd_{i\in Q_0} D_i$ and~$z=x^{D/g}$. On this ray the form vanishes, so the image belongs to the commutative algebra~$\Q(y)[z]/(z^{g+1})$. Both logarithms are defined there, with substitutions~$y\mapsto y^k$, $z\mapsto z^k$ for~$k\ge1$. Define
\begin{equation}\label{eq:qdt}
 \bal_\theta(D;y)=s(y)\,[x^D]\log\cA_{\theta,\le D},\qquad
 \Omega_\theta(D;y)=s(y)\,[x^D]\Log\cA_{\theta,\le D}.
\end{equation}
These are the rational and integer normalizations of the refined quiver DT invariant. In particular~$\bal_\theta(D;y)=C_{\cA}(D,\theta)$. Signs on~$[0,D]$ determine the factorization through degree~$D$, so both values are constant on each chamber. Avoiding the countably many proper hyperplanes~$\theta(u)=0$ with~$u\in\Lambda_Q\setminus\Q D$ gives a weight in that chamber with integral kernel~$\Lambda_Q\cap\Q D$. Its entire middle factor lies on the ray, recovering~\cite[(3.12)--(3.13)]{MP} and~\cite[Definition 2.1]{XS}. Proposition~\ref{critweight} compares~\eqref{eq:qdt} with the weight realization of critical cohomology.

\subsubsection{Multiple covers and the two normalizations}\label{sub:covers}
The difference between the two coefficients in~\eqref{eq:qdt} depends on divisibility. A divisor of a nonzero class~$v\in\K$ is a positive integer~$k$ such that~$v=kw$ for some~$w\in\K$. In this case write~$k\mid v$ and~$w=v/k$. Since~$d$ in~\eqref{eq:charge} is an integral isomorphism,
\begin{equation*}
 k\mid v\iff k\mid d_i(v)\quad\text{for all }i\in Q_0.
\end{equation*}
For vectors\phantomsection\label{par:vectorcover} write~$k\mid D$ if~$D/k\in\Lambda_Q$. A class or vector is \emph{primitive} if its only divisor is one. Since~$e([\cO_x])=1$ and~$d$ is an integral isomorphism, $\delta$ is primitive. Thus~$\Lambda_Q\cap\Q_{>0}\delta=\Z_{>0}\delta$. For~$k\mid D$ a term of degree~$D/k$ can contribute to degree~$D$ through the substitution~$x^u\mapsto x^{ku}$. We call this a cover of order~$k$.

Let~$A=\cA_{\theta,\le D}$ with~$\theta$ generic for~$D$. Write~$f=\Log A$, so that~$A=\Exp f$. Taking the ordinary logarithm in the commutative algebra of the ray gives
\begin{equation*}
 \log A=\sum_{k\ge1}\frac{f(y^k,x^k)}{k},\qquad
 [x^D]\log A=\sum_{k\mid D}\frac{([x^{D/k}]f)(y^k)}{k}.
\end{equation*}
The coefficient of~$f$ at~$D/k$ is normalized by~$s(y^k)$ after substitution, whereas the left side is normalized by~$s(y)$. This accounts for the \emph{cover factor}
\begin{equation}\label{eq:ell}
 \ell_k(y)=\frac{s(y)}{k\,s(y^k)}
   =\frac{y^{-1}-y}{k(y^{-k}-y^k)}
 \quad(k\ge1),\qquad
 \ell_1(y)=1,\quad \ell_2(y)=\frac1{2(y+y^{-1})}.
\end{equation}
The same weight is generic for~$D/k$, since its box is smaller and its ray is unchanged. Truncating again to that box leaves the coefficient unchanged. We have proved
\begin{equation}\label{eq:qcover}
 \bal_\theta(D;y)=\sum_{k\mid D}\ell_k(y)\,\Omega_\theta(D/k;y^k).
\end{equation}
The calculation works for any commutative series supported on a ray, in particular for the attractor series in~\eqref{eq:self}.

To recover the integer normalization from the rational one, we invert the sum over divisors in~\eqref{eq:qcover}. The inverse uses the arithmetic M\"obius function
\begin{equation}\label{eq:moebius}
 \mu_{\rm ar}(k)=
 \begin{cases}
 0 & \text{if a prime square divides }k,\\
 (-1)^r & \text{if }k\text{ is the product of }r\text{ distinct primes}.
 \end{cases}
 \quad(k\in\Z_{>0})
\end{equation}
The empty product gives~$\mu_{\rm ar}(1)=1$. In particular~$\mu_{\rm ar}(2)=-1$, $\mu_{\rm ar}(4)=0$ and~$\mu_{\rm ar}(6)=1$. The cancellation follows from $\sum_{j\mid k}\mu_{\rm ar}(j)=\mathbf1_{k=1}$, proved in Section~\ref{sub:invert}. It remains to compute the rational invariants in~\eqref{eq:qcover}.

\subsubsection{The flow tree formula}\label{sub:qtree}
Each leaf carries a charge and its rational attractor invariant. A binary tree prescribes how these charges combine. Its internal vertices contribute quantum integers, with a sign test at each split determined by the stability weight.

\paragraph{Labelled leaves.}
Fix~$D\in\Lambda_Q^{\ge0}\setminus\{0\}$ and~$\omega:\Lambda_Q\to\R$ additive with~$\omega(D)=0$. Choose an ordered list~$\gamma=(\gamma_1,\ldots,\gamma_a)$ of positive charges with~$\sum_{j=1}^a\gamma_j=D$. Its entries label the leaves. Distinct leaves may carry the same charge. Put~$P_0=\{1,\ldots,a\}$ and~$a_U=\sum_{j\in U}\gamma_j$ for~$U\subseteq P_0$. Let~$\epsilon$ be a formal variable. For label weights~$\lambda_j\in\R[\epsilon]$ write~$\lambda(U)=\sum_{j\in U}\lambda_j$. Start at the root with
\begin{equation}\label{eq:epsilon}
 \lambda_j=\omega(\gamma_j)+\epsilon^j-\frac1a\sum_{i=1}^a\epsilon^i
 \quad (1\le j\le a).
\end{equation}
For~$f=\sum_{i\ge0} f_i\epsilon^i\ne0$ let~$j=\min\{i:f_i\ne0\}$. Declare~$f>0$ if~$f_j>0$. In particular~$\lambda(P_0)=0$ by~$\omega(D)=0$. Thus~$\epsilon$ is positive and infinitesimal.

\begin{defn}\label{def:tree}
At a nonempty node~$P\subseteq P_0$ with~$\lambda(P)=0$ consider unordered splits~$P=U\sqcup V$ with both children nonempty. Put~$m=B(a_U,a_V)$. A split contributes only if~$m\lambda(U)>0$. Then~$m\ne0$. For a contributing split define the quantum integer and the new weights by
\begin{equation}\label{eq:update}
 [j]_t=\sum_{b=0}^{j-1}t^{j-1-2b}\quad(j\ge1),\qquad
 \lambda'_i=\lambda_i+\frac{\lambda(U)}{m}B(a_P,\gamma_i)\quad(i\in P).
\end{equation}
More generally, for $z\ne0$ in a field put $[j]_z=\sum_{b=0}^{j-1}z^{j-1-2b}$. This equals $(z^j-z^{-j})/(z-z^{-1})$ when $z^2\ne1$. In particular $\ell_k(y)=1/(k[k]_y)$.
In the recursion at a child $U$, replace the old weights by~$\lambda^\prime|_U=(\lambda^\prime_i)_{i\in U}$. Define~$\mathsf T(P,\lambda)=1$ when~$|P|=1$. Otherwise put
\begin{equation*}
 \mathsf T(P,\lambda)=
 \sum_{\substack{P=U\sqcup V\\ m\lambda(U)>0}}
 [|m|]_t\,\mathsf T(U,\lambda'|_U)\,\mathsf T(V,\lambda'|_V),
 \qquad
 \mathsf T_\omega(\gamma)=\mathsf T(P_0,\lambda).
\end{equation*}
The value of an empty sum is zero. The last equality uses~\eqref{eq:epsilon} and also applies to a singleton.
\end{defn}
The update is independent of the order of the two children, and~$\lambda'(U)=\lambda'(V)=0$ since~$B(a_P,a_U)=-m$ and~$B(a_P,a_V)=m$. The recursion runs through labelled rooted binary trees.

The tree sum is symmetric in the list when~$\omega$ satisfies~\eqref{eq:admissible}, as we prove in Proposition~\ref{prop:ordered}. For example, if~$B(\vct_i,\vct_j)=1$ and~$\omega=0$, the two orders of~$(\vct_i,\vct_j)$ give one and zero, respectively, since $\lambda_1=(\epsilon-\epsilon^2)/2>0$. Here~\eqref{eq:admissible} fails. Section~\ref{sec:counter} tests the effect of averaging over orders.

\paragraph{Partitions at the vertices.}
By Theorem~\ref{thm:A} and~\eqref{eq:ell}--\eqref{eq:qcover}, the rational attractor value of a leaf of charge~$k\vct_i$ is~$\ell_k(y)=s(y)/(k\,s(y^k))$. Thus grouping the leaves at vertex~$i$ amounts to partitioning~$D_i$. Write~$n_{ik}$ for the number of parts of size~$k$ at~$i$ and put
\begin{equation}\label{eq:vertexsum}
 \mathsf{Part}(D)=\left\{(n_{ik})_{i\in Q_0,\,k\ge1}:n_{ik}\in\Z_{\ge0},\
 \sum_{k\ge1}k n_{ik}=D_i\text{ for each }i\in Q_0\right\}.
\end{equation}
For~$\mathbf n\in\mathsf{Part}(D)$ let~$\gamma(\mathbf n)$ list, in lexicographic order of $(i,k)$, $n_{ik}$ separately labelled copies of each $k\vct_i$. For example, when~$D=\vct_i+2\vct_j$ with~$i\ne j$, the lists up to order are
\begin{equation*}
 (\vct_i,2\vct_j),\qquad(\vct_i,\vct_j,\vct_j).
\end{equation*}
Their factors multiplying the tree sum in~\eqref{eq:qvertex} are~$\ell_2(y)$ and~$1/2!$, respectively. The first list has a double cover at~$j$. The second has two equal charges whose labels can be exchanged. Section~\ref{sub:planeexamples} evaluates these terms for a line in~$\PP^2$.

\ifdim\pagetotal>.91\textheight\newpage\fi
\bookmark[level=3,dest=mainthm.2]{Theorem 2}
\begin{mainthm}\label{thm:quiver}
Fix a quiver with potential as in Theorem~\ref{thm:A}. Let~$D>0$ be any dimension vector and~$\theta$ any weight generic for~$D$. Then
\begin{align}
 \bal_\theta(D;y)
 &=\sum_{a=1}^{|D|}\frac{1}{a!}
 \sum_{\substack{\gamma_1+\cdots+\gamma_a=D\\ \gamma_j>0}}
 \mathsf T_\theta(\gamma_1,\ldots,\gamma_a)
 \prod_{j=1}^a\bal_*(\gamma_j;y),\label{eq:alltrees}\\
 \Omega_\theta(D;y)
 &=\sum_{k\mid D}\mu_{\rm ar}(k)\ell_k(y)\bal_\theta(D/k;y^k).\label{eq:qinv}
\end{align}
The inner sum in~\eqref{eq:alltrees} runs over ordered lists, including repetitions. More explicitly, off the point ray one has
\begin{equation}\label{eq:qvertex}
 \bal_\theta(D;y)=\sum_{\mathbf n\in\mathsf{Part}(D)}\mathsf T_\theta(\gamma(\mathbf n))
 \prod_{\substack{i\in Q_0\\1\le k\le D_i}}
 \frac{\ell_k(y)^{n_{ik}}}{n_{ik}!}\quad(D\notin\Z_{>0}\delta).
\end{equation}
On the point ray the values are independent of the chamber. For~$n\ge1$ and~$D=n\delta$ they are
\begin{equation}\label{eq:qpoint}
 \bal_\theta(n\delta;y)=-\sum_{k\mid n}\ell_k(y)\frac{P(S;y^k)}{y^k},
 \qquad \Omega_\theta(n\delta;y)=-\frac{P(S;y)}{y}.
\end{equation}
If~$B(D,-)=0$ and~$D\notin\Z_{>0}\delta$, both invariants vanish.

More generally, if~$\omega$ is admissible for~$D$ and~$\theta$ is any generic refinement of~$\omega$ at~$D$, then
\begin{equation}\label{eq:qwall}
 C_{\cA}(D/k,\omega)=\bal_\theta(D/k;y)\qquad(k\mid D).
\end{equation}
In~\eqref{eq:alltrees} and~\eqref{eq:qvertex} one may then use~$\omega$ in the tree weights.
\end{mainthm}

Section~\ref{sec:trees} proves Theorem~\ref{thm:quiver}. Here~$P(S;y)=1+b_2y^2+y^4$ by Lemma~\ref{lem:pointseries}. Away from the point ray, only the skew form and the signs specifying the chamber enter the computation. The comparison in~\eqref{eq:qwall} concerns logarithmic coefficients. It does not identify the moduli stacks on the wall with those in the neighboring chambers. Section~\ref{sub:twochambers} gives a two-chamber calculation, including a nonprimitive dimension vector.

\subsection{Sheaf counts for the anticanonical polarization}\label{part:comparison}
\subsubsection{Sheaf classes and stability}\label{sub:window}
To pass from Theorem~\ref{thm:quiver} to a count on $X$, one must choose both a charge and a weight. The choice depends on the dimension of the support. We first give the stability test that the quiver weight must reproduce.

\begin{defn}\label{def:purity}
For a coherent sheaf~$E$ let~$\operatorname{Ann}E=\{f:fE=0\}$ be its annihilator ideal sheaf. Its zero scheme~$\operatorname{Supp}E=V(\operatorname{Ann}E)$ is the support. Proper support means~$\operatorname{Supp}E\to\Spec\C$ is proper. Take~$E\ne0$ on~$S$ or with proper support on~$X$. On~$X$ the support maps finitely to~$S$, since the map is proper and affine. Set~$v(E)=[E]$ on~$S$ and~$v(E)=[\pi_*E]$ on~$X$. Write~$P_E=P_{v(E)}$ and~$\dim E=\dim\operatorname{Supp}E$. Define
\begin{equation*}
 E\text{ pure of dimension }d
 \quad\Longleftrightarrow\quad
 \dim F=d\quad\text{for every }0\ne F\subseteq E .
\end{equation*}
For~$u$ with nonzero Hilbert polynomial let~$\widehat P_u=P_u/\operatorname{lc}(P_u)$, dividing by the leading coefficient. A pure~$E$ is Gieseker semistable if
\begin{equation*}
 \widehat P_{v(F)}(m)\le\widehat P_{v(E)}(m)
 \quad(m\gg0)\qquad\text{for each }0\ne F\subsetneq E .
\end{equation*}
Stability requires strict inequality for every such~$F$. This includes subsheaves of equal rank.
\end{defn}

\phantomsection\label{par:slopes}Formula~\eqref{eq:hilbert} gives three comparisons. We abbreviate~$r(v(E))$ to~$r(E)$ and use the same convention for other functions of the class. In dimension two, order the pairs
\begin{equation*}
 p(u)=(\mu(u),\nu(u))=\big(h(u)/r(u),e(u)/r(u)\big)\qquad(r(u)>0)
\end{equation*}
lexicographically, so~$(a,b)<(a',b')$ means~$a<a'$ or~$a=a'$ and~$b<b'$. In dimension one, $r(u)=0$ and~$h(u)>0$, so compare the constants~$\tau(u)=e(u)/h(u)$ of~$\widehat P_u(m)=m+\tau(u)$. \phantomsection\label{par:cycle}For a curve sheaf~$F$ on~$S$, the generic length along each irreducible curve component of the support~$Z$ with generic point~$\eta_Z$ gives its multiplicity in the support cycle,
\begin{equation*}
 \operatorname{cyc}(F)=\sum_Z\operatorname{length}_{\cO_{S,\eta_Z}}(F_{\eta_Z})\,Z,
 \qquad c_1(F)=[\operatorname{cyc}(F)],\qquad h(F)=H\cdot\operatorname{cyc}(F).
\end{equation*}
Indeed, the determinant of a resolution over the discrete valuation ring at~$\eta_Z$ has order equal to the module length, by diagonalization. In dimension zero the reduced polynomial is~$1$ and~$e(u)$ is the length. On~$S$ a sheaf of positive rank is pure exactly when it is torsion-free, i.e.\ $F\subseteq E$ and~$r(F)=0$ imply~$F=0$. For a torsion-free sheaf~$E$ we also use slope semistability,
\begin{equation*}
 \mu(F)\le\mu(E)\qquad(0<r(F)<r(E),\ F\subset E),
\end{equation*}
with strict inequality for slope stability. Write~$\sigma=\widehat P$ with eventual order for Gieseker stability or~$\sigma=\mu$ for slope stability. With nonzero quotients~$F_j$ use the conventions
\begin{align*}
 &0=E_0\subset E_1\subset\cdots\subset E_l=E,\qquad F_j=E_j/E_{j-1},\\
 &\text{Harder--Narasimhan}\quad F_j\text{ semistable},\quad
 \sigma(F_1)>\cdots>\sigma(F_l),\\
 &\text{Jordan--H\"older}\hspace{2.9em} F_j\text{ stable},\qquad\quad
 \sigma(F_j)=\sigma(E)\quad(1\le j\le l).
\end{align*}
The second filtration is for semistable~$E$. For slope stability take saturated steps, so that~$E/E_j$ is torsion-free.

\phantomsection\label{par:sheafstacks}Fix $Y\in\{S,X\}$ and $v\in\K$. For sheaf stacks and numerical counts we give the space first and the stability condition second. We suppress $S$ in the notation for its moduli spaces and their structural maps. For example, $X,H$ refers to sheaves on $X$ tested with $\pi^*H$, and $S,H$ to sheaves on $S$ tested with $H$. For a quiver the model $(Q,W)$ stays fixed and only the weight appears in the subscript. For a scheme~$U$ of finite type over~$\C$, let~$\bar u:\Spec k\to U$ range over geometric points, with~$k$ algebraically closed. Use a subscript~$k$ for extension of scalars and write~$\mathcal E_{\bar u}$ for the restriction to~$Y_k=Y\times\Spec k$. The objects of the stack~$\cM_{Y,H}(v)$ over~$U$ are families~$\mathcal E\in\Coh(Y\times U)$ satisfying
\begin{equation*}
 \begin{gathered}
 \mathcal E\text{ flat over }U,\qquad\operatorname{Supp}\mathcal E\to U\text{ proper},\\
 v(\mathcal E_{\bar u})=v,\qquad \mathcal E_{\bar u}\text{ Gieseker semistable for every }\bar u,
 \end{gathered}
\end{equation*}
with isomorphisms as arrows and pullback as base change. Use Definition~\ref{def:purity} over~$k$. For~$G=\mathcal E_{\bar u}$ on~$S_k$ or~$G=(\pi_k)_*\mathcal E_{\bar u}$ in the local case, interpret the class in the fixed lattice by~$d_i(v(\mathcal E_{\bar u}))=-\chi_{S_k}((T_i)_k,G)$ for all~$i\in Q_0$. An empty moduli problem contributes zero. We count the zero sheaf separately by the constant term.

A finite-length sheaf~$A$ on~$Y_k$ has length~$\dim_k H^0(Y_k,A)$. Let~$\Coh_n Y$ denote the stack of flat families with proper support and all fibers of length~$n$. Every nonzero such fiber is semistable. For a fixed closed point~$x\in S$ we therefore have
\begin{equation*}
 \Coh_0 Y=\{\mathbf 0\},\qquad \Coh_n Y=\cM_{Y,H}(n[\cO_x])\quad(n\ge1).
\end{equation*}
The class specifies no support point.

To group classes with the same reduced Hilbert polynomial, fix~$p_0=(\mu_0,\nu_0)\in\Q^2$ and~$\tau_0\in\Q$. The index sets in support dimensions two, one and zero are
\begin{align*}
 \Gamma_2(p_0)&=\{u\in\K:r(u)>0,\ p(u)=p_0\},\\
 \Gamma_1(\tau_0)&=\{u\in\K:r(u)=0,\ h(u)>0,\ \tau(u)=\tau_0\},\\
 \Gamma_0&=\{n[\cO_x]:n\in\Z_{>0}\}\,.
\end{align*}
\phantomsection\label{par:gamma}The last line specifies the point class itself. When~$b_2>1$, a nonzero divisor class perpendicular to~$H$ can have degree zero, so imposing only~$r=h=0$ would admit extraneous classes. Let~$\Gamma$ denote one of these sets. On the additive monoid~$\Gamma^+=\Gamma\cup\{0\}$ set~$\operatorname{size}(0)=0$. Its nonzero elements have positive additive size
\begin{equation}\label{eq:size}
 \operatorname{size}(u)=
 \begin{cases}
 r(u)&u\in\Gamma_2(p_0),\\
 h(u)&u\in\Gamma_1(\tau_0),\\
 n&u=n[\cO_x]\in\Gamma_0.
 \end{cases}
\end{equation}
We use series in commuting monomials with coefficients in~$\Q(y)$ and only finitely many nonzero coefficients in each bounded range of sizes. For~$u,v\in\Gamma^+$ the conventions are
\begin{equation*}
 z^0=1,\qquad z^u z^v=z^{u+v},\qquad [z^v]\sum_{u\in\Gamma^+}g_u(y)z^u=g_v(y).
\end{equation*}
The $k$th Adams operation is the substitution $\psi_k(g_u(y)z^u)=g_u(y^k)z^{ku}$ of Section~\ref{sub:logs}, for $k\ge1$. Lemma~\ref{lem:bounded} ensures that the following series belongs to this completion.
\begin{equation}\label{eq:Ip}
 I(\Gamma)=1+\sum_{u\in\Gamma}t^{\chi_S(u,u)}P(\cM_{S,H}(u))z^u,\quad
 I_{p_0}=I(\Gamma_2(p_0)),\quad I^{(1)}_{\tau_0}=I(\Gamma_1(\tau_0))\,.
\end{equation}
For positive rank, Manschot and Mozgovoy relate the analogue of~$I_{p_0}$ in~\eqref{eq:Ip} for their polarization to the intersection cohomology of the coarse moduli spaces~\cite[Theorem~1.1]{MM}. Their theorem assumes a generic polarization~$H^\prime$ with~$H^\prime\cdot K_S<0$. In the first comparison we fix~$H=-K_S$, which need not be generic, and work with the stack series itself. Theorem~\ref{icmap} below treats arbitrary rational polarizations.

For~$\Gamma_0$ write~$z^n$ for~$z^{n[\cO_x]}$ and~$n$ for the argument of an invariant.

The following identities give the local Donaldson--Thomas counts in terms of a surface series. For $v\in\Gamma$ they read
\begin{equation}\label{eq:Hcompute}
 \bal_{X,H}(v;y)=s(y)[z^v]\log I(\Gamma),\qquad
 \Omega_{X,H}(v;y)=s(y)[z^v]\Log I(\Gamma).
\end{equation}
The bar indicates the rational count. The second count removes multiple covers. Applying the same inversion as in~\eqref{eq:qinv} to $I(\Gamma)$ gives
\[
 \Omega_{X,H}(v;y)=\sum_{k\mid v}\mu_{\rm ar}(k)\ell_k(y)\bal_{X,H}(v/k;y^k).
\] Section~\ref{sub:hall} defines the two counts intrinsically on $X$ using flags of sheaves. Lemma~\ref{lem:ptflag} proves~\eqref{eq:Hcompute} for all three support dimensions. For points, this comparison concerns integrals only. A point of $X$ can lie off the zero section.

\subsubsection{The charge and weight for a sheaf class}\label{sub:rec}
Each row of the table below uses a twisted thread $T$ with signed charge map $d_T$. We suppress $T$ once the choice has been made. The endpoints of its slope interval are\phantomsection\label{par:boundsfirst}
\begin{equation*}
 \alpha=\max_{i\in Q_0}\mu(T_i(K)),\qquad \beta=\min_{i\in Q_0}\mu(T_i).
\end{equation*}

\begin{defn}
For a twisted thread~$T$ and~$p_0=(\mu_0,\nu_0)\in\Q^2$, define the window~$\mathcal W_T$ and the weight~$\eta_{p_0}:\Lambda_Q\to\Q^2$ by
\begin{align}
 \mathcal W_T&=\left\{p_0\in\Q^2:\max_{i\in Q_0}p(T_i(K))<p_0<\min_{i\in Q_0}p(T_i)\right\},\label{eq:window}\\
 \eta_{p_0}(d(u))&=\big(h(u)-\mu_0 r(u),\,e(u)-\nu_0 r(u)\big).\label{eq:eta}
\end{align}
\end{defn}

\paragraph{Positive rank.}
In positive rank take a thread with $p(v)\in\mathcal W_T$. Section~\ref{sub:coverage} proves that rotations and twists suffice away from the plane. On $\PP^2$ the consecutive line bundles miss $v=r[\cO(a_0)]$ for $a_0\in\Z$. For these classes the second row uses $(\cO(a_0+1),\cO(a_0+2),\cO(a_0+3))$ in vertex order $1,2,3$. Alternatively, the thread $(\cO(1),T_{\PP^2},\cO(2))$ twisted by $\cO(a_0)$ (Section~\ref{model:tangent}) puts the same classes in the first row with $D=r\vct_2$.

\paragraph{Curve classes.}
Fix a twisted thread with a summand $\cO_S$ and $\alpha<\beta$. Choose
\begin{equation*}
 b\in\Q,\quad \alpha<b<\beta,\qquad
 c\in\R\setminus\Q,\quad c>1+\frac{|b|}{2}+\frac{b^2}{d_S}.
\end{equation*}
Each reference model in Sections~\ref{sec:toric} and~\ref{sec:blocks} has a line summand and $\alpha<\beta$. Twisting by the inverse of the line makes it trivial and translates both endpoints by the same amount. For a curve class $v$ and $n\in\Z_{>0}$ put
\begin{align}
 v_n&=v(-nH),\qquad N_n=n-\tau(v),\qquad D_n=d(v_n),\nonumber\\
 \omega^{\rm cur}_{H,n}:\Lambda_Q&\to\R,\qquad \omega^{\rm cur}_{H,n}(d(u))=e_u-c r_u+N_n(h_u-b r_u)\quad(u\in\K).\label{eq:curveweight}
\end{align}

\paragraph{Points.}
For length $n$ take a thread with $\alpha<\beta$ and $b\in(\alpha,\beta)$. For a length-$n$ sheaf $E$ on $X$ we apply the unshifted functor $\Psi$ to $\pi_*E$ on $S$. This accounts for the sign $-d_T$ in the last row.

In the table $a\in\Lambda_Q$ is an arbitrary charge and $r_a,h_a,e_a$ are the coordinates of Section~\ref{par:basis}. Each row specifies a charge $D$ and an additive weight $\omega:\Lambda_Q\to\R$ with $\omega(D)=0$. In all four cases $k\mid v$ if and only if $k\mid D$, since $d_T$, negation and twisting by $-nH$ are integral isomorphisms. In the curve case $\tau(v/k)=\tau(v)$, so the weight is unchanged at the same twist.
\begin{center}\small
\phantomsection\label{par:sheafweights}\renewcommand{\arraystretch}{1.32}
\begin{tabular}{@{}lll@{}}
\toprule
Sheaf class&$D$&$\omega(a)$ for~$a\in\Lambda_Q=\Z^{Q_0}$\\
\midrule
Positive rank in the window&$d_T(v)$&$-B(D,a)$\\
Plane endpoint~$r[\cO(a_0)]$&$-d_T(v)=r\vct_3$&$-B(D,a)$\\
Curve, large~$n$&$d_T(v(-nH))$&$\omega^{\rm cur}_{H,n}(a)=e_a-c\,r_a+N_n(h_a-b\,r_a)$\\
Length~$n$&$-d_T(v)=n\delta$&$\lambda_b(a)=h_a-b\,r_a$\\
\bottomrule
\end{tabular}
\end{center}
In the first row of the table the weight has a simple geometric interpretation. For $u\in\K$,
\[
 -B(D,d_T(u))=r_vh_u-h_vr_u=r_v\bigl(h_u-\mu(v)r_u\bigr).
\]
It tests the first coordinate of $p$ and suffices to extract the coefficient. The equivalence of stacks uses both coordinates of $\eta_{p(v)}$ in~\eqref{eq:eta}. In the last row $\lambda_b$ recovers the point sheaves. For their coefficient we may also use the zero weight, since $n\delta\in\radR B$ and Lemma~\ref{lem:trace} gives
\begin{equation*}
 C_{\cA}(n\delta,\lambda_b)
 =s(y)\,[x^{n\delta}]\log_\circ\cA
 =C_{\cA}(n\delta,0)\qquad(n\ge1).
\end{equation*}

\ifdim\pagetotal>.86\textheight\newpage\fi
\bookmark[level=3,dest=mainthm.3]{Theorem 3}
\begin{mainthm}\label{thm:B}
Let $S$ be a smooth complex del Pezzo surface, $X=\tot_S(K_S)$ and $H=-K_S$. Fix $v\in\Gamma$ for one of the three index sets of Section~\ref{sub:window}. Consider pure sheaves on $X$ with proper support, Gieseker semistable for $\pi^*H$, with counts given by~\eqref{eq:Hcompute}. Choose $(D,\omega)$ as above, taking $n$ sufficiently large for curves. A sufficient bound is given in~\eqref{eq:large}. In the first row, if $D$ has a negative coordinate, both counts vanish.

In every other case $D>0$ and $\omega$ is admissible for $D$. For any generic refinement $\theta$ of $\omega$ at $D$ we have
\begin{align}
 \bal_{X,H}(v/k;y)&=C_{\cA}(D/k,\omega)=\bal_\theta(D/k;y)
       \qquad(k\mid v),\label{eq:root}\\
 \Omega_{X,H}(v;y)&=\Omega_\theta(D;y)
       =\sum_{k\mid v}\mu_{\rm ar}(k)\ell_k(y)\bal_{X,H}(v/k;y^k).\label{eq:invert}
\end{align}
In positive support dimension, the partitions in~\eqref{eq:vertexsum} give the explicit expression
\begin{equation}\label{eq:trees}
 \bal_{X,H}(v;y)=\sum_{\mathbf n\in\mathsf{Part}(D)}\mathsf T_\omega(\gamma(\mathbf n))
 \prod_{\substack{i\in Q_0\\1\le k\le D_i}}
 \frac{\ell_k(y)^{n_{ik}}}{n_{ik}!}\,.
\end{equation}
For $v=n[\cO_x]$ only the single leaf of charge $n\delta$ contributes to~\eqref{eq:alltrees}. Thus $\bal_{X,H}(v;y)=\bal_*(n\delta;y)$ and $\Omega_{X,H}(v;y)=-P(S;y)/y$.

At~$y=1$ we obtain the generalized numerical DT invariant~$\bal_{X,H}(v;1)$ by taking the limits~$\ell_k(1)=1/k^2$ and~$[j]_{-1}=(-1)^{j-1}j$.
\end{mainthm}

Sections~\ref{sec:sheaves}--\ref{sec:points} establish the comparison for each support dimension. Section~\ref{sec:comparison} proves Theorem~\ref{thm:B} by passing to a generic weight after extracting the logarithmic coefficient. Section~\ref{sub:planeexamples} illustrates all three cases on $\PP^2$. The chamber may depend on the class.

\subsection{Changing the polarization in positive rank}
\subsubsection{Refining Gieseker stability}\label{par:J}
Theorem~\ref{thm:B} uses the anticanonical class twice, first in the stability test and then in the skew form of the quiver. When the polarization changes, only the first of these changes. This is the reason for the third entry in the refinement below.

For a rational ample class $J$ on $S$, scale by a positive integer to make it integral. For $u\in\K$ put $P_{J,u}(m)=e(u(mJ))$, using the class of $\pi_*E$ on the local side. Riemann--Roch gives

\[
 P_{J,u}(m)=\tfrac12 r_u J^2m^2+(J\cdot c_u+\tfrac12 r_u H\cdot J)m+e_u .
\]
Use the same purity and reduced-polynomial test with $P_{J,u}$. At fixed support dimension the comparison value is
\[
 p_J(u)=
 \begin{cases}
  (\mu_J(u),\nu(u))=(J\cdot c_u/r_u,e_u/r_u)&r_u>0,\\
  e_u/(J\cdot c_u)&r_u=0,\ J\cdot c_u>0,\\
  1&u\text{ of positive length}.
 \end{cases}
\]
Scaling $J$ preserves all comparisons. In positive rank we also use Zowislok's $(J,H)$-stability~\cite[Definition~7.1 and Lemma~7.2]{Zow}. Compare subsheaves by the lexicographic triple
\begin{equation}\label{weights}
 \xi_J(u)=(\mu_J(u),\nu(u),-\mu_H(u)),\qquad \mu_H(u)=h_u/r_u .
\end{equation}
Thus if $p_J(F)=p_J(E)$, refined semistability requires $\mu_H(F)\ge\mu_H(E)$ for $0\ne F\subset E$. Unless otherwise specified, we retain $\mu=\mu_H$.

\subsubsection{Stable closures and the refinement map}\label{setup}
Write $\sigma=J$ for the Gieseker test $p_J$ and, in positive rank, $\sigma=\xi_J$ for the refinement~\eqref{weights}. We abbreviate $\xi_J$ to $\xi$ when $J$ is fixed. For $A\in\{S,X\}$ define $\cM_{A,\sigma}(v)$ by the family conditions of Section~\ref{sub:window} with this test on each geometric fiber. In dimension zero $\cM_{A,J}(n[\cO_x])=\Coh_n A$ for every $J$. In positive rank
\[
 F\in\cM_{A,\xi}(v)\ \Longleftrightarrow\
 \begin{cases}
 F\in\cM_{A,J}(v),\\
 \mu_H(G)\ge\mu_H(F)\text{ if }0\ne G\subset F,\ p_J(G)=p_J(F).
 \end{cases}
\]
For $\xi_J$-stability one retains $J$-semistability and imposes the strict inequality $\mu_H(G)>\mu_H(F)$ for every proper nonzero subobject with $p_J(G)=p_J(F)$. In particular a strictly $J$-semistable sheaf can be $\xi_J$-stable.

A \emph{good moduli map} $\rho:\mathcal M\to M$ from an algebraic stack to an algebraic space is quasi-compact, the unit $\cO_M\to\rho_*\cO_{\mathcal M}$ is an isomorphism and $\rho_*$ is exact on quasi-coherent sheaves. For the surface stack write $\rho_{\sigma,v}$ for this map, $j_{\sigma,v}$ for the inclusion of the stable locus and $Y_\sigma(v)$ for its reduced closure, called the \emph{stable closure}.
\begin{equation}\label{goodsigma}
 \rho_{\sigma,v}:\cM_{S,\sigma}(v)\to M_\sigma(v),\qquad
 j_{\sigma,v}:M_\sigma^\st(v)\hookrightarrow M_\sigma(v),\qquad
 Y_\sigma(v)=\overline{M_\sigma^\st(v)}_{\rm red}.
\end{equation}

Here $M_J(v)$ is the projective Gieseker space~\cite[Ch.~4]{HL}. Lemma~\ref{git} constructs the refined space. Closed points are polystable objects, namely direct sums of stable objects of the given value. The map sends a semistable sheaf to the isomorphism class of its graded object
\[
 \operatorname{gr}_\sigma F=\bigoplus_{d=1}^{l}F_d/F_{d-1}
\]
for a Jordan--H\"older filtration in the corresponding category. The unordered factors are unique up to isomorphism. Write $[F]_\sigma=\rho_{\sigma,v}(F)$ for the moduli point of $F$ and $[F]\in\K$ for its numerical class. Forgetting the refinement induces the map
\begin{equation}\label{refmap}
 f_v:M_\xi(v)\longrightarrow M_J(v),\qquad
 [F]_\xi\longmapsto[\operatorname{gr}_J F]_J,\qquad
 f_v\rho_{\xi,v}=\rho_{J,v}|_{\cM_{S,\xi}(v)}.
\end{equation}

Use rational constructible complexes in the classical topology. Let $\Q_Y$ be the constant rational sheaf in degree zero, $\mathbf R\Gamma$ the derived global sections functor and $j_!$ extension by zero along an open immersion $j$. Write $\mathbb D$ for Verdier duality and $\mathbb H^a(Y,C)=H^a(\mathbf R\Gamma(Y,C))$. For the middle perverse structure a constructible complex $C$ is perverse precisely when, on an adapted stratification by smooth strata $Z$,
\[
 H^a(C_x)=H^a((\mathbb D C)_x)=0
 \quad(x\in Z,\ a>-\dim Z).
\]
Write $\,{}^pH^i$ for its cohomology functors. \phantomsection\label{par:ICdef}On a pure $d$-dimensional variety $Y$ with dense smooth open $j:U\hookrightarrow Y$, the perverse intersection complex is
\[
 \IC_Y=j_{!*}\Q_U[d]
   =\operatorname{im}\big({}^pH^0\mathbf Rj_!\Q_U[d]\to{}^pH^0\mathbf Rj_*\Q_U[d]\big).
\]
We take the image in perverse sheaves. Equivalently, $\IC_Y$ is the perverse extension of $\Q_U[d]$ for which both vanishings above also hold at $a=-\dim Z$ on every boundary stratum. We extend by zero into any ambient moduli space and use zero for the empty set. Set
\[
 IH^j(Y,\Q)=\mathbb H^{j-d}(Y,\IC_Y),\qquad
 \IP(Y;y)=\sum_j(-1)^j y^j\dim IH^j(Y,\Q).
\]
For smooth projective $Y$ this gives $P(Y;y)$.

Assume now that the support has dimension one or two. Use $\sigma=J$ in both dimensions and allow $\sigma=\xi_J$ only in positive rank. Put $m_v=-\chi_S(v,v)$ and $D_v=m_v+1$. A $\sigma$-stable sheaf $F$ has $\End_S(F)=\C$. Indeed, the image of a nonzero endomorphism is both a quotient and a subsheaf, so the endomorphism is invertible, and every finite-dimensional division algebra over $\C$ is $\C$. Since $F$ is $J$-semistable, Lemma~\ref{local} gives $\Ext^2_S(F,F)=0$. Thus the stable locus, if nonempty, is smooth of dimension $\dim\Ext^1_S(F,F)=D_v$. Define
\begin{equation}\label{ic}
 \om_{S,\sigma}(v;y)=t^{-D_v}\IP(Y_\sigma(v);y)
   =\sum_{a\in\Z} t^a\dim\mathbb H^a(M_\sigma(v),\IC_{Y_\sigma(v)}),\qquad t=-y .
\end{equation}
The stable closure may be empty even when $M_\sigma(v)$ is nonempty, as allowed in~\cite[\S7.3, (207)]{Moz}. For a point, the Koszul resolution gives $\dim\Ext^i_S(\cO_x,\cO_x)=\binom{2}{i}$ for $0\le i\le2$. Thus $1-\chi_S(\cO_x,\cO_x)=1$, whereas the coarse moduli space is the surface $S$. Section~\ref{pointdiagonal} treats local point sheaves via their support map.

\subsubsection{The DT series of a fixed refined value}\label{sub:ordered}
Fix the support dimension $d_0\in\{1,2\}$ and a value $p$ of $p_J$. Write
\[
 \Gamma_{J,p}=\{u\in\K:\ u=[F]\text{ for a nonzero pure sheaf on }S
             \text{ of dimension }d_0,\ p_J(u)=p\}.
\]
The semistables of these data, together with zero, form a slice. Sum over $\Gamma_{J,p}$ at fixed $p$, with missing coefficients zero. By~\eqref{eq:RRgeneral} and~\eqref{eq:B},
\[
 b(u,w)=\chi_S(u,w)-\chi_S(w,u)=r_u h_w-h_u r_w=-B(d(u),d(w)).
\]
For $p_J(u)=p$ write
\[
 a_J(u)=t^{\chi_S(u,u)}P(\cM_{S,J}(u)),\qquad
 I_{J,p}=1+\sum_{p_J(u)=p}a_J(u)z^u,\qquad
 z^u\circ z^w=t^{b(u,w)}z^{u+w}.
\]
Complete by rank in dimension two and by $J\cdot c_u$ in dimension one. At fixed $p$ and fixed positive rank, both $J\cdot c_u$ and $e_u$ are fixed. Write $J^\perp=\{c\in\operatorname{NS}(S)\otimes_\Z\R:J\cdot c=0\}$. Gieseker semistability implies slope semistability, so $c_u^2/(2r_u)\ge\ch_2(u)$ by the Bogomolov inequality. The intersection form is negative definite on $J^\perp$. Thus the quadratic term in the perpendicular component of $c_u$ dominates the linear term in $h_u$, leaving only finitely many possibilities for $c_u$. In dimension one choose a basis $A_i$ of numerical divisor classes and $\epsilon>0$ with $J\pm\epsilon A_i$ ample for all $i$. For an effective $c_u$ we have $\epsilon|A_i\cdot c_u|\le J\cdot c_u$. A degree bound therefore leaves only finitely many integral $c_u$, and $p$ fixes $e_u$ for each. In positive rank put
\[
 I_{\xi,p,a}=1+\sum_{\substack{p_J(u)=p\\\mu_H(u)=a}}
 t^{\chi_S(u,u)}P(\cM_{S,\xi}(u))z^u \qquad (a\in\Q).
\]
For $r_v>0$ take $p=p_J(v)$ and $a=\mu_H(v)$, so $\xi_J(v)=(p,-a)$. The product on this slice is commutative since $h_u=ar_u$ and $h_w=ar_w$ imply $b(u,w)=0$. Define the rational and integer DT invariants for the refined stability by

\begin{equation}\label{xidt}
 \bal_{X,\xi_J}(v;y)=s(y)[z^v]\log I_{\xi,p,a},\qquad
 \Omega_{X,\xi_J}(v;y)=s(y)[z^v]\Log I_{\xi,p,a}.
\end{equation}
Here $\log$ is ordinary and $\Log$ is plethystic, with $\psi_k(g(y)z^u)=g(y^k)z^{ku}$. As in Section~\ref{sub:covers},
\[
 \Omega_{X,\xi_J}(v;y)
  =\sum_{k\mid v}\mu_{\rm ar}(k)\ell_k(y)\bal_{X,\xi_J}(v/k;y^k).
\]
Section~\ref{refinedflags} derives~\eqref{xidt} from the local flag integral, independently of the comparison with intersection cohomology.

\subsubsection{From a refinement to a chamber}\label{sub:genwindow}
For a torsion-free sheaf $G\ne0$ with $J$-Gieseker Harder--Narasimhan factors $G_1,\ldots,G_l$ in decreasing order, put
\[
 p_J^+(G)=p_J(G_1),\qquad p_J^-(G)=p_J(G_l).
\]
Fix $v\in\K$ with $r_v>0$ and $p_0=p_J(v)=(\mu_0,\nu_0)$. For a twisted thread $T$ consider the window and the two-coordinate weight $\eta:\Lambda_Q\to\Q^2$,
\begin{align}
 \max_i p_J^+(T_i(K))&<p_0<\min_i p_J^-(T_i),\label{window}\\
 \eta(d(u))&=(J\cdot c_u-\mu_0 r_u,\ e_u-\nu_0 r_u).\label{weight}
\end{align}
The hypothesis in~\eqref{window} allows $T_i$ to be unstable for $J$.
For $r_u>0$ we have $\eta(d(u))=0$ precisely when $p_J(u)=p_0$. On subobjects tied at that value we impose the final slope comparison by adding a third coordinate.
\begin{equation}\label{betaweight}
 \beta_v:\Lambda_Q\to\Q^3,\qquad
 \beta_v(d(u))=\big(J\cdot c_u-\mu_0r_u,\ e_u-\nu_0r_u,\ \mu_H(v)r_u-h_u\big).
\end{equation}
Both targets have the lexicographic order. The equality
$\mu_H(v)r_u-h_u=r_u(\mu_H(v)-\mu_H(u))$ for $r_u>0$
explains the sign of the last entry. Put $D=d_T(v)$. Thus $\beta_v=(\eta_1,\eta_2,\beta_{v,3})$ with $\beta_v(D)=0$. When $D>0$ the last coordinate gives the vanishing required in~\eqref{eq:admissible}. Indeed,
\[
 \beta_v(a)=0\quad\Longrightarrow\quad h_a=\mu_H(v)r_a
 \quad\Longrightarrow\quad B(a,D-a)=h_a r_v-r_a h_v=0 .
\]
For $D>0$ and sufficiently small $\epsilon>0$, the real weight $\omega=\eta_1+\epsilon\eta_2+\epsilon^2\beta_{v,3}$ has exactly the signs of $\beta_v$ on $[0,D]$, including zeros. It is admissible for Theorem~\ref{thm:quiver} and has the same generic refinements as $\beta_v$. By the height recursion the two middle factors agree through degree $D$.

\bookmark[level=3,dest=mainthm.4]{Theorem 4}
\begin{mainthm}\label{icmap}\label{compare}
Let $S$ be a smooth complex del Pezzo surface, $J$ a rational ample class and $v$ a numerical class of positive rank. The refinement map~\eqref{refmap} is projective and is an isomorphism over $M_J^\st(v)$. Without any primitivity or window assumption,
\begin{align}
 \mathbf R(f_v)_*\IC_{Y_{\xi_J}(v)}&\simeq\IC_{Y_J(v)},\label{push}\\
 \om_{S,J}(v;y)&=\Omega_{X,\xi_J}(v;y).\label{geometriccount}
\end{align}
Suppose in addition that $T$ satisfies~\eqref{window} and $D>0$. There are stability-preserving equivalences of stacks
\begin{equation}\label{refstack}
 \cM_{X,\xi_J}(v)\simeq\cM_{S,\xi_J}(v)
 \simeq\cM_R^{\beta_v,\ssm}(D)\simeq\cM_\Jac^{\beta_v,\ssm}(D).
\end{equation}
For every generic refinement $\theta$ of $\beta_v$ at $D$ one has
\begin{equation}\label{chamber}
 \boxed{\displaystyle
 \om_{S,J}(v;y)=\Omega_{X,\xi_J}(v;y)=\Omega_\theta(D;y).}
\end{equation}
For every $(S,J,v)$ as above one can choose a thread satisfying~\eqref{window}. In degrees one and two the choice of blow-down $S\to\PP^2$ may depend on $J$. On $\PP^2$ the windows of consecutive line bundles omit exactly the classes $v=r[\cO(a)]$, $a\in\Z$. The thread $(\cO(1),T_{\PP^2},\cO(2))$ twisted by $\cO(a)$ covers these classes with $D=r\vct_2$ and both sides of~\eqref{geometriccount} equal to $\mathbf1_{r=1}$. In any window a negative coordinate of $D$ forces emptiness.
\end{mainthm}

Each term in~\eqref{chamber} has a different definition. The left side uses the stable closure in the coarse moduli space. The middle term includes every refined semistable object in the stack integral. The right side is a chamber invariant, computed by Theorems~\ref{thm:A} and~\ref{thm:quiver}. The equivalences in~\eqref{refstack} hold at the three-coordinate weight $\beta_v$. Perturbing to $\theta$ preserves the specified logarithmic coefficient even when it changes the semistable locus.

Zowislok constructs the refined moduli by geometric invariant theory~\cite[Theorem~8.4]{Zow}. Our argument for~\eqref{push} uses the cohomology of a stack of filtrations over each polystable point. It allows a singular source and a nonsymmetric Euler form on the original slice. The small resolution theorem for quiver moduli in~\cite[Theorem~4.3]{Rei} assumes symmetry on the kernel of the original weight and an indivisibility condition for the perturbation. Section~\ref{sub:perv} explains the relation of~\eqref{ic} to the local vanishing cycles.

For~\eqref{push} we first obtain an intersection complex on the refined space from the symmetric stack theorem in Section~\ref{refinement}. Section~\ref{transport} bounds the cohomology of the stack fibers over each polystable type. This excludes every new summand supported over the strictly semistable locus. Sections~\ref{win} and~\ref{cover} give the window comparison and its coverage. Section~\ref{change} finishes the proof of~\eqref{refstack} and~\eqref{chamber}.

\paragraph{The anticanonical case.}
In positive rank $p_H$ determines $\mu_H$. The last entry of $\xi_H$ is therefore redundant, and Theorem~\ref{compare} gives the geometric interpretation of the anticanonical count in Theorem~\ref{thm:B},
\[
 \om_{S,H}(v;y)=\Omega_{X,\xi_H}(v;y)=\Omega_{X,H}(v;y).
\]
For curves, Proposition~\ref{lowercounts} proves that the count is independent of the rational ample polarization.
\subsection{The direct image on the original wall}\label{wallstatement}
Theorem~\ref{icmap} transports a single intersection complex. We now keep the entire stack over the wall. This leads to a different question. Can the cohomology of a strictly polystable fiber contribute a new summand in the same perverse degree as the stable locus?

For positive support dimension and $\sigma=J$, or for positive rank and $\sigma=\xi$, use the moduli maps of Section~\ref{setup}. Define
\begin{equation}\label{perv}
 \mathcal P^i_\sigma(v)={}^{p}H^i\!\left(\mathbf R(\rho_{\sigma,v})_*
                  \Q_{\cM_{S,\sigma}(v)}[m_v]\right),\qquad
 \mathcal P_\sigma(v)=\mathcal P^1_\sigma(v).
\end{equation}
We use ordinary direct image in the bounded-below category with constructible cohomology in each degree. Section~\ref{sub:perv} identifies the shifted constant sheaf with the Betti complex of local vanishing cycles. The choice of degree one puts the constant perverse sheaf on the stable open. Define its global count on the entire moduli space by
\begin{equation}\label{piwall}
 \Pi_{S,J}(v;y)=\sum_{a\in\Z}t^a\dim\mathbb H^a(M_J(v),\mathcal P_J(v)).
\end{equation}
This Betti count is defined even when the Euler form is not symmetric on the slice. We make no assertion that it counts primitive states in that case.

Fix $r_v>0$ and $p=p_J(v)$. Take a finite list of pairs $(u_d,k_d)$, up to permutation, with
\[
 r_{u_d}>0,\qquad p_J(u_d)=p,\qquad Y_J(u_d)\ne\varnothing,\qquad
 k_d\in\Z_{\ge0},\qquad \sum_d u_d=v.
\]
Write $\mathbf n=(n_{u,k})$ for their multiplicities, $N_u=\sum_k n_{u,k}$ and
\begin{equation}\label{selection}
 \ell=\sum_u N_u,\qquad j=\sum_d k_d,\qquad
 \beta(\mathbf n)=\sum_{d<e}|b(u_d,u_e)|,\qquad
 j_{\min}=\sum_{u:\,D_u=0}\binom{N_u}{2}.
\end{equation}
Both $\beta(\mathbf n)$ and $j_{\min}$ depend only on the underlying multiset of classes.
The direct sum map $a_{\mathbf n}:\prod_dY_J(u_d)\to M_J(v)$ is finite. It descends from direct sum on the stacks by the universal property of good moduli spaces, since products of the quotient maps here are again good moduli maps. It is proper and a polystable sheaf has only finitely many allocations of its simple factors to these slots. Let $G_{\mathbf n}=\prod_{u,k}\mathfrak S_{n_{u,k}}$ permute equal pairs, where $\mathfrak S_n$ denotes the symmetric group. For the projections $\operatorname{pr}_d$ and a finite group $G$ acting on a complex $C$, our conventions are
\[
 \boxtimes_d C_d=\bigotimes_d^{\mathbf L}\operatorname{pr}_d^* C_d,\qquad
 C^G=\operatorname{im}\left(\frac1{|G|}\sum_{g\in G}g:C\to C\right).
\]
Here the image denotes the direct summand cut out by the averaging idempotent. Put
\begin{equation}\label{dn}
 \mathcal D_J(\mathbf n)=
 \left[(a_{\mathbf n})_*
     \left(\boxtimes_d\bigl(\IC_{Y_J(u_d)}[-1-2k_d]\bigr)\right)
 \right]^{G_{\mathbf n}}[\ell+2j].
\end{equation}
Permute the shifted complexes before cancelling the shifts. Exchanging homogeneous elements of degrees $a,b'$ gives the sign $(-1)^{ab'}$. Finite pushforward is perverse exact, as is taking invariants over $\Q$, so~\eqref{dn} is perverse.

\bookmark[level=3,dest=mainthm.5]{Theorem 5}
\begin{mainthm}\label{allwall}
For every positive-rank class and rational ample polarization there are noncanonical isomorphisms of perverse sheaves
\begin{equation}\label{wallparts}
 \mathcal P^i_J(v)\ \simeq\
 \bigoplus_{\mathbf n:\ \ell+2j-\beta(\mathbf n)=i}\mathcal D_J(\mathbf n)
 \qquad(i\in\Z).
\end{equation}
Each sum is finite. In degree one the single-factor term is $\IC_{Y_J(v)}$, understood to be zero if the stable locus is empty. Fix the multiset of classes $u_1,\ldots,u_\ell$ with $\ell\ge2$, forgetting their indices $k_d$. Some choice of these indices gives a nonzero additional summand in degree one if and only if
\begin{equation}\label{walltest}
 \beta(\mathbf n)-\ell+1\ \in\ 2j_{\min}+2\Z_{\ge0}.
\end{equation}
\end{mainthm}

In rank two the test asks whether a pair of rank-one factors has odd difference of anticanonical degrees. Section~\ref{walldecomp} proves the theorem and computes~\eqref{piwall} from the chamber counts of Theorem~\ref{compare}. Proposition~\ref{allTate} shows that the intersection polynomials also determine the Hodge numbers in positive support dimension. Section~\ref{active} exhibits a wall where the intersection count, the degree-one count and the two stack counts defined in Section~\ref{win} are pairwise distinct.

\section{Tilting bundles and rotation of the cut}\label{sec:rotation}
Rotating a thread can change the algebra~$R$ and the surface rank~$r_u$ of a fixed charge~$u$. We show that the skew form~$B$ and the series~$\cA$ survive the rotation. The key is to realize all the surface algebras as degree-zero subalgebras of one algebra, changing the grading at each step. We give the simultaneous cut construction of~\cite[\S2]{XC} with details of the multiplication and the minimality of the rotated relations.

\subsection{The surface equivalence and the endpoint classes}

To see that~$d$ is an integral isomorphism, start with any~$F\in\dS$ and run through the thread in reverse order. At each step replace~$F$ by
\begin{equation*}
 \operatorname{Cone}\big(\HH_S(T_i,F)\otimes T_i\longrightarrow F\big).
\end{equation*}
Applying~$\HH_S(T_i,-)$ kills this cone by exceptionality. For a term~$T_j$ already treated, $\HH_S(T_j,T_i)=0$, so the step preserves the earlier vanishings. The final object~$F^\prime$ satisfies~$\HH_S(T_i,F^\prime)=0$ for every~$i$. Fullness then gives~$\Hom_S(F^\prime,F^\prime)=0$, so~$F^\prime=0$. Thus the classes of the terms span integrally. Their Euler matrix in thread order is unitriangular, which proves the assertion. In particular~$N\ge3$, since~$\cO_x,\cO_S,\cO_S(H)$ have independent triples~$(r,h,e)$.

We next check finiteness of the global dimension
\begin{equation*}
 \operatorname{gldim}R=\sup\{k\ge0:\Ext_R^k(M,N)\ne0\text{ for some }M,N\in R\text{-}\mathrm{mod}\}.
\end{equation*}
In a minimal projective resolution set~$Z_0=\mathsf S_i$ and take the successive kernels~$Z_{j+1}=\ker(P_j\twoheadrightarrow Z_j)$, called syzygies, with~$Z_{j+1}\subseteq(\radR R)P_j$. The radical of~$R\iota_i$ is spanned by nonconstant paths from~$i$. Thus~$Z_j$ is supported at endpoints of paths of length at least~$j$ from~$i$, and~$Z_N=0$. The bound for simples extends to all modules by a composition series.

Each bundle in a thread is slope stable for~$H$~\cite[\S4.1, Lemmas 4.1--4.3 and Proposition 4.7]{Bou}. For~$E,F\in\dS$, Riemann--Roch gives
\begin{equation*}
 \chi_S(E,F)-\chi_S(F,E)=r(E)h(F)-h(E)r(F)\,.
\end{equation*}
For an earlier term~$E$ and a later one~$F$, the left side is~$\dim\Hom_S(E,F)$ by strength and exceptionality. Thus slopes are nondecreasing, and terms of equal slope are orthogonal. With~$i_-$ and~$i_+$ the first and last labels, the bounds are
\begin{equation}\label{eq:bounds}
 \alpha=\max_i\mu(T_i(K))=\mu(T_{i_+})-d_S,\qquad
 \beta=\min_i\mu(T_i)=\mu(T_{i_-})\,.
\end{equation}
For the untwisted thread of~\eqref{eq:numbering} these are~$\mu(E_{j_0-1})$ and~$\mu(E_{j_0})$. A common twist by~$L$ adds~$h(L)$ to both. In particular~$\alpha\le\beta$, with equality allowed.

The summands of~$T$ form a full strong exceptional collection. By~\cite[Theorem 2.4 and Lemma 2.6]{BS} the functor~$\Psi$ is an equivalence, as is its shift~$\Phi$. In our left-module convention we have
\begin{equation}\label{eq:phi}
 \Psi=\HH_S(T,-),\qquad
 \Phi=\Psi[1]\colon\dS\xrightarrow{\ \sim\ }\db(R\text{-}\mathrm{mod})\,.
\end{equation}
The equivalence holds after any algebraically closed extension~$k/\C$. Indeed, write a subscript~$k$ for base change. The Ext groups of the summands commute with extension of scalars. Fullness on~$S$ places each~$\cO_{S_k}(-mH)$ in~$\operatorname{thick}(T_k)$ by pullback. An object~$F$ right orthogonal to~$T_k$ therefore satisfies, for~$m\gg0$,
\begin{equation*}
 0=\Hom_{\db(\Coh S_k)}(\cO_{S_k}(-mH),F[j])
   =H^0(S_k,H^j(F)(mH))\qquad(j\in\Z).
\end{equation*}
The last equality follows from Serre vanishing on the finitely many cohomology sheaves. Global generation forces~$F=0$. Applying the same successive evaluation cones now proves fullness over~$k$. The functor~$\HH_{S_k}(T_k,-)$ preserves all maps between shifts of the summands, hence all maps in their thick closure by exactness in both variables. Its image contains every projective~$R_k\iota_i$, and finite resolutions over the acyclic presentation give essential surjectivity. The evaluation cones and the unchanged unitriangular Euler matrix identify~$\K$ with~$K_{\rm num}(S_k)$ by base change. Twists, rank, degree and Euler characteristic commute with this identification.

Slope stability of the summands also persists. Indeed, a destabilizing inclusion and its quotient over~$k$ are defined over a finitely generated~$\C$-subalgebra, since their presentation and maps involve finitely many coefficients. After localization the sequence is exact and the quotient is flat by generic flatness. At a closed point the sequence remains exact and the kernel has the same Hilbert polynomial, hence the same rank and degree by~\eqref{eq:hilbert}. This contradicts slope stability on~$S$.

Over~$\C$ we have~$\Psi(T_i)=R\iota_i$, whereas~$\Phi$ induces~$d$ on classes. The simple modules at the endpoints satisfy
\begin{equation}\label{eq:ends}
 d^{-1}\vct_{i_-}=-[T_{i_-}],\qquad d^{-1}\vct_{i_+}=-[T_{i_+}(K)]\,.
\end{equation}
Indeed~$\Phi(T_{i_-}[-1])\simeq\mathsf S_{i_-}$ by exceptionality and~$\Phi(T_{i_+}(K)[1])\simeq\mathsf S_{i_+}$ by Serre duality. Orthogonality gives the same identifications for every term of minimal and maximal slope, respectively.

\subsection{The graded algebra and its cuts}\label{sub:cuts}
Give the arrows of~$Q'$ degree zero and each~$c_\rho$ degree one. The degree of a path counts its cut arrows with multiplicity. The cyclic derivatives are homogeneous, so~$\Jac$ inherits this grading. Let~$\Jac_m$ be the image in~$\Jac$ of the span of paths of degree~$m$. Then~$\Jac=\bigoplus_{m\ge0}\Jac_m$ and~$\Jac_0=R$ by~\eqref{eq:potentialdef}, so multiplication makes~$\Jac_1$ an~$R$-bimodule. For any such bimodule~$M$ we use the tensor algebra with product given by concatenation,
\begin{equation*}
 T_R M=\bigoplus_{m\ge0}M^{\otimes_R m},\qquad M^{\otimes_R 0}=R.
\end{equation*}
On~$\End_X(\pi^*T)^{\op}$ we take degree~$m$ to mean homogeneity of degree~$m$ along the fibers of~$\pi$. The graded Jacobian presentation of the rolled-up helix algebra~$\End_X(\pi^*T)$ appears in~\cite[Theorem~4.2.1 and Appendix~A]{TV}. We work with the opposite algebra and track the cut as the thread rotates.

\begin{prop}\label{prop:rotation}
The algebra~$R$ has global dimension two. There are graded isomorphisms
\begin{equation*}
 T_R \Jac_1\simeq \Jac\simeq\End_X(\pi^*T)^{\op}
\end{equation*}
preserving the vertex idempotents. For all charges~$u,v$,
\begin{equation}\label{eq:B}
 B(u,v)=\chi_R(v,u)-\chi_R(u,v)=h_u r_v-r_u h_v\,.
\end{equation}
Every rotated thread is obtained from a cut of the same~$(Q,W)$ with minimal surviving arrows and minimal relations. In the fixed labels~$Q_0$, the pair~$(B,\cA)$ is unchanged by rotation or common twist.
\end{prop}
\begin{proof}
We first determine the projective resolutions that compute~$B$ and present~$\Jac$. The dual bimodule resolution will identify multiplication in~$\Jac$ with composition on~$X$. This lets us move the cut and integrate the same trace function in each grading.

\emph{Serre duality and global dimension.}
Write~$(-)^*=\Hom_\C(-,\C)$. Recall that a Serre functor~$\mathbb S$ is an autoequivalence with bifunctorial isomorphisms~$\Hom(U,V)^*\simeq\Hom(V,\mathbb S U)$. The bimodule~$R^*$ has action~$(a\varphi b)(x)=\varphi(bxa)$. For a left module~$V$, evaluation at~$1$ identifies~$\Hom_R(V,R^*)$ with~$V^*$, with inverse sending~$\ell$ to~$v\mapsto(x\mapsto\ell(xv))$. Thus~$R^*$ is injective. Since~$\Hom_R(R,V)=V$, the same calculation on complexes identifies~$R^*$ with the Serre image of~$R$, representing the functor~$V\mapsto\Hom_{\db(R\text{-}\mathrm{mod})}(R,V)^*$.

This identification respects the right action. Precomposing a map out of~$R$ with right multiplication by~$b$ sends~$v$ to~$bv$. Its dual acts by~$\varphi\mapsto\varphi b$ on the representing object. Under~$\Psi$, right multiplication by~$b$ on~$R$ comes from the endomorphism of~$T$ represented by~$b\in\End_S(T)^{\op}$. Surface Serre duality transports this endomorphism to its twist and shift on~$T(K)[2]$. Consequently~$\Psi(T(K)[2])\simeq R^*$ with both actions.

Let~$g$ be the global dimension of~$R$, finite by acyclicity of~$Q'$. For a closed point~$x\in S$, the module~$\Psi(\cO_x)$ has nonzero second self-Ext by Serre duality, so~$g\ge2$. Choose finite modules~$U,V$ with~$\Ext_R^g(U,V)\ne0$. Such a pair exists since global dimension is detected on simples by a composition series. Dualize a free cover of the dual of the first argument to embed it in a finite sum of copies of~$R^*$. Cover the second argument by a finite free module. With~$a,b$ the respective ranks of these free modules, the maps
\begin{equation*}
 \Ext^g_R((R^*)^{\oplus a},R^{\oplus b})\longrightarrow
 \Ext^g_R(U,R^{\oplus b})\longrightarrow \Ext^g_R(U,V)
\end{equation*}
are surjective by vanishing in degree~$g+1$. Hence
\begin{equation*}
 0\ne\Ext^g_R(R^*,R)\simeq\Ext^{g-2}_S(T,T(H))\,.
\end{equation*}
Every term of~$T(H)$ follows every term of~$T$ in the twisted helix, so~$g=2$.

\emph{The simple resolutions.}
The chosen relations generate~$\mathfrak a$. Indeed modulo their ideal the image of~$\mathfrak a$ equals the image of~$\mat\mathfrak a+\mathfrak a\mat$, and iteration gives zero since~$\mat$ is nilpotent. Use~$\mathrm{s},\mathrm{t}$ also for the common endpoints of the paths in a relation. For a relation~$\rho=\sum_p b_p p$ in the path basis put~$u_{\rho,a}=\sum_{p=p^\prime a}b_p p^\prime$. Thus~$\rho=\sum_a u_{\rho,a}a$ separates the first arrow traversed. For each vertex~$i$ we obtain a minimal resolution, with sums over~$\rho\in\mathcal R$ and~$a\in Q'_1$,
\begin{equation}\label{eq:simple}
 0\longrightarrow\bigoplus_{\mathrm{s}(\rho)=i}R\iota_{\mathrm{t}(\rho)}
 \longrightarrow\bigoplus_{\mathrm{s}(a)=i}R\iota_{\mathrm{t}(a)}
 \longrightarrow R\iota_i\longrightarrow\mathsf S_i\longrightarrow0\,.
\end{equation}
The two maps between projectives use right multiplication by~$u_{\rho,a}$ and by~$a$, respectively. Factoring off the first arrow identifies the middle sum with~$\mat\iota_i/\mathfrak a\mat\iota_i$. Its kernel over~$R\iota_i$ is~$\mathfrak a\iota_i/\mathfrak a\mat\iota_i$, projective as a second syzygy. For any module~$U$ write~$\operatorname{top}U=U/(\radR R)U$. The top of this kernel is~$\mathfrak a\iota_i/(\mat\mathfrak a+\mathfrak a\mat)\iota_i$. The map from the first sum to this kernel induces an isomorphism on tops by the choice of~$\mathcal R$. It surjects by Nakayama, and the splitting has zero complement since that complement has zero top. All differential entries lie in the radical since~$\mathfrak a\subseteq\mat^2$.

Applying~$\Hom_R(-,\mathsf S_j)$ gives
\begin{equation}\label{eq:euler}
 \chi_R(u,v)=\sum_i u_i v_i-\sum_{i\to j\text{ in }Q'}u_i v_j+\sum_{\rho:i\to j}u_i v_j\,.
\end{equation}
The difference~$\chi_R(u,v)-\chi_Q(u,v)=\sum_{\rho:i\to j}(u_i v_j+u_j v_i)$ is symmetric. Now~\eqref{eq:phi} and Riemann--Roch give~\eqref{eq:B}.

\emph{A bimodule resolution.}
We spell out the construction of~\cite[\S\S3.3, 4.1, 6.9--6.10]{Kel} for ordinary path algebras. The generation hypothesis in the correction to Theorem~6.10 there follows from nilpotence as above. Here and in the dual complex, the indices~$i,a,\rho$ range over~$Q_0,Q'_1,\mathcal R$, respectively. For a vertex, arrow or relation~$\sigma:i\to j$ put
\begin{equation*}
 P_\sigma=R\iota_j\otimes_\C\iota_iR,\qquad [\sigma]=\iota_j\otimes\iota_i\,,
\end{equation*}
taking~$i=j$ at a vertex. Until the end of the multiplication argument, let~$P$ denote the bimodule complex in degrees~$-2,-1,0$ with augmentation given by multiplication,
\begin{equation*}
 0\longrightarrow \bigoplus_\rho P_\rho
 \xrightarrow{d_2}\bigoplus_a P_a
 \xrightarrow{d_1}\bigoplus_i P_i\longrightarrow R\longrightarrow0\,.
\end{equation*}
For~$\rho=\sum_p b_p p$ we use~$\sum_{\rho=u a v}$ as shorthand for~$\sum_p b_p\sum_{p=u a v}$ over all factorizations with~$a$ an arrow. If~$a$ is fixed, only occurrences of that arrow enter the sum. On generators set
\begin{equation*}
 d_1[a]=a[\mathrm{s}(a)]-[\mathrm{t}(a)]a,\qquad
 d_2[\rho]=\sum_{\rho=u a v}u[a]v\,.
\end{equation*}
Telescoping gives~$d_1d_2[\rho]=\rho[\mathrm{s}(\rho)]-[\mathrm{t}(\rho)]\rho=0$. Tensoring on the right with~$\mathsf S_i$ gives~\eqref{eq:simple}, since only terms with~$v$ of length zero survive in~$d_2$. All terms are right projective. Induction on length therefore gives exactness after tensoring with any finite left module, including~$R$.

\emph{The dual differentials.}
View an~$R$-bimodule as a left module over~$R^{\mathrm e}=R\otimes_\C R^{\op}$ via~$(a\otimes b^{\op})m=amb$. On~$R\otimes_\C R$ use the outer action~$(a\otimes b^{\op})(x\otimes y)=ax\otimes yb$ and the commuting action~$a\cdot(x\otimes y)\cdot b=xb\otimes ay$. Taking maps for the outer action leaves the second action on the values. Define
\begin{equation*}
 P^\vee=\Hom_{R^{\mathrm e}}(P,R\otimes_\C R),\qquad
 \Theta=P^\vee[2]\,.
\end{equation*}
For~$\sigma:i\to j$ let~$[\sigma]^*$ send~$[\sigma]$ to~$\iota_j\otimes\iota_i$ and all other generators to zero. This dual generator has reversed endpoints, i.e.\ $[\sigma]^*=\iota_i[\sigma]^*\iota_j$. For~$f$ of degree~$p$ in~$P^\vee$ use~$d^\vee f=(-1)^{p+1}f d_P$. Thus the two differentials of~$\Theta$ are
\begin{align*}
 [i]^*&\longmapsto
 \sum_{\mathrm{t}(a)=i}a[a]^*-
 \sum_{\mathrm{s}(a)=i}[a]^*a,\\
 [a]^*&\longmapsto\sum_{\rho\in\mathcal R}\sum_{\rho=u a v}v[\rho]^*u\,.
\end{align*}
Thus~$M=H^0(\Theta)$ is generated over~$R$ as a bimodule by~$[\rho]^*=c_\rho$. Its relations are
\begin{equation*}
 \partial_a W=\sum_{\rho\in\mathcal R}\sum_{\rho=u a v}v c_\rho u=0\qquad(a\in Q'_1).
\end{equation*}
The remaining derivatives~$\partial_{c_\rho}W=\rho$ present~$R$. The universal property of the tensor algebra now gives
\begin{equation*}
 \Jac=T_R M=\bigoplus_{m\ge0}M^{\otimes_R m},\qquad \Jac_0=R,\qquad \Jac_1=M\,.
\end{equation*}
In particular the construction uses a direct sum in the cut degree.

\emph{Multiplication.}
We compute the derived tensor product~$\otimes_R^{\mathbf L}$ by resolving one factor by projectives. For homogeneous elements~$x,y$ and homogeneous maps~$A$, our signs are
\begin{equation*}
 d(x\otimes y)=dx\otimes y+(-1)^{\deg x}x\otimes dy,\qquad dA=d_{\rm target}A-(-1)^{\deg A}A d_{\rm source}.
\end{equation*}
The functor~$P^\vee\otimes_R^{\mathbf L}-$ is inverse Serre duality by~\cite[\S3.3, Lemma 3.4]{Kel}, applied to~$R^{\op}$ for left modules. The smoothness hypothesis means that~$R$ admits a finite resolution by finitely generated projective~$R^{\mathrm e}$-modules, as constructed above. Explicitly, for bounded complexes of finite modules~$U,V$ one has the natural trace duality
\begin{equation*}
 \HH_R(P^\vee\otimes_R U,V)\simeq
 \HH_R(P\otimes_R V,U)^*\,.
\end{equation*}
Both first arguments are bounded complexes of left projectives. We give the signs for this duality. For~$\sigma:i\to j$ set~$p_\sigma=\deg_P[\sigma]$. For homogeneous maps~$A:P^\vee\otimes_R U\to V$ and~$D:P\otimes_R V\to U$ of graded modules, write
\begin{equation*}
 A_\sigma=A([\sigma]^*\otimes-):\iota_j U\to\iota_i V,\qquad
 D_\sigma=D([\sigma]\otimes-):\iota_i V\to\iota_j U\,.
\end{equation*}
Write~$\tr$ for the usual matrix trace. For a degree-zero endomorphism~$L$ of a bounded graded space, let~$L^k$ be its component in degree~$k$ and~$\operatorname{str}(L)=\sum_k(-1)^k\tr(L^k)$ its supertrace. For~$\deg A=n$ and~$\deg D=-n$ pair the maps by
\begin{equation*}
 \langle A,D\rangle=\sum_\sigma(-1)^{p_\sigma(n+1)}
 \operatorname{str}(A_\sigma D_\sigma).
\end{equation*}
This pairing is perfect by the ordinary matrix trace pairing in each degree. For~$\deg D=-n-1$ one has~$\langle dA,D\rangle+(-1)^n\langle A,dD\rangle=0$. Indeed the internal differentials cancel by graded cyclicity since~$\deg A_\sigma=n-p_\sigma$. A term~$x[\sigma]y$ in~$d_P[\tau]$ contributes the same trace~$\operatorname{str}(yA_\tau xD_\sigma)=\operatorname{str}(A_\tau xD_\sigma y)$ in both summands, with signs~$(-1)^{p_\sigma(n+2)+n-p_\sigma}$ and~$(-1)^{(p_\sigma-1)(n+1)}$. These are opposite. The pairing is natural in chain maps. Since~$P$ resolves~$R$, this proves the inverse Serre identification on morphisms.

Put~$\mathcal G=\Theta\otimes_R^{\mathbf L}-$ and fix the natural isomorphism~$\mathcal G\Psi(E)\simeq\Psi(E(H))$ given by inverting~$E\mapsto E(K)[2]$ and shifting by~$[2]$. Use its iterates for all powers of~$\mathcal G$. The complex~$\Theta$ is nonpositive and termwise projective on both sides. For~$m\ge0$ the boundaries in degree zero of~$\Theta^{\otimes_R m}$ are the sum of the images of the last differential in each factor. Hence~$H^0(\Theta^{\otimes_R m})=M^{\otimes_R m}$ by right exactness. For~$i,j\in Q_0$, evaluation at~$\iota_j$ on maps out of~$R\iota_j$ gives
\begin{equation}\label{eq:graded}
 \iota_j \Jac_m\iota_i
 \simeq\Hom_{\db(R\text{-}\mathrm{mod})}(R\iota_j,\mathcal G^m(R\iota_i))
 \simeq\Hom_S(T_j,T_i(mH))\,.
\end{equation}
For~$k\in Q_0$ and~$n\ge0$, take~$f:T_j\to T_i(mH)$ and~$g:T_k\to T_j(nH)$. Regard~$f,g$ as elements of~$\iota_j\Jac_m\iota_i,\iota_k\Jac_n\iota_j$, respectively. The product~$gf$ applies~$\mathcal G^n$ to the map representing~$f$ and precomposes with the map representing~$g$. Indeed this tensors on the left by~$n$ factors and sends the generator to~$g\otimes f$. By naturality the result on~$S$ is~$f(nH)\circ g$. This is the opposite multiplication in~$\End_X(\pi^*T)$ by affineness and~$\pi_*\cO_X=\bigoplus_{m\ge0}\cO_S(mH)$.

\emph{Moving the cut.}
Set~$k=i_-$, $\epsilon_i=\mathbf1_{i=k}$ and~$T'_i=T_i(\epsilon_i H)$. Move~$T'_k$ to the end and write~$T'=\bigoplus_{i\in Q_0}T'_i$. For each arrow~$a:i\to j$ put
\begin{equation*}
 \deg'(a)=\deg(a)+\epsilon_j-\epsilon_i\,.
\end{equation*}
Degree-zero arrows ran backwards in thread order and degree-one arrows forwards. Precisely the arrows incident to~$k$ switch degrees, so the new degrees are again zero and one with the same direction rule. The changes telescope on cycles. Each word of~$W$ therefore contains exactly one new cut arrow, and~$\partial_a W$ has new degree~$1-\deg'(a)$ whenever nonzero.

The new degree~$m$ corner from~$i$ to~$j$ is the old degree~$m+\epsilon_i-\epsilon_j$ corner. Twisting both arguments of~\eqref{eq:graded} by~$\epsilon_j H$ identifies it with~$\Hom_S(T'_j,T'_i(mH))$ and respects products by the multiplication formula. The only possible negative old degree occurs for~$m=0$, $j=k\ne i$, when this Hom vanishes by exceptionality. Thus the new degree-zero algebra is~$R'=\End_S(T')^{\op}$. It is presented by the new surviving arrows and the derivatives at the new cut arrows, since all other derivatives have positive degree. The surviving quiver is acyclic and these arrows are minimal because every word in~$W$ has length at least three.

To count relations let~$d'$ be the charge map for~$T'$ and fix~$v\in\K$. By Serre duality~$\chi_S(T_k(H),v)=\chi_S(v,T_k)$, so~\eqref{eq:ends} and~\eqref{eq:B} give
\begin{equation*}
 d'(v)-d(v)=(\chi_S(T_k,v)-\chi_S(v,T_k))\vct_k
            =B(\vct_k,d(v))\vct_k\,.
\end{equation*}
This formula compares the coordinates of a fixed surface class for two threads. In Theorem~\ref{thm:A} we instead hold the labelled vector~$D$ fixed. Its two surface classes are~$d^{-1}D$ and~$(d')^{-1}D$, which can have different ranks.

The substitution~$u\mapsto u+B(\vct_k,u)\vct_k$ preserves~$B$ by skew symmetry. Applying~\eqref{eq:phi} to~$T'$ therefore gives~$\chi_{R'}(v,u)-\chi_{R'}(u,v)=B(u,v)$ for charges~$u,v$. For~$i$ later than~$j$ in the new thread,~$B(\vct_i,\vct_j)$ counts surviving arrows~$i\to j$ minus cut arrows~$j\to i$. Write~$a'_{ij}=(m^a_{ij})'$ and~$c'_{ji}=(m^c_{ji})'$ for these arrow counts after rotation and~$b'_{ij}$ for the number of minimal relations from~$i$ to~$j$ in~$R'$. All positive-length surviving paths run backwards. Hence~\eqref{eq:euler} applied to a minimal presentation of~$R'$ gives
\begin{equation*}
 a'_{ij}-c'_{ji}=B(\vct_i,\vct_j)=a'_{ij}-b'_{ij}.
\end{equation*} Thus the generating derivatives give a basis modulo multiplication by surviving arrows at either end, separately for each pair of endpoints. This argument retains all opposing arrows. Cyclically~$W=\sum_{\deg'(c)=1}c\,\partial_c W$, so the construction iterates. After~$N$ rotations every term has acquired the common twist~$H$.

\emph{Integrating out the cut.}
For~$u\ge0$ write~$Y=(Y_a)_{a\in Q'_1}$ for the surviving matrices and~$Z=(Z_\rho)_{\rho\in\mathcal R}$ for the cut matrices, with~$Z_\rho:\C^{u_j}\to\C^{u_i}$ when~$\rho:i\to j$. The trace of~$W$ is the function
\begin{equation*}
 f_u:\prod_{a:i\to j\text{ in }Q}\Hom_\C(\C^{u_i},\C^{u_j})\longrightarrow\C,\qquad
 (Y,Z)\longmapsto\sum_\rho\tr(Z_\rho\rho(Y))\,.
\end{equation*}
Consider the normalized coefficient
\begin{equation}\label{eq:potential}
 t^{\chi_Q(u,u)}\frac{P(f_u^{-1}(0))-P(f_u^{-1}(1))}{P(G_u)}\,.
\end{equation}
At fixed~$Y$ the trace is a linear functional of~$Z$. Where it is nonzero the two fibers cancel by solving for one entry on each of finitely many locally closed strata. Elsewhere all~$\rho(Y)$ vanish by nondegeneracy of the rectangular trace pairings, and the difference contributes~$q^{\sum_{\rho:i\to j}u_i u_j}$. Since~$q=t^2$, equation~\eqref{eq:euler} turns~\eqref{eq:potential} into~$t^{\chi_R(u,u)}P(\cM_R(u))$ for every cut, as in~\cite[(2.41)]{MP}. This proves invariance of~\eqref{eq:total}. The coefficient depends only on the labelled algebra~$R$, so it also survives changes of minimal presentation and common twists.
\end{proof}

\subsection{The pullback tilting bundle and the zero section}\label{sub:pullback}
The identification of~$\Jac$ in Proposition~\ref{prop:rotation} has a categorical interpretation. The tilting statement appears in the proof of~\cite[Theorem 3.6]{BS}. We give a proof of generation using bounded complexes and indicate where the helix condition enters the vanishing argument.

\begin{lem}\label{lem:pullback}
The bundle~$\widetilde T=\pi^*T$ is tilting on~$X$.
\end{lem}
\begin{proof}
Since~$\pi$ is affine and~$T$ is locally free, adjunction and the projection formula give
\begin{equation}\label{eq:localtilt}
 \Ext_X^k(\widetilde T,\widetilde T)
 \simeq\bigoplus_{m\ge0}\Ext_S^k(T,T(mH)).
\end{equation}
A finite affine cover of~$S$ computes cohomology by a \v{C}ech complex, so the direct sum commutes with cohomology. For~$k>0$ the term at~$m=0$ vanishes by tilting on~$S$. For~$m\ge1$ every summand of~$T(mH)$ occurs later in the helix than every summand of~$T$. This proves vanishing for the remaining terms.

For generation, $\operatorname{thick}(\widetilde T)$ contains~$\pi^*G$ for every~$G\in\Coh S$ by fullness on~$S$ and flatness of~$\pi$. Every coherent sheaf~$F$ on~$X$ is a quotient of such a pullback. Indeed, $\pi_*F$ is locally finitely generated over~$\pi_*\cO_X$. As a quasi-coherent~$\cO_S$-module it is a filtered union of coherent subsheaves~\cite[Tag 0GN6]{Stacks}. Choose generators over~$\pi_*\cO_X$ on a finite affine cover. One coherent subsheaf~$G$ contains all these local generators. Adjunction gives the surjection.

Iterating on kernels gives sheaves~$G_0,\ldots,G_6\in\Coh S$ and a final kernel~$A\in\Coh X$ in an exact sequence
\begin{equation*}
 0\longrightarrow A\longrightarrow P_6\longrightarrow\cdots
   \longrightarrow P_0\longrightarrow F\longrightarrow0,
 \qquad P_j=\pi^*G_j .
\end{equation*}
The complex~$P=[P_6\to\cdots\to P_0]$ in degrees~$-6,\ldots,0$ sits in a triangle~$P\to F\to A[7]\to P[1]$. With~$\mathcal{E}\!xt_X^q(F,A)=H^q(\mathbf R\mathcal{H}om_X(F,A))$, the local-to-global spectral sequence
\begin{equation*}
 E_2^{p,q}=H^p(X,\mathcal{E}\!xt_X^q(F,A))\ \Longrightarrow\ \Ext_X^{p+q}(F,A)\qquad(p,q\ge0)
\end{equation*}
gives~$\Ext_X^7(F,A)=0$. Indeed, local Ext vanishes above degree three by smoothness, and coherent cohomology above degree three by dimension. Thus~$F$ is a direct summand of~$P$. Truncating bounded complexes now proves generation.
\end{proof}

Write~$\Jac\text{-}\mathrm{mod}_{\rm fg}$ for the category of finitely generated left~$\Jac$-modules. The surface is Fano since~$-K_S=H$ is ample. Its Serre functor is~$\mathbb S_S(E)=E(K)[2]$. Thus~$E_{j-N}\simeq\mathbb S_S(E_j)[-2]$, the required periodicity for a helix of type~$(N,3)$ in~\cite[Definition 3.1]{BS}. A common line bundle twist preserves the helix conditions. The endomorphism algebra in~\cite[Theorem 3.6 and its proof]{BS} is noetherian of finite global dimension. Its right modules are left~$\Jac$-modules by Proposition~\ref{prop:rotation}. In these conventions the equivalence takes the form
\begin{equation}\label{eq:localfunctor}
 \Psi_X=\HH_X(\widetilde T,-)\colon
 \db(\Coh X)\xrightarrow{\ \sim\ }\db(\Jac\text{-}\mathrm{mod}_{\rm fg}).
\end{equation}
\paragraph{Proper support.}
For~$E\in\db(\Coh X)$ one has
\begin{equation*}
 \bigcup_j\operatorname{Supp}H^j(E)\text{ is proper}
 \quad\Longleftrightarrow\quad
 \sum_j\dim_\C H^j(\Psi_X E)<\infty.
\end{equation*}
The forward implication follows by truncation and finiteness of coherent cohomology on the proper supports of~$\widetilde T^\vee\otimes E$. Conversely, finite-dimensional cohomology of~$\Psi_X E$ implies that~$\End_{\db(\Coh X)}(E)$ is finite-dimensional. To see this, $\Psi_X E$ is perfect over~$\Jac$, i.e.\ it belongs to~$\operatorname{thick}(\Jac)$, because~$E\in\operatorname{thick}(\widetilde T)$ and~$\Psi_X\widetilde T\simeq \Jac$. Morphisms from any shift of~$\Jac$ to~$\Psi_X E$ form a finite-dimensional space. This property passes to finite sums, cones and summands of such shifts. Apply it to the source~$\Psi_X E$ and use~\eqref{eq:localfunctor}.

Choose sections~$\sigma_1,\ldots,\sigma_l$ generating~$\cO_S(mH)$ for some~$m>0$. They give functions~$f_j(x,z)=\sigma_j(x)z^m$ on~$X$ for~$z\in K(x)$. Put~$f=(f_1,\ldots,f_l):X\to\mathbb A^l$. The map~$(\pi,f):X\to S\times\mathbb A^l$ is finite. On a trivializing affine open where one section is invertible, its function expresses the~$m$-th power of the fiber coordinate in the image of the coordinate ring. Thus~$f$ is proper since~$S$ is projective. Multiplication gives an algebra map
\begin{equation*}
 \C[z_1,\ldots,z_l]\longrightarrow\End_{\db(\Coh X)}(E),\qquad z_j\longmapsto f_j\,\mathrm{id}_E.
\end{equation*}
Its kernel defines a finite subscheme of~$\mathbb A^l$ and annihilates every~$H^j(E)$. Their supports are therefore proper.

\paragraph{Restriction and the zero section.}

The two algebra maps~$R\hookrightarrow \Jac\twoheadrightarrow R$ of Section~\ref{sub:quiver} have different geometric meanings. For a coherent sheaf~$E$ with proper support on~$X$, restriction to~$R$ is described in each degree by
\begin{equation}\label{eq:restriction}
 \left.H^k(\Psi_X E)\right|_R
 \simeq\Ext_S^k(T,\pi_*E)=H^k(\Psi(\pi_*E)).
\end{equation}
This follows by adjunction, since the inclusion of~$R=\Jac_0$ pulls back endomorphisms. For~$F\in\Coh S$ the action on~$H^k(\Psi_X i_*F)$ factors through the projection~$\Jac\to R$. Indeed, under the adjunction
\begin{equation*}
 \Ext_X^k(\pi^*T,i_*F)\simeq\Ext_S^k(i^*\pi^*T,F)=\Ext_S^k(T,F)
\end{equation*}
precomposition by a bundle map on~$X$ becomes precomposition by its restriction to the zero section. Every map of positive fiber degree restricts to zero. Thus the module in~\eqref{eq:conc} extends to~$\Jac$ by setting the cut arrows to zero. Section~\ref{sec:points} treats the action for points away from the zero section as well.

\subsection{The action on finite-length sheaves}
For a finite-length sheaf~$Z$ on~$S$, the complex~$\Psi Z$ is a module. For~$m\ge0$ and~$i,j\in Q_0$ take~$f:T_j\to T_i(mH)$ and~$u:T_i\to Z$. Under~\eqref{eq:graded} the natural isomorphism~$\Jac_m\otimes_R\Psi Z\simeq\Psi(Z(mH))$ of left~$R$-modules is given at vertex~$j$ by
\begin{equation}\label{eq:moduleaction}
 \iota_j(\Jac_m\otimes_R\Psi Z)\xrightarrow{\ \sim\ }\Hom_S(T_j,Z(mH)),\qquad
 f\otimes u\longmapsto u(mH)\circ f\,.
\end{equation}
Indeed~$H^0(\mathcal G^m\Psi Z)=\Jac_m\otimes_R\Psi Z$ by the same degree-zero calculation as in~\eqref{eq:graded}. Applying~$\mathcal G^m$ to the map~$R\iota_i\to\Psi Z$ given by~$u$ proves the formula by naturality.

For a flat family~$Z$ of finite-length sheaves over a finite-type base~$B_0$, write~$p:S\times B_0\to B_0$ for the projection. With~$T_{B_0}$ the pullback of~$T$ from~$S$, use
\begin{equation*}
 R_{B_0}=R\otimes_\C\cO_{B_0},\qquad \Jac_{m,B_0}=\Jac_m\otimes_\C\cO_{B_0},\qquad
 \Psi Z=p_*(T_{B_0}^\vee\otimes Z).
\end{equation*}
In~\eqref{eq:moduleaction} the tensor product now means~$\Jac_{m,B_0}\otimes_{R_{B_0}}\Psi Z$. The support is finite over~$B_0$ by properness and quasi-finiteness. Thus~$\Psi Z$ and~$\Psi(Z(mH))$ are locally free and commute with base change. The source of~\eqref{eq:moduleaction} also commutes with base change since a tensor product is a cokernel. The map is surjective by the fiberwise formula and Nakayama. Since the target is locally free the surjection splits locally over~$B_0$. Hence its kernel has zero fibers and vanishes by Nakayama. This proves~\eqref{eq:moduleaction} in families.

\paragraph{Computing a charge from the bundles.}
For the models below, a useful form of~\eqref{eq:charge} is
\begin{equation}\label{eq:rr}
 d_i(v)=c_1(T_i)\cdot c_1(v)-r(T_i)e(v)
 -r(v)\big(e(T_i)-h(T_i)-r(T_i)\big)\,.
\end{equation}
This is~\eqref{eq:RRgeneral} with first argument~$T_i$ and an overall minus sign. For a bundle given by an extension, add the classes of its ends before applying the formula. Thus a thread supplies both the quiver and the coordinates of the sheaf to be counted.

\subsection{The semistable factor from the trace function}\label{sub:tracefactor}

The cut computation in~\eqref{eq:potential} uses the full space of matrices. We now check how the trace function enters the chamber series of Section~\ref{sub:chamber}. In particular we derive the sign of the twist in the wall-crossing product of~\cite[Theorem 3.1]{MP}.

For a real weight $\theta:\Lambda_Q\to\R$ and $u>0$ the complex number
\begin{equation*}
 Z_\theta(u)=-\theta(u)+\sqrt{-1}\,|u|
\end{equation*}
has argument greater than, equal to or less than $\pi/2$ according to the sign of $\theta(u)$. At total weight zero the condition that subobjects have no larger argument is Definition~\ref{def:factor}. Ordering the rays by decreasing argument and grouping them by sign gives the three factors of that definition. The skew form in~\cite[(3.1)--(3.4)]{MP} equals $-B$ here. In view of~\cite[Remark 2.6]{MP}, we interpret the semistable coefficients of~\cite[(2.43)--(2.44)]{MP} via this ordered product.

For a real weight~$\theta$ and~$u>0$ put~$\sigma_\theta(u)=\theta(u)/|u|$. Work first with representations of~$Q$ without relations. Let~$V_u$ be their affine space of matrices, the domain of~$f_u$ above. Put
\begin{equation*}
 V_u^{\rm ss}=\{M\in V_u:\sigma_\theta(\ddim U)\le\sigma_\theta(u)
                 \text{ for every }0\ne U\subset M\}.
\end{equation*}
Here~$U$ is a subrepresentation. This locus is open since for any fixed offending dimension the invariant subspaces form a closed incidence over a product of projective Grassmannians. The critical equations on this open are the Jacobian relations, since differentiating in the entries of an arrow pairs its variation with the cyclic derivative by the trace. At~$\theta(u)=0$ the slope inequality is the semistability test of Definition~\ref{def:factor}.

\phantomsection\label{par:deltaf}For a constructible locus~$Y$ with a function~$f$ write
\begin{equation*}
 \Delta(Y,f)=P(Y\cap f^{-1}(0))-P(Y\cap f^{-1}(1)).
\end{equation*}
When~$Y$ carries a~$\C^\times$-action with~$f(zp)=zf(p)$, the fibers over~$\C^\times$ are trivialized by the action. This holds on~$V_u$ and~$V_u^{\rm ss}$ by scaling the cut arrows, which preserves every invariant subspace. When~$f_u=0$, the second fiber is empty and the difference is the ordinary weight of the locus. For a second pair~$(Y^\prime,g)$ with the same property, let~$b_i=P(f^{-1}(i))$ and~$b'_i=P(g^{-1}(i))$ on the two loci for~$i=0,1$. For the function~$f\boxplus g:(x,z)\mapsto f(x)+g(z)$ on the product, splitting according to the value of~$f$ gives
\begin{align*}
 P((f\boxplus g)^{-1}(0))&=b_0b'_0+(q-1)b_1b'_1,\\
 P((f\boxplus g)^{-1}(1))&=b_0b'_1+b_1b'_0+(q-2)b_1b'_1 .
\end{align*}
Thus the difference is~$(b_0-b_1)(b'_0-b'_1)$. For~$\sigma\in\R$ define~$F_{\theta,\sigma}$ by the first formula below. We claim the second.
\begin{equation}\label{eq:tracefactor}
 F_{\theta,\sigma}=1+\sum_{\substack{u>0\\\sigma_\theta(u)=\sigma}}
  t^{\chi_Q(u,u)}\frac{\Delta(V_u^{\rm ss},f_u)}{P(G_u)}x^u ,
 \qquad
 \cA=\prod_{\sigma\ \mathrm{decreasing}}^{\circ} F_{\theta,\sigma} .
\end{equation}
Only finitely many slopes occur in any bounded height range.

Every nonzero representation has a unique filtration by semistable factors of strictly decreasing slopes. To construct it, choose a subobject of maximal slope and among those one of maximal height. It contains every other subobject of maximal slope. Indeed the sum has at least that slope by additivity of weight and height and the upper bound for the slope of the intersection. The quotient has strictly smaller maximal slope by taking inverse images. Induct on height. Conversely intersecting a subobject with the steps of any such filtration bounds its slope by that of the first factor, with equality only for a subobject of the first step. This proves uniqueness.

Fix a list of factor dimensions in this order, with the subobject first. Forgetting the flag of this type is a bijection onto its stratum on complex points. It preserves the trace fibers and their virtual polynomials. Indeed, a bijective morphism onto a constructible image in characteristic zero is a piecewise isomorphism on reductions, by taking dense opens where the maps are birational and then applying noetherian induction. For the flag count choose adapted bases. The matrices are block upper triangular and the trace is the sum of the diagonal traces. For each earlier block of dimension~$a$ and later block of dimension~$b$, there are~$\sum_{i\to j}b_i a_j$ free entries, counting all arrows. The off-diagonal change of basis has~$\sum_i b_i a_i$ parameters. These counts multiply over pairs, since the flag varieties have locally trivial adapted frame bundles. Thus, after division by the group weight and removal of the diagonal factors, the contribution of this pair is
\begin{equation*}
 q^{-\chi_Q(b,a)}t^{\chi_Q(a,b)+\chi_Q(b,a)}
 =t^{\chi_Q(a,b)-\chi_Q(b,a)}=t^{-B(a,b)}.
\end{equation*}
Together with multiplicativity of~$\Delta$ for sums, this gives~\eqref{eq:tracefactor} by summing over all types and using~\eqref{eq:potential} on the total space. Grouping by the three signs of~$\sigma$ proves~$F_{\theta,0}=\pr_\theta(\cA)$ by uniqueness. In particular the fiber difference on the semistable open gives exactly the series used in~\eqref{eq:qdt}. This argument uses the cut computation only on the total space and requires no vanishing-cycle formula on the open locus.

\paragraph{Quotients by frame groups.}\label{frames}
We use the expansion at $y=\infty$, in $\Q((y^{-1}))=\{\sum_{j\le b}c_jy^j:\ b\in\Z,\ c_j\in\Q\}$. For a quotient $\mathcal U=[U/G]$ of finite type with $G=\prod_i\GL_{n_i}$, this expansion of $P(\mathcal U)$ equals the compactly supported weight series of the stack. Indeed, the weight bound on the direct image of the dualizing complex~\cite[\S5.1.1]{Sym} gives a lower bound on its cohomological degrees and weights at least the degree. By duality only finitely many compactly supported degrees contribute to a fixed weight. The product of frame bundles of the tautological bundles on $\mathcal U$ is $U$. Extending a partial frame of size $j$ by one vector in rank $n_i$ removes the rank-$j$ span from the whole bundle. This multiplies the weight series by $q^{n_i}-q^j$. Iterating over $0\le j<n_i$ and all factors proves the formula.

\subsection{Comparison with critical cohomology}\label{critical}
We verify that the coefficients obtained from the cut give the weight realization of the quiver invariants of Davison and Meinhardt~\cite{DM}. We take all finite-dimensional representations as the Serre subcategory there. For the central charge $Z_\theta$ of Section~\ref{sub:tracefactor}, their slope is $\sigma_\theta$ and their two pairings are $\chi_Q(a,b)$ and $\langle a,b\rangle=-B(a,b)$. The cyclic identity $W=\sum_{c\in Q_1^{\rm cut}}c\,\partial_c W$ for cut arrows implies that the trace vanishes on its critical locus, as required in~\cite[Assumption~2.14 and \S3.4]{DM}.

\paragraph{Vanishing cycles.}\label{par:cycles}
For a regular function~$h:U\to\mathbb A^1$ on a smooth space of pure dimension~$d$, write~$\varphi_h$ for the monodromic vanishing-cycle functor of~\cite[\S5.2.2]{Sym}. Let~$\Q_U$ be the constant complex with rational coefficients and~$\Q(-1)$ the Tate structure of weight two. With coordinate~$u$ on~$\mathbb A^1$, use the normalization of~\cite[\S5.2.6]{Sym} in monodromic mixed Hodge modules,
\begin{equation*}
 \mathbb L=\Q(-1)[-2],\qquad
 \mathbb L^{1/2}=\varphi_{u^2}(\Q_{\mathbb A^1}),\qquad
 \mathrm{IC}^{\rm vir}_U=(\mathbb L^{1/2})^{\otimes(-d)}\otimes\Q_U.
\end{equation*}
Write~$\mathbb L^{k/2}=(\mathbb L^{1/2})^{\otimes k}$ for~$k\in\Z$, with inverse tensor powers for~$k<0$. Write $\mathbf R\Gamma_c$ for derived sections with compact support, $H_c^i=H^i\mathbf R\Gamma_c$ and $H_c^\bullet=\bigoplus_i H_c^i$. For a complex $C$ on $Y$ use $\mathbb H_c^a(Y,C)=H^a(\mathbf R\Gamma_c(Y,C))$.

Let $w$ denote the square root variable of~\cite{DM}. Regard a graded object as a complex with zero differential. For a complex $E$ of monodromic mixed Hodge structures use its weight series, expanded at $w=0$ before setting $w=y^{-1}$,
\[
 \chi_w(E)=\sum_{i,j}(-1)^i w^j
     \dim\operatorname{Gr}^{W^{\rm wt}}_j H^i(E).
\]
Weights here are those of~\cite[\S2.1]{DM}, so $\chi_w(\mathbb L^{1/2})=-w$. For $U=V_u$ or $V_u^{\rm ss}$ put
\[
 E_u(U)=H^\bullet_c\!\left([U/G_u],
     \varphi_{f_u}\big(\mathbb L^{\chi_Q(u,u)/2}\otimes\Q\big)\right)^\vee.
\]
The input is the virtual intersection complex of a smooth stack of dimension $-\chi_Q(u,u)$. We take the graded dual, so the piece in degree $i$ is dual to the piece in degree $-i$. This accounts for our substitution $w=y^{-1}$.

For $\theta$ generic for $D$, choose $\theta'$ in the same chamber with integral kernel $\Lambda_Q\cap\Q D$, as in Section~\ref{sub:chamber}. Let $\mathrm{BPS}_{W,D}^{\theta'}$ denote the absolute BPS cohomology of~\cite[Theorem~A]{DM} for $Z_{\theta'}$ in class $D$. We use its weight polynomial in the same convention as for $E_u(U)$.

\begin{prop}\label{critweight}
For any real weight $\theta$ and $u>0$ one has
\[
 \left.\chi_w(E_u(V_u^{\rm ss}))\right|_{w=y^{-1}}
       =[x^u]F_{\theta,\sigma_\theta(u)}.
\]
If $\theta$ is generic for $D$, then
\[
 \Omega_\theta(D;y)=
 \left.\chi_w(\mathrm{BPS}_{W,D}^{\theta'})\right|_{w=y^{-1}}
 \in\Z[y,y^{-1}].
\]
\end{prop}
\begin{proof}
Let $c(u)=\sum_{\rho:i\to j}u_i u_j$ be the dimension of the space of cut matrices. On the full representation space the independence conditions of~\cite[Assumptions~3.1 and A.10]{Dcut} hold automatically. The zero scheme of the cut derivatives on the remaining matrices is $\Rep_R(u)$. In graded monodromic mixed Hodge structures, dimensional reduction~\cite[Theorem~A.11]{Dcut} gives
\[
 E_u(V_u)\simeq
 \left(\mathbb L^{\chi_Q(u,u)/2+c(u)}
       \otimes H^\bullet_c(\cM_R(u),\Q)\right)^\vee .
\]
Indeed the twist $\{-c(u)\}$ of~\cite[(13)]{Dcut} is $\mathbb L^{c(u)}$. The monodromic constructions and the equivariant normalizations agree by~\cite[\S2.3 and (30)]{Dcut} and~\cite[Lemma~2.6, (29) and Definition~2.20]{DM}. Taking weights by the frame computation in Section~\ref{frames} gives
\[
 \left.\chi_w(E_u(V_u))\right|_{w=y^{-1}}
 =t^{\chi_Q(u,u)+2c(u)}P(\cM_R(u))=[x^u]\cA.
\]

Apply the first isomorphism of~\cite[Corollary~4.13]{DM} to these dual compactly supported groups. It factors the series in decreasing slope. For successive degrees $a,b$ the twist in~\cite[(51)]{DM} is $\mathbb L^{\langle b,a\rangle/2}$, with weight $(-w)^{B(a,b)}=t^{-B(a,b)}$ at $w=y^{-1}$. The product is therefore $\circ$. Such slope factors are unique. At height $|u|$ every term involving two or more positive degrees is known by induction, and only the factor at $\sigma_\theta(u)$ can supply the remainder. Comparison with~\eqref{eq:tracefactor} proves the first assertion. In particular this argument never requires independence of the cut matrices on the semistable open.

For the chosen $\theta'$, the signs agree with those of $\theta$ on $[0,D]$ and the zero slope is generic in the sense of~\cite[Definition~3.1]{DM}. The scalar factor in~\cite[(6)--(7) and Theorem~4.10]{DM} contributes $(w-w^{-1})^{-1}=s(y)^{-1}$. The Koszul rule for symmetric powers gives the Adams substitutions of Section~\ref{sub:covers}. Applying $s(y)\Log$ to the zero-slope series through $D$ therefore extracts the stated weight polynomial.

Finite dimensionality of the BPS cohomology for a fixed dimension vector gives the Laurent polynomial assertion.
\end{proof}

\section{The middle factor at a slope or a polynomial}\label{sec:tilt}

\subsection{Positive rank and the polynomial window}\label{sub:positive}
Given a sheaf class~$v$, we seek a charge~$D\in\Lambda_Q$ and a scalar weight~$\omega:\Lambda_Q\to\R$ with~$\omega(D)=0$. For~$D>0$ we require admissibility in the sense of~\eqref{eq:admissible}. For positive rank we first impose the full reduced Hilbert polynomial and then pass to a scalar weight for the coefficient~\eqref{eq:coef}.

The inequalities in~\eqref{eq:window} compare the full pairs, as in~\cite[(4.5)]{Mai}. For example, a tie in slope is resolved by the constant term. For~$p(v)=p_0$ and~$D=d(v)$, the pairing computed in~\eqref{eq:B} gives
\begin{equation*}
 -B(D,d(u))=r(v)\big(h(u)-\mu_0r(u)\big).
\end{equation*}
The lexicographic weight~$\eta_{p_0}$ preserves every strict sign of this scalar weight. Its second coordinate distinguishes sheaves of equal slope with different reduced Hilbert polynomials.

\subsection{The two hearts}
Fix a twisted thread. For the slope test assume $\alpha<\beta$ and choose $\mu_0\in[\alpha,\beta)$ as in~\eqref{eq:bounds}. For the polynomial test choose~$p_0=(\mu_0,\nu_0)$ in~\eqref{eq:window}. In this case the inequalities are strict in lexicographic order, even when the slopes agree at an endpoint. Let~$A$ be~$\R$ for the slope test and~$\R^2$ with lexicographic order for the polynomial test. For~$v\in\K$ define~$w:\K\to A$ and its expression~$\lambda:\Lambda_Q\to A$ in module coordinates by
\begin{equation}\label{eq:weights}
 w(v)=
 \begin{cases}
 h(v)-\mu_0 r(v)&\text{for the slope test},\\
 (h(v)-\mu_0 r(v),e(v)-\nu_0 r(v))&\text{for the polynomial test},
 \end{cases}
 \qquad \lambda=w\circ d^{-1}\,.
\end{equation}
In the polynomial case~$\lambda=\eta_{p_0}$. The target is~$\mu_0$ in the slope order and~$p_0$ in lexicographic order. For a complex~$E$ put~$w(E)=w([E])$. In either case, for~$r(E)>0$ the sign of~$w(E)$ compares the corresponding value of~$E$ to the target.

For~$n\ge0$, a sheaf~$Z$ of length~$n$ on~$S$ has degree zero but Euler characteristic~$n$. Its point module~$\Phi(Z[-1])=\Hom_S(T,Z)$ has dimension vector~$n\delta$. Thus~$\lambda(n\delta)=0$ in the slope test and~$\lambda(n\delta)=(0,-n)$ in the polynomial test. A second distinction occurs at the lower slope endpoint, where several vertex simples can have weight zero. We adapt the tilt of~\cite[Lemmas 5.1--5.2]{XS} to keep track of both effects.

A torsion pair~$(\mathcal X,\mathcal Y)$ in an abelian category consists of full subcategories with~$\Hom(\mathcal X,\mathcal Y)=0$ such that each object~$M$ fits into an exact sequence~$0\to X\to M\to Y\to0$ with~$X\in\mathcal X$ and~$Y\in\mathcal Y$. The subobject~$X$ is unique since every map into~$M$ from~$\mathcal X$ factors through~$X$. In particular~$\mathcal X$ is closed under quotients and~$\mathcal Y$ under subobjects.

For~$E\in\Coh S$ \phantomsection\label{par:torsion}write~$E_{\rm tor}$ for the maximal subsheaf of rank zero and~$\overline E=E/E_{\rm tor}$. Let~$\zeta$ denote~$\mu$ or~$p$ and~$\zeta_0$ denote~$\mu_0$ or~$p_0$, respectively. Write~$\mathrm{HN}_\zeta(G)$ for the set of Harder--Narasimhan factors of a torsion-free sheaf~$G$, with~$\mathrm{HN}_\zeta(0)=\varnothing$. Define
\begin{align*}
 \cF&=\{E\in\Coh S:E_{\rm tor}=0,\ \zeta(F)\le\zeta_0\text{ for all }F\in\mathrm{HN}_\zeta(E)\},\\
 \cT&=\{E\in\Coh S:\zeta(F)>\zeta_0\text{ for all }F\in\mathrm{HN}_\zeta(\overline E)\}.
\end{align*}
These form a torsion pair~$(\cT,\cF)$ in~$\Coh S$. Indeed, take the inverse image of the initial segment strictly above the target in the filtration of the torsion-free quotient. Orthogonality follows since torsion maps trivially to torsion-free sheaves and there are no maps from a higher semistable factor to a lower one. Indeed, for a nonzero map~$A\to B$ of torsion-free semistable factors with image~$L$, we have
\begin{equation*}
 \mu(A)\le\mu(L)\le\mu(B)\qquad\text{or}\qquad
 p(A)\le p(L)\le p(B)
\end{equation*}
in the respective test. The first inequality uses~$L$ as a quotient and the second uses it as a subsheaf. In the slope test a full-rank inclusion gives the weak inequality because the quotient is torsion and has nonnegative degree.

For hearts\phantomsection\label{par:hearts} we use the conventions of~\cite[\S2.1]{Mai}. A bounded~$t$-structure on~$\dS$ consists of two full subcategories~$D^{\le0}$ and~$D^{\ge0}$ with the following properties. For~$k\in\Z$ their shifts satisfy
\begin{equation*}
 D^{\le k}=D^{\le0}[-k]\subseteq D^{\le k+1},\qquad
 D^{\ge k}=D^{\ge0}[-k]\supseteq D^{\ge k+1}\,.
\end{equation*}
There are no nonzero maps from~$D^{\le k}$ to~$D^{\ge k+1}$. Each object~$E$ has a triangle defining the truncations~$\tau^{\le k}E$ and~$\tau^{\ge k+1}E$,
\begin{equation*}
 \tau^{\le k}E\longrightarrow E\longrightarrow\tau^{\ge k+1}E\longrightarrow(\tau^{\le k}E)[1]\,,
\end{equation*}
with the first and third terms in these respective subcategories. Boundedness means that~$E$ belongs to~$D^{\ge a}\cap D^{\le b}$ for some integers~$a\le b$. The heart~$\mathcal H=D^{\le0}\cap D^{\ge0}$ is abelian, with short exact sequences given by triangles whose three terms lie in~$\mathcal H$. We use
\begin{equation*}
 H^k_{\mathcal H}(E)=(\tau^{\ge k}\tau^{\le k}E)[k],\qquad
 D^{[a,b]}_{\mathcal H}=\{E:H^j_{\mathcal H}(E)=0\text{ for }j\notin[a,b]\}\,.
\end{equation*}
We label truncations and half-lines by the same subscript. For the standard heart~$\Coh S$ we abbreviate~$H^k_{\Coh S}(E)$ to~$H^k(E)$. The condition~$H^{>0}(E)=0$ means~$H^k(E)=0$ for all~$k>0$, and similarly for~$H^{<0}$.

\phantomsection\label{par:twohearts}The two hearts arise in different ways. We tilt the category of sheaves at~$(\cT,\cF)$ to obtain~$\cD$, and we transport the module category by~\eqref{eq:phi} to obtain~$\cB$. Explicitly,
\begin{align*}
 \cD&=\{E\in\dS:H^{-1}(E)\in\cF,\ H^0(E)\in\cT,\ H^k(E)=0\ (k\ne-1,0)\}\,,\\
 \cB&=\Phi^{-1}(R\text{-}\mathrm{mod})=\{E\in\dS:\Ext^j_S(T,E)=0\ (j\ne1)\}.
\end{align*}
To see the truncation for the first heart, its nonpositive part requires~$H^{>0}=0$ and~$H^0\in\cT$, and its positive part requires~$H^{<0}=0$ and~$H^0\in\cF$. Orthogonality reduces to~$\Hom(\cT,\cF)=0$ by ordinary truncation. For~$E\in\dS$, take the torsion pair sequence~$0\to L\to H^0(E)\to G\to0$ with~$L\in\cT$, $G\in\cF$. Complete the composite~$\tau^{\le0}_{\Coh S}E\to H^0(E)\to G$ to a triangle
\begin{equation*}
 A\longrightarrow\tau^{\le0}_{\Coh S}E\longrightarrow G\longrightarrow A[1].
\end{equation*}
Then~$H^0(A)=L$ and~$A$ has no positive cohomology. The cone of~$A\to E$ has degree-zero sheaf~$G$ and no negative cohomology, as required. The shift and boundedness conditions follow from the coherent degree bounds.

Identify~$\cB$ with the category of modules by~$\Phi$. For $M\in\cB$ put $M_i=H^0(\Phi M)_i$. Then $\ddim M=d([M])$ and $w(M)=\lambda(\ddim M)$. The two possible degrees of an object of~$\cB$ with respect to~$\cD$ will separate the signs of the weight. Put
\begin{equation*}
 \cU=\cB\cap\cD,\qquad \cV=\cB\cap\cD[-1],\qquad
 \cU_0=\{U\in\cU:w(U)=0\},\qquad \cV_0=\{V\in\cV:w(V)=0\}\,.
\end{equation*}

\begin{lem}\label{lem:halves}
For either choice in~\eqref{eq:weights}, $(\cU,\cV)$ is a torsion pair in~$\cB$. Every~$U\in\cU$ and~$V\in\cV$ satisfy~$w(U)\ge0$, $w(V)\le0$ and
\begin{equation}\label{eq:ext}
 \Ext^k_R(V,U)=0\qquad(k\ge2)\,.
\end{equation}
For the polynomial test, $\cU_0=0$ and~$\cV_0$ consists of zero and the Gieseker semistable torsion-free sheaves of reduced polynomial~$p_0$. For the slope test the following hold.
\begin{enumerate}
\item If~$\alpha<\mu_0$, then~$\cU_0=0$. If~$\alpha=\mu_0$, then~$\cU_0=\{M\in\cB:M_i=0\text{ whenever }\mu(T_i)<\mu(T_{i_+})\}$. Thus only vertices of maximal slope occur.
\item Every~$V\in\cV_0$ has nonnegative surface rank. The rank-zero objects are precisely~$Z[-1]$ for finite-length sheaves~$Z$ on~$S$.
\end{enumerate}
\end{lem}
\begin{proof}
\emph{Cohomological degrees.}
Each~$T_i$ is slope stable, hence Gieseker stable. For~$G\in\cF$, the strict upper bound on the target gives~$\Hom_S(T,G)=0$. For~$L\in\cT$, Serre duality gives~$\Ext^2_S(T,L)=\Hom_S(L,T(K))^*=0$. Indeed, the torsion maps trivially to a bundle, and the remaining factors lie strictly above the target while all~$T_i(K)$ are at or below it. Since~$\Phi=\HH_S(T,-)[1]$, the complexes~$\Phi(G[1])$ and~$\Phi(L)$ have cohomology only in degrees~$-1,0$. Coherent truncation expresses every object of~$\cD$ as an extension of such an~$L$ by such a~$G[1]$. Thus
\begin{equation*}
 \cD\subset D^{[-1,0]}_{\cB},\qquad \cB\subset D^{[0,1]}_{\cD}\,.
\end{equation*}
For the second inclusion, boundedness extends the first to~$D^{\le0}_{\cD}\subset D^{\le0}_{\cB}$ and~$D^{\ge0}_{\cD}\subset D^{\ge-1}_{\cB}$. Taking orthogonals and shifting gives~$D^{\ge0}_{\cB}\subset D^{\ge0}_{\cD}$ and~$D^{\le0}_{\cB}\subset D^{\le1}_{\cD}$.

For~$M\in\cB$ the truncation triangle is therefore
\begin{equation}\label{eq:torsion}
 H^0_{\cD}(M)\longrightarrow M\longrightarrow H^1_{\cD}(M)[-1]\longrightarrow H^0_{\cD}(M)[1]\,.
\end{equation}
The first term has possible~$\cB$-degrees~$-1,0$, the third~$0,1$. The long exact sequence in~$\cB$-cohomology forces degree~$-1$ of the first and degree~$1$ of the third to vanish. We obtain the required short exact sequence in~$\cB$. Orthogonality follows from the~$\cD$-degrees.

\emph{Weight zero.}
For~$E\in\cD$ we have~$w(E)=w(H^0E)-w(H^{-1}E)\ge0$, so the signs on~$\cU$ and~$\cV$ follow. Here any torsion sheaf with one-dimensional support has positive degree by ampleness, and a finite-length sheaf has degree zero and Euler characteristic its length. The Harder--Narasimhan factors contribute with the same weak sign to~$w(E)$. Hence at weight zero the coherent truncation triangle takes the form
\begin{equation}\label{eq:zero}
 G[1]\longrightarrow E\longrightarrow Z\longrightarrow G[2]\,,
\end{equation}
where~$G$ is zero or torsion-free semistable at the target and~$Z$ has finite length. In the polynomial case~$Z=0$. Both strict bounds then give~$\Hom_S(T,G)=\Ext^2_S(T,G)=0$, so~$G\in\cB$. Conversely each such~$G$ lies in~$\cV_0$ since~$G[1]\in\cD$. Now~$\cB\cap\cB[1]=0$ implies~$\cU_0=0$.

For the slope test, $H^0_{\cB}(Z)=0$ since~$\Phi(Z)=\Hom_S(T,Z)[1]$. Applying~$H^0_{\cB}$ to~\eqref{eq:zero} gives a surjection
\begin{equation*}
 \Ext^2_S(T,G)=\Hom_S(G,T(K))^*\longrightarrow H^0_{\cB}(E)\,.
\end{equation*}
When~$E\in\cU_0$ the target is~$E$ itself. Semistability permits a nonzero component only at~$\mu(T_i(K))=\mu_0$, hence only at a maximal-slope term and only when~$\alpha=\mu_0$. Conversely, for every maximal-slope term the endpoint argument following~\eqref{eq:ends} gives~$\Phi(T_i(K)[1])\simeq\mathsf S_i$. At equality these simples belong to~$\cU_0$. The maximal-slope terms are mutually orthogonal, so any module supported there is a direct sum of these simples. For~$V=E[-1]\in\cV_0$, the rank is~$r(G)$ by~\eqref{eq:zero}. It vanishes precisely for~$G=0$, and every~$Z[-1]$ belongs to~$\cB$ and~$\cD[-1]$.

\emph{Extension vanishing.}
The coherent degrees of~$U$ lie in~$[-1,0]$ and those of~$V$ in~$[0,1]$. By Serre duality the dual of~$\Ext^k_R(V,U)$ is~$\Hom_{\dS}(U,V(K)[2-k])$. For~$k>2$ the degrees exclude maps. For~$k=2$ coherent truncation identifies this space with~$\Hom_S(H^0U,(H^0V)(K))$. Here~$H^0U\in\cT$ and~$H^0V\in\cF$. Twisting by~$K=-H$ decreases slope by~$d_S$ and translates the polynomial variable by~$-1$, preserving either order. Hence~$(H^0V)(K)\in\cF$, proving~\eqref{eq:ext}.
\end{proof}

\subsection{Counting extensions in the cut algebra}
For a class~$\mathcal L$ of modules containing zero, assume that membership defines a constructible locus in each~$\Rep_R(a)$ invariant under~$G_a$. For~$a\ge0$ in~$\Lambda_Q$ put
\begin{align*}
 \cM_{\mathcal L}(a)&=[\{M\in\Rep_R(a):M\in\mathcal L\}/G_a],\\
 \cA_{\mathcal L}&=\sum_{a\ge0}t^{\chi_R(a,a)}P(\cM_{\mathcal L}(a))x^a\,.
\end{align*}
The four classes in Lemma~\ref{lem:halves} satisfy this requirement. In fact we have the following tests in~$\cB$.
\begin{align*}
 M\in\cU &\iff \big(w(L)>0\ \text{or}\ L\in\cU_0\big)
                    &&\text{for every quotient }L\text{ of }M,\\
 M\in\cV &\iff w(N)\le0\ \text{and}\ N\notin\cU_0
                    &&\text{for every }0\ne N\subseteq M.
\end{align*} Necessity follows from closure under quotients or subobjects and~$\cU\cap\cV=0$. For sufficiency, apply the first test to the quotient in~\eqref{eq:torsion}, or the second to its subobject. In either case the tested term must vanish. By the description of~$\cU_0$, both criteria exclude only finitely many submodule dimensions for each total dimension. For~$0\le b\le a$ let~$\operatorname{Gr}(b_i,a_i)$ parametrize the~$b_i$-dimensional subspaces of~$\C^{a_i}$. The incidence variety
\begin{equation*}
 \left\{(M,(L_i))\in\Rep_R(a)\times\prod_{i\in Q_0}\operatorname{Gr}(b_i,a_i):
    M_g L_i\subseteq L_j\ \text{for all }g:i\to j\text{ in }Q'\right\}
\end{equation*}
is closed. Its projection to~$\Rep_R(a)$ is proper, so admitting a submodule of dimension~$b$ is a closed condition.

\begin{prop}\label{prop:factor}
In both cases of~\eqref{eq:weights},
\begin{equation}\label{eq:middle}
 \cA=\cA_{\cU}\circ\cA_{\cV},\qquad
 \pr_\lambda(\cA)=\cA_{\cU_0}\circ\cA_{\cV_0}\,.
\end{equation}
The two series on the right of the second equality commute.
\end{prop}
\begin{proof}
We count only the extensions in~\eqref{eq:torsion}, using the matrix calculation of~\cite[Lemma 6.1 and Proposition 6.4]{XS}. The subsequent separation of weight zero takes place in the quantum torus.

\emph{Relations in an extension.}
First take arbitrary~$R$-modules~$U,V$ of dimension vectors~$u,v$. Write~$C^j=C^j(V,U)$ for the vector spaces
\begin{equation*}
 C^0=\bigoplus_{i\in Q_0}\Hom_\C(V_i,U_i),\quad
 C^1=\bigoplus_{a:i\to j\text{ in }Q'}\Hom_\C(V_i,U_j),\quad
 C^2=\bigoplus_{\rho:i\to j}\Hom_\C(V_i,U_j)\,.
\end{equation*}
Given an extension~$0\to U\to M\to V\to0$, choose splittings~$M_i=U_i\oplus V_i$ at all vertices. For some~$\xi=(\xi_a)_a\in C^1$ each arrow~$a:i\to j$ has matrix~$\left(\begin{smallmatrix}U_a&\xi_a\\0&V_a\end{smallmatrix}\right)$. Changing the splitting by~$f=(f_i)_i\in C^0$ and evaluating the relations give a complex
\begin{equation*}
 C^0\xrightarrow{\ \partial^0\ } C^1\xrightarrow{\ \partial_{V,U}\ }C^2,
 \qquad
 (\partial^0 f)_a=U_a f_i-f_j V_a\,.
\end{equation*}
The component~$(\partial_{V,U}\xi)_\rho$ is the upper right block of~$\rho$ on these matrices. As in the bimodule resolution, sum over the occurrences of each arrow, retaining the coefficients of the paths. Block multiplication gives
\begin{equation*}
 (\partial_{V,U}\xi)_\rho=\sum_{\rho=p a q}U_p\,\xi_a\,V_q .
\end{equation*}
This map is linear. Substituting~$\partial^0 f$ makes the sum telescope to~$\rho(U)f_i-f_j\rho(V)=0$ for~$\rho:i\to j$.

The first kernel is~$\Hom_R(V,U)$. The second kernel describes extensions with the splittings chosen, and its quotient by~$\operatorname{im}\partial^0$ identifies with~$\Ext^1_R(V,U)$. Indeed the Baer sum pulls back along the diagonal of~$V$ and pushes out along addition on~$U$, adding the off-diagonal blocks. By~\eqref{eq:euler} the alternating dimension of the complex is~$\chi_R(v,u)$. As~$R$ has global dimension two, comparison with the alternating dimension of its cohomology gives
\begin{equation}\label{eq:diff}
 \dim\operatorname{coker}\partial_{V,U}=\dim\Ext^2_R(V,U)\,.
\end{equation}
In particular, when~$U=V$, $\partial_{U,U}$ is the differential at~$U$ of the relation map~$(Y_a)_a\mapsto(\rho(Y))_{\rho\in\mathcal R}$.

\emph{The stack contribution.}
Take~$U\in\cU$ and~$V\in\cV$. Equations~\eqref{eq:ext} and~\eqref{eq:diff} give surjectivity of~$\partial_{V,U}$. With the vertex subspaces fixed, the allowed blocks form a vector bundle of rank~$\dim C^1-\dim C^2$ over the strata of diagonal matrices. Allowing the subspaces to vary multiplies the result by the polynomial of a product of Grassmannians,
\begin{equation*}
 \frac{P(G_{u+v})}{P(G_u)P(G_v)q^{\dim C^0}}\,.
\end{equation*}
Indeed the stabilizer of the standard subspaces consists of invertible block triangular matrices with diagonal group~$G_u\times G_v$ and off-diagonal space~$C^0$. The construction is locally trivial on the usual Grassmannian charts. After division by~$P(G_{u+v})$ the factor relative to the two diagonal stacks is~$q^{\dim C^1-\dim C^2-\dim C^0}=q^{-\chi_R(v,u)}$.

Forgetting the subspaces, after taking the disjoint union over~$u+v$ fixed, is bijective on geometric points by uniqueness in~\eqref{eq:torsion}. This preserves~$P$ before division by the group polynomial. Indeed, stratify the reduced source and target into varieties. Over each irreducible target piece a dominant source piece is generically of degree one by injectivity and characteristic zero. Restricting to a dense open gives an isomorphism, and induction treats the complement. Including the Euler powers leaves the following exponent of~$t$,
\begin{equation*}
 \chi_R(u+v,u+v)-\chi_R(u,u)-\chi_R(v,v)-2\chi_R(v,u)
 =\chi_R(u,v)-\chi_R(v,u)=-B(u,v)\,.
\end{equation*}
This proves the first equality of~\eqref{eq:middle}, with the submodule first.

\emph{Separating weight zero.}
All inverses here use $\circ$. For $[x^0]U=0$ we have $(1+U)^{-1}=\sum_{j\ge0}(-1)^jU^{\circ j}$ with $U^{\circ0}=1$. Rewrite the product as
\begin{equation*}
 (\cA_{\cU}\circ\cA_{\cU_0}^{-1})\circ
 (\cA_{\cU_0}\circ\cA_{\cV_0})\circ
 (\cA_{\cV_0}^{-1}\circ\cA_{\cV})\,.
\end{equation*}
The first factor has nonnegative weights and its weight-zero part is one. The last has nonpositive weights and the same cancellation at zero. Uniqueness of the ordered factorization gives the second equality of~\eqref{eq:middle}. Every~$u\in\ker\lambda$ satisfies~$h_u=\mu_0 r_u$, so~\eqref{eq:B} makes the middle product commutative.
\end{proof}

Only the vanishing in the order~\eqref{eq:ext} entered this count. A further extension calculation inside~$\cV$ could encounter nonzero second Ext groups. For example, at an interior slope the point module~$M_x=\Phi(\cO_x[-1])$ at a closed point~$x\in S$ lies in~$\cV_0$ and satisfies~$\Ext^2_R(M_x,M_x)\simeq\Ext^2_S(\cO_x,\cO_x)\simeq\C$ by Serre duality.

\subsection{The equivalence in families}
Let~$U$ be a scheme of finite type over~$\C$. A family of~$R$-modules over~$U$ consists of vector bundles~$M_i$ on~$U$ and maps~$M_a:M_i\to M_j$ for~$a:i\to j$. The relations hold as bundle maps. We test semistability on the geometric fibers. In particular, the semistable locus in a fixed dimension is open by the Grassmannian test in Section~\ref{sec:tilt}.

\begin{lem}\label{lem:families}
Let~$p_0\in\mathcal W_T$, $\eta=\eta_{p_0}$ and~$v\in\K$ with~$d(v)>0$ and~$\eta(d(v))=0$. For~$r(v)>0$ the functor~$\Phi$ induces an equivalence
\begin{equation*}
 \cM_{S,H}(v)\xrightarrow{\ \sim\ }\cM_R^{\eta,\ssm}(d(v))
\end{equation*}
preserving stability. For~$r(v)\le0$ the module stack is empty. In the slope test with~$\alpha<\mu_0<\beta$ the unshifted functor~$\Psi$ identifies~$\Coh_n S$ with the stack of objects of~$\cV_0$ of dimension~$n\delta$ for every~$n\ge0$.
\end{lem}
\begin{proof}
\emph{Objects and subobjects.}
In the polynomial test~$\cU_0=0$. If~$M$ is semistable, the submodule~$H^0_{\cD}M$ in~\eqref{eq:torsion} vanishes, since otherwise it would have positive weight. Hence~$M\in\cV_0$. Conversely every submodule of an object in~$\cV_0$ belongs to~$\cV$ and has nonpositive weight. Thus the nonzero semistables are precisely the nonzero objects of~$\cV_0$. Lemma~\ref{lem:halves} identifies these with the semistable torsion-free sheaves of reduced polynomial~$p_0$. In the interior slope test the same argument identifies the semistables with the nonzero objects of~$\cV_0$ for that test. For any closed point~$x\in S$ we have~$d^{-1}(n\delta)=-n[\cO_x]$, which has rank zero. Lemma~\ref{lem:halves} therefore gives precisely the objects~$Z[-1]$ with~$Z$ of length~$n$, including zero for~$n=0$. In particular, the shift cancels in~$\Phi(Z[-1])=\Psi Z$.

For the stability assertion consider a semistable module and a nonzero proper submodule of weight zero. Both the submodule and the quotient are semistable, by testing submodules and taking inverse images. For a semistable sheaf and a proper nonzero subsheaf of the same reduced polynomial, the quotient has positive rank since a nonzero torsion quotient would strictly lower the polynomial of the subsheaf. Any torsion in the quotient would lift to a destabilizing subsheaf. Thus the quotient is torsion-free, and both terms are semistable by the same inverse image argument. A distinguished triangle with its three terms in~$\Coh S\cap\cB$ is a short exact sequence in both hearts. This identifies the subobjects attaining equality in the two tests.

\emph{Relative functors.}
For a base~$U$ let~$f:S\times U\to U$ be projection, $T_U$ the pullback of~$T$ and~$R_U=R\otimes_\C\cO_U$. The right~$f^*R_U$-action on~$T_U$ is given by~$u\cdot a=a(u)$ for~$a\in\End_S(T)^{\op}$. Let~$F$ be a coherent sheaf on~$S\times U$ flat over~$U$, and let~$M$ be a family of left~$R$-modules on~$U$. Set~$j=1$ for the polynomial test and~$j=0$ for finite-length sheaves. With~$\mathbf R f_*$ the derived direct image, use the adjoint functors
\begin{equation}\label{eq:relativephi}
 F\longmapsto\mathbf R f_*(T_U^\vee\otimes F)[j],\qquad
 M\longmapsto\big(T_U\otimes^{\mathbf L}_{f^*R_U} f^*M\big)[-j]\,.
\end{equation}
The second functor is left adjoint to the first. We show that whenever the two functors identify the specified objects on geometric fibers, they give inverse equivalences of their stacks.

Over an affine open of~$U$ a finite affine cover of~$S$ gives a bounded \v Cech complex of flat modules for the first functor. Indeed all intersections are affine and~$F$ is flat over~$U$. Tensoring this complex with the coordinate ring of an affine base change gives the corresponding complex on that base. Moreover, it has finite Tor amplitude, meaning that for this complex~$C$ there are integers~$a\le b$ such that~$H^i(C\otimes^{\mathbf L}_{\cO_U}N)=0$ for every~$\cO_U$-module~$N$ and every~$i\notin[a,b]$. Properness gives coherent cohomology, so the complex is perfect over~$U$, that is, locally represented by a bounded complex of vector bundles. In each fiber its cohomology occurs only in degree zero. Locally one can cancel any invertible entry in a differential by splitting off a two-term identity complex. After all such cancellations at a point, the residual differentials vanish at that point. The fiber condition leaves a bundle in degree zero, and the idempotents~$\iota_i$ give its vertex bundles.

For the inverse let~$D_U=\prod_{i\in Q_0}\cO_U\iota_i$ and~$\mathfrak r_U=(\radR R)\otimes_\C\cO_U$. The diagonal projection~$R_U\to D_U$ splits with kernel~$\mathfrak r_U$. Use the normalized bar resolution of~$M$ relative to~$D_U$, with term in degree~$-k$ given by
\begin{equation*}
 R_U\otimes_{D_U}\mathfrak r_U^{\otimes_{D_U}k}\otimes_{D_U}M
 \qquad(k\ge0)\,.
\end{equation*}
Here~$\mathfrak r_U^{\otimes_{D_U}0}=D_U$. For~$k>0$ the differential is~$\sum_{i=0}^k(-1)^i m_i$, where~$m_i$ multiplies factors~$i$ and~$i+1$, numbering from zero and ending with the action on~$M$. The augmentation is that action in degree zero. After restriction to~$D_U$ the augmented complex contracts by inserting~$1$ on the left and projecting the old first factor to~$\mathfrak r_U$, with~$m\mapsto1\otimes m$ on~$M$. Every radical factor moves strictly backwards in thread order, so all terms with~$k\ge N$ vanish. Each term is locally a sum of~$R_U\iota_i$ since the other factors are bundles at the vertices. Pulling back and tensoring with~$T_U$ therefore gives a bounded complex of bundles, compatible with base change.

Its shifted fibers are sheaves in degree zero by hypothesis. Split off the positive degrees locally, starting at the top, since fiberwise surjectivity implies surjectivity by Nakayama's lemma. In the remaining complex all terms are flat over~$U$ and the fiber complexes are exact in negative degrees. At~$(x,u)\in S\times U$ we apply~\cite[Tag 00MI]{Stacks} to the local homomorphism~$\cO_{U,u}\to\cO_{S\times U,(x,u)}$. The complex is exact in negative degrees and the cokernel in degree zero is flat over~$U$. Both functors thus commute with ordinary pullback on the resulting families. Their adjunction maps are isomorphisms on all geometric fibers by~\eqref{eq:phi}. If a cone were nonzero, at a point of the support of its highest nonzero cohomology sheaf, that sheaf would survive in the highest degree on the derived fiber by Nakayama's lemma. Thus both cones vanish, giving the claimed equivalences.
\end{proof}

\section{The attractor calculation}\label{sec:attractors}
For nonzero self-stability we will rotate the thread until the weight is a positive multiple of a slope weight. The lower endpoint then accounts for the simple modules. When self-stability is zero we can choose an interior slope, and the relevant part of the middle factor counts finite-length sheaves. Both arguments use the same comparison between logarithmic coefficients.

\subsection{Refining a weight}
Fix a nonzero dimension vector~$D\in\Z_{\ge0}^{Q_0}$. A weight~$\xi$ \emph{refines} a weight~$\lambda$ on the box~$[0,D]$ if
\begin{equation*}
 \lambda(u)\ne0\quad\Longrightarrow\quad
 \operatorname{sgn}\xi(u)=\operatorname{sgn}\lambda(u)
 \qquad(0\le u\le D).
\end{equation*}
Each sign uses the order on the target of its own weight. In particular the two targets may differ. We use a form of the refinement argument of~\cite[Lemma 8.2]{XS} that also applies to the weights in the tree calculation.

\begin{lem}\label{lem:trace}
Let~$F$ have constant term one in the completed quantum torus, and let~$D>0$ and~$\lambda(D)=0$. Assume
\begin{equation*}
 B(u,D-u)=0\qquad(0\le u\le D,\ \lambda(u)=0)\,.
\end{equation*}
If~$\xi(D)=0$ and~$\xi$ refines~$\lambda$ on~$[0,D]$, then
\begin{equation*}
 [x^D]\log_\circ\pr_\xi(F)=[x^D]\log_\circ\pr_\lambda(F)\,.
\end{equation*}
\end{lem}
\begin{proof}
Discard monomials of degrees outside~$[0,D]$. Their closed span is a two-sided ideal since all degrees are nonnegative. Thus the quotient and the subalgebra of weight zero are
\begin{equation*}
 \mathsf A_D=\bigoplus_{0\le u\le D}\Q(y)x^u,\qquad
 \mathsf A_D^0=\bigoplus_{\substack{0\le u\le D\\ \lambda(u)=0}}\Q(y)x^u\,,
\end{equation*}
where~$x^u\circ x^v=0$ if~$u+v\notin[0,D]$. Factorization commutes with this quotient by the recursion in Definition~\ref{def:factor}. The positive-height ideal in the quotient has zero~$(|D|+1)$-st power, so inversion of series with constant term one and their logarithms are finite calculations.

Write~$F=F_+\circ F_0\circ F_-$ at~$\lambda$ and factor~$F_0=G_+\circ G_0\circ G_-$ at~$\xi$. The recursion keeps all~$G$-factors in the subalgebra supported on~$\ker\lambda$. Since~$\xi$ preserves strict signs, the three factors at~$\xi$ of~$F$ are
\begin{equation*}
 F_+\circ G_+,\qquad G_0,\qquad G_-\circ F_-\,.
\end{equation*}
In particular~$\pr_\xi(F)=\pr_\xi(\pr_\lambda(F))$ in the quotient.

The coefficient functional~$\operatorname{tr}_D:\mathsf A_D^0\to\Q(y)$ is a trace,
\begin{equation*}
 \operatorname{tr}_D(A)=[x^D]A,\qquad
 \operatorname{tr}_D(A\circ C)=\operatorname{tr}_D(C\circ A)
 \quad(A,C\in\mathsf A_D^0)\,.
\end{equation*}
Indeed the only monomial products to check have complementary degrees~$u,D-u$, and the pairing hypothesis makes both twists equal to one. Take~$A,C\in\mathsf A_D^0[z]$ with constant term one in~$x$, where~$z$ is a central variable. Write~$A'=dA/dz$ and take inverses for~$\circ$. Extending the trace coefficientwise in~$z$ gives
\begin{equation*}
 \frac{d}{dz}\operatorname{tr}_D(\log_\circ A)
 =\operatorname{tr}_D(A^{-1}\circ A')\,.
\end{equation*}
In each power of~$A-1$, cyclically moving the differentiated factor to the end cancels the denominator of the logarithm and leaves the geometric series for~$A^{-1}$. Applying the identity to~$A\circ C$ gives the sum of the two derivatives since
\begin{equation*}
 \operatorname{tr}_D(C^{-1}\circ A^{-1}\circ A'\circ C+C^{-1}\circ C')
 =\operatorname{tr}_D(A^{-1}\circ A')+\operatorname{tr}_D(C^{-1}\circ C')\,.
\end{equation*}
Interpolate each factor~$G$ by~$1+z(G-1)$ from~$z=0$ to~$z=1$. The constant of integration is zero. Thus~$\operatorname{tr}_D$ takes the logarithm of a product to the sum of the logarithmic coefficients. The logarithms of~$G_+$ and~$G_-$ have strictly positive and strictly negative~$\xi$-weights respectively. As~$\xi(D)=0$, only~$G_0$ contributes to~$\operatorname{tr}_D(\log_\circ F_0)$.
\end{proof}

The pairing hypothesis holds for either sign of~$B(D,-)$, since~$B(u,D-u)=-B(D,u)$. In particular, taking~$F=\cA$ proves independence of the generic perturbation in the rational normalization of~\eqref{eq:self}. When~$B(D,-)=0$, the lemma compares every weight vanishing on~$D$ with the zero weight.

Recall that~$k\mid D$ means~$k\in\Z_{>0}$ and~$D/k\in\Z^{Q_0}$. A generic perturbation for~$D$ also works for every~$D/k$ since the boxes shrink and~$\theta_{D/k}=\theta_D/k$. The middle factor for this perturbation is supported on~$\Q_{\ge0}D$, where multiplication is ordinary by skew symmetry. Expanding the defining exponential of~$\Log$ therefore gives
\begin{equation}\label{eq:cover}
 \bal_*(D;y)=\sum_{k\mid D}\ell_k(y)\Omega_*(D/k;y^k),\qquad
 \ell_k(y)=\frac{s(y)}{k\,s(y^k)}\,.
\end{equation}
Indeed the~$k$-th summand of the ordinary logarithm uses the coefficient in degree~$D/k$ of the plethystic logarithm evaluated at~$y^k$, divided by~$k$. Since~$\ell_1=1$, induction on height proves independence also for~$\Omega_*$. The same induction gives a useful comparison. If a commutative series~$A$ of constant term one satisfies
\begin{equation*}
 s(y)\,[x^{D/k}]\log A=\bal_*(D/k;y)\qquad(k\mid D),
\end{equation*}
then~$\Omega_*(D;y)=s(y)\,[x^D]\Log A$. Only these finitely many logarithmic coefficients have to agree.

\subsection{The series of points on the surface}\label{sub:mot}
We use a formal variable~$\zeta$ to record length, so the substitution of order~$k$ in~$\Exp$ sends~$\zeta$ to~$\zeta^k$. We derive the surface series from the plane product. This is the point series appearing in~\cite[Proposition 9.1]{XS} in the toric case.

\begin{lem}\label{lem:pointseries}
For the stack~$\Coh_n S$ of coherent sheaves of length~$n$ on~$S$, with the zero sheaf included at~$n=0$, one has
\begin{equation}\label{eq:points}
 \sum_{n\ge0}P(\Coh_n S)\zeta^n
 =\Exp\left(\frac{P(S)}{q-1}\,\frac{\zeta}{1-\zeta}\right),\qquad
 P(S)=1+b_2q+q^2\,.
\end{equation}
\end{lem}
\begin{proof}
For this computation write~$[Y]$ for a motivic class and~$\mathbb L_{\rm mot}=[\mathbb A^1]$ for the class of the line. Start with the Grothendieck ring of complex varieties, with~$[Y][V]=[Y\times V]$ and~$[Y]=[Z]+[Y\setminus Z]$ for closed~$Z\subset Y$. Invert~$\mathbb L_{\rm mot}$ and take the dimension completion~$\widehat K_{\rm mot}$ for the descending filtration
\begin{equation*}
 F^d=\big\langle [Y]\mathbb L_{\rm mot}^{-l}:\dim Y-l\le-d,\ l\ge0\big\rangle_{\Z}
 \qquad(d\in\Z)\,.
\end{equation*}
For a product~$G$ of general linear groups write the class of a quotient stack as~$\big[[Y/G]\big]=[Y]/[G]$. The denominators are invertible since~$[\GL_l]=\mathbb L_{\rm mot}^{l^2}\prod_{j=1}^l(1-\mathbb L_{\rm mot}^{-j})$ by choosing a frame one vector at a time. When a stack has its own symbol $\mathcal Y$ we write its class as $[\mathcal Y]$.

Let~$\Coh_n(\mathbb A^2)_0$ denote the locus of length~$n$ sheaves supported at the origin, including zero at~$n=0$. For a smooth surface~$Y$ set
\begin{equation*}
 Z_Y^{\rm mot}=\sum_{n\ge0}[\Coh_n Y]\zeta^n,\qquad
 Z_{\rm pun}=\sum_{n\ge0}[\Coh_n(\mathbb A^2)_0]\zeta^n\,.
\end{equation*}
The geometric power structure assigns~$A^c\in 1+\zeta\widehat K_{\rm mot}[[\zeta]]$ to each series~$A$ in this set and~$c\in\widehat K_{\rm mot}$. For example, with~$\operatorname{Sym}^n Y=Y^n/\mathfrak S_n$ the ordinary quotient by permutations, one has~$(1-\zeta)^{-[Y]}=\sum_{n\ge0}[\operatorname{Sym}^n Y]\zeta^n$. The rules we need are
\begin{equation*}
 (AB)^c=A^c B^c,\qquad A^{c+d}=A^c A^d,\qquad (A^c)^d=A^{cd},\qquad A^1=A\,.
\end{equation*}
Decomposing a sheaf by its distinct support points gives~$Z_Y^{\rm mot}=Z_{\rm pun}^{[Y]}$ by~\cite[Remark 1.12 and Theorem 5.2]{FR}. Thus~$Z_S^{\rm mot}=(Z_{\mathbb A^2}^{\rm mot})^{[S]/\mathbb L_{\rm mot}^2}$. The Feit--Fine product in~\cite[Theorem 5.5]{FR} and the power structure rule in~\cite[(6)]{BM} give, for a formal variable~$z$,
\begin{equation*}
 Z_{\mathbb A^2}^{\rm mot}=\prod_{j,m\ge1}(1-\mathbb L_{\rm mot}^{2-m}\zeta^j)^{-1},\qquad
 (1-z)^{-\mathbb L_{\rm mot}^a}=(1-\mathbb L_{\rm mot}^a z)^{-1}\quad(a\in\Z)\,.
\end{equation*}
The second formula holds also for negative powers. To justify powering the infinite product, we check coefficientwise continuity in the dimension filtration. For~$c\in F^d$ with~$d>0$ one has
\begin{equation*}
 [z^r](1-z)^{-c}\in F^{rd}\qquad(r\ge1).
\end{equation*}
For a generator~$c=[Y]\mathbb L_{\rm mot}^{-l}$ the coefficient is~$[\operatorname{Sym}^r Y]\mathbb L_{\rm mot}^{-lr}$ by~\cite[(6)]{BM}, of dimension at most~$r(\dim Y-l)$. Products and inverses preserve the bound by convolution. This proves it for sums and differences and gives the continuous extension to the completion. Factor a series~$A$ of constant term one uniquely as~$\prod_{j\ge1}(1-\zeta^j)^{-c_j}$ by matching successive coefficients. Each~$c_j$ then depends continuously on the coefficients through order~$j$. Raising~$A$ to a fixed power~$b$ replaces~$c_j$ by~$bc_j$, so this operation commutes with the coefficientwise limit.

Each blow-up of a point adds~$[\PP^1]-[\Spec\C]=\mathbb L_{\rm mot}$ to the surface class. Put~$b_j=\dim_\Q H^j(S,\Q)$. The description of del Pezzo surfaces as plane blow-ups or~$\PP^1\times\PP^1$~\cite[\S3.5]{KN} gives
\begin{equation*}
 [S]=\sum_{i=0}^2 b_{2i}\mathbb L_{\rm mot}^i,\qquad b_0=b_4=1\,.
\end{equation*}
Raising each plane factor to~$[S]/\mathbb L_{\rm mot}^2$ now gives
\begin{equation*}
 Z_S^{\rm mot}=\prod_{j,m\ge1}\prod_{i=0}^2(1-\mathbb L_{\rm mot}^{i-m}\zeta^j)^{-b_{2i}}\,.
\end{equation*}
Indeed the original exponent~$\mathbb L_{\rm mot}^{2-m}$ multiplies~$\mathbb L_{\rm mot}^{i-2}$ to give~$\mathbb L_{\rm mot}^{i-m}$. For fixed length the index~$j$ is bounded, and the terms with~$m$ tending to infinity converge in the dimension filtration.

Apply~$P:\widehat K_{\rm mot}\to\Q((y^{-1}))$ coefficientwise, with~$P(\mathbb L_{\rm mot})=q$. This realization is continuous since the highest power of~$y$ for a variety is bounded by twice its dimension and division by~$P(\GL_l)$ lowers the bound by~$2l^2$. For~$j\ge1$ we have~$(1-q^{i-m}\zeta^j)^{-1}=\Exp(q^{i-m}\zeta^j)$. Adding the arguments with multiplicities gives
\begin{equation*}
 \sum_{j,m\ge1}\sum_{i=0}^2 b_{2i} q^{i-m}\zeta^j
 =\frac{P(S)}{q-1}\,\frac{\zeta}{1-\zeta}\,.
\end{equation*}
Both series have rational functions of~$y$ as coefficients, so the identity holds over~$\Q(y)$. In length one it gives~$P(S)/(q-1)$, as expected from a point of~$S$ with a one-dimensional vector space.
\end{proof}

\subsection{The two cases for self-stability}
\begin{proof}[Proof of Theorem~\ref{thm:A}]
Proposition~\ref{prop:rotation} proves the invariance assertion and allows a separate choice of thread for each~$D$. First consider any vertex~$i$. On the axis~$\Z_{\ge0}\vct_i$ the quiver~$Q'$ has no arrows, and the total series restricts to
\begin{equation*}
 A_i=\sum_{m\ge0}\frac{t^{m^2}x^{m\vct_i}}{P(\GL_m)}
 =\Exp\left(\frac{x^{\vct_i}}{s}\right)
\end{equation*}
by~\cite[Example 2.7, (2.42)]{MP}. Indeed the coefficient of~$z^m$ for~$z=x^{\vct_i}$ is~$y^m/\prod_{j=1}^m(1-q^j)$. The resulting series~$A_i(z)$ is uniquely determined by~$A_i(0)=1$ and~$A_i(qz)=(1-yz)A_i(z)$, also satisfied by the displayed exponential since~$1/s=y/(1-q)$. Restriction to an axis respects multiplication and factorization by nonnegativity of degrees. Every perturbation used for~$m\vct_i$ vanishes on this axis, so~$\Omega_*(m\vct_i;y)=\mathbf1_{m=1}$ and~$\bal_*(m\vct_i;y)=\ell_m(y)$ for~$m\ge1$.

For the rest of the proof fix~$D\in\Z_{\ge0}^{Q_0}\setminus\{0\}$ and write~$\theta=\theta_D=B(D,-)$. Equation~\eqref{eq:B} places~$\delta$ in the radical of~$B$, so~$\theta(\delta)=0$.

\emph{Nonzero self-stability.}
Suppose~$\theta\ne0$. As every entry of~$\delta$ is positive, the list of vertex weights contains both signs. In increasing cyclic helix order choose a nonnegative entry followed immediately by a negative one, as in~\cite[\S7.1, (7.3)--(7.4)]{XC}. Rotate so these are the last and first terms, retaining the fixed labels~$i_+,i_-$ of~\eqref{eq:numbering} for those terms. The shift in~\eqref{eq:phi} negates both the rank and the degree used in that reference. By~\eqref{eq:ends} and~\eqref{eq:B}, in the rotated thread
\begin{equation*}
 0\le\frac{\theta(\vct_{i_+})}{\rk T_{i_+}}=r_D\alpha-h_D,\qquad
 0>\frac{\theta(\vct_{i_-})}{\rk T_{i_-}}=r_D\beta-h_D\,.
\end{equation*}
Subtracting gives~$r_D(\alpha-\beta)>0$. Since~$\alpha\le\beta$, it follows that~$\alpha<\beta$, $r_D<0$ and~$\alpha\le\mu_0=h_D/r_D<\beta$. Thus~$\theta(u)=(-r_D)(h_u-\mu_0r_u)$ is a positive multiple of the slope weight in~\eqref{eq:weights}.

For every $k\mid D$ we have $[0,D/k]\subseteq[0,D]$ and $\theta_{D/k}=\theta_D/k$. The same perturbation therefore works for every divisor. Lemma~\ref{lem:trace} and Proposition~\ref{prop:factor} give
\begin{equation*}
 \bal_*(D/k;y)=s(y)\,[x^{D/k}]\big(\log\cA_{\cU_0}+\log\cA_{\cV_0}\big)\,.
\end{equation*}
The factors commute by~\eqref{eq:B}. Each monomial in~$\log\cA_{\cV_0}$ has nonnegative rank, since rank is additive and Lemma~\ref{lem:halves} gives nonnegative rank on~$\cV_0$. Thus this logarithm cannot contribute to~$D/k$, whose rank is~$r_D/k<0$. For~$\alpha<\mu_0$ the first series is one. At~$\alpha=\mu_0$ its modules are direct sums of simples at the vertices in~$I_{\max}=\{i\in Q_0:\mu(T_i)=\max_{j\in Q_0}\mu(T_j)\}$. Their inverse images~$T_i(K)[1]$ have identity Euler matrix by orthogonality, and their automorphism groups are products of general linear groups. Hence
\begin{equation*}
 \cA_{\cU_0}=\prod_{i\in I_{\max}}A_i
 =\Exp\left(\sum_{i\in I_{\max}}\frac{x^{\vct_i}}{s}\right)\,.
\end{equation*}
Applying the comparison after~\eqref{eq:cover} to~$\cA_{\cU_0}$ leaves only the single vertices already counted.

\emph{Zero self-stability.}
Suppose $\theta=0$. For every rotated thread, evaluate $B(D,-)$ on $d_T([\cO_S])$ and $d_T([\cO_S(H)])$. Their rank--degree pairs are $(1,0)$ and $(1,d_S)$. By~\eqref{eq:B} we have $h_D=0$ and $h_D-r_Dd_S=0$, hence $r_D=h_D=0$ in that thread. Some consecutive slopes differ strictly because the increase over a period is~$d_S>0$. Choose this pair for the bounds in~\eqref{eq:bounds} and take~$\alpha<\mu_0<\beta$. The associated slope weight vanishes on~$D$. Lemma~\ref{lem:trace} compares this weight and the generic perturbation separately with the zero weight, also for every~$D/k$. In~\eqref{eq:middle} only~$\cA_{\cV_0}$ remains. On its support all ranks are nonnegative, so restriction to rank zero respects products and logarithms.

By Lemma~\ref{lem:halves}, the rank-zero objects are exactly~$\Phi(Z[-1])=\Psi Z$ for finite-length sheaves~$Z$. This identification holds for stacks by the family argument in Lemma~\ref{lem:families}. For length~$n$ their charge is~$n\delta$ and the Euler self-pairing is zero by~\eqref{eq:RRgeneral}. Thus for every~$k\mid D$ we obtain
\begin{equation*}
 \bal_*(D/k;y)=s(y)\,[x^{D/k}]\log\left(\sum_{n\ge0}P(\Coh_n S)x^{n\delta}\right)\,.
\end{equation*}
Use~\eqref{eq:points} with~$\zeta=x^\delta$ and the comparison after~\eqref{eq:cover}. The vector~$\delta$ is primitive because~$d$ is an integral isomorphism and~$e(\cO_x)=1$. In the radical the only nonzero values are therefore
\begin{equation*}
 \Omega_*(n\delta;y)=\frac{sP(S)}{q-1}=-\frac{P(S)}{y}=-y^3-b_2y-y^{-1}
 \qquad(n\ge1)\,.
\end{equation*}
This proves~\eqref{eq:answer}.
\end{proof}

\section{Quiver DT invariants by flow trees}\label{sec:trees}
For local~$\PP^2$ and local~$\PP^1\times\PP^1$, the scattering diagrams in~\cite[\S\S4--6]{BDLP} and~\cite[\S\S3--5]{LPR} describe how the contributing trees vary between the quiver and large volume regions. Here we fix a quiver and a charge~$D$. The chamber invariants in~\eqref{eq:qdt} depend only on the signs of the weight on~$[0,D]$.

Alexandrov and Pioline proposed a flow tree formula for quivers with generic potential~\cite[Conjecture~2, (3.8)]{AP}. We follow the flow tree expansion of Arg\"uz and Bousseau~\cite[Theorems 4.24 and 5.6]{AB} and the labelled formulation in~\cite[\S8]{XS}. The quivers in~\cite[\S5.1]{AB} have no oriented two-cycles. We prove the identity we need in the completed quantum torus, allowing opposite arrows and admissible weights on walls.

The expansion in Theorem~\ref{thm:quiver} separates the dependence on stability from the attractor calculation. Mozgovoy's attractor tree formula allows vertices with more than two children~\cite[Theorem~3.6]{MO}. Our binary expansion uses only the skew form and the sign convention for subobjects. We first prove it for an arbitrary series. We then use Theorem~\ref{thm:A} to restrict the possible leaves and evaluate the central term.

\subsection{The formal identity}
\begin{prop}\label{prop:ordered}
Let~$F$ be any series with constant term one in the completed quantum torus. Put~$C_{F,*}(u)=C_F(u,B(u,-))$ for~$u>0$. For~$D>0$ and a real weight~$\omega$ satisfying~\eqref{eq:admissible}, the tree sum of Definition~\ref{def:tree} is independent of the ordering of its list and
\begin{equation}\label{eq:ordertree}
 C_F(D,\omega)=\sum_{a=1}^{|D|}\frac{1}{a!}
 \sum_{\substack{\gamma_1+\cdots+\gamma_a=D\\\gamma_j>0}}
 \mathsf T_\omega(\gamma_1,\ldots,\gamma_a)
 \prod_{j=1}^a C_{F,*}(\gamma_j)\,.
\end{equation}
\end{prop}
We prove Proposition~\ref{prop:ordered} in the next three subsections. We first assign a separate label to each copy of a vertex vector. A wall crossing then splits a set of labels into two disjoint subsets. Finally, we give the subsets independent coefficients to distinguish partitions with the same list of charges.

\subsection{Separating identical charges}\label{sub:subset}
Fix~$D$ and~$\omega$ as in Proposition~\ref{prop:ordered}. Give each vertex~$i\in Q_0$ exactly~$D_i$ labels. Thus our set of labels and their charges are
\begin{equation*}
 \mathcal L_D=\{(i,h):i\in Q_0,\ 1\le h\le D_i\},\quad
 \gamma_{(i,h)}=\vct_i,\quad a_U=\sum_{j\in U}\gamma_j
 \quad(U\subseteq\mathcal L_D).
\end{equation*}
Here each label represents one copy of a vertex. A leaf of a tree in Definition~\ref{def:tree} will correspond to a block $U$ of such labels, of total charge $a_U$.
For~$P\subseteq\mathcal L_D$ form the subset algebra~$\mathsf R(P)=\bigoplus_{U\subseteq P}\Q(y)X_U$ with unit~$X_\varnothing$ and product
\begin{equation*}
 X_U\circ X_V=
 \begin{cases}
 t^{-B(a_U,a_V)}X_{U\cup V}&U\cap V=\varnothing,\\
 0&U\cap V\ne\varnothing.
 \end{cases}
\end{equation*}
This is associative by bilinearity on disjoint triples, and both products vanish on triples with an overlap. For~$u\ge0$ define the vector factorial~$u!=\prod_{i\in Q_0}u_i!$, with~$0!=1$. Denote by~$\widetilde F$ the image of a series~$F$ under the substitution
\begin{equation*}
 x^u\longmapsto u!\sum_{\substack{U\subseteq\mathcal L_D\\a_U=u}}X_U\,.
\end{equation*}
This defines a homomorphism from the completed quantum torus. Indeed, a set of charge~$u+w$ admits~$(u+w)!/(u!w!)$ ordered decompositions with charges~$u,w$, all with the same twist. Only charges in~$[0,D]$ have nonzero image.

For~$G=\sum_{U\subseteq\mathcal L_D}g_U X_U\in\mathsf R(\mathcal L_D)$ and~$P\subseteq\mathcal L_D$ put
\begin{equation*}
 [X_P]G=g_P,\qquad G|_P=\sum_{U\subseteq P}g_U X_U\in\mathsf R(P)\,.
\end{equation*}
The discarded terms span a two-sided ideal, so restriction is multiplicative. For~$\lambda=(\lambda_j)_{j\in P}\in\R^P$ put~$\lambda(U)=\sum_{j\in U}\lambda_j$ on subsets~$U\subseteq P$. Assume from now on that~$g_\varnothing=1$. Factor~$G|_P$ by the signs of~$\lambda(U)$ as in Definition~\ref{def:factor}, using subset size for the induction. Write~$\pr_\lambda(G|_P)$ for the middle factor. Restriction and the substitution above preserve factorization by uniqueness, in the latter case lifting a charge weight~$\zeta$ to labels by~$\lambda_j=\zeta(\gamma_j)$.

For nonempty~$P$ \phantomsection\label{par:subsetweights}the weights of interest lie in~$\mathsf H(P)=\{\lambda\in\R^P:\lambda(P)=0\}$. Define the coefficient at~$\lambda\in\mathsf H(P)$ and its value at self-stability by
\begin{equation*}
 c_G(P,\lambda)=s(y)\,[X_P]\log_\circ\pr_\lambda(G|_P),\qquad
 c_{G,*}(P)=c_G\big(P,(B(a_P,\gamma_j))_{j\in P}\big)\,.
\end{equation*}
All operations are finite because any product of more than~$|P|$ nonconstant monomials on~$P$ vanishes. Lemma~\ref{lem:trace} applies here with subsets in place of charges. Indeed the same factorization argument applies, and~$[X_P]$ is a trace on the weight-zero subalgebra if every zero-weight subset pairs trivially with its complement.

Now take~$G=\widetilde F$. If~$\lambda\in\mathsf H(\mathcal L_D)$ satisfies~$\lambda(U)\omega(a_U)>0$ whenever~$\omega(a_U)\ne0$, then for every nonempty~$P\subseteq\mathcal L_D$ we have
\begin{equation*}
 c_{\widetilde F}(\mathcal L_D,\lambda)=D!\,C_F(D,\omega),\qquad
 c_{\widetilde F,*}(P)=a_P!\,C_{F,*}(a_P)\,.
\end{equation*}
For the first equality, if~$\omega(a_U)=0$, then~$B(a_U,a_{\mathcal L_D\setminus U})=0$ by~\eqref{eq:admissible}. Lemma~\ref{lem:trace} on subsets therefore permits the refinement of the lifted weight. For the second, restrict to~$P$ and lift the weight~$B(a_P,-)$. The factorials come from the full set of labels in each restriction.

\subsection{Crossing one wall at a time}
Fix any~$G\in\mathsf R(\mathcal L_D)$ with~$[X_\varnothing]G=1$ and abbreviate~$c_G,c_{G,*}$ to~$c,c_*$. At a nonempty node~$P$ start with~$\lambda\in\mathsf H(P)$ and follow the ray in~$\mathsf H(P)$ given by
\begin{equation*}
 (\lambda_z)_j=\lambda_j+zB(a_P,\gamma_j)\quad(j\in P,\ z\ge0).
\end{equation*}
For a split~$P=U\sqcup V$ put~$m=B(a_U,a_V)$. Then~$\lambda_z(U)=\lambda(U)-zm$. The wall of~$U$ is~$\{\nu\in\mathsf H(P):\nu(U)=0\}$. We call the initial weights generic for the recursion if, at every node reached by any sequence of updates~\eqref{eq:update} with nonzero pairing, all nonempty proper subset sums at entry are nonzero and all ratios~$\lambda(U)/m$ for distinct unordered splits with~$m\ne0$ are distinct. We include updates even when the split test fails.

These conditions hold in~\eqref{eq:epsilon} for every sufficiently small real~$\epsilon>0$, for any finite list of charges. In~$\mathsf H(P)$, the forbidden equalities define proper hyperplanes. Indeed, two indicators~$(\mathbf1_{j\in U})_{j\in P}$ of nonempty proper subsets are proportional modulo constants only for equal or complementary subsets, as one sees from their two level sets. For a fixed split with~$m\ne0$, the update followed by restriction to either child is a surjective linear map of the corresponding weight spaces. Extending a child weight of sum zero by zero on the other child is a right inverse. Thus all forbidden equalities pull back to proper hyperplanes at the root. There are only finitely many, since each step decreases the number of labels. For a list of length~$a$, the coefficient vectors of~$\epsilon,\ldots,\epsilon^a$ in~\eqref{eq:epsilon} are the coordinate vectors with their means subtracted. They span the space of weights of sum zero. Each forbidden linear form therefore gives a nonzero polynomial. Taking~$\epsilon$ small enough avoids their zeros and preserves every strict sign of the unperturbed weight. This justifies the infinitesimal convention even when the unperturbed crossing times coincide.

\begin{lem}\label{lem:wallrec}
Let $\lambda\in\mathsf H(P)$ be generic for the recursion, including the induced weights on all descendants as above. Then
\begin{equation}\label{eq:recurse}
 c(P,\lambda)=c_*(P)+
 \sum_{\substack{P=U\sqcup V\\m\lambda(U)>0}}
 [|m|]_t\,c(U,\lambda'|_U)c(V,\lambda'|_V),
\end{equation}
where the sum uses each unordered split once and~$\lambda'$ is the update~\eqref{eq:update} for that split.
\end{lem}
\begin{proof}
The factorization depends only on signs. A subset with~$m=0$ has constant nonzero weight if it is nonempty and proper. All changes at positive times thus occur at the finitely many distinct values~$z=\lambda(U)/m$ with~$m\lambda(U)>0$. At such a time the weight is~$\lambda'$, and the only nonempty zero subsets are~$U,V,P$. Order the children so that~$m>0$. Put~$A_W=[X_W]\pr_{\lambda^\prime}(G|_P)$ for~$W=U,V,P$. The middle factor at the wall is
\begin{equation*}
 1+A_U X_U+A_V X_V+A_P X_P,\qquad
 A_U=c(U,\lambda'|_U)/s,\quad A_V=c(V,\lambda'|_V)/s.
\end{equation*}
Indeed, on restriction to a child, only the whole child survives at weight zero and its monomial squares to zero.

Both neighboring weights preserve every strict sign at the wall. Refactor the displayed middle factor at either neighboring weight and multiply its outer factors into the corresponding outer factors at the wall. Sums of charges of the same strict sign retain that sign, so uniqueness gives the neighboring factorization of~$G|_P$. In particular this argument identifies the new middle factor without assuming invariance of its logarithm. At the crossing time~$z_0=\lambda(U)/m$, write~$c_\pm=c(P,\lambda_{z_0\pm h})$ for sufficiently small~$h>0$. Before it,~$U$ is positive and~$V$ negative, so the three factors multiply to
\begin{equation*}
 (1+A_U X_U)\circ(1+c_-X_P/s)\circ(1+A_V X_V).
\end{equation*}
Afterwards the outer factors exchange places and~$c_+$ replaces~$c_-$. Since~$X_P$ kills every nonconstant monomial on~$P$, we get
\begin{equation*}
 A_P=\frac{c_-}{s}+t^{-m}A_U A_V
     =\frac{c_+}{s}+t^m A_U A_V,\qquad
 c_--c_+=[m]_t\,c(U,\lambda'|_U)c(V,\lambda'|_V).
\end{equation*}
For large~$z$, every strict sign of~$B(a_P,-)$ is preserved. If~$B(a_P,a_U)=0$, then~$B(a_U,a_{P\setminus U})=-B(a_P,a_U)=0$. Lemma~\ref{lem:trace} therefore identifies the final value with~$c_*(P)$, even for a constant ray. Summing the jumps proves~\eqref{eq:recurse}.
\end{proof}

\subsection{Terminal blocks and multiplicities}
Iterating~\eqref{eq:recurse} terminates because each child is smaller than its parent. Choosing the summand~$c_*(U)$ stops the expansion on~$U$. The terminal sets form a partition~$\mathcal P$ of~$\mathcal L_D$. For a fixed partition~$\mathcal P=\{U_1,\ldots,U_a\}$ its trees are precisely those on the block charges~$(a_{U_j})_{j=1}^a$ with weights~$(\lambda(U_j))_{j=1}^a$. Indeed, summing~\eqref{eq:update} over a block gives the update on its charge. All subsequent tests are tests on unions of blocks. Conversely, every ordered list of positive charges $\gamma_j$ summing to $D$ arises in this way. At vertex $i$ assign $(\gamma_j)_i$ of its labels to $U_j$ for each $j$.

We next justify perturbing the shorter list by~\eqref{eq:epsilon}. Give each nonempty subset~$U$ an independent variable~$b_U$ over~$\Q(y)$ and extend scalars to $\Q(y)[b_U:\varnothing\ne U\subseteq\mathcal L_D]$. Put $G=1+\sum_{\varnothing\ne U\subseteq\mathcal L_D}b_U X_U$. The factorization and logarithm are polynomial operations in these variables. At self-stability the term~$b_U X_U$ belongs to the middle factor on~$U$ to first order, so
\begin{equation*}
 c_*(U)=s b_U+\text{a polynomial in the }b_V\text{ with }\varnothing\ne V\subsetneq U.
\end{equation*}
Every nonlinear product uses only proper subsets. Ordering subsets by size gives an invertible triangular change of variables, since~$s\ne0$ in~$\Q(y)$. By Lemma~\ref{lem:trace} on subsets, the root value is the same for every generic refinement of the lift of~$\omega$. Here the refinement assigns weights to individual labels. It need not come from a weight on the charge lattice. Distinct partitions have distinct monomials~$\prod_{U\in\mathcal P}c_*(U)$, so each tree sum multiplying such a monomial is separately independent of the refinement.

Let~$\nu_j$ be the weight from~\eqref{eq:epsilon} for block~$U_j$. Distribute its change equally among the labels of~$U_j$ by taking
\begin{equation*}
 \lambda_i=\omega(\gamma_i)+\frac{\nu_j-\omega(a_{U_j})}{|U_j|}
 \quad(i\in U_j),\qquad \lambda(U_j)=\nu_j\,.
\end{equation*}
For sufficiently small~$\epsilon$ this preserves all strict signs of the original lift of~$\omega$. The finitely many strict recursive tests on the blocks persist in an open neighborhood of these label weights. Within that neighborhood avoid the forbidden hyperplanes for the original labels. This produces a generic refinement with precisely the desired block tests. The same argument works in any order of the blocks, and a single block requires no test. Consequently the coefficient for~$\mathcal P$ is~$\mathsf T_\omega((a_U)_{U\in\mathcal P})$.

\begin{proof}[Completion of the proof of Proposition~\ref{prop:ordered}]
Return to the image~$\widetilde F$ of the original series. For an ordered list of block charges~$\gamma_1,\ldots,\gamma_a$, there are~$D!/\prod_j\gamma_j!$ ordered partitions. Each contributes the tree sum times~$\prod_{j=1}^a\big(\gamma_j!\, C_{F,*}(\gamma_j)\big)$. In the sum over all ordered lists, each unordered partition occurs~$a!$ times because its blocks are distinct subsets even when their charges repeat. Dividing by~$a!$ and by the root factor~$D!$ proves~\eqref{eq:ordertree}.
\end{proof}

\subsection{Chamber invariants and multiple-cover inversion}\label{sub:invert}

\paragraph{A double cover.}
If~$a>0$ is primitive and~$\theta$ is generic for~$2a$, the possible orders are one and two. Thus
\begin{equation*}
 \bal_\theta(a;y)=\Omega_\theta(a;y),\qquad
 \Omega_\theta(2a;y)=\bal_\theta(2a;y)-\ell_2(y)\,\bal_\theta(a;y^2).
\end{equation*}

\begin{proof}[Proof of Theorem~\ref{thm:quiver}]
\emph{The root coefficient.}
Let~$\omega$ be admissible for~$D$ and let~$\theta$ be a generic refinement at~$D$. This includes the case~$\omega=\theta$ with~$\theta$ generic. For every~$k\mid D$ we have
\begin{equation*}
 [0,D/k]\subseteq[0,D],\qquad B(u,D/k-u)=B(u,D-u)/k .
\end{equation*}
Hence~$\omega$ is admissible for each~$D/k$, and~$\theta$ is a generic refinement there. Lemma~\ref{lem:trace} and~\eqref{eq:qdt} give
\begin{equation*}
 C_{\cA}(D/k,\omega)=C_{\cA}(D/k,\theta)=\bal_\theta(D/k;y).
\end{equation*}
This proves~\eqref{eq:qwall}. At each leaf of charge~$a$ the weight~$B(a,-)$ satisfies the same pairing condition. Thus Lemma~\ref{lem:trace} identifies~$C_{\cA,*}(a)$ with~$\bal_*(a;y)$ from~\eqref{eq:self}. Taking~$F=\cA$ in Proposition~\ref{prop:ordered} gives~\eqref{eq:alltrees} with either choice of root weight.

\emph{Inverting the cover formula.}
For an integer~$m\ge1$, let~$r$ be the number of distinct primes dividing~$m$. By~\eqref{eq:moebius} only square-free divisors contribute to the sum below. Such divisors correspond to subsets of the~$r$ primes. Consequently
\begin{equation*}
 \sum_{k\mid m}\mu_{\rm ar}(k)=\sum_{i=0}^r\binom ri(-1)^i=\mathbf1_{m=1}.
\end{equation*}
Substitute~\eqref{eq:qcover} into the right side of~\eqref{eq:qinv}. At total cover order~$m\mid D$ the coefficient of~$\Omega_\theta(D/m;y^m)$ is
\begin{equation}\label{eq:cancel}
 \sum_{kj=m}\mu_{\rm ar}(k)\ell_k(y)\ell_j(y^k)
 =\ell_m(y)\sum_{k\mid m}\mu_{\rm ar}(k)=\mathbf1_{m=1},
\end{equation}
by cancellation of~$s(y^k)$ and~\eqref{eq:moebius}. This proves~\eqref{eq:qinv}.

\emph{The leaves.}
The point vector is primitive since~$\delta=-d([\cO_x])$ and~$e([\cO_x])=1$. All its coordinates are positive and~$N\ge3$, so its ray is distinct from the vertex rays. By Theorem~\ref{thm:A} and~\eqref{eq:cover} the only possible nonzero leaf weights are
\begin{equation*}
 \bal_*(k\vct_i;y)=\ell_k(y),\qquad
 \bal_*(n\delta;y)=-\sum_{k\mid n}\ell_k(y)\frac{P(S;y^k)}{y^k}.
\end{equation*}
Since~$r_\delta=h_\delta=0$, equation~\eqref{eq:B} gives~$B(\delta,-)=0$. A leaf of charge~$n\delta$ would pair trivially with its sibling, so it can occur only as the entire tree. Off the point ray the leaves therefore form a vertex partition~$\mathbf n\in\mathsf{Part}(D)$. With~$a=\sum_{i,k}n_{ik}$ leaves, the~$a!/\prod_{i,k}n_{ik}!$ orders of this multiset have equal tree sums by Proposition~\ref{prop:ordered}. After division by~$a!$ this gives exactly the product of reciprocal factorials in~\eqref{eq:qvertex}.

\emph{Charges in the radical.}
For~$B(D,-)=0$ every root split has~$B(u,D-u)=0$. Thus the only contribution is the single leaf of charge~$D$. This applies also to each~$D/k$. By~\eqref{eq:qcover} and~\eqref{eq:cover}, both normalizations agree with their attractor values. This proves~\eqref{eq:qpoint}. No vertex vector is central. Indeed, rotate the thread until~$i$ is first. For the rotated thread, equation~\eqref{eq:ends} gives~$d^{-1}\vct_i=-[T_i]$, a class of nonzero rank. The forms~$r,h$ are independent, as seen on~$\cO_S$ and~$\cO_S(H)$, so~\eqref{eq:B} gives~$B(\vct_i,-)\ne0$. Rotation preserves~$B$. The remaining vanishing follows from Theorem~\ref{thm:A}.
\end{proof}

\paragraph{What the chamber data determine.}
Take two models with the same labelled skew form. Fix~$D$ with~$B(D,-)\ne0$ and use the same chamber for~$D$ in both models. Each~$D/k$ also pairs nontrivially with some charge. Thus~\eqref{eq:qvertex} and~\eqref{eq:qinv} give the same values in both normalizations, even if the coefficients of the potentials differ. On the radical the point series supplies independent data.

\subsection{A test of the weight hypothesis}\label{sec:counter}
Condition~\eqref{eq:admissible} cannot be omitted from the formal expansion~\eqref{eq:ordertree} for arbitrary~$F$. Even averaging over all orders can give a wrong answer. Take two basis vectors~$a,b$ with~$B(a,b)=1$, and set
\begin{equation*}
 F=1+x^a+x^b,\qquad D=2a+b,\qquad\omega=0\,.
\end{equation*}
Here~$\omega(a)=0$ but~$B(a,D-a)=1$. Write~$aab$ for the ordered product~$x^a\circ x^a\circ x^b$, and likewise for its permutations. The only words contributing to~$[x^D]\log_\circ F$ are~$aab,aba,baa$, with twists~$t^{-2},1,t^2$. Hence
\begin{equation*}
 C_F(D,0)=\frac{s}{3}(t^2+1+t^{-2})\,.
\end{equation*}
For the self-weight at~$D$ we have~$\theta_D(a)=-1$ and~$\theta_D(b)=2$. By the recursion in Definition~\ref{def:factor} the positive and negative factors in the box are~$1+x^b-tx^{a+b}$ and~$1+x^a$. Multiplying them leaves an unwanted~$-t^2x^D$, so~$C_{F,*}(D)=st^2$. At~$a+b$ the corresponding factors are~$1+x^b$ and~$1+x^a$, giving~$C_{F,*}(a+b)=-st$. On the axes the values at~$a,b,2a$ are~$s,s,-s/2$.

The two unordered pairs are~$\{a,a+b\}$ and~$\{2a,b\}$. The first label in~\eqref{eq:epsilon} has positive weight, so only the order with positive pairing passes the split test for each pair. No three-block tree contributes. Indeed splitting off~$b$ leaves two identical charges. Splitting off~$a$ requires its weight to be positive, so it must be first in the list. The weight of the remaining~$a$ was negative and decreases in the update. It cannot split from~$b$. The proposed ordered sum therefore gives
\begin{equation*}
 st^2-\frac{s^2t}{2}-\frac{s^2(t+t^{-1})}{4}
 =C_F(D,0)-\frac{s^3}{12}\,.
\end{equation*}
The zero weight is valid for points because their total charge is radical. The example explains why that choice cannot be extended to arbitrary charges.

\section{Sheaf stacks and the Hall logarithm}\label{sec:sheaves}
In the polynomial window the finite-length term in~\eqref{eq:zero} vanishes. Lemma~\ref{lem:halves} then identifies the modules in the middle factor with semistable sheaves on~$S$. Lemma~\ref{lem:families} gives the identification in families. To prove Proposition~\ref{prop:window} we show that two kinds of extra data vanish, even over nonreduced bases. These are the action in the canonical direction on~$X$ and the cut arrows of~$\Jac$. We then compute the Hall logarithm for each support dimension.

\subsection{The zero section and the cut}

We prove the zero-section assertion for every rational ample $J$. We shall use it first for $J=H$. For this case compare~\cite[Lemmas 2.3--2.4]{Toda}. For general $J$, twisting a curve sheaf by $K$ need not preserve semistability.

\begin{lem}\label{lem:local}\label{local}
Let the support dimension be one or two. For $J$-semistable $F,G$ on $S$ with $p_J(F)=p_J(G)$ one has
\begin{equation}\label{eq:surfaceext}
 \Hom_S(F,G(K))=0,\qquad \Ext^2_S(G,F)=0.
\end{equation}
For each numerical class $v$ in this dimension the functors $i_*,\pi_*$ induce inverse equivalences between $\cM_{S,J}(v)$ and $\cM_{X,J}(v)$ preserving stability.
\end{lem}
\begin{proof}
If $0\ne B\subseteq G$, then
\[
 \begin{array}{ll}
 \mu_J(B(K))=\mu_J(B)-J\cdot H & (\dim G=2),\\[1mm]
 p_J(B(K))=p_J(B)-\dfrac{H\cdot c_1(B)}{J\cdot c_1(B)} & (\dim G=1).
 \end{array}
\]
Every nonzero subsheaf of $G(K)$ is such a twist. Its reduced polynomial is strictly below that of $G$ by semistability and ampleness. A nonzero image of $F$ would have reduced polynomial at least that of $F$ by purity and semistability. This proves the Hom vanishing and hence the second assertion by Serre duality.

Let~$E$ be a geometric point of~$\cM_{X,J}(v)$ and put~$F=\pi_*E$. Since~$\pi$ is affine, the sheaf~$E$ amounts to~$F$ together with an action of~$\operatorname{Sym}(\cO_S(H))$. Its degree-one action~$F(H)\to F$ is equivalently a field~$\phi:F\to F(K)$. Subsheaves on~$X$ correspond to subsheaves~$A\subset F$ satisfying~$\phi(A)\subseteq A(K)$. For~$d=\dim F$ the largest subsheaf of smaller dimension is
\begin{equation*}
 F_{<d}=\sum_{\substack{0\ne A\subseteq F\\\dim A<d}}A.
\end{equation*}
The sum reduces to a finite one by noetherianity. Since tensoring with a line bundle preserves dimension, $\phi(F_{<d})\subseteq(F(K))_{<d}=F_{<d}(K)$. Finiteness of~$\pi$ on the support preserves dimension, so purity of~$E$ forces this subsheaf to vanish.

Let $F_1$ be the first $J$-Gieseker Harder--Narasimhan term of $F$. Every nonzero subsheaf of $F(K)$ has the form $B(K)$ with $0\ne B\subseteq F$. Its reduced polynomial is strictly smaller than that of $B$ by the displayed inequalities, and $p_J(B)\le p_J(F_1)$ by maximality. An image of $F_1$ would be a quotient, so $\phi(F_1)=0$. If $F_1$ were proper, the corresponding subsheaf would destabilize $E$. Hence $F$ is semistable and $\phi=0$. With zero field every subsheaf is invariant, so $i_*F$ has the same stability test as $F$.

For a family~$E$ over~$U$ put~$\pi_U=\pi\times\mathrm{id}_U$. The restriction of~$\pi_U$ to the support is affine and proper, the latter because the support is proper over~$U$ and~$S\times U$ is separated over~$U$. Thus it is finite. Affine pushforward preserves flatness over~$U$ and commutes with base change, giving a flat coherent family~$F=(\pi_U)_*E$. For the projection~$\operatorname{pr}_S:S\times U\to S$, put~$F(K)=F\otimes\operatorname{pr}_S^*\cO_S(K)$. Vanishing on geometric fibers alone would allow a field with nilpotent coefficients. To exclude this, let~$f:S\times U\to U$ be the projection and consider, for two flat coherent families~$F,G$, the derived direct image of the derived sheaf Hom,
\begin{equation}\label{eq:relativehom}
 \mathcal H_U(F,G)=\mathbf R f_*\mathbf R\mathcal H\!om_{S\times U}(F,G)\,.
\end{equation}
Over an affine open of~$U$, relative Serre generation applied twice gives an exact sequence
\begin{equation*}
 0\to L_2\to L_1\to L_0\to F\to0,\qquad
 L_j=\operatorname{pr}_S^*\cO_S(-n_jH)^{\oplus b_j}\quad(j=0,1)
\end{equation*}
for suitable integers~$n_j,b_j\ge0$. The syzygies are flat over~$U$ since~$F$ is, so the resolution restricts to a resolution on each fiber. The second syzygy~$L_2$ is locally free on each fiber since a regular local ring of dimension at most two has global dimension at most two. Lifting a fiber basis gives a local surjection from a free module by Nakayama's lemma. Its kernel has zero fiber by flatness and therefore vanishes. This proves perfection of~$F$. Thus the internal Hom complex is locally a bounded complex of~$U$-flat sheaves and commutes with derived pullback along base changes. Proper pushforward gives a perfect complex on~$U$ compatible with base change, by the same affine cover argument as in Lemma~\ref{lem:families}.

Apply this to~$\mathcal H_U(F,F(K))$. Its fibers have cohomology only in strictly positive degrees by~\eqref{eq:surfaceext}. Cancelling invertible differential entries locally as before, the complex has no cohomology in degrees~$\le0$. In particular the group of fields, $H^0(\mathbf R\Gamma(U,\mathcal H_U(F,F(K))))$, is zero. This proves the equivalence also for nonreduced~$U$.
\end{proof}

\begin{prop}\label{prop:window}
In the setting of Theorem~\ref{thm:A} let~$p_0\in\mathcal W_T$ and~$\eta=\eta_{p_0}$. For~$v\in\K$ with~$d(v)>0$ and~$\eta(d(v))=0$, restriction to~$Q'$ and extension by zero on the cut identify
\begin{equation*}
 \cM_\Jac^{\eta,\ssm}(d(v))\simeq\cM_R^{\eta,\ssm}(d(v))
 \simeq
 \begin{cases}
  \cM_{S,H}(v)\simeq\cM_{X,H}(v)& r(v)>0,\\
  \varnothing & r(v)\le0.
 \end{cases}
\end{equation*}
The sheaf maps are~$\Phi$ on~$S$ and pushforward along the zero section~$i:S\to X$. These equivalences preserve stability. Every~$u\in\Gamma_2(p_0)$ with~$\cM_{S,H}(u)\ne\varnothing$ has~$d(u)>0$, and
\begin{equation}\label{eq:Bfactor}
 \pr_\eta(\cA)=I_{p_0}\big|_{z^u\mapsto x^{d(u)}} .
\end{equation}
\end{prop}
For exceptional collections satisfying his hypotheses, Maiorana identifies the surface moduli stacks with stacks of representations of a quiver with relations in the region specified by~\cite[(4.5)--(4.6), Theorem~4.14 and Corollary~4.15]{Mai}. Proposition~\ref{prop:window} extends the window comparison of~\cite[\S\S5--7]{XS}. The full polynomial is needed for the stack identification. For the coefficient~\eqref{eq:coef}, Lemma~\ref{lem:trace} allows us to drop the second coordinate.

\begin{proof}[Proof of Proposition~\ref{prop:window}]
Take~$p_0\in\mathcal W_T$ and~$\eta=\eta_{p_0}$. Let~$M$ be the restriction to~$R$ of an~$\eta$-semistable~$\Jac$-module of dimension~$d(v)>0$. Write~$Y=(Y_a)_{a\in Q'_1}$ for its surviving arrow maps and~$Z=(Z_\rho)_{\rho\in\mathcal R}$ for the cut maps. For a relation~$\rho:i\to j$, evaluation gives~$\rho(Y):M_i\to M_j$ and~$Z_\rho:M_j\to M_i$. The trace of~\eqref{eq:potentialdef} and the relation map are
\begin{equation*}
 \tr W(Y,Z)=\sum_{\rho\in\mathcal R}\tr(Z_\rho\rho(Y)),\qquad
 \varrho(Y)=(\rho(Y))_{\rho\in\mathcal R}\,.
\end{equation*}
Differentiating a cyclic word inside the trace pairs its cyclic derivative with the variation of the arrow. For a variation~$\dot Y$ write~$d\varrho_Y(\dot Y)=\left.\frac{d}{du}\right|_{u=0}\varrho(Y+u\dot Y)$. The trace pairing defines the transpose
\begin{equation*}
 ((d\varrho_Y)^*Z)(\dot Y)=\sum_\rho\tr\big(Z_\rho(d\varrho_Y(\dot Y))_\rho\big).
\end{equation*}
The equations of~$\Jac$ are therefore~$\varrho(Y)=0$ and~$(d\varrho_Y)^*Z=0$.

Take the sequence~$0\to U\to M\to V\to0$ of~\eqref{eq:torsion} and split the vertex spaces with~$U$ first. The surviving arrows are block upper triangular. Varying their upper right blocks produces only upper right relation blocks, by the map~$\partial_{V,U}$ in Proposition~\ref{prop:factor}. Equations~\eqref{eq:ext} and~\eqref{eq:diff} make this map surjective. For a relation~$\rho:i\to j$ each possible block~$V_i\to U_j$ therefore pairs to zero with the lower left block~$U_j\to V_i$ of~$Z_\rho$. Nondegeneracy forces every such cut block to vanish. Hence~$U$ is a~$\Jac$-submodule. Any nonzero~$U$ would have strictly positive weight since~$\cU_0=0$. Consequently~$M\in\cV_0$ and the restriction is semistable.

Lemma~\ref{lem:families} excludes~$r(v)\le0$. Otherwise~$M=\Phi F$ for~$F\in\cM_{S,H}(v)$, and
\begin{equation*}
 \Ext^2_R(M,M)\simeq\Ext^2_S(F,F)=0
\end{equation*}
by~\eqref{eq:phi} and~\eqref{eq:surfaceext}. The full differential~$d\varrho_Y=\partial_{M,M}$ is surjective by~\eqref{eq:diff}. Over a base it is a morphism of vector bundles, surjective on every geometric fiber and thus locally split surjective. Its dual is injective, forcing~$Z=0$ in the family. Conversely extension by zero on the cut preserves exactly the submodules of the restriction and hence both stability tests. Lemmas~\ref{lem:families} and~\ref{lem:local} give the remaining equivalences.

For every~$u\in\Gamma_2(p_0)$ represented by a semistable sheaf, its image under~$\Phi$ is a nonzero module by Lemma~\ref{lem:halves}, so~$d(u)>0$. The factorization~\eqref{eq:middle} gives
\begin{equation*}
 \pr_\eta(\cA)=\cA_{\cU_0}\circ\cA_{\cV_0}=1\circ\cA_{\cV_0}\,.
\end{equation*}
The coefficients agree with~\eqref{eq:Ip} by Lemma~\ref{lem:families} and~$\chi_R(d(u),d(u))=\chi_S(u,u)$. On these classes the product~$\circ$ is ordinary by~\eqref{eq:B}, proving~\eqref{eq:Bfactor}.
\end{proof}

\subsection{Finiteness and quotient presentations}
To take a logarithm in~\eqref{eq:Ip} we need both boundedness in a fixed class and finiteness of the classes contributing to each coefficient. For a coherent family~$A$ on a projective scheme over~$U$ use the relative Quot scheme. For~$V\to U$ its points are
\begin{equation*}
 \operatorname{Quot}_{A/U}^{P'}(V)
 =\{A_V\twoheadrightarrow G:G\text{ flat over }V,\ P_{G_{\bar v}}=P'\text{ at every geometric point }\bar v\}/\simeq .
\end{equation*}
Here~$A_V$ is the pullback and isomorphisms commute with the quotient maps.
\phantomsection\label{par:dual}For a coherent sheaf~$E$ on~$S$ use the ordinary sheaf dual and double dual
\begin{equation*}
 E^*=\mathcal{H}om_S(E,\cO_S),\quad E^{**}=(E^*)^*,\qquad
 E^\vee=\mathbf R\mathcal{H}om_S(E,\cO_S),\quad E^*=H^0(E^\vee).
\end{equation*}
For torsion-free~$E$ the map~$E\to E^{**}$ is injective and is an isomorphism in codimension one, since torsion-free modules over discrete valuation rings are free. Thus~$E^{**}/E$ has finite length. In rank one~$E^{**}$ is a line bundle because every Weil divisor on a smooth surface is Cartier.

\begin{lem}\label{lem:bounded}
For~$Y=S,X$ and~$u\in\Gamma$, the stack~$\cM_{Y,H}(u)$ admits a presentation as an open subscheme of a projective Quot scheme modulo a general linear group. For each~$B_0>0$, only finitely many~$u\in\Gamma$ with~$\operatorname{size}(u)\le B_0$ have nonempty stack. For each~$n\ge0$ the stacks~$\Coh_n S$ and~$\Coh_n X$ also have such finite-type presentations.
\end{lem}
\begin{proof}
\emph{Numerical classes.}
In dimension zero there is only one numerical class for each length. We give its quotient presentation at the end of the proof. Consider first the two cases of positive support dimension. By Lemma~\ref{lem:local} we can work on~$S$ in positive dimension. For a stable sheaf~$F$ of class~$a$, simplicity gives~$\dim\End_S(F)=1$. Indeed a nonzero endomorphism has image both a quotient and a subsheaf, so stability forces an isomorphism. For an endomorphism~$g$, take an eigenvalue~$c$ of left multiplication by~$g$ on~$\End_S(F)$. Then~$g-c\,\mathrm{id}_F$ is noninvertible, hence zero. By~\eqref{eq:surfaceext} and~\eqref{eq:RRgeneral},
\begin{equation}\label{eq:stablebound}
 2r(a)e(a)-r(a)^2-r(a)h(a)-c_1(a)^2=\chi_S(a,a)\le1\,.
\end{equation}
For either~$\Gamma$, fixing~$\operatorname{size}(a)$ fixes~$r(a),h(a),e(a)$. Hence~$c_1(a)^2$ is bounded below. The projection of~$c_1(a)$ onto~$\Q H$ is~$h(a)H/d_S$. On the subspace~$H^\perp=\{L:L\cdot H=0\}$ of rational numerical divisor classes, the intersection form is negative definite by the Hodge index theorem. Only finitely many integral numerical divisor classes satisfy these bounds. They determine~$a$ together with~$r(a)$ and~$e(a)$. For a semistable sheaf of class~$u$ the Jordan--H\"older factors have classes in~$\Gamma$ with positive values of~$\operatorname{size}$ summing to~$\operatorname{size}(u)$. This gives the asserted finiteness.

\emph{A uniform twist.}
At fixed~$u$, every sheaf in~$\cM_{S,H}(u)$ is pure of dimension~$\deg P_u$ with polynomial~$P_u$. For~$F$ in this stack the maximal slope is fixed. Indeed, the comparison of reduced polynomials gives
\begin{equation*}
 \max_{0\ne A\subseteq F}\mu(A)=\mu(u)\quad(\dim F=2),\qquad
 \max_{0\ne A\subseteq F}\tau(A)=\tau(u)\quad(\dim F=1).
\end{equation*} Langer's boundedness theorem~\cite[Theorem 4.2]{Lan} applies to pure sheaves with fixed polynomial and bounded maximal slope for the ample line bundle~$\cO_S(H)$. Thus the sheaves occur in a family over a finite-type scheme. By relative Serre vanishing and generation, after stratifying the parameter scheme into finitely many pieces on which the family is flat, one integer~$m$ suffices for every~$F$ in the stack to satisfy
\begin{equation*}
 H^k(S,F(mH))=0\quad(k>0),\qquad
 H^0(S,F(mH))\otimes\cO_S\twoheadrightarrow F(mH)\,.
\end{equation*}

\emph{Openness.}
We detail why the pure semistable locus is open in a flat family with fixed Hilbert polynomial~$P$ of positive degree. Failure of purity or semistability gives a semistable quotient~$Q$ of the same dimension with~$\widehat P_Q<\widehat P$. Indeed, divide out the largest subsheaf of smaller dimension and take the last Harder--Narasimhan quotient. The first operation strictly lowers the reduced polynomial if that subsheaf is nonzero. Conversely any quotient of the same dimension with smaller reduced polynomial excludes semistability, by additivity of Hilbert polynomials.

Work locally over a quasi-compact open of the base. There are only finitely many possible polynomials for these semistable quotients. To see this, use relative Serre generation to twist the family until every fiber is generated by global sections. Its quotients are then generated as well. Keep the notation~$P,Q$ for the twisted data. The order is unchanged by translation. In dimension one~$0<h(Q)\le\operatorname{lc}(P)$ and~$e(Q)/h(Q)$ is bounded above by the constant term of~$\widehat P$. In dimension two the rank~$r'$ of~$Q$ is bounded by the rank of the family, and~$h(Q)/r'$ is bounded above by the slope of the family. Choose~$r'$ generically independent sections to obtain~$0\to\cO_S^{r'}\to Q\to C\to0$ with~$C$ torsion and globally generated. Thus~$h(Q)=h(C)\ge0$. For each stable factor~$A$ of~$Q$ the argument of~\eqref{eq:stablebound} applies at the reduced polynomial of~$Q$. With~$s_A=r(A)$ and~$\mu'=h(Q)/r'$ the Hodge index bound gives
\begin{equation*}
 2e(A)\le s_A^{-1}+s_A\big(1+\mu'+(\mu')^2/d_S\big)\,.
\end{equation*}
Since~$s_A\ge1$ and~$\sum_A s_A=r'$, this bounds~$e(Q)$ above.

For the lower bound in either dimension take~$C=Q$ in dimension one and use the preceding~$C$ in dimension two. Filter~$C$ by the subsheaves generated by successive sections. Each successive quotient is a cyclic torsion sheaf~$\cO_S/\mathcal I$. Its quotient by finite-length torsion is zero or~$\cO_B$ for an effective divisor~$B$. Indeed the double dual of the nonzero ideal~$\mathcal I$ is a line bundle~$\cO_S(-B)\subseteq\cO_S$ on the smooth surface, with~$\mathcal I^{**}/\mathcal I$ of finite length. For~$h_B=H\cdot B$ one has
\begin{equation*}
 e(\cO_B)=\frac{h_B-B^2}{2}\ge-\frac{h_B^2}{2d_S}\,.
\end{equation*}
Since these degrees sum to~$h(C)$, we obtain~$e(C)\ge-h(C)^2/(2d_S)$. This bounds~$e(Q)$ below and proves finiteness of the polynomials. For each such polynomial the relative Quot scheme of the original family, after undoing the twist, is projective over the base. Its image is closed and every point of the image fails the test, whether or not the corresponding quotient is semistable. This proves openness.

\emph{Frames.}
Return to the uniform twist~$m$ and put~$b=P_u(m)$. Consider Grothendieck's Quot scheme
\begin{equation*}
 Q_u=\operatorname{Quot}_S\big(\cO_S(-mH)^{\oplus b},P_u\big)
\end{equation*}
of flat quotients~$\cO_S(-mH)^{\oplus b}\twoheadrightarrow F$ with Hilbert polynomial~$P_u$. One can use a very ample multiple of~$H$ throughout the Quot construction, replacing the polynomial variable by the same multiple. The numerical class is locally constant since the Euler characteristics against the bundles~$T_i$ are locally constant by~\eqref{eq:relativehom}, and~$d$ is injective. Let~$U_u\subset Q_u$ be the open locus of semistable quotients of class~$u$ for which the induced map~$\C^b\to H^0(S,F(mH))$ is invertible. For a family with projection~$f$ to its base, invertibility is open on the semistable locus because~$f_*F(mH)$ is locally free and commutes with base change by the uniform vanishing. The resulting scheme parametrizes a sheaf and a basis of this bundle of sections. Conversely a basis gives the quotient by evaluation, surjective by the fiberwise generation and Nakayama's lemma. With~$\GL_b$ acting by change of basis, forgetting the basis gives~$\cM_{S,H}(u)\simeq[U_u/\GL_b]$.

A sheaf of length~$n$ has no higher cohomology and is generated by a basis of its~$n$-dimensional space of sections, since its support is finite. The same construction works with~$m=0$ and~$b=n$. For~$X$ compactify by~$\overline X=\PP_S(\cO_S\oplus K)$ in the convention of lines, with~$X=\overline X\setminus\PP_S(K)$ via~$v\mapsto[1:v]$. Avoiding that section is open by properness of the universal support. Families with proper support on~$X$ extend by zero to the compactification since their support is already closed there. This gives the claimed presentations, also for the zero sheaf with~$\GL_0=1$.
\end{proof}

\subsection{The cotangent orientation and the Hall logarithm}\label{sub:hall}
Write~$t_0\mathfrak Y$ for the classical truncation of a derived stack. On affine charts~$t_0\Spec A=\Spec H^0(A)$. For a perfect complex~$P$ represented locally by a bounded complex of vector bundles~$P^j$, write~$\det P^j=\bigwedge^{\rk P^j}P^j$. A line to the power~$-1$ means its dual. Define
\begin{equation*}
 \rk P=\sum_j(-1)^j\rk P^j,\qquad
 \det P=\bigotimes_j(\det P^j)^{(-1)^j}.
\end{equation*}
Determinants are graded lines, with parity~$\rk P\bmod 2$. For a perfect cotangent complex~$\mathrm L_{\mathfrak Y}$ set
\begin{equation*}
 \mathrm T_{\mathfrak Y}=\mathrm L_{\mathfrak Y}^\vee,\qquad
 K_{\mathfrak Y}=\det\mathrm L_{\mathfrak Y},\qquad
 \operatorname{vdim}\mathfrak Y=\rk\mathrm T_{\mathfrak Y}.
\end{equation*}
We call a derived Artin stack~$\mathfrak Y$ quasi-smooth if~$\mathrm L_{\mathfrak Y}$ is perfect of Tor-amplitude in~$[-1,1]$, i.e.\ $H^j(\mathrm L_{\mathfrak Y}\otimes^{\mathbf L}M)=0$ for every discrete module~$M$ and~$j\notin[-1,1]$. The shifted cotangent projection uses the derived graded-commutative symmetric algebra,
\begin{equation*}
 \rho:\mathfrak X=T^*[-1]\mathfrak Y
   =\Spec_{\mathfrak Y}\operatorname{Sym}(\mathrm T_{\mathfrak Y}[1])\longrightarrow\mathfrak Y .
\end{equation*}
A $(-1)$-shifted symplectic structure on~$\mathfrak X$ is a closed two-form of degree~$-1$ inducing an equivalence~$\mathrm T_{\mathfrak X}\simeq\mathrm L_{\mathfrak X}[-1]$. An orientation is a graded line~$L$ with a specified isomorphism~$L^{\otimes2}\simeq K_{\mathfrak X}$. Taking determinants in the cotangent triangle gives a map~$\bar o$,
\begin{equation*}
 \rho^*\mathrm L_{\mathfrak Y}\to\mathrm L_{\mathfrak X}\to\rho^*\mathrm T_{\mathfrak Y}[1],
 \qquad \bar o:(\rho^*K_{\mathfrak Y})^{\otimes2}\xrightarrow{\sim}K_{\mathfrak X}.
\end{equation*}
For the canonical shifted symplectic form on this cotangent stack, denote the induced isomorphism by~$\alpha:\mathrm T_{\mathfrak X}\xrightarrow{\sim}\mathrm L_{\mathfrak X}[-1]$. The second arrow of the triangle is~$d\rho[1]\circ(\alpha[1])^{-1}$, where~$d\rho$ is the tangent map. We use the signed cotangent orientation of~\cite[\S\S6.1.3--6.1.4]{Sym},
\begin{equation}\label{eq:orientation}
 L=\rho^*K_{\mathfrak Y},\qquad
 L^{\otimes2}\xrightarrow{\ (-1)^{\operatorname{vdim}\mathfrak Y}\bar o\ }K_{\mathfrak X}.
\end{equation}
For the derived moduli of sheaves on~$S$ the tangent at~$F$ is~$\HH_S(F,F)[1]$, of virtual dimension~$-\chi_S(F,F)$. Thus the negative of the virtual dimension is the exponent of~$t$ in~\eqref{eq:Ip}.

Fix~$v\in\Gamma$. Let~$\mathfrak Y_v,\mathfrak X_v$ be the derived semistable opens for sheaves of class~$v$ on~$S,X$ respectively. The truncations and the pushforward map are
\begin{equation*}
 t_0\mathfrak Y_v=\cM_{S,H}(v),\qquad t_0\mathfrak X_v=\cM_{X,H}(v),\qquad
 \rho_v:\mathfrak X_v\longrightarrow\mathfrak Y_v,\quad E\longmapsto\pi_*E.
\end{equation*}
Section~\ref{sub:flags} proves that this map is well defined and identifies it with the shifted cotangent projection. We use the monodromic vanishing cycles and the Tate normalization of Section~\ref{par:cycles}.

For $h:U\to\mathbb A^1$ as in Section~\ref{par:cycles}, the derived critical locus is the derived intersection~$\operatorname{Crit}(h)=U\times^{\mathbf R}_{T^*U}U$ of the zero section and~$dh$. Assume that~$h$ vanishes on its reduced classical locus. On an oriented $(-1)$-shifted symplectic stack, the normalized DT complex~$\varphi_{\mathfrak X}$ on~$t_0\mathfrak X$ has the local model~\cite[(6.2.1.1)]{Sym}
\begin{equation*}
 \varphi_{\operatorname{Crit}(h)}\simeq\varphi_h(\mathrm{IC}^{\rm vir}_U)
\end{equation*}
for the standard critical structure and orientation. On the sheaf stack we put~$\varphi_v=\varphi_{\mathfrak X_v}$ using~\eqref{eq:orientation}.

\paragraph{The Hall logarithm.}\label{par:hall}
For~$1\le\ell\le\operatorname{size}(v)$ and an ordered list~$\mathbf v=(v_1,\ldots,v_\ell)\in\Gamma^\ell$ with~$\sum_i v_i=v$ let~$F_{\mathbf v}$ be the stack of flags~$E_\bullet$ of the form~$0=E_0\subset E_1\subset\cdots\subset E_\ell=E$ on~$X$ with flat factors~$A_i=E_i/E_{i-1}$ semistable of classes~$v_i$. To check semistability of~$E$, take~$0\ne B\subseteq E$. Each nonzero quotient~$(B\cap E_i)/(B\cap E_{i-1})$ embeds in~$A_i$, so it is pure of the same dimension and its reduced polynomial is at most the common value. This proves purity of~$E$. The reduced polynomial of~$B$ is a weighted average of those of the nonzero quotients, with weights proportional to their leading coefficients. Write
\begin{equation*}
 \cM_{X,H}(v)\xleftarrow{\ f\ }F_{\mathbf v}\xrightarrow{\ g\ }\prod_i\cM_{X,H}(v_i),
 \qquad f(E_\bullet)=E,\qquad g(E_\bullet)=(A_i)_i\,.
\end{equation*}
Set~$m_u=-\chi_S(u,u)$ for~$u\in\Gamma$ and~$M=\sum_{i=1}^\ell m_{v_i}$. Use derived functors throughout. The exceptional inverse image~$f^!$ is right adjoint to pushforward with proper supports~$f_!$, and the direct image~$g_*$ is right adjoint to~$g^*$. Write~$\mathbf R\Gamma$ for derived global sections. For a mixed Hodge structure~$B$ let~$B^\vee=\operatorname{Hom}_{\Q}(B,\Q)$ carry the dual filtrations. We use the Laurent series field~$\Q((y^{-1}))=\{\sum_{j\le b}c_jy^j:b\in\Z,\ c_j\in\Q\}$. Define the complex and its weight series by
\begin{align}
 C_{\mathbf v}&=\mathbb L^{-M/2}\otimes\mathbf R\Gamma(F_{\mathbf v},f^!\varphi_v),\notag\\
 A(\mathbf v)&=t^{-M}\sum_{a,j\in\Z}(-1)^a y^j
 \dim\operatorname{Gr}^{W^{\rm wt}}_j\big(H^{-a}(C_{\mathbf v})^\vee\big) \in\Q((y^{-1}))\,.\label{eq:flags}
\end{align}
Removing the half Tate factor before taking weights is essential when~$M$ is odd. Lemma~\ref{lem:ptflag} identifies the resulting groups with ordinary mixed Hodge structures and the series in~$y^{-1}$ with the expansion at infinity of a rational function.

Initially allow series coefficients in $\Q((y^{-1}))$ and substitute $y^k$ in their expansions. For~$v\in\Gamma$ let~$a_v=A((v))$ be the one-factor weight. Write~$Z_{X,H}(\Gamma)=1+\sum_{v\in\Gamma} a_v z^v$ and~$Z_{X,H}(z)=Z_{X,H}(\Gamma_0)$ in length notation. By~\eqref{eq:size}, a flag of total class~$v$ has at most~$\operatorname{size}(v)$ nonzero factors. Lemma~\ref{lem:bounded} gives only finitely many possible classes for these factors, so the sum below is finite. We integrate the Hall logarithm for the rational count, with subobjects preceding quotients, and take the plethystic logarithm of the integrated series for the integer count. Thus
\begin{equation}\label{eq:ptlog}
 \bal_{X,H}(v;y)=s(y)\sum_{\ell=1}^{\operatorname{size}(v)}\frac{(-1)^{\ell-1}}{\ell}
 \sum_{\substack{\mathbf v\in\Gamma^\ell\\ \sum_i v_i=v}} A(\mathbf v),\qquad
 \Omega_{X,H}(v;y)=s(y)\,[z^v]\Log Z_{X,H}(\Gamma)\,.
\end{equation}
Whenever a rational function~$G(y)$ is regular at~$y=1$, its numerical specialization is~$G(1)=\lim_{y\to1}G(y)$. Both counts include strictly semistable objects. The names of the two normalizations specify the logarithm used. They make no integrality assumption. The next lemma identifies the local flag integral with the surface expressions in~\eqref{eq:Hcompute}. More precisely,
\begin{equation}\label{eq:sheaf}
 Z_{X,H}(\Gamma)=I(\Gamma),\qquad
 \bal_{X,H}(v;y)=s(y)\,[z^v]\log I(\Gamma),\qquad
 \Omega_{X,H}(v;y)=s(y)\,[z^v]\Log I(\Gamma)\,.
\end{equation}
To see why the first equality alone does not give the second, compare the terms with two factors. Before multiplication by~$s(y)$ these are
\begin{equation*}
 -\frac12\sum_{\substack{u,w\in\Gamma\\u+w=v}} A((u,w))
 \quad\text{in the integrated Hall logarithm},\qquad
 -\frac12\sum_{\substack{u,w\in\Gamma\\u+w=v}}a_u a_w
 \quad\text{in }\log Z_{X,H}(\Gamma).
\end{equation*}
The first sum integrates extensions with a specified subobject. The second uses products of one-factor weights. Lemma~\ref{lem:ptflag} proves~$A(\mathbf v)=\prod_{i=1}^\ell a_{v_i}$ for every ordered list, including point sheaves whose support need not lie on the zero section.

\subsection{The flag integral in all three dimensions}\label{sub:flags}
In this subsection we allow all three choices of~$\Gamma$ in Section~\ref{sub:window}. The following calculation uses one orientation throughout. It explains why the same surface series computes the two local logarithms even though the local stacks behave differently for points.

On either space, the semistable sheaves of the fixed reduced Hilbert polynomial together with zero form an abelian subcategory closed under extensions. In an extension purity follows from purity of the ends. Intersecting a subsheaf with the first term and projecting to the last gives the polynomial inequality by additivity. For a nonzero morphism between semistables, its image has the common reduced polynomial by the quotient and subsheaf inequalities. Its kernel and cokernel, if nonzero, have the same reduced polynomial. A lower-dimensional subsheaf of the cokernel would lift to a destabilizing subsheaf. The subobject and inverse image tests then give semistability of kernel, image and cokernel. In particular the category is closed under direct summands.

\begin{lem}\label{lem:ptflag}
Fix an ordered list~$\mathbf v=(v_1,\ldots,v_\ell)$ in~$\Gamma$ of sum~$v$, and let~$f,g$ be the flag maps of Section~\ref{sub:hall}. For a stack~$Y$ with structure map~$p_Y:Y\to\Spec\C$, write~$\mathbb D\Q_Y=p_Y^!\Q$ for its dualizing complex, the Verdier dual of the constant complex. Set
\begin{equation*}
 Y_{\rm gr}=\prod_{i=1}^\ell\cM_{S,H}(v_i),\qquad
 \rho_{\rm gr}=\prod_{i=1}^\ell t_0\rho_{v_i},\qquad
 M=-\sum_{i=1}^\ell\chi_S(v_i,v_i)\,.
\end{equation*}
Then there are isomorphisms
\begin{align}
 (\rho_{\rm gr})_*g_* f^!\varphi_v
 &\simeq \mathbb L^{M/2}\otimes\mathbb D\Q_{Y_{\rm gr}},\label{eq:flagdirect}\\
 H^{-a}(C_{\mathbf v})^\vee&\simeq H_c^a(Y_{\rm gr},\Q)\qquad(a\in\Z)\,.\label{eq:flagdual}
\end{align}
In particular,
\begin{equation}\label{eq:flagweight}
 A(\mathbf v)=\prod_i t^{-m_{v_i}}P(\cM_{S,H}(v_i))\,.
\end{equation}
Consequently~\eqref{eq:sheaf} holds for each~$\Gamma$.
\end{lem}
\begin{proof}
\emph{The semistable open.}
By~\cite[Theorem 5.1]{Kin}, the derived moduli stack of proper-support sheaves on~$X$ is the~$(-1)$-shifted cotangent stack of the derived surface moduli stack over the projection induced by~$\pi_*$. In positive dimension the inverse image of the semistable surface open in class~$u$ is precisely the corresponding local open. One inclusion is Lemma~\ref{lem:local}. For the other, the field on any semistable surface sheaf vanishes by~\eqref{eq:surfaceext}, so the local subsheaf test agrees with that on the surface. In dimension zero, projection preserves length and every object is semistable. Derived open restrictions are determined on classical truncations. Thus~$\mathfrak X_u\simeq T^*[-1]\mathfrak Y_u$ over~$\mathfrak Y_u$.

At a sheaf~$G$ of class~$u$ the tangent complex~$\HH_S(G,G)[1]$ is perfect with cohomology in degrees~$-1,0,1$. Thus the surface stack is quasi-smooth of virtual dimension~$m_u$. It is smooth in positive dimension by~\eqref{eq:surfaceext}. For properly supported sheaves~$A,B$ on~$Y=S$ or~$X$, use the Euler pairing~$\chi_Y(A,B)=\sum_{j\ge0}(-1)^j\dim\Ext^j_Y(A,B)$. For finite-length sheaves this gives
\begin{equation}\label{eq:ptchi}
 \chi_Y(A,B)=0\,.
\end{equation}
By additivity it suffices to take two skyscrapers. Distinct points give no Ext groups, and at the same point the Koszul resolution gives dimensions~$\binom{\dim Y}{j}$.

\emph{The grading and the flag.}
If any factor stack is empty, both sides vanish. Assume all are nonempty. We check the hypotheses of~\cite[\S6.2.3]{Sym}. By Lemma~\ref{lem:bounded}, the classical stacks have finite-type quotient presentations. Their diagonals are affine. In particular they are quasi-separated with separated inertia, affine stabilizers and quasi-compact components, and their graded points are quasi-compact in the sense of~\cite[\S2.3.7]{Sym}. For direct sums use the union over classes of the fixed reduced polynomial together with zero, then restrict to the specified classes.

For a flag with factors~$A_i=E_i/E_{i-1}$, grade~$\bigoplus_i A_i$ by the coordinate characters~$\epsilon_i:(\C^\times)^\ell\to\C^\times$, $\epsilon_i(z)=z_i$. The graded locus is~$\prod_i\mathfrak X_{v_i}$, since taking torus weight spaces splits a family into its summands. The same description works in the derived category by exactness of weight spaces. In the terminology of~\cite[\S\S2.4.2--2.4.6]{Sym}, this grading gives a nondegenerate face because the characters of the nonzero summands span the rational character space. Apply the construction componentwise if necessary. Tangent weights are differences~$\epsilon_i-\epsilon_j$ in additive notation, coming from maps from~$A_j$ to~$A_i$. Thus the one-parameter subgroup~$z\mapsto(z^{w_1},\ldots,z^{w_\ell})$ with~$w_i=\ell-i$ avoids all the hyperplanes of the nonzero weights. The chamber containing the cone~$\{(w_i)\in\R^\ell:w_1>\cdots>w_\ell\}$ orders the subobject first.
The same characters give a nondegenerate face on the surface stack because all $\pi_*A_i$ are nonzero. On graded objects the total object is $\bigoplus_i\pi_*A_i$ and the list of factors is $(\pi_*A_i)_i$.

Let~$\mathfrak F$ be the derived stack of~$\C^\times$-equivariant families over the affine line with scaling action and prescribed graded pieces of classes~$v_i$ and weights~$w_i$ at zero. We claim~$t_0\mathfrak F\simeq F_{\mathbf v}$. For a coordinate~$u$ on the line, write~$E[u]=E\otimes_\C\C[u]$ and~$E[u,u^{-1}]=E\otimes_\C\C[u,u^{-1}]$. The equivariant Rees family is
\begin{equation*}
 \mathcal R_E=\sum_{i=1}^\ell u^{-w_i} E_i[u]\subset E[u,u^{-1}],\qquad
 \mathcal R_E|_{u=1}=E,\qquad
 \mathcal R_E|_{u=0}=\bigoplus_i A_i\,.
\end{equation*}
The pullback of the annihilator ideal of~$E$ annihilates~$\mathcal R_E$. Thus its support is closed in the product of the support of~$E$ with the parameter line and is proper over the corresponding product of the base with that line. On sections the action is by pullback under inverse scaling, $(z\cdot h)(u)=h(z^{-1}u)$, so~$u^{-w_i}$ has weight~$w_i$. The partial sums~$\mathcal R_j=\sum_{i\le j}u^{-w_i}E_i[u]$ form a flag with quotients~$u^{-w_j}A_j[u]$, as is seen by projecting onto~$A_j[u,u^{-1}]$. Thus the terms and quotients are flat over the parameter and base. At zero this flag is the filtration by partial direct sums. Conversely flatness embeds an equivariant family in its localization at~$u$, which equivariance identifies with~$E[u,u^{-1}]$. Its homogeneous terms recover~$E_i$ as the local sections~$v$ with~$u^{-w_i}v$ in the family. Reduction modulo~$u$ gives precisely the prescribed flat quotients. This identifies evaluation at one with~$f$ and passage to the graded object with~$g$.

The tangent complex of~$\mathfrak F$ is perfect. Over a test affine~$\Spec A$ it is the complex of equivariant deformations of the corresponding map from the parameter line, hence the weight-zero part of the pullback of~$\mathrm T_{\mathfrak X_v}$ over~$A[u]$. Indeed the line is affine and taking weight spaces is exact. Graded perfect complexes are generated under shifts, cones and direct summands by character twists of~$A[u]$, whose weight-zero parts are either~$A$ or zero.

At a split flag the tangent complex of~$\mathfrak F$ is
\begin{equation*}
 \bigoplus_{1\le a\le b\le\ell}\HH_X(A_b,A_a)[1].
\end{equation*}
Indeed, taking equivariant deformations on the parameter line keeps the invariant terms in the tangent complex with polynomial coefficients. In block~$(a,b)$ the monomial required is~$u^{w_a-w_b}$, available just when~$a\le b$. For positive-dimensional factors write~$A_b=i_*G_b$ for each~$b$, with~$i:S\hookrightarrow X$ the zero section. The resolution of the zero section by~$\pi^*\cO_S(H)\to\cO_X$ has zero differential after restriction to~$S$, so
\begin{equation*}
 \mathbf L i^*i_*G_b\simeq G_b\oplus G_b(H)[1]\,.
\end{equation*}
Adjunction and Serre duality on~$S$ now give
\begin{equation*}
 \chi_X(A_b,A_a)=\chi_S(v_b,v_a)-\chi_S(v_a,v_b)=0\,.
\end{equation*}
Indeed, the slopes agree for positive rank and both ranks vanish for curves. For points use~\eqref{eq:ptchi}. Thus the tangent complex at each split flag has Euler characteristic zero. The Rees family with the filtration~$(\mathcal R_j)_j$ specializes every flag to its split flag, and the rank of a perfect complex is locally constant. Hence~$\operatorname{vdim}\mathfrak F=0$.

\emph{Orientation and reduction.}
Write~$\varphi_{\rm gr}$ for the DT complex with the orientation induced by this chamber on the graded locus. For a one-parameter filtration, Kinjo, Park and Safronov prove the integral isomorphism for perverse sheaves~\cite[Corollary~7.19]{KPS}. The chamber version for monodromic mixed Hodge modules~\cite[(6.2.3.1)]{Sym} gives
\begin{equation*}
 g_* f^!\varphi_v\simeq
 \mathbb L^{-\operatorname{vdim}(\mathfrak F)/2}\otimes\varphi_{\rm gr}
 =\varphi_{\rm gr}\,.
\end{equation*}
Projection from $T^*[-1]\mathfrak Y_v$ preserves the grading. The shifted cotangent triangle adds only shifted dual weights and splits at the zero section, so we use the same chamber on the base and on the total space. Put $\mathfrak Y_{\rm gr}=\prod_i\mathfrak Y_{v_i}$. The graded locus is $T^*[-1]\mathfrak Y_{\rm gr}$, and the induced orientation agrees with its standard cotangent orientation by~\cite[(3.1.6.1) and \S8.1.8]{Sym}. This comparison applies to a quasi-smooth base, including the stack of points. The projection is $\rho_{\rm gr}$ and $\operatorname{vdim}\mathfrak Y_{\rm gr}=M$. Dimensional reduction~\cite[(6.2.1.4) and (8.1.8.1)]{Sym} gives~\eqref{eq:flagdirect}.

\emph{Weights and logarithms.}
After removing~$\mathbb L^{M/2}$ the resulting complex has trivial monodromy. Indeed, \eqref{eq:flagdirect} gives
\begin{equation*}
 C_{\mathbf v}\simeq\mathbf R\Gamma(Y_{\rm gr},\mathbb D\Q_{Y_{\rm gr}})\,.
\end{equation*}
Verdier duality now gives~\eqref{eq:flagdual}, with compact supports on the right. Replacing~$M$ by~$M+2$ in both parts of~\eqref{eq:flags} would introduce~$y^2$ from the dual Tate twist and~$t^{-2}$ outside the sum, leaving the weight unchanged.

The compactly supported weight series on each frame quotient equals the expansion at infinity of its virtual Poincar\'e polynomial by Section~\ref{frames}. Applying this to the product gives~\eqref{eq:flagweight}.

For a single factor we get~$a_v=t^{\chi_S(v,v)}P(\cM_{S,H}(v))$, so~$Z_{X,H}(\Gamma)=I(\Gamma)$. The Hall product uses the subobject first~\cite[\S\S2.2.4, 3.2.2 and (4.1.2.1)]{Bu}. For every ordered decomposition the integral is the product of the one-factor weights. Thus~\eqref{eq:ptlog} gives the ordinary logarithm for the rational count, and the one-factor equality gives the plethystic logarithm for the integer normalization. This proves~\eqref{eq:sheaf}.
\end{proof}

\subsection{Numerical specialization in positive dimension}\label{sub:specialization}
For the rest of this section return to~$\Gamma_2(p_0)$ and~$\Gamma_1(\tau_0)$. Include the zero object and give the resulting stack the direct sum operation
\begin{equation*}
 \mathcal M(\Gamma)=\{\mathbf 0\}\sqcup\coprod_{u\in\Gamma}\cM_{S,H}(u),
 \qquad (F,G)\longmapsto F\oplus G.
\end{equation*} The equivalence with the local category preserves exact sequences since~$i_*$ and~$\pi_*$ are exact. In particular the stacks of flags on the two spaces agree, also in families.

\begin{prop}\label{prop:integration}
For either choice of~$\Gamma$ and every~$v\in\Gamma$, the coefficient~$[z^v]\log I(\Gamma)$ is the virtual Poincar\'e realization of the Hall logarithm integrated with the cotangent weight. The normalized count~$\bal_{X,H}(v;y)$ is regular at~$y=1$ and its value there is the unframed generalized DT invariant in the linear stack convention of~\cite[(4.2.6.1)]{Bu}.
\end{prop}
\begin{proof}
For~$v\in\Gamma$ the shifted cotangent stack of the smooth open~$\mathfrak Y_v$ has classical truncation equal to the base, since the generators~$\mathrm T_{\mathfrak Y_v}[1]$ have strictly negative degrees. The one-factor case of~\eqref{eq:flagdirect} gives~$\varphi_v\simeq\mathbb L^{m_v/2}\otimes\mathbb D\Q_{\cM_{X,H}(v)}$. For an ordered list~$\mathbf v=(v_1,\ldots,v_\ell)$ in~$\Gamma$ of sum~$v$, use~$f$ and~$M$ from Section~\ref{sub:hall}. Pulling back by~$f^!$ gives~$\mathbb L^{m_v/2}\otimes\mathbb D\Q_{F_{\mathbf v}}$ by duality. Since~$\chi_S$ is symmetric on these classes,
\begin{equation*}
 m_v-M=-2\sum_{i<j}\chi_S(v_i,v_j)\,.
\end{equation*}
Thus~$m_v$ and~$M$ differ by an even integer. By the Tate-twist computation in Lemma~\ref{lem:ptflag}, we can replace~$M$ by~$m_v$ in both parts of~\eqref{eq:flags}. The flag stack has a finite-type quotient presentation. Indeed, over the framed atlas of~$\cM_{S,H}(v)$ take the locus in the relative flag Quot scheme with the prescribed semistable factors and divide by the change of frame group. The locus is open for the given Hilbert polynomials by Lemma~\ref{lem:bounded} and its proof. We can therefore use the ordinary quotient weight to obtain
\begin{equation*}
 t^{-m_v}P(F_{\mathbf v})=A(\mathbf v)=\prod_{i=1}^\ell t^{-m_{v_i}}P(\cM_{S,H}(v_i))\,.
\end{equation*}
Distinguish the motivic class of the affine line from the Tate complex by writing
\begin{equation*}
 \mathbb L_{\rm mot}=[\mathbb A^1],\qquad P(\mathbb L_{\rm mot})=y^2,\qquad
 P(\mathbb L_{\rm mot}^{1/2})=t=-y.
\end{equation*}
Thus the preceding equality realizes the motivic cotangent weight~$\mathbb L_{\rm mot}^{-m_v/2}$ with orientation~\eqref{eq:orientation} in~\cite[\S\S4.2.6, 4.3.7]{Bu}.

We apply~\cite[\S\S2.2--2.3, 3.1, 4.1]{Bu} to the linear stack~$\mathcal M(\Gamma)$ with trivial stability, given by the constant function~$u\mapsto0$ on~$\Gamma$. Its addition is direct sum, and a line bundle on the base acts by tensor product. A grading is a decomposition into weight spaces for the multiplicative group~$\mathbb G_m=\Spec\C[z,z^{-1}]$, which are direct summands. Conversely a finite list of summands with distinct integral weights gives such an action.

The Rees construction in Lemma~\ref{lem:ptflag} identifies filtrations with flags in families as in~\cite[\S2.2.4]{Bu}. The relative flag Quot description above gives quasi-compactness of the map forgetting a flag of specified type. Each class is a finite-type general linear quotient with affine diagonal. It has finitely many connected components, and the class is constant on each component. Thus the trivial stability is permissible, and we may sum the component formulas in~\cite{Bu} over each numerical class. The hypothesis of being Nisnevich locally a quotient stack in~\cite[\S4.3.7]{Bu} also follows from these presentations.

In the group of motives over the object stack set
\begin{equation*}
 \mathbf 1^{\rm Hall}_a=[\cM_{S,H}(a)\hookrightarrow\mathcal M(\Gamma)]\qquad(a\in\Gamma).
\end{equation*}
For~$k\ge1$ and~$a_1,\ldots,a_k\in\Gamma$ the Hall product~$\mathbf 1^{\rm Hall}_{a_1}*\cdots *\mathbf 1^{\rm Hall}_{a_k}$ is the class of the stack of flags
\begin{equation*}
 0=F_0\subset F_1\subset\cdots\subset F_k,\qquad
 F_j/F_{j-1}\in\cM_{S,H}(a_j)\quad(1\le j\le k)
\end{equation*}
with flat factors in families, mapped to the object stack by~$F_\bullet\mapsto F_k$. By~\cite[(4.1.2.1)]{Bu} the Hall logarithm in class~$v$ is
\begin{equation*}
 \varepsilon_v=\sum_{k=1}^{\operatorname{size}(v)}\frac{(-1)^{k-1}}{k}
 \sum_{\substack{a_1,\ldots,a_k\in\Gamma\\a_1+\cdots+a_k=v}}
 \mathbf 1^{\rm Hall}_{a_1}*\cdots *\mathbf 1^{\rm Hall}_{a_k}\,.
\end{equation*}
The bound on~$k$ uses positivity and additivity of~$\operatorname{size}$. Lemma~\ref{lem:bounded} leaves only finitely many nonempty summands. Each flag in the sum has total class~$v$. We restrict~$\varepsilon_v$ to the open and closed substack~$\cM_{S,H}(v)$ before integrating. This substack is quasi-compact by Lemma~\ref{lem:bounded}, whereas the union over~$\Gamma$ need not be. On quotient generators the integral of~\cite[\S3.1.4]{Bu} and its realization are given by
\begin{equation*}
 \int_v\big[[U/\GL_n]\to\cM_{S,H}(v)\big]=\frac{[U]}{[\GL_n]},\qquad
 \mathcal J_{H,v}(y)=P\left(\int_v\varepsilon_v\right).
\end{equation*}
Here~$U$ is a finite-type algebraic space. We compute its weight by stratifying its reduction into varieties. We keep the notation~$\varepsilon_v$ for the restriction. The Rees family connects every total object to the direct sum of its factors, so summing the logarithms over connected components of class~$v$ counts precisely the flags in this restriction.

Applying~\eqref{eq:flagweight} to the flag of each ordered decomposition gives
\begin{equation*}
 \bal_{X,H}(v;y)=s(y)\,[z^v]\log I(\Gamma)=s\,t^{-m_v}\mathcal J_{H,v}(y)\,,
\end{equation*}
the realization of~\cite[(4.3.7.1)]{Bu}.

\emph{Numerical specialization.}
By the no-pole theorem~\cite[Theorem 4.1.6(i) and \S\S3.1.5--3.1.6]{Bu}, the integral of~$(1-\mathbb L_{\rm mot})\varepsilon_v$ is regular for Euler characteristic. In the regular ring the inverted elements~$\mathbb L_{\rm mot}$ and~$\sum_{i=0}^{j-1}\mathbb L_{\rm mot}^i$ for~$j\ge1$ specialize to~$1$ and~$j$ respectively. Torsion by powers of~$\mathbb L_{\rm mot}-1$ maps to zero in~$\Q(y)$. Since~$P$ on varieties specializes to the compactly supported Euler characteristic, the Euler characteristic of the integral is the value of the rational function~$(1-y^2)\mathcal J_{H,v}(y)$ at~$y=1$. Since~$s=(1-y^2)/y$ and~$t=-y$, we obtain
\begin{equation*}
 \bal_{X,H}(v;1)=(-1)^{m_v}\lim_{y\to1}(1-y^2)\mathcal J_{H,v}(y)\,,
\end{equation*}
which is the numerical prescription in~\cite[(4.2.6.1)]{Bu}.
\end{proof}

\subsection{Coverage of the polynomial windows}\label{sub:coverage}

\begin{prop}\label{prop:positive}
Let~$S$ be a smooth complex del Pezzo surface and let~$r(v)>0$. For~$S\ne\PP^2$, any geometric helix of bundles admits a thread and common line bundle twist with~$p(v)\in\mathcal W_T$. For~$S=\PP^2$, the windows of the helix~$(\cO(j))_{j\in\Z}$ miss precisely~$v=r[\cO(a)]$, $a\in\Z$, $r\ge1$. For these classes~$\bal_{X,H}(v;y)=\ell_r(y)$ and~$\Omega_{X,H}(v;y)=\mathbf1_{r=1}$.

Whenever~$p(v)\in\mathcal W_T$, a negative coordinate of~$d(v)$ implies~$\cM_{S,H}(v)=\cM_{X,H}(v)=\varnothing$ and both counts vanish.
\end{prop}
For a class inside the window take~$D=d(v)$. At the omitted plane class~$v=r[\cO(a_0)]$ with~$a_0\in\Z$ use the reference thread $(\cO(1),\cO(2),\cO(3))$ with fixed labels $1,2,3$. Twist it by $\cO(a_0)$ to obtain the triple~$(\cO(a_0+1),\cO(a_0+2),\cO(a_0+3))$ and take~$D=-d(v)=r\vct_3$. In both cases take~$\omega=-B(D,-)$.

We prove Proposition~\ref{prop:positive}. By the classification in~\cite[\S3.5]{KN}, $b_2>1$ unless~$S=\PP^2$. For~$p(v)\in\mathcal W_T$, the last assertion of Proposition~\ref{prop:window} places every class contributing to~$I_{p(v)}$ in the cone~$d^{-1}(\Z_{\ge0}^{Q_0})$. If~$d(v)$ has a negative coordinate, the surface stack is empty, and so is the local stack by Lemma~\ref{lem:local}. Sums and positive integral multiples preserve this cone, so neither logarithm in~\eqref{eq:sheaf} can have a term of class~$v$.

Rotation chooses the interval containing the prescribed slope. At an endpoint the ratio of Euler characteristic to rank must also satisfy a strict inequality.

\begin{prop}\label{prop:coverage}
If~$b_2>1$, then for every~$(\mu_0,\nu_0)\in\Q^2$ and every geometric helix of bundles there exist a thread and a common line bundle twist with~$(\mu_0,\nu_0)\in\mathcal W_T$.
\end{prop}
\begin{proof}
The slopes are nondecreasing. Since~$\mu(E_{j+N})=\mu(E_j)+d_S$, they are unbounded in both directions. Take the least~$j\in\Z$ with~$\mu(E_j)>\mu_0$. For the untwisted thread beginning at~$E_j$, equation~\eqref{eq:bounds} gives
\begin{equation*}
 \alpha=\mu(E_{j-1})\le\mu_0<\mu(E_j)=\beta\,.
\end{equation*}
If~$\alpha<\mu_0$ the window contains the pair for every~$\nu_0$.

Suppose~$\alpha=\mu_0$. The numerical divisor lattice has rank~$b_2$ by the description of~$S$ as a rational surface in~\cite[\S3.5]{KN}. Choose an integral divisor~$L$ with nonzero numerical class and~$L\cdot H=0$. Then~$L^2<0$ by the Hodge index theorem. For each~$G=T_i(K)$ of slope~$\alpha$, Riemann--Roch gives
\begin{equation*}
 \frac{e(G(nL))}{r(G)}
 =\frac{e(G)}{r(G)}+n\,\frac{c_1(G)\cdot L}{r(G)}+\frac{n^2L^2}{2}
 \longrightarrow-\infty\qquad(n\to+\infty)\,.
\end{equation*}
Choose one~$n$ making all these ratios less than~$\nu_0$. The common twist by~$\cO_S(nL)$ changes no slope, so the upper inequality and every strict lower slope inequality persist. This proves~\eqref{eq:window} with the target sheaf class unchanged.
\end{proof}

\paragraph{The plane.}
On~$\PP^2$ the consecutive triples of line bundles form the Beilinson helix~\cite[Example 3.3(a)]{BS}. Every common twist gives another consecutive triple. For the triple beginning at~$\cO(j)$ its window has endpoints~$p(\cO(j-1))$ and~$p(\cO(j))$, since~$H$ is three times the line class. Thus every slope strictly between consecutive multiples of three is covered. At~$\mu_0=3a$ with~$a\in\Z$ take~$j=a+1$ if~$\nu_0>e(\cO(a))$ and~$j=a$ if~$\nu_0<e(\cO(a))$. Equality misses both open intervals. Since~$h$ determines~$c_1$ on the plane, the omitted positive-rank classes are precisely~$v=r[\cO(a)]$.

Fix~$r\ge1$. Twist such sheaves by~$\cO(-a)$, which translates the Hilbert polynomial variable by~$-a/3$. Each stable Jordan--H\"older factor~$F$ now has~$\mu(F)=0$ and~$e(F)=r(F)$. Serre duality and the slope inequality give~$H^2(\PP^2,F)=\Hom_S(F,\cO(-3))^*=0$. Thus~$h^0(F)\ge r(F)>0$, and a nonzero section gives an isomorphism~$\cO\simeq F$ by stability at the same reduced polynomial. All extensions split by~$H^1(\PP^2,\cO)=0$. For a flat family of such sums the direct image to the base is a bundle of rank~$r$ by the vanishing of higher cohomology on every fiber. The evaluation map from the pullback is an isomorphism on fibers and therefore globally by flatness and Nakayama's lemma. Hence the stack is~$B\GL_r$.

Finally~$\chi_S(\cO(a),\cO(a))=1$. Writing~$\zeta=z^{[\cO(a)]}$, the series at this polynomial is
\begin{equation*}
 I_{p(\cO(a))}=\sum_{r\ge0}\frac{t^{r^2}\zeta^r}{P(\GL_r)}
 =\Exp\left(\frac{\zeta}{s}\right)
\end{equation*}
by the one-vertex calculation in Section~\ref{sec:attractors}. Its two logarithms give~$\bal_{X,H}(r[\cO(a)];y)=\ell_r(y)$ and~$\Omega_{X,H}(r[\cO(a)];y)=\mathbf1_{r=1}$.

For use in the tree formula take the triple~$(\cO(a+1),\cO(a+2),\cO(a+3))$ in that order. Since~$\cO(-1)$ and~$\cO(-2)$ are acyclic and~$\cO(-3)$ has only~$H^2=\C$, the simple at vertex~$3$ is
\begin{equation*}
 \Psi(\cO(a))[2]=\Phi(\cO(a)[1])\,,\qquad
 -d(r[\cO(a)])=r\vct_3\,.
\end{equation*}
Restriction to the third axis preserves products. The weight~$-B(r\vct_3,-)$ vanishes there. Its middle factor restricts to the full series on that axis, whose coefficients~$t^{r^2}/P(\GL_r)$ agree with the surface calculation above. This also identifies every divisor coefficient at this endpoint.

\section{A weight for pure one-dimensional sheaves}\label{sec:curves}

\subsection{The curve weight}\label{sub:rankzero}
For a curve class $v$ the weight used in positive rank reduces to $-B(d(v),a)=-h(v)r_a$ for $a\in\Lambda_Q$. It loses the constant term of the Hilbert polynomial and can exclude every representation. Section~\ref{sub:largeplane} explains the obstruction at the first vertex of the thread.

Use the thread, constants $b,c$ and twist of Section~\ref{sub:rec}. The charge $D_n$ and weight $\omega^{\rm cur}_{H,n}$ are defined by~\eqref{eq:curveweight}.

Since~$h(v_n)=h(v)$ and~$e(v_n)=e(v)-nh(v)$, we have~$\omega^{\rm cur}_{H,n}(D_n)=0$. For integral~$a$, all terms in~$\omega^{\rm cur}_{H,n}(a)$ except~$-c\,r_a$ are rational. Thus~$\omega^{\rm cur}_{H,n}(a)=0$ forces~$r_a=0$.

\begin{prop}\label{prop:curve}
Let~$S$ be a smooth complex del Pezzo surface and~$v\in\K$ satisfy~$r(v)=0$ and~$h(v)>0$. With the choices in~\eqref{eq:curveweight}, for all sufficiently large~$n$ every entry of~$D_n$ is positive and there are equivalences
\begin{equation*}
 \cM_{X,H}(v)\ \xleftarrow{\ i_*\ }\ \cM_{S,H}(v)
 \ \xrightarrow{\ F\mapsto\Phi(F(-nH))\ }\ \cM_R^{\omega^{\rm cur}_{H,n},\ssm}(D_n)
 \ \xrightarrow{\ \sim\ }\ \cM_\Jac^{\omega^{\rm cur}_{H,n},\ssm}(D_n).
\end{equation*}
The last map sets all cut arrows to zero. The maps preserve stability. For every divisor~$k\mid v$ the same~$n$ gives
\begin{equation}\label{eq:curveroot}
 \bal_{X,H}(v/k;y)=C_{\cA}(D_n/k,\omega^{\rm cur}_{H,n})\,.
\end{equation}
\end{prop}
We take~$D=D_n$ and~$\omega=\omega^{\rm cur}_{H,n}$ for this case. See Lemma~\ref{lem:generation} and~\eqref{eq:large} for explicit sufficient inequalities. At a fixed target the argument needs an extension vanishing only in~$[0,D_n]$. The auxiliary integer~$k_0$ ensures that evaluation~$H^0(S,T_i(k_0H))\otimes\cO_S\twoheadrightarrow T_i(k_0H)$ is surjective for all~$i$. One may take~$k_0=4$. The twist~$n$ of the sheaf still depends on~$v$.

Fix~$v\in\K$ with~$r(v)=0$ and~$h(v)>0$, the thread and the constants~$b,c$ of Proposition~\ref{prop:curve}. Choose~$i_0\in Q_0$ with~$T_{i_0}\simeq\cO_S$. For sufficiently large~$n\in\Z_{>0}$ every semistable sheaf~$F$ of class~$v$ on~$S$ gives a module~$\Phi(F(-nH))$. The inverse image of a submodule under~$\Phi$ can have coherent cohomology in several degrees. We control these degrees by comparing subobjects in the two hearts of Section~\ref{sec:tilt}.

On~$\PP^2$, Bousseau computes intersection cohomology of Gieseker moduli, including those of curve sheaves, by scattering diagrams~\cite[Theorem 0.1 and \S6.4]{BP}. For a surface with~$(-K_S)\cdot C\ge0$ for all integral curves~$C$ (nef anticanonical bundle), Mozgovoy proves continuity of stability data for special geometric stability conditions~\cite[Theorem 7.10]{Moz}. We work in the module category of a fixed cut algebra. The key restriction is that for~$D_n=d(v(-nH))$ only dimensions in~$[0,D_n]$ enter the logarithmic coefficient at~$D_n$. Although this box grows with~$n$, it gives a bound independent of~$n$ for the slope weight of the submodules we need to test.

\subsection{A uniform bound for one coefficient}
Use the slope tilt of Section~\ref{sec:tilt} at~$\mu_0=b$, with its hearts~$\cB,\cD$ and classes~$\cT,\cF,\cU,\cV$. Recall~$v_n=v(-nH)$ and~$D_n=d(v_n)$. In this section~$w$ is the slope test and~$\lambda$ denotes the curve weight. On~$\K$ these two additive functions are given by
\begin{equation*}
 \begin{gathered}
 h_0=h(v),\qquad \tau_0=\tau(v),\qquad N_n=n-\tau_0\,,\\
 w(u)=h(u)-b\,r(u),\qquad
 \lambda(u)=e(u)-c\,r(u)+N_n w(u)\quad (u\in\K)\,.\end{gathered}
\end{equation*}
For~$E\in\dS$ evaluate the functions on~$[E]$. For~$a\in\Lambda_Q$ evaluate them on~$d^{-1}a$. Thus for~$M\in\cB$, identified with its module under~$\Phi$, we have
\begin{equation*}
 [M]=d^{-1}(\ddim M),\quad w(M)=h_{\ddim M}-b\,r_{\ddim M},\quad
 \lambda(M)=\omega^{\rm cur}_{H,n}(\ddim M)\,.
\end{equation*}
For a bundle~$U$ on~$S$, global generation means that evaluation~$H^0(S,U)\otimes\cO_S\to U$ is surjective. For a line bundle~$\cO_S(A)$ this says that the complete linear system~$|A|$ is base point free.

\begin{lem}\label{lem:generation}
The linear system~$|2H|$ is base point free. If the thread contains~$\cO_S$, every~$T_i(4H)$ is generated by global sections.
\end{lem}
\begin{proof}
We first find a smooth member~$C\in|H|$. By~\cite[\S3.5]{KN} the surface is the quadric, the plane or a blow-up of the plane at one to eight points. On the quadric take a smooth member of~$|2F_1+2F_2|$ on~$\PP^1\times\PP^1$, where~$F_i$ is a fiber of the~$i$th projection. In the other cases add points until there are eight, keeping no three collinear and no six on a conic. The original centers satisfy these restrictions by ampleness, and further points need avoid only finitely many lines and conics. The space of cubic equations through the eight points has dimension at least~$10-8=2$. Choose independent equations~$s_0,s_1$ in this space. Every member of the pencil~$\{V(us_0+vs_1):[u:v]\in\PP^1\}$ is irreducible since a line and a conic cover at most seven points. Two generators cannot both be singular at a base point. The local intersection multiplicity would be at least four there, and at least seven of the prescribed points would remain, contradicting B\'ezout's bound of nine. Bertini away from the base points gives a smooth general member whose strict transform is~$C$.

Adjunction gives genus one. The sequence
\begin{equation*}
 0\longrightarrow\cO_S(H)\longrightarrow\cO_S(2H)
 \longrightarrow\cO_C(2H)\longrightarrow0
\end{equation*}
is exact on global sections by Kodaira vanishing. The last bundle has degree~$2d_S\ge2$. Removing one point leaves positive degree and hence zero first cohomology by duality. This proves generation on~$C$. The square of its defining section generates off~$C$.

The morphism given by~$|2H|$ contracts no curve by ampleness. For any~$x\in S$, take two hyperplanes through its image whose intersection with the image surface is finite. Their pullbacks meet in a finite scheme~$Z$ containing~$x$. Let~$\mathcal I_Z=\ker(\cO_S\to\cO_Z)$. The two equations form a regular sequence along~$Z$ since their common zero scheme has codimension two on the smooth surface. The twisted Koszul sequence is
\begin{equation*}
 0\longrightarrow T_i\longrightarrow T_i(2H)^{\oplus2}
 \longrightarrow T_i(4H)\otimes\mathcal I_Z\longrightarrow0.
\end{equation*}
Write~$T_{i_0}=E_a\otimes L\simeq\cO_S$ and~$T_i=E_j\otimes L$ in the same thread. Strength gives~$H^2(S,T_i)=0$. As~$j+2N>a$, the helix condition gives~$H^1(S,T_i(2H))=\Ext^1_S(E_a,E_{j+2N})=0$. Thus~$H^1(S,T_i(4H)\otimes\mathcal I_Z)=0$. Sections restrict onto~$Z$, hence onto the fiber at~$x$ since~$Z$ is finite.
\end{proof}

Choose an integer\phantomsection\label{par:genk}~$k_0\ge0$ with all~$T_i(k_0H)$ globally generated. The choice~$k_0=4$ always works, and particular threads may allow a smaller value. Choose real constants~$L_0,C$ independent of~$n$ by
\begin{equation*}
 L_0=\max_{i\in Q_0}\big|e(d^{-1}\vct_i)-c\,r_{\vct_i}\big|,\qquad
 C\ge h_0,\qquad C>L_0 h_0\sum_{i\in Q_0}\rk T_i\,.
\end{equation*}
The following inequalities suffice for the proof.
\begin{equation}\label{eq:large}
 \begin{gathered}
 (D_n)_i>0\quad(i\in Q_0),\qquad L_0|D_n|\le C N_n\,,\\
 N_n>\max\left\{0,\ k_0+\frac{h_0}{2d_S}-\frac12,\ \frac{c}{\beta-b},\ \frac12+\frac C{d_S}\right\}\,.
 \end{gathered}
\end{equation}
Indeed, since~$r(v)=0$, formulas~\eqref{eq:hilbert} and~\eqref{eq:rr} give
\begin{equation*}
 e(v_n)=-N_n h_0,\qquad (D_n)_i=c_1(T_i)\cdot c_1(v)+N_n h_0\rk T_i\,.
\end{equation*}
Every entry grows with positive leading coefficient, and the strict lower bound on~$C$ ensures~\eqref{eq:large} for all sufficiently large~$n$. For any~$M\in\cB$ with~$\ddim M\in[0,D_n]$ and~$\lambda(M)\le0$, additivity on the vertex basis gives
\begin{equation}\label{eq:box}
 N_n w(M)\le c\,r(M)-e(M)\le L_0|\ddim M|\le L_0|D_n|,\qquad w(M)\le C\,.
\end{equation}

\begin{lem}\label{lem:curvebounds}
Under~\eqref{eq:large} the following hold.
\begin{enumerate}
\item Every nonzero~$V\in\cV$ satisfies~$\lambda(V)<0$.
\item If~$0\ne G\in\cF$ and~$-w(G)\le C$, then~$\lambda(G)<0$.
\item If~$F$ is a pure semistable curve sheaf with~$\tau(F)=\tau_0$ and~$h(F)\le h_0$, then~$F(-nH)\in\cU$.
\end{enumerate}
\end{lem}
\begin{proof}
\emph{The sign on modules in~$\cV$.}
Write~$G=H^0V\in\cF$ and~$E=H^1V\in\cT$. The inverse equivalence tensors a projective resolution of~$\Phi V$ with~$T$ and shifts by~$[-1]$. Its last term, in degree one, is a sum of the~$T_i$, so~$E$ is a quotient of such a sum. Every torsion-free quotient of~$E$ has slopes at least~$\beta$, since a last semistable quotient of lower slope would receive no nonzero map from any~$T_i$. Any torsion in~$E$ has nonnegative degree, so~$w(E)\ge(\beta-b)r(E)$. Since~$w(G)\le0$ and~$T_{i_0}=\cO_S$, we have
\begin{equation*}
 -w(V)=w(E)-w(G)\ge(\beta-b)r(E),\qquad e(V)=-\dim(\Phi V)_{i_0}\le0\,.
\end{equation*}
Since~$r(V)=r(G)-r(E)$, it follows that
\begin{equation*}
 \lambda(V)\le c\,r(E)+N_nw(V)\le\left(N_n-\frac{c}{\beta-b}\right)w(V)\,.
\end{equation*}
The right side is negative if~$w(V)<0$. If~$w(V)=0$, then~$r(E)=0$ and~$r(V)\ge0$. Positive rank gives strict negativity from~$-c\,r(V)$. At rank zero Lemma~\ref{lem:halves} gives~$V=Z[-1]$ for a nonzero finite-length sheaf, so~$e(V)<0$.

\emph{The sign on sheaves in~$\cF$.}
Refine the slope Harder--Narasimhan filtration of~$G$ by saturated Jordan--H\"older filtrations to obtain slope-stable factors~$G_j$, with ranks~$r_j$ and slopes~$\mu_j=b-z_j$ for~$z_j\ge0$. Each factor is Gieseker stable and hence simple by the argument of Lemma~\ref{lem:bounded}. Moreover~$\Ext^2_S(G_j,G_j)=0$ by Serre duality, since twisting by~$K$ lowers slope. Hence~$\chi_S(G_j,G_j)\le1$. Applying~\eqref{eq:RRgeneral} and the Hodge index bound~$c_1(G_j)^2\le r_j^2\mu_j^2/d_S$ gives
\begin{equation*}
 \frac{e(G_j)}{r_j}\le\frac{1+r_j^{-2}+\mu_j+\mu_j^2/d_S}{2}
 \le 1+\frac{|b|}{2}+\frac{b^2}{d_S}+\frac{z_j^2}{d_S}\,.
\end{equation*}
Since~$\sum_j r_j z_j=-w(G)\le C$, each~$z_j\le C$. Summing and using~$z_j^2\le C z_j$ gives
\begin{equation*}
 \lambda(G)\le\left(1+\frac{|b|}{2}+\frac{b^2}{d_S}-c\right)r(G)
 +\left(N_n-\frac{C}{d_S}\right)w(G)<0\,.
\end{equation*}

\emph{The twisted curve sheaf.}
A nonzero map~$T_i\to F(-nH)$ would, by global generation of~$T_i(k_0H)$, give a nonzero map~$\cO_S\to F((k_0-n)H)$. Its image is pure of dimension one, hence of the form~$\cO_B$ for an effective divisor~$B$ on~$S$. Indeed, for the kernel ideal~$\mathcal I$ the finite-length subsheaf~$\mathcal I^{**}/\mathcal I\subseteq\cO_S/\mathcal I$ vanishes by purity. Thus~$\mathcal I=\mathcal I^{**}=\cO_S(-B)$ as in Lemma~\ref{lem:bounded}. Put~$h_B=H\cdot B$. Additivity of degree gives~$0<h_B\le h_0$. The exact sequence~$0\to\cO_S(-B)\to\cO_S\to\cO_B\to0$ and~$B^2\le h_B^2/d_S$ give
\begin{equation*}
 \tau(\cO_B)=\frac{h_B-B^2}{2h_B}\ge\frac12-\frac{h_0}{2d_S}>k_0-N_n
 =\tau(F((k_0-n)H))\,,
\end{equation*}
contradicting semistability. Thus~$\Hom_S(T,F(-nH))=0$. The second Ext vanishes by the dimension of the support, so~$\Phi(F(-nH))$ is concentrated in degree zero. The sheaf is torsion, hence also belongs to~$\cD$.
\end{proof}

\subsection{Subobjects in the two hearts}
The curve weight gives a new torsion pair in~$\cB$. Put
\begin{align*}
 \cP&=\{P\in\cB:\lambda(L)>0\text{ for every nonzero quotient }P\twoheadrightarrow L\}\,,\\
 \cN&=\{M\in\cB:\lambda(Y)\le0\text{ for every submodule }Y\subseteq M\}\,.
\end{align*}
In a module~$M$ choose~$P\subseteq M$ maximizing~$\lambda(P)$ and, among maximizers, minimizing~$|\ddim P|$. Only finitely many dimension vectors occur. For~$L\subsetneq P$ one has~$\lambda(P/L)=\lambda(P)-\lambda(L)>0$. For~$P\subseteq Y\subseteq M$ one has~$\lambda(Y/P)\le0$. Thus~$P\in\cP$ and~$M/P\in\cN$. Any nonzero image of a map from~$\cP$ to~$\cN$ would have both positive and nonpositive weight. The incidence argument preceding Proposition~\ref{prop:factor} gives constructibility in each dimension. This torsion pair uses~$\lambda$, whereas~$(\cU,\cV)$ comes from the tilt at slope~$b$.

We use both truncation sequences for the change of heart. Equation~\eqref{eq:torsion} gives the first sequence below. For the second, truncate in~$\cB$ and take~$\cD$-cohomology, using the ranges in the proof of Lemma~\ref{lem:halves}.
\begin{align*}
 0\longrightarrow H^0_{\cD}M\longrightarrow M\longrightarrow H^1_{\cD}(M)[-1]\longrightarrow0
 &\qquad(M\in\cB)\,,\\
 0\longrightarrow H^{-1}_{\cB}(E)[1]\longrightarrow E\longrightarrow H^0_{\cB}E\longrightarrow0
 &\qquad(E\in\cD)\,.
\end{align*}
The first sequence is exact in~$\cB$ with ends in~$\cU,\cV$. The second is exact in~$\cD$ with ends in~$\cV[1],\cU$. Indeed, the outer terms of the second truncation triangle have possible~$\cD$-degrees~$-1,0$ and~$0,1$, respectively. Since~$E$ lies in~$\cD$, the long exact sequence eliminates both outer degrees.

\begin{lem}\label{lem:curvehearts}
Assume~\eqref{eq:large}. Let~$P\in\cP$ be arbitrary and~$M\in\cN$ satisfy~$\ddim M\in[0,D_n]$.
\begin{enumerate}
\item We have~$P\in\cU$, and every nonzero quotient of~$P$ in~$\cD$ has positive~$\lambda$.
\item The object~$A=H^0_{\cD}M\in\cU$ is a sheaf in~$\cT$. Every subobject of~$A$ in~$\cD$ has nonpositive~$\lambda$.
\item We have~$\Ext^2_R(M,P)=0$.
\end{enumerate}
\end{lem}
\begin{proof}
\emph{Quotients of~$P$.}
Lemma~\ref{lem:curvebounds}(1) excludes a nonzero quotient in~$\cV$, so~$P\in\cU$. For a quotient~$P\twoheadrightarrow E$ in~$\cD$, the map~$P\to H^0_{\cB}E$ is epic in~$\cB$ since the kernel in~$\cD$ has no positive~$\cB$-cohomology. This gives positive weight if~$H^0_{\cB}E\ne0$. The remaining term~$H^{-1}_{\cB}(E)[1]\in\cV[1]$ also has positive weight whenever nonzero.

\emph{Subobjects of~$A$.}
For a sequence~$0\to Y\to A\to E\to0$ in~$\cD$, taking~$\cB$-cohomology gives~$H^{-1}_{\cB}Y=0$, so~$Y\in\cU$. The kernel of~$Y\to A$ in~$\cB$ is~$H^{-1}_{\cB}E\in\cV$, and its image is a submodule of~$A\subseteq M$. Both have nonpositive weight, giving~$\lambda(Y)\le0$.

In particular, for~$G=H^{-1}A\in\cF$ the subobject~$G[1]\subseteq A$ in~$\cD$ gives~$\lambda(G)\ge0$. Every object of~$\cD$ has nonnegative~$w$. Since~$A$ is a submodule of~$M\in\cN$, it lies in the box and~$\lambda(A)\le0$. Applying~\eqref{eq:box} to~$A$ gives~$-w(G)\le w(A)\le C$. Lemma~\ref{lem:curvebounds}(2) forces~$G=0$. Thus~$A=H^0 A\in\cT$.

\emph{The second extension group.}
Write~$V=M/A$ in~$\cB$. Since~$V\in\cV$ and~$A$ is a sheaf, $M$ has coherent degrees~$0,1$ and there is a sequence of sheaves
\begin{equation*}
 0\longrightarrow A\longrightarrow H^0M\longrightarrow H^0V\longrightarrow0,\qquad H^0V\in\cF\,.
\end{equation*}
Serre duality and coherent truncation as in~\eqref{eq:ext} give
\begin{equation*}
 \Ext^2_R(M,P)^* \simeq \Hom_S(H^0P,(H^0M)(K)).
\end{equation*} Since~$H^0P\in\cT$ and~$(H^0V)(K)\in\cF$, it suffices to rule out a nonzero map~$H^0P\to A(K)$.

Suppose its image is~$L\ne0$. As a sheaf quotient of~$H^0P$, it belongs to~$\cT$. Twisting by~$H$ preserves~$\cT$, and~$A/L(H)$ also belongs to~$\cT$ by closure under quotients. Thus~$L(H)\subseteq A$ is a subobject in~$\cD$. By part~2,
\begin{equation}\label{eq:Qbound}
 w(L)\le w(L(H))\le w(A)\le C,\qquad \lambda(L(H))\le0\,.
\end{equation}
The first inequality uses~$w(L(H))-w(L)=d_S r(L)$.

To determine the sign of~$\lambda(L)$, let~$E'$ be the coherent kernel of~$H^0P\to L$ and write its torsion pair sequence as~$0\to U'\to E'\to G'\to0$ with~$U'\in\cT$ and~$G'\in\cF$. Then~$H^1_{\cD}E'=G'[1]$, so the cokernel of~$H^0P\to L$ in~$\cD$ is~$G'[1]$. The truncation~$0\to(H^{-1}P)[1]\to P\to H^0P\to0$ is exact in~$\cD$, so~$P\to H^0P$ is epic there. Writing~$P'=\operatorname{im}_{\cD}(P\to L)$, we obtain an exact sequence in~$\cD$
\begin{equation*}
 0\longrightarrow P'\longrightarrow L\longrightarrow G'[1]\longrightarrow0
 \qquad\text{with }P'\text{ a quotient of }P\,.
\end{equation*}
Since~$w$ is nonnegative on~$\cD$, the sequence and~\eqref{eq:Qbound} give~$0\le-w(G')=w(L)-w(P')\le w(L)\le C$. Part~1 and Lemma~\ref{lem:curvebounds}(2) give positive weight for each nonzero end term, using~$\lambda(G'[1])=-\lambda(G')$. Hence~$\lambda(L)>0$. But~\eqref{eq:hilbert} gives
\begin{equation*}
 \lambda(L(H))-\lambda(L)=w(L)+(b+d_S+N_n d_S)r(L)\,.
\end{equation*}
This is nonnegative since~$L\in\cT$ and~$b>\alpha\ge-d_S$ by the summand~$\cO_S$. This contradicts~\eqref{eq:Qbound}.
\end{proof}

\subsection{The curve stack and its coefficient}
\begin{proof}[Proof of Proposition~\ref{prop:curve}]
\emph{From modules to sheaves.}
Fix~$n$ satisfying~\eqref{eq:large}. Let~$M$ be a nonzero~$\lambda$-semistable~$R$-module with~$\ddim M\in[0,D_n]$. Every quotient has nonnegative weight. Lemma~\ref{lem:curvebounds}(1) therefore excludes a nonzero~$\cV$ quotient in~\eqref{eq:torsion}. Hence~$M=H^0_{\cD}M$. Since~$M\in\cN$, Lemma~\ref{lem:curvehearts}(2) makes~$M$ a sheaf in~$\cT$ and gives nonpositive weight on its~$\cD$-subobjects.

The equality~$c\,r(M)=e(M)+N_nw(M)$ has rational right side. Since~$c$ is irrational and~$r(M)$ integral, $r(M)=0$. Every subsheaf of this torsion sheaf is a subobject in~$\cD$, since the subsheaf and the quotient are both torsion. A nonzero finite-length subsheaf would have positive weight equal to its length. Thus~$M$ is pure of dimension one. For each nonzero subsheaf~$Y$ we have
\begin{equation*}
 0\ge\lambda(Y)=e(Y)+N_n h(Y)=h(Y)\big(\tau(Y(nH))-\tau_0\big)\,.
\end{equation*}
Equality holds for~$Y=M$, so~$M(nH)$ is semistable with reduced constant~$\tau_0$. Moreover
\begin{equation*}
 N_n h(M)=-e(M)=(\ddim M)_{i_0}\le(D_n)_{i_0}=N_n h_0\,.
\end{equation*}
The trivial summand has thus supplied the degree bound~$h(M)\le h_0$.

\emph{From sheaves to modules.}
Let~$F$ be a pure semistable curve sheaf with~$\tau(F)=\tau_0$ and degree at most~$h_0$. Then~$A=F(-nH)\in\cU$ by Lemma~\ref{lem:curvebounds}(3), with~$\lambda(A)=0$. We do not assume that its charge lies in the box. For a subobject~$Y\subseteq A$ in~$\cD$ with quotient~$E$, the coherent cohomology sequence gives~$H^{-1}Y=0$ and
\begin{equation*}
 0\longrightarrow G\longrightarrow Y\longrightarrow A\longrightarrow H^0E\longrightarrow0,\qquad
 G=H^{-1}E\in\cF\,.
\end{equation*}
Write~$Y'$ for the sheaf image in~$A$. If~$Y'\ne0$, then~$\lambda(Y')=h(Y')(\tau(Y'(nH))-\tau_0)\le0$ by semistability of~$F$. This inequality also holds if~$Y'=0$. Since~$Y\in\cT$, we have~$-w(G)=w(Y')-w(Y)\le h(Y')\le h_0$. Lemma~\ref{lem:curvebounds}(2) gives~$\lambda(Y)=\lambda(G)+\lambda(Y')\le0$. Finally, for a submodule~$U\subseteq A$ the map~$H^0_{\cD}U\to A$ is monic in~$\cD$ because~$A/U\in\cB$ has no negative~$\cD$-cohomology. The other term of~\eqref{eq:torsion} for~$U$ lies in~$\cV$, so~$\lambda(U)\le0$. This proves module semistability.

\emph{Families and stability.}
We need the family comparison at every nonzero charge~$a\in[0,D_n]$ with~$\omega^{\rm cur}_{H,n}(a)=0$. Put~$u=(d^{-1}a)(nH)$. Irrationality and the coordinate at the trivial summand give
\begin{equation*}
 r(u)=0,\qquad e(u)=\tau_0 h(u),\qquad
 N_n h(u)=a_{i_0}\in[0,N_n h_0].
\end{equation*}
If~$h(u)=0$, there is no nonzero semistable module by the first direction above, and no sheaf of class~$u$ since its Hilbert polynomial is zero. Otherwise~$0<h(u)\le h_0$. Both directions give concentration on every geometric fiber. The construction of Lemma~\ref{lem:families} with shift one therefore gives
\begin{equation*}
 \cM_{S,H}(u)\simeq\cM_R^{\omega^{\rm cur}_{H,n},\ssm}(a),\qquad
 F\longmapsto\Phi(F(-nH)),\qquad M\longmapsto(\Phi^{-1}M)(nH).
\end{equation*}
At~$a=D_n$ the class is~$u=v$.

A nonzero proper weight-zero submodule of a semistable module and its quotient are semistable, by the submodule test and inverse images. Both charges remain in the box. Conversely, let~$F'\subsetneq F$ be a nonzero subsheaf with~$\tau(F')=\tau(F)=\tau_0$. A positive-length subsheaf of~$F/F'$ would lift to a subsheaf of~$F$ with the same degree as~$F'$ and larger Euler characteristic, contradicting semistability. Thus~$F/F'$ is pure. Both~$F'$ and~$F/F'$ are semistable of reduced constant~$\tau_0$, and their degrees are at most~$h_0$. In either direction the three terms of the exact sequence therefore lie, after the twist, in both~$\Coh S$ and~$\cB$. The triangle gives an exact sequence in both hearts. This identifies the equality cases in the two stability tests.

\emph{The cut and the zero section.}
Write~$M$ for the restriction to~$R$ of a~$\lambda$-semistable~$\Jac$-module in the box. Take its torsion pair sequence~$0\to P\to M\to N'\to0$ for~$(\cP,\cN)$. The quotient~$N'$ lies in the box. By Lemma~\ref{lem:curvehearts}(3) and~\eqref{eq:diff}, the map~$\partial_{N',P}$ is onto. As in the proof of Proposition~\ref{prop:window}, variations of the upper right arrow blocks pair with the lower left cut blocks in the differential of~$\tr W$. Surjectivity forces these cut blocks to vanish. Hence~$P$ is a~$\Jac$-submodule and must vanish by its strict weight condition. The restriction is therefore semistable over~$R$.

For this restriction the associated twisted sheaf~$A$ has~$\Hom_S(A,A(K))=0$, since the twist by~$K$ lowers~$\tau$ by one. Consequently~$\Ext^2_R(M,M)=0$ by~\eqref{eq:phi} and Serre duality. The full differential~$\partial_{M,M}$ is surjective by~\eqref{eq:diff}, so its dual kills no nonzero cut tuple. This holds over any base by local splitting of a fiberwise surjection of vector bundles. Thus every cut map is zero, and extension by zero preserves all submodules. On the geometric side Lemma~\ref{lem:local} identifies the curve stacks by~$i_*$ in families and preserves stability. This proves the asserted stack equivalences.

\emph{The logarithmic coefficient.}
Work in the quotient of the completed quantum torus by the monomials outside~$[0,D_n]$. Their closed span is a two-sided ideal since all exponents are nonnegative. Every quotient in a torsion pair sequence contributing here is still in the box. Thus Lemma~\ref{lem:curvehearts}(3) supplies the vanishing needed in the extension count of Proposition~\ref{prop:factor}. Put~$\cN_0=\{M\in\cN:\lambda(M)=0\}$. Its series has constant term one, so its inverse for~$\circ$ is the finite sum~$\sum_{j=0}^{|D_n|}(1-\cA_{\cN_0})^{\circ j}$ in this quotient, with zeroth power one. Hence
\begin{equation*}
 \cA=\cA_{\cP}\circ\cA_{\cN}
 =\cA_{\cP}\circ\cA_{\cN_0}\circ(\cA_{\cN_0}^{-1}\circ\cA_{\cN})\,.
\end{equation*}
The first factor has strictly positive weights away from its constant term. The last has nonpositive weights. Its weight-zero part is~$\cA_{\cN_0}^{-1}\circ\cA_{\cN_0}=1$, since no negative weight can enter a product of nonpositive weights summing to zero. Thus~$\pr_\lambda(\cA)=\cA_{\cN_0}$ in this quotient, and~$\cN_0$ consists of zero and the semistable modules. All integral charges of weight zero have rank zero, so~$B$ vanishes on pairs of them by~\eqref{eq:B}.

Under the correspondence~$u\mapsto d(u(-nH))$ the Euler weights agree, since the twist and~$\Phi$ preserve the Euler form. In any decomposition of~$D_n$ contributing to~$\log_\circ\cA_{\cN_0}$, each charge~$a_i$ comes from a semistable curve sheaf of class~$u_i=(d^{-1}a_i)(nH)$ and degree at most~$h_0$. The classes~$u_i$ sum to~$v$ by additivity. Conversely, in each contributing sheaf decomposition of~$v$ all degrees are positive and sum to~$h_0$. The converse proved above therefore gives nonnegative charges for all terms. They sum to~$D_n$, placing each one in the box. By the family argument, the moduli stacks at~$u_i$ and~$a_i$ agree. We can therefore compare the ordinary logarithms term by term to obtain
\begin{equation}\label{eq:curvelog}
 s(y)\,[x^{D_n}]\log_\circ\pr_{\omega^{\rm cur}_{H,n}}(\cA)=s(y)\,[z^v]\log I^{(1)}_{\tau_0}\,.
\end{equation}
For~$k\mid v$ the same argument works at~$D_n/k$ and~$v/k$, with the original box and the same weight, since the twist is additive and~$\tau(v/k)=\tau_0$. Lemma~\ref{lem:ptflag} identifies the surface coefficient with the normalized Hall logarithm by~\eqref{eq:sheaf}. Proposition~\ref{prop:integration} gives its numerical specialization at~$y=1$. Theorem~\ref{thm:quiver} expands the left side once admissibility is checked in Section~\ref{sec:comparison}.
\end{proof}

\subsection{Why the curve weight is needed}\label{sub:largeplane}
The bound~\eqref{eq:box} only controls the extensions needed for one coefficient. There is also a reason to change the weight itself. On any of our surfaces, every~$R$-module of dimension~$D_n$ under~\eqref{eq:large} contains a simple at~$i_-$, the first vertex in the thread. Indeed, there are no outgoing arrows at that vertex in~$Q'$, so any line in its nonzero vertex space defines a submodule supported there. By~\eqref{eq:ends} the positive-rank recipe assigns it weight
\begin{equation*}
 -B(D_n,\vct_{i_-})=-h_0 r_{\vct_{i_-}}=h_0\rk T_{i_-}>0\,.
\end{equation*}
Thus it rejects every such module. The curve weight is strictly negative there for large~$n$ because~$w(-T_{i_-})=(b-\beta)\rk T_{i_-}<0$.

\paragraph{A line in the plane.}
For a line~$\ell\subset\PP^2$ take~$v=j[\cO_\ell]$ with~$j\in\{1,2\}$. Use vertex labels~$1,2,3$ in the order~$(\cO,\cO(1),\cO(2))$. Here~$h_0=3j$, $\tau_0=1/3$, $\alpha=-3$ and~$\beta=0$. Take
\begin{equation*}
 b=-1,\qquad c=\sqrt3,\qquad k_0=0,\qquad C=32j,\qquad n=13\,.
\end{equation*}
The three summands are globally generated, so~$k_0=0$ suffices in~\eqref{eq:large}. The ranks of the simples are~$-1,2,-1$ by~\eqref{eq:ends} and~$r_{(1,1,1)}=r_\delta=0$, while~$e(d^{-1}a)=-a_1$ for a charge~$a=(a_1,a_2,a_3)$. Hence~$L_0=2\sqrt3$ and~$C>18\sqrt3\,j$. Formula~\eqref{eq:rr} gives~$N_n=38/3$ and~$D_n=j(38,39,40)$. The size inequality in~\eqref{eq:large} reduces to~$702\sqrt3\le1216$, which holds by squaring. The largest lower bound for~$N_n$ is~$1/2+32j/9<38/3$ for both choices of~$j$.

At rank zero the consecutive differences of the coordinates equal~$h_a/3$ by~\eqref{eq:rr}. Since~$r_a=2a_2-a_1-a_3$ and~$\lambda(a)=0$ forces~$r_a=0$, the weight-zero test is
\begin{equation*}
 2a_2-a_1-a_3=0,\qquad 3a_1=114(a_3-a_2)\,.
\end{equation*}
Putting~$i=a_3-a_2$ gives precisely the charges~$i(38,39,40)$ with~$0\le i\le j$ in the box. For~$j=2$ the direct sum~$\cO_\ell^{\oplus 2}$ is strictly semistable. Its two summands both enter the logarithmic calculation.

For~$j=1$, Section~\ref{sub:planeexamples} gives a separate calculation with charge~$(0,1,2)$ using the three arrows from~$3$ to~$2$. The estimate here is sufficient for an arbitrary curve class and need not produce the smallest dimension vector.

\section{Point sheaves and the cut arrows}\label{sec:points}

\subsection{Points and the central factor}\label{sub:points}
A point of~$X$ consists of a point~$x\in S$ and a vector in the fiber~$K(x)$. The cut arrows record this second coordinate. We will see why the integrated series on~$X$ is nonetheless the same series that occurs in the calculation of Theorem~\ref{thm:A}.

For~$F=\sum_{a\ge0} f_a x^a$, the projection~$[F]_{\rm rad}=\sum_{a\ge0,\,a\in\radR B} f_a x^a$ retains only central monomials. Indeed~$x^a\circ x^u=x^{a+u}=x^u\circ x^a$ when~$a\in\radR B$. Take a thread with~$\alpha<\beta$, available after rotation as in Section~\ref{sec:attractors}. For~$n\in\Z_{\ge1}$ and~$b\in\R$ with~$\alpha<b<\beta$ set
\begin{equation}\label{eq:pointweight}
 D=n\delta=-d(n[\cO_x]),\qquad
 \lambda_b=(h-br)\circ d^{-1}:\Lambda_Q\longrightarrow\R\,.
\end{equation}
Thus~$\lambda_b(a)=h_a-br_a$ for every~$a\in\Lambda_Q$. We use the unshifted functor~$\Psi$ on the surface. In particular~$\ddim\Psi(\pi_*E)=n\delta$ for any length-$n$ sheaf~$E$ on~$X$, by a filtration with point quotients. In the series~$Z_{X,H}(x^\delta)$ we substitute~$z^n\mapsto x^{n\delta}$.

\begin{prop}\label{prop:points}
For any such thread, any real~$b$ in this open interval and every~$n\ge1$,
\begin{equation*}
 \cM_\Jac^{\lambda_b,\ssm}(n\delta)\simeq\Coh_n X,\qquad
 a_{n[\cO_x]}=P(\Coh_n S)\,.
\end{equation*}
For irrational~$b$ the full middle factor satisfies
\begin{equation}\label{eq:center}
 Z_{X,H}(x^\delta)=\pr_{\lambda_b}(\cA)=\exp\big([\log_\circ\cA]_{\rm rad}\big)\,.
\end{equation}
The two normalizations are
\begin{align}
 \Omega_{X,H}(n;y)&=\Omega_*(n\delta;y)=-\frac{P(S;y)}y,\notag\\
 \bal_{X,H}(n;y)&=\bal_*(n\delta;y)=-\sum_{k\mid n}\ell_k(y)\frac{P(S;y^k)}{y^k}\,.\label{eq:pointresult}
\end{align}
Taking the limit at~$y=1$ gives the generalized numerical invariant
\begin{equation*}
 \bal_{X,H}(n;1)=-(b_2+2)\sum_{k\mid n}k^{-2}.
\end{equation*}
\end{prop}
In~\eqref{eq:center} the projection to radical degrees comes \emph{after} the logarithm. Proposition~\ref{prop:open} compares the stacks for~$\lambda_b$ and a single generic refinement up to any prescribed length bound when~$b$ is irrational.

A length-one sheaf on~$X$ records both a point of~$S$ and a vector in the canonical line there. By~\eqref{eq:restriction} the underlying~$R$-module sees only the projected point. The cut arrows recover the second datum. For a finite-length sheaf~$E$ on~$X$ the corresponding datum is an action of~$\pi_*\cO_X$ on~$\pi_*E$. We first recover this action from the cut maps. Lemma~\ref{lem:ptflag} then lets us compare the point series with the central part of the quiver logarithm.

\subsection{Lifting a module from the surface}
Fix~$n\ge1$ and~$\alpha<b<\beta$ as in Proposition~\ref{prop:points}. Return to the slope test of~\eqref{eq:weights} at~$\mu_0=b$, with~$\lambda(a)=\lambda_b(a)=h_a-br_a$ for~$a\in\Lambda_Q$. Let~$M$ be the restriction to~$R$ of a~$\lambda$-semistable~$\Jac$-module of dimension~$n\delta$. Write~$0\to U\to M\to V\to0$ for~\eqref{eq:torsion}, with~$U\in\cU$ and~$V\in\cV$. The cut maps preserve~$U$. Indeed, in a splitting with~$U$ first, variation of the upper right arrow blocks pairs the lower left cut blocks with the image of~$\partial_{V,U}$, as in the proof of Proposition~\ref{prop:window}. By~\eqref{eq:ext} and~\eqref{eq:diff} this image is the entire space of relation blocks. The critical equations therefore force the lower left cut blocks to vanish.

Since~$b$ is interior, Lemma~\ref{lem:halves} gives~$\cU_0=0$. If~$U\ne0$, then~$U\in\cU\setminus\cU_0$ has positive weight, contradicting semistability over~$\Jac$. Hence~$M=V\in\cV_0$. Since~$r_{n\delta}=0$, the rank-zero assertion in that lemma gives
\begin{equation*}
 M=\Psi Z=\Phi(Z[-1])=\Hom_S(T,Z),\qquad
 Z\in\Coh_n S,\qquad \ddim M=-d([Z])=n\delta\,.
\end{equation*}
Conversely every~$\Jac$-action extending the~$R$-action on such an~$M$ is semistable. All its submodules are~$R$-submodules, and~$\cV$ is closed under subobjects of~$\cB$ and has nonpositive weights.

By Proposition~\ref{prop:rotation}, $\Jac$ is the tensor algebra of~$\Jac_1$ over~$R$. An extension of the action is therefore an arbitrary~$R$-linear map~$\Jac_1\otimes_R M\to M$. Under~\eqref{eq:moduleaction} and the equivalence of Lemma~\ref{lem:families}, the maps specifying this action are related by
\begin{equation}\label{eq:ptfield}
 \Jac_1\otimes_R\Psi Z\longrightarrow\Psi Z
 \quad\longleftrightarrow\quad
 Z(H)\xrightarrow{\,\sigma\,}Z
 \quad\longleftrightarrow\quad Z\longrightarrow Z(K)\,.
\end{equation}
The first correspondence uses the adjunction in~\eqref{eq:relativephi} with~$j=0$. The unit and counit identify the objects on both sides for~$Z(H)$ and~$Z$, so the adjunction identifies all morphisms over the base, including noninvertible ones. In fact, for~$p\in\iota_j \Jac_1\iota_i$ represented by~$p:T_j\to T_i(H)$ and~$u:T_i\to Z$, the action is~$p\cdot u=\sigma\circ u(H)\circ p$. As~$\cO_S(H)$ is a line bundle, $\sigma$ extends uniquely to an action of~$\pi_*\cO_X=\operatorname{Sym}\cO_S(H)$. Affineness of~$\pi$ identifies this datum with a sheaf~$E$ on~$X$ with~$\pi_*E=Z$.

These correspondences are natural in maps intertwining the actions. They hold over a base by~\eqref{eq:moduleaction} and Lemma~\ref{lem:families}, with all bundles pulled back. Indeed, the image of~$\operatorname{Sym}\cO_S(H)\to\mathcal{E}nd(Z)$ is coherent and annihilated by the ideal of~$\operatorname{Supp}Z$. Its relative spectrum is the scheme-theoretic support of~$E$. It is finite over~$\operatorname{Supp}Z$, hence finite over the base. Conversely~$\pi$ is finite on the proper support of a family on~$X$. The affine correspondence preserves flatness over the base, commutes with base change and preserves length on fibers. This proves the stack identification.

For a nonzero proper~$\Jac$-submodule of weight zero, both it and its quotient are semistable over~$R$ by the submodule test on~$M$. Since $\alpha<b<\beta$, both lie in $\cV_0$ by the interior slope argument in the proof of Lemma~\ref{lem:families}. Their ranks are nonnegative by Lemma~\ref{lem:halves} and add to zero. They therefore come from finite-length sheaves. On these sheaves~$\Hom_S(T,-)$ is exact since higher cohomology vanishes, and the inverse derived equivalence carries the resulting module sequences to triangles of sheaves concentrated in degree zero. Thus~\eqref{eq:ptfield} identifies flags with weight-zero factors with flags of subsheaves~$Z_i\subseteq Z$ satisfying~$\sigma(Z_i(H))\subseteq Z_i$. This also gives exact sequences in families. All three terms of a transformed sequence are flat over the base and the sequence is exact on geometric fibers. Lift surjectivity on the right by Nakayama's lemma. The kernel is flat and commutes with base change, so the map from the left term to it is a fiberwise isomorphism and hence an isomorphism.

For the skyscraper at~$(x,\xi)$, where~$x\in S$ and~$\xi$ lies in the fiber~$K(x)$, the vertex spaces are~$T_i(x)^\vee$. For~$m\ge0$ a homogeneous element~$p\in\iota_j \Jac_m\iota_i$ corresponds by~\eqref{eq:graded} to~$p:T_j\to T_i(mH)$. Its fiber map is~$p_x:T_j(x)\to T_i(x)\otimes(K(x)^\vee)^{\otimes m}$. Iterating~\eqref{eq:ptfield} with~$\xi^{\otimes0}=1$ gives the map
\begin{equation}\label{eq:ptev}
 T_i(x)^\vee\longrightarrow T_j(x)^\vee,\qquad
 u\longmapsto (u\otimes\xi^{\otimes m})\circ p_x\,.
\end{equation}
At~$\xi=0$ every cut arrow acts by zero. For~$\xi\ne0$, ampleness supplies~$m>0$ and a section of~$mH$ nonzero at~$x$. Multiplication by this section on~$T_i$ gives a degree-$m$ element acting nontrivially. Since the surviving arrows have degree zero, some cut arrow acts nontrivially.

\subsection{The central part of the logarithm}
Fix~$D>0$. With the coefficient notation of~\eqref{eq:coef}, Lemma~\ref{lem:trace} and~\eqref{eq:self} give~$\bal_*(D;y)=C_{\cA}(D,B(D,-))$. For~$D\in\radR B$ we have~$B(u,D-u)=B(u,D)=0$ for every~$u$. Let~$F$ be any series of constant term one and~$\omega\in D^\perp$ any real weight. Since~$\pr_0(F)=F$ and~$\omega$ preserves all strict signs of the zero weight, the same lemma gives
\begin{equation}\label{eq:centralcoef}
 C_F(D,\omega)=s(y)\,[x^D]\log_\circ F
 \qquad(D>0,\ D\in\radR B,\ \omega(D)=0)\,.
\end{equation}

\begin{proof}[Proof of Proposition~\ref{prop:points}]
The module assertion follows from~\eqref{eq:ptfield} and~\eqref{eq:ptev}. For a single factor Lemma~\ref{lem:ptflag} gives~$a_{n[\cO_x]}=P(\Coh_n S)$, since~\eqref{eq:ptchi} makes the Euler exponent zero. For positive lengths~$n_i$ with~$\sum_{i=1}^\ell n_i=n$ put~$\mathbf v=(n_i[\cO_x])_{i=1}^\ell$. Formula~\eqref{eq:flagdual} gives~$H^{-a}(C_{\mathbf v})^\vee\simeq H_c^a(\prod_i\Coh_{n_i} S,\Q)$ for all~$a\in\Z$. Thus~$\bal_{X,H}(n;y)=s(y)\,[z^n]\log Z_{X,H}(z)$ by~\eqref{eq:sheaf}.

Choose~$b$ irrational. By~\eqref{eq:B}, the radical consists of the charges of rank and degree zero. Indeed these two linear functions are independent, as seen on~$\cO_S$ and~$\cO_S(H)$. Integrality gives~$\ker\lambda_b=\radR B$ on the charge lattice. At this interior slope the first middle factor of Proposition~\ref{prop:factor} is one. Every object of the second has rank zero, so Lemmas~\ref{lem:halves} and~\ref{lem:families} identify it in families with~$\Psi Z$ for a finite-length sheaf~$Z$ on~$S$. The charge at length~$n$ is~$n\delta$ and its Euler self-pairing is zero. Consequently
\begin{equation*}
 \pr_{\lambda_b}(\cA)=\sum_{n\ge0}P(\Coh_n S)x^{n\delta}=Z_{X,H}(x^\delta)\,.
\end{equation*}
Its entire support is central. Taking~\eqref{eq:centralcoef} for every positive radical degree and exponentiating gives~\eqref{eq:center}. This also explains why radical degrees off the point ray contribute nothing.

By~\eqref{eq:centralcoef}, for \emph{every} weight~$\omega$ annihilating~$\delta$,
\begin{equation}\label{eq:pointroot}
 \bal_{X,H}(n;y)=C_{\cA}(n\delta,\omega)=\bal_*(n\delta;y)\,.
\end{equation}
The class~$[\cO_x]$ is primitive because~$e([\cO_x])=1$, and so is~$\delta=-d([\cO_x])$. The multiple-cover relation~\eqref{eq:cover} and its analogue for~\eqref{eq:sheaf} therefore run over exactly the same divisors~$k\mid n$. Subtracting the terms with~$k>1$ by induction on~$n$ gives~$\Omega_{X,H}(n;y)=\Omega_*(n\delta;y)$. This comparison uses no explicit value of the point series. Now Theorem~\ref{thm:A} gives~\eqref{eq:pointresult}. Since~$X$ retracts onto~$S$ and~$\ell_k(1)=k^{-2}$ by continuity, the topological Euler characteristic and the rational limit satisfy
\begin{equation*}
 \chi_{\rm top}(X)=\sum_{j\ge0}(-1)^j\dim_\Q H^j(X,\Q)=b_2+2,\qquad
 \bal_{X,H}(n;1)=-\chi_{\rm top}(X)\sum_{k\mid n}k^{-2}\,.
\end{equation*}

\emph{Numerical specialization.} To identify this limit with the Joyce--Song invariant~\cite[(6.19)--(6.20), \S6.7]{JS}, we verify the compact embeddability hypothesis of~\cite[Definition 6.27 and Theorem 6.28]{JS}. This requires each compact subset of~$X$ to have a neighborhood analytically isomorphic to an open subset of a smooth projective threefold~$Y$ with trivial canonical bundle and~$H^1(Y,\cO_Y)=0$.

The linear system~$|2H|$ is base point free by Lemma~\ref{lem:generation}. So is~$|4H|$. Bertini gives a section~$s_4\in H^0(S,\cO_S(4H))$ with smooth zero divisor. Compactify~$X$ to the bundle of lines~$\overline X=\PP_S(\cO_S\oplus K)$. Write~$[a:\xi]$ for the line spanned by~$(a,\xi)\in\C\oplus K(x)$ over~$x\in S$. Then~$X=\{a\ne0\}$ and~$D_\infty=\{a=0\}$ is the divisor at infinity. The relative cotangent sequence gives~$K_X=\pi^*(K_S\otimes K^{-1})\simeq\cO_X$. A nowhere vanishing canonical form on $X$ extends to a rational section on $\overline X$ with divisor supported on the irreducible complement $D_\infty$. Hence $K_{\overline X}$ is a multiple of $D_\infty$. Its restriction to a fiber has degree~$-2$, so~$K_{\overline X}=-2D_\infty$.

Set~$L=\cO_{\overline X}(2D_\infty)$. The quartic~$f=a^4+s_4(x)\xi^4$ is a section of~$L^{\otimes2}$ since~$s_4(x)$ contracts~$\xi^{\otimes4}$. Its zero divisor is smooth by the fiber derivative in the chart~$a=1$ and by smoothness of the zeros of~$s_4$ at infinity. With~$q_L:\tot(L)\to\overline X$ the bundle map, the double cover is
\begin{equation*}
 Y=\{\ell\in\tot(L):\ell^{\otimes2}=f(q_L(\ell))\},\qquad
 p=q_L|_Y,\qquad K_Y=p^*(K_{\overline X}\otimes L)\simeq\cO_Y
\end{equation*}
by adjunction. Since~$p_*\cO_Y=\cO_{\overline X}\oplus K_{\overline X}$, rationality of~$\overline X$ and Serre duality give connectedness and~$H^1(Y,\cO_Y)=0$. On~$|s_4(x)\xi^4|<1$ the analytic square root of~$1+s_4(x)\xi^4$ equal to one along the zero section gives an open embedding into~$Y$. Scaling the fibers by a sufficiently small nonzero constant takes any compact subset into this neighborhood.

Finally, the Euler pairing with a length-$n$ sheaf~$E$ on~$X$ is defined even for a bundle~$U$ of rank~$r$ in the first argument. Indeed~$U^\vee\otimes E$ has finite support, so~$\chi_X(U,E)=\sum_j(-1)^j\dim\Ext^j_X(U,E)=\dim H^0(X,U^\vee\otimes E)=rn$. Thus the numerical class of~\cite[\S6.7]{JS} is~$n$ times the point class, since coherent sheaves on smooth quasi-projective~$X$ admit finite locally free resolutions. Conversely, for any properly supported sheaf~$G$ in this numerical class we have
\begin{equation*}
 P_{\pi_*G}(m)=e\big((\pi_*G)(mH)\big)
 =\chi_X\big(\pi^*\cO_S(-mH),G\big)=n \qquad (m\in\Z).
\end{equation*}
The Hilbert polynomial is constant, so~$\pi_*G$ has length~$n$. Since~$\pi$ is finite on the support, the same holds for~$G$. Thus the cited formulas count precisely the length-$n$ sheaves.
\end{proof}

\subsection{A simultaneous comparison of point stacks}
The identity for logarithmic coefficients holds at every weight vanishing on~$\delta$. For a comparison of stacks we keep the strict signs of a geometric weight on a finite box.

\begin{prop}\label{prop:open}
Fix irrational~$b$ in~\eqref{eq:pointweight}. For each integer~$L\ge1$ there is a weight~$\zeta:\Lambda_Q\to\R$ with~$\ker\zeta=\Z\delta$ such that
\begin{equation*}
 \cM_A^{\zeta,\ssm}(n\delta)=\cM_A^{\lambda_b,\ssm}(n\delta)
 \quad\text{inside }\cM_A(n\delta)
 \qquad(A\in\{R,\Jac\},\ 1\le n\le L)\,.
\end{equation*}
Their flags with weight-zero factors also agree.
\end{prop}
\begin{proof}
In~$\delta^\perp=\{\zeta\in\Hom(\Lambda_Q,\R):\zeta(\delta)=0\}$ impose the inequalities
\begin{equation*}
 \zeta(u)\lambda_b(u)>0
 \qquad\big(u\in[0,L\delta],\ \lambda_b(u)\ne0\big).
\end{equation*}
The box is finite, so these inequalities define an open neighborhood of~$\lambda_b$. The hyperplanes~$\zeta(u)=0$ for~$u\in\Lambda_Q\setminus\Q\delta$ are proper in~$\delta^\perp$. Their countable union has measure zero there. Choosing~$\zeta$ in the neighborhood outside this union, we obtain a weight that has the stated kernel and is a generic perturbation of the zero self-stability at each~$n\delta$.

Semistability means that all submodules have nonpositive weight at total weight zero. Thus~$\zeta$-semistability implies~$\lambda_b$-semistability. Conversely, a~$\lambda_b$-semistable module here has underlying~$R$-module~$\Psi Z$ by Lemma~\ref{lem:halves} and the restriction argument in Section~\ref{sec:points}. That restriction is itself semistable. A submodule of weight zero restricts to a semistable $R$-submodule. Its charge $a$ satisfies $h_a=br_a$. Irrationality of $b$ forces $r_a=h_a=0$. To identify the class, use semistability. By the interior slope argument in the proof of Lemma~\ref{lem:families}, the restricted submodule belongs to $\cV_0$. Lemma~\ref{lem:halves} therefore identifies its inverse image under $\Phi$ with $Z'[-1]$ for a sheaf $Z'$ of finite length $k$. Hence $a=-d([Z'])=k\delta$. Its new weight remains zero. Strictly negative weights stay negative. This proves the converse and the assertion for flags by testing each step. These are fiberwise conditions, so they give the same substacks over every base.
\end{proof}

\paragraph{What changes on the wall.}
Choose irrational~$b$ as in~\eqref{eq:pointweight} and let~$\zeta$ be the perturbation of Proposition~\ref{prop:open} for a fixed length bound~$L$. For~$1\le n\le L$ one has
\begin{equation*}
 C_{\cA}(n\delta,0)=C_{\cA}(n\delta,\lambda_b)=\bal_\zeta(n\delta;y)
\end{equation*}
by~\eqref{eq:centralcoef}. The weights~$\lambda_b$ and~$\zeta$ give the same semistable locus in this range. The zero weight already gives a larger locus at length one. Indeed, the direct sum~$\bigoplus_i\mathsf S_i^{\oplus\delta_i}$ of the vertex simples has dimension~$\delta$ and is semistable at weight zero. Since~$\lambda_b$ is nonzero, $\lambda_b(\delta)=0$ and every~$\delta_i>0$, some summand has positive weight under~$\lambda_b$ and destabilizes this module. Thus equality of the logarithmic coefficients in~\eqref{eq:qwall} need not preserve semistability.

\subsection{The support of the point contribution}\label{pointdiagonal}
Fix $n\ge1$ and let $\mathfrak S_n$ permute the factors of $X^n$. Let $\operatorname{Sym}^n X=X^n/\mathfrak S_n$ be the space of effective zero-cycles of length $n$. Use the support map and the small diagonal
\[
 \sigma_n:\Coh_n X\longrightarrow\operatorname{Sym}^n X,\qquad
 F\longmapsto\sum_x\operatorname{length}(F_x)x,\qquad
 \Delta_n:X\longrightarrow\operatorname{Sym}^n X,\quad x\longmapsto nx .
\]
Any finite set in $S$ lies in a Zariski open isomorphic to an open of $\mathbb A^2$. On the plane choose a line at infinity avoiding the set, and on the quadric choose one fiber of each ruling. In a blow-up first place the images and the center in such a chart. Choose a line through the center avoiding the other images and the finitely many specified exceptional directions. Removing its strict transform gives an open in a standard affine blow-up chart. This proves the assertion by induction. Trivializing $K_S$ by the coordinate two-form now places the support of any zero-cycle on $X$ in an open of $\mathbb A^3$. The corresponding opens of the symmetric power cover it. Shrinking to a principal open containing the support, we can take $A=\C[x,y,z,1/g]$ for a polynomial $g$ nonvanishing at the support points. For a family, the condition that the support lie in this chart is open on the base. Indeed, the part of the support outside the chart is closed and its image under the proper map to the base is closed.

On an affine open $\Spec A\subset X$ containing the support, a family over a base $B$ gives a rank-$n$ vector bundle $E$ on $B$ with an $A$-action. Polarizing the homogeneous polynomial $a\mapsto\det(a|_E)$ defines a linear map
\[
 (A^{\otimes n})^{\mathfrak S_n}\longrightarrow\Gamma(B,\cO_B),
 \qquad a^{\otimes n}\longmapsto\det(a|_E).
\]
Pure powers span in characteristic zero. Multiplicativity of the determinant on pure powers therefore makes this an algebra map. It commutes with base change and localization, giving $\sigma_n$ on families. On a principal open as above, trivialize $E$ locally on $B$ and let $A_1,A_2,A_3$ be the commuting matrices of multiplication by the three coordinates. On a geometric fiber the cycle $\sum_{i=1}^n(x_i,y_i,z_i)$ is characterized by
\[
 \det(\lambda I_n-u_1 A_1-u_2 A_2-u_3 A_3)
    =\prod_{i=1}^n(\lambda-u_1x_i-u_2y_i-u_3z_i)
\]
in independent variables $\lambda,u_1,u_2,u_3$, where $I_n$ is the identity matrix. This follows by simultaneous triangularization. Denote the rational Betti realization of $\varphi_{n[\cO_x]}$ by $\varphi_n^{\rm B}$.

\begin{prop}\label{pointperv}
For $n\ge1$ one has
\begin{equation}\label{diag}
 {}^pH^1\mathbf R(\sigma_n)_*\varphi_n^{\rm B}
       \simeq(\Delta_n)_*\Q_X[3].
\end{equation}
Its compactly supported Betti count is
\[
 \sum_{a\in\Z}t^a\dim\mathbb H_c^a
 \big(\operatorname{Sym}^n X,{}^pH^1\mathbf R(\sigma_n)_*\varphi_n^{\rm B}\big)
   =\Omega_{X,H}(n;y).
\]
\end{prop}
\begin{proof}

We explain the orientation in these coordinates. With a frame of the global sections of a length-$n$ sheaf on $\mathbb A^2$, the derived chart is the derived zero locus of $[A,B]=AB-BA$ on pairs of $n$ by $n$ matrices. Indeed the free associative differential graded algebra with generators $x,y$ in degree zero and $\epsilon$ in degree $-1$, with $d\epsilon=xy-yx$, resolves $\C[x,y]$. To see this, filter at fixed expanded word length by lexicographic order after replacing $\epsilon$ by $xy$, with $xy>yx$. In the associated graded, each occurrence of $xy$ may be marked by $\epsilon$. These occurrences cannot overlap. For a word with at least one occurrence the complex is a tensor product of two-term identity complexes, hence acyclic. The remaining words are the ordered monomials. Applying the derived representation functor, computed on this free resolution, gives the asserted equations. Changes of frame act by simultaneous conjugation.

The shifted cotangent construction of Section~\ref{sub:hall} on this chart gives the critical function
\[
 (A,B,C)\longmapsto\operatorname{tr}(C[A,B]).
\]
Here $C$ is dual to the equation by the trace pairing. It is the operator in the fiber direction, since the Koszul resolution of the diagonal for the two coordinates pairs its first and last terms by the chosen volume form. In fact the two-variable Koszul resolution computes $\Ext^2(F,F)$ as the cokernel of $(a,b)\mapsto[a,B]+[A,b]$ on pairs of endomorphisms of $\C^n$. Under the trace pairing its dual is $\{C:[C,A]=[C,B]=0\}=\End(F)$, precisely the possible fiber operators. The critical chart carries the cotangent orientation by~\cite[Lemmas~2.7, 2.19 and Propositions~4.7, 4.10]{Kin}. Indeed for the equation bundle $\mathcal E$ over the space $U$ of pairs, both orientation lines on the framed chart pull back $K_U\otimes\det\mathcal E$. This is the determinant of the cotangent complex of the derived zero locus and also the canonical line of the total space of $\mathcal E^\vee$. Make the comparison on the full affine chart $\mathbb A^3$ before restricting the support to a smaller open. Simultaneous scaling of the three matrices contracts the framed critical locus to the origin. The torsor of orientation comparisons is therefore trivial, and a trivialization is equivariant since $\GL_n$ is connected. Descent along the frame atlas removes the smooth shift $\dim\GL_n=n^2$. The Betti normalization on the quotient uses dimension $3n^2-n^2$.

We compare the targets of the two direct images. Let $M_n^{(3)}=\operatorname{Spec}\C[\operatorname{End}(\C^n)^3]^{\GL_n}$ be the affine quotient of all triples by simultaneous conjugation. Diagonal triples define a closed immersion
\[
 j_n:\operatorname{Sym}^n\mathbb A^3\longrightarrow M_n^{(3)}.
\]
Indeed, lift any $p\in\C[x,y,z]$ to a polynomial $\widetilde p$ in three noncommuting variables by ordering each monomial. The invariant $\det\widetilde p(A,B,C)$ restricts to $p^{\otimes n}$. These powers span the coordinate ring of the symmetric product by polarization, so the restriction is surjective. On the reduced critical locus simultaneous triangularization identifies semisimplification with $j_n\circ\sigma_n$. The functor $(j_n)_*$ is fully faithful and perverse exact. We may therefore compute on the symmetric product.

For this three-loop potential, the ordinary direct image formula~\cite[(21) and Theorem~5.1]{Dpoint} gives one generator $(\Delta_d)_*\Q_{\mathbb A^3}[3]$ in each length $d>0$, tensored with $\bigoplus_{k\ge0}\Q[-1-2k]$. Addition of cycles is finite. A product of $m$ generators with indices $k_1,\ldots,k_m$ occurs in perverse degree $m+2\sum_i k_i$. Degree one therefore requires $m=1$ and $k_1=0$. Restricting to cycles in the chart gives~\eqref{diag} locally. This proves that globally the left side is the pushforward of a rank-one local system shifted by three. The system is constant because $X$ retracts onto the simply connected surface $S$.

Finally $H_c^{a+3}(X,\Q)\simeq H^{a+1}(S,\Q)$ as vector spaces by the Thom isomorphism. The sum of their dimensions weighted by $t^a$ is $t^{-1}P(S;y)$, precisely~\eqref{eq:pointresult}.
\end{proof}

\section{The anticanonical count in all support dimensions}\label{sec:comparison}

The geometric comparisons of Sections~\ref{sec:sheaves}--\ref{sec:points} use weights adapted to subobjects. To apply Theorem~\ref{thm:quiver} we must show that a single perturbation preserves the logarithmic coefficients for the target charge and all its divisors.

\subsection{The coefficient at the root}
For the chosen row of the table in Section~\ref{sub:rec}, fix the thread~$T$, the twist and the sign. Use the lattice map~$\kappa:\K\to\Lambda_Q$ taking~$v$ to~$D$, given by
\begin{equation*}
 \kappa(u)=\varepsilon\,d_T(u(A)),\qquad
 (\varepsilon,A)=
 \begin{cases}
 (+1,0)&\text{in the window},\\
 (+1,-nH)&\text{for curves},\\
 (-1,0)&\text{for points and plane endpoints}.
 \end{cases}
\end{equation*}
The map is an isomorphism because each operation is invertible. In particular, $k\mid D$ if and only if~$k\mid v$, and the same map sends~$v/k$ to~$D/k$. For~$D>0$ take~$\omega$ from the same row. Admissibility at~$D$ implies admissibility at every~$D/k$ since~$B(u,D/k-u)=B(u,D-u)/k$.

\begin{proof}[Proof of Theorem~\ref{thm:B}]
In positive rank the window and the exceptional plane classes are covered by Proposition~\ref{prop:positive}. Inside the window a negative coordinate of~$d(v)$ gives the asserted vanishing. Otherwise~$D>0$ by injectivity. For the window case, the skew form vanishes on classes of the same reduced polynomial by~\eqref{eq:B}, so the substitution in~\eqref{eq:Bfactor} respects ordinary products. Moreover
\begin{equation*}
 -B(D,d(u))=r(v)\big(h(u)-\mu(v)r(u)\big)\,.
\end{equation*}
Hence~$\eta_{p(v)}$ refines~$\omega=-B(D,-)$. The weight~$\omega$ satisfies~\eqref{eq:admissible} by skew symmetry. Lemma~\ref{lem:trace} and~\eqref{eq:Bfactor} give the first equality of~\eqref{eq:root} using~\eqref{eq:sheaf}, since all divisors have the same reduced polynomial. At a plane endpoint the weight is again admissible and the last calculation of Section~\ref{sub:coverage} gives the coefficient.

For curves, Proposition~\ref{prop:curve} gives the first equality of~\eqref{eq:root} for~$D=D_n$ with~$\omega=\omega^{\rm cur}_{H,n}$, using the original box also for every divisor. If $a\in[0,D_n]$ and $\omega(a)=0$, then $c r_a=e_a+N_n(h_a-b r_a)\in\Q$ by~\eqref{eq:curveweight}. As $c$ is irrational and $r_a$ is integral, $r_a=0$. Since~$r_D=0$, equation~\eqref{eq:B} proves~\eqref{eq:admissible}.

For points, take~$D=n\delta$ and apply~\eqref{eq:pointroot}. Every complementary pairing vanishes, even for the zero weight.

This proves admissibility and the equality with~$C_{\cA}$ in~\eqref{eq:root} in each case. The second equality follows from~\eqref{eq:qwall}, with a single refinement~$\theta$ for all divisors. Expanding $\log I(\Gamma)=\sum_{k\ge1}\psi_k(\Log I(\Gamma))/k$ at $z^v$ and applying~\eqref{eq:sheaf} gives
\begin{equation*}
 \bal_{X,H}(v;y)=\sum_{k\mid v}\ell_k(y)\Omega_{X,H}(v/k;y^k).
\end{equation*}
Each~$v/k$ has the same reduced polynomial as~$v$. The cancellation in~\eqref{eq:cancel} now gives~\eqref{eq:invert} by~\eqref{eq:root} and~\eqref{eq:qinv}.

The charge of a positive-rank class has nonzero surface rank, including at the plane endpoint. A curve retains its positive degree under the twist by~$-nH$. Neither charge can lie on the point ray. Formula~\eqref{eq:trees} now follows from~\eqref{eq:qvertex}, using~$\omega$ in the tree sum. For points apply~\eqref{eq:qpoint}. Each terminal coefficient is regular at~$y=1$ by Theorem~\ref{thm:A} and~\eqref{eq:cover}, since~$\ell_k(1)=1/k^2$. Also~$[j]_{-1}=(-1)^{j-1}j$. Proposition~\ref{prop:integration} identifies the numerical invariant in positive dimension and Proposition~\ref{prop:points} does so for points.
\end{proof}

\paragraph{Choosing an integral weight for a fixed calculation.}
The real weights used in the proof can be replaced by integral ones for the purpose of computing~\eqref{eq:root}. To see this, first impose the conditions
\begin{equation*}
 \theta(D)=0,\qquad
 \theta(u)\omega(u)>0\quad(u\in[0,D],\ \omega(u)\ne0)
\end{equation*}
and avoid~$\theta(u)=0$ for every~$u\in[0,D]\setminus\Q D$. The resulting set is open and nonempty in the rational hyperplane~$D^\perp$. It contains a rational point, which can be scaled by a positive integer to give integral coordinates. This finite choice works simultaneously for all~$D/k$. In the tree calculation itself one can simply use~$\omega$ and the perturbation~\eqref{eq:epsilon}. No system of choices for all classes at once is needed.

\subsection{Point counts and the information lost in wall crossing}
Keep the irrational~$b$ of Section~\ref{sec:points} and let~$\zeta$ be the perturbation in Proposition~\ref{prop:open} with length bound at least two. The first two coefficients distinguish the integrated weight of the stack from its ordinary weight, and the rational normalization from the integer one.
\paragraph{Length one.}
The local stack is~$X\times B\GL_1$. Its ordinary weight and the coefficient in~\eqref{eq:center} are, respectively,
\begin{equation*}
 P(\Coh_1 X)=\frac{y^2P(S;y)}{y^2-1},\qquad
 [x^\delta]\pr_{\lambda_b}(\cA)=\frac{P(S;y)}{y^2-1}.
\end{equation*}
The first weight contains a factor~$y^2$ for the fiber of~$\pi$. Integration along this direction cancels it in the second expression. Multiplying the second coefficient by~$s$ gives~$-P(S;y)/y$. The weight~$\zeta$ gives the same stack and coefficient here. Even in this generic chamber the ordinary weight of the semistable Jacobian stack would give an incorrect answer in~\eqref{eq:qdt}.

\paragraph{Length two.}
The single terminal block of charge~$2\delta$ already includes the multiple cover. The split~$\delta+\delta$ contributes nothing. Thus
\begin{equation*}
 \bal_{X,H}(2;y)=-\frac{P(S;y)}y-\ell_2(y)\frac{P(S;y^2)}{y^2},\qquad
 \Omega_{X,H}(2;y)=-\frac{P(S;y)}y\,.
\end{equation*}
At~$y=1$ the rational value on the plane is~$-15/4$. For two copies of a plane line bundle, the endpoint charge is~$2\vct_3$. Its rational value at one is~$1/4$ and its integer normalization vanishes.

\paragraph{Why the point input is necessary.}
Fix a real weight~$\omega:\Lambda_Q\to\R$. Choose~$f(z)=\sum_{j\ge1}f_j(y)z^j$ with~$f_j(y)\in\Q(y)$. Multiply a series~$F$ of constant term one by~$\exp f(x^\delta)$. All nonconstant monomials of this factor are central, and their weights have the sign of~$\omega(\delta)$. They can therefore be absorbed into the corresponding sign factor of~$F$. In particular,
\begin{equation*}
 \log_\circ\pr_\omega\big(F\exp f(x^\delta)\big)=
 \log_\circ\pr_\omega(F)+
 \begin{cases}
 f(x^\delta)&\omega(\delta)=0,\\
 0&\omega(\delta)\ne0.
 \end{cases}
\end{equation*}
All logarithmic coefficients off the point ray are unchanged. On that ray, for~$\omega(\delta)=0$ the normalized coefficient of degree~$n\delta$ increases by~$s(y)\,[z^n]f(z)$ in every chamber. The wall jumps alone cannot recover the point values. Lemma~\ref{lem:pointseries} supplies the independent input in Theorem~\ref{thm:A}. The geometric comparison in Proposition~\ref{prop:points} does not assume its closed formula.

\section{The original stack at a general polarization}\label{win}
\subsection{Flags and the total-class normalization}
Fix a rational ample class $J$, scaled to be integral, and a class $v$ of positive support dimension. At $H=-K_S$ the Hall integral reduces to an ordinary logarithm. For a general $J$ the order of the factors can affect the integral. We distinguish the local Hall invariant from two operations on the surface series $I_{J,p}$ of Section~\ref{sub:ordered}.

Put $p=p_J(v)$. Define the flag stack $F_{\mathbf v,J}$ as in Section~\ref{par:hall} with $\Gamma_{J,p}$ and $\cM_{X,J}$ in place of $\Gamma$ and $\cM_{X,H}$. Use the same cotangent orientation~\eqref{eq:orientation}. Define $A_J(\mathbf v)$ by~\eqref{eq:flags}, replacing $M$ throughout by $m_v=-\chi_S(v,v)$ for the total class $v=\sum_i v_i$. With $\operatorname{size}_J(v)=r_v$ in positive rank and $\operatorname{size}_J(v)=J\cdot c_v$ in dimension one, set
\[
 \bal_{X,J}(v;y)
   =s(y)\sum_{\ell=1}^{\operatorname{size}_J(v)}\frac{(-1)^{\ell-1}}{\ell}
     \sum_{\substack{\mathbf v\in\Gamma_{J,p}^{\ell}\\\sum_i v_i=v}}A_J(\mathbf v).
\]
For the surface series use $z^u\circ z^w=t^{b(u,w)}z^{u+w}$ in $\log_\circ$. In $\Log$ use the same coefficients with ordinary multiplication $z^uz^w=z^{u+w}$ and $\psi_k(g(y)z^u)=g(y^k)z^{ku}$. The two surface coefficients and the local Hall count after multiple-cover inversion are
\begin{align}
 L_{S,J}(v;y)&=s(y)[z^v]\log_\circ I_{J,p},\qquad
 C_{S,J}(v;y)=s(y)[z^v]\Log I_{J,p},\label{LC}\\
 \ov_{X,J}(v;y)&=\sum_{k\mid v}\mu_{\rm ar}(k)\ell_k(y)\,\bal_{X,J}(v/k;y^k).\label{inverse}
\end{align}
The hat records inversion of the Hall count. On a primitive class $\ov_{X,J}(v;y)=\bal_{X,J}(v;y)$. On a nonsymmetric slice neither this inversion nor the plethystic logarithm of the ordinary series guarantees integrality.
We will compare both expressions with $\om_{S,J}$, which is defined by the stable closure in~\eqref{ic}.

\paragraph{Flag weights.}
Order the classes of the semistable successive factors $v_1,\ldots,v_n$ of a flag from subobject to quotient, all with reduced value $p$, and put $v=\sum_i v_i$. Write $F_{\mathbf v,J}$ for this stack of flags. For two factors the extension groupoid over $A,B$ has objects parametrized by $\Ext^1_S(B,A)$ and automorphisms $\Hom_S(B,A)$. Lemma~\ref{local} applies at each step. Stratifying by the ranks of the relative extension groups gives
\begin{align}
 P(F_{\mathbf v,J})&=q^{-\sum_{i<j}\chi_S(v_j,v_i)}\prod_i P(\cM_{S,J}(v_i)),\notag\\
 t^{\chi_S(v,v)}P(F_{\mathbf v,J})
 &=t^{\sum_{i<j} b(v_i,v_j)}\prod_i a_J(v_i).\label{flags}
\end{align}
This explains the sign of the product and fixes the normalization even for an odd skew pairing.
Lemma~\ref{local} identifies surface and local flags, including their subobjects and quotients.

With the cotangent orientation~\eqref{eq:orientation}, Section~\ref{sub:flags} identifies the local vanishing cycles on this open with $\mathbb L^{m_v/2}\otimes\mathbb D\Q_{\cM_{S,J}(v)}$. Indeed the surface stack is smooth of dimension $m_v$ by the obstruction vanishing, and the zero section identifies the two classical opens. Only the one-factor cotangent calculation is needed here. The vanishing of the virtual dimension of the derived flag stack used for~\eqref{eq:flagweight} need not hold for $J$. Pulling back exceptionally along the forgetful map preserves the dualizing complex. Hence removing $\mathbb L^{m_v/2}$ in~\eqref{eq:flags} gives
\[
 A_J(\mathbf v)=t^{-m_v}P(F_{\mathbf v,J}),\qquad
 \bal_{X,J}(v;y)=s(y)[z^v]\log_\circ I_{J,p}=L_{S,J}(v;y).
\]
To compare with~\eqref{eq:ptlog}, recall that $M=\sum_i m_{v_i}$. Bilinearity gives
\[
 m_v-M=-\sum_{i<j}\big(\chi_S(v_i,v_j)+\chi_S(v_j,v_i)\big)
 \equiv\sum_{i<j} b(v_i,v_j)\pmod{2}.
\]
If the difference is even, removing $\mathbb L^{M/2}$ and multiplying by $t^{-M}$ gives the same weight, since $t^2=q$. An odd difference would leave a half Tate twist. The difference is even on the $H$-slices, on the refined slices and for curves, where $b$ vanishes. In particular the two definitions agree for $J=H$. In every positive support dimension we obtain
\begin{equation}\label{eq:Hconsistency}
 \bal_{X,H}(v;y)=L_{S,H}(v;y),\qquad
 \ov_{X,H}(v;y)=C_{S,H}(v;y)=\Omega_{X,H}(v;y).
\end{equation}
For general $J$, one may now substitute $L_{S,J}$ for $\bal_{X,J}$ in~\eqref{inverse}. The example in Section~\ref{active} shows why the other equalities need a hypothesis.

For the numerical specialization, let $\mathcal J_{J,v}(y)$ denote the realization of the integral of the surface Hall logarithm as in Section~\ref{sub:specialization}, now with the equal-$p_J$ condition. The smooth linear stack of objects of this slice is open in each class and closed under sums and summands. Its bounded-size part is of finite type by the class bound in Section~\ref{sub:ordered} and Gieseker boundedness~\cite[Ch.~3]{HL}. Thus the no-pole argument of Section~\ref{sub:specialization} applies to the total-class integral~\cite[Theorem~4.1.6(i), (4.2.6.1) and (4.3.7.1)]{Bu}. It uses no symmetry of the Euler form. We get
\[
 L_{S,J}(v;y)=s(y)t^{-m_v}\mathcal J_{J,v}(y),\qquad
 L_{S,J}(v;1)=(-1)^{m_v}\lim_{y\to1}(1-y^2)\mathcal J_{J,v}(y).
\]
This specialization gives the generalized numerical invariant in that convention.

\subsection{The two-coordinate weight}
\begin{prop}\label{basewindow}
Let $J$ be rational ample. In the window~\eqref{window} at $p_0$ one has
\begin{equation}\label{middle}
 \pr_\eta(\cA)=1+\sum_{r_u>0,\ p_J(u)=p_0} a_J(u)x^{d(u)} .
\end{equation}
Omit zero coefficients. Every nonzero semistable sheaf in this window maps to a nonzero module, so its class satisfies $d(u)>0$. For $r_u>0$, $p_J(u)=p_0$ and $d(u)>0$, $\Phi$ followed by zero cut maps identifies the surface stack with the $\eta$-semistable stacks of $R$ and of $\Jac$ in degree $d(u)$.
The equivalences preserve stability and are exact on the categories at the specified value.
\end{prop}
\begin{proof}
We adapt the two hearts of Section~\ref{sec:tilt} to $J$. Let $\cF$ consist of torsion-free sheaves with all Harder--Narasimhan values at most $p_0$, and $\cT$ of sheaves whose torsion-free quotient has all values above $p_0$. Include zero in both. These give a torsion pair by Harder--Narasimhan truncation. Let $\cD$ be the tilted heart with coherent cohomology in degrees $-1,0$ belonging respectively to $\cF,\cT$. Let $\cB=\Phi^{-1}(R\text{-}\mathrm{mod})$. For $G\in\cF$ and $L\in\cT$ the endpoint bounds give
\[
 \Hom_S(T,G)=0,\qquad \Ext^2_S(T,L)=\Hom_S(L,T(K))^*=0 .
\]
Consequently $\cD$ has $\cB$-degrees $-1,0$, so $\cB$ has $\cD$-degrees $0,1$ by orthogonality. Truncation in $\cD$ gives a torsion pair in $\cB$ with parts
\[
 \mathcal U=\cB\cap\cD,\qquad \mathcal V=\cB\cap\cD[-1].
\]
Indeed in the truncation triangle the outer terms have respective $\cB$-degrees $[-1,0]$ and $[0,1]$. The middle term belongs to $\cB$, forcing both outer terms into $\cB$.

The weight $\eta d$ is nonnegative on $\cD$. Every nonzero torsion sheaf has strictly positive weight, including points by the second coordinate. Thus weight zero in $\cD$ consists of $G[1]$ for $G$ semistable at $p_0$, and zero. Both endpoint bounds put $G$ in $\cB$. Hence every nonzero $U\in\mathcal U$ has positive weight, while $\mathcal V$ has nonpositive weight and its zero part consists precisely of those $G$ and zero. Closure under subobjects of $\mathcal V$ identifies the semistable $R$-modules. The relative equivalence follows by the base-change argument of~Lemma~\ref{lem:families}, since both transforms have just one cohomology sheaf on each fiber.

For $V\in\mathcal V$ and $U\in\mathcal U$, duality and coherent truncation give
\[
 \Ext_R^2(V,U)^*=\Hom_S(H^0U,(H^0V)(K))=0 .
\]
In fact $H^0U\in\cT$ and $H^0V\in\cF$. Every nonzero subsheaf of $(H^0V)(K)$ has $J$-slope at most $\mu_0-J\cdot H$ by untwisting. No invariance of Gieseker order under twisting is needed. The extension stack for $U$ below $V$ therefore contributes $q^{-\chi_R(V,U)}$. Including the Euler powers gives precisely the twist in $\circ$. Indeed, for $a=\ddim U$ and $b'=\ddim V$,
\[
 t^{\chi_R(U,V)+\chi_R(V,U)}q^{-\chi_R(V,U)}
 =t^{\chi_R(U,V)-\chi_R(V,U)}=t^{-B(a,b')}.
\]
 The unique torsion filtration gives a positive factor followed by the series for $\mathcal V$. Splitting off the weight-zero terms on the left of the latter series gives~\eqref{middle} by uniqueness. Equivalently one multiplies by the inverse of its zero part on the left, leaving only strictly negative degrees and the unit. The derived equivalence preserves Euler forms. For a fixed module dimension the unique torsion subobject varies piecewise in families by the same incidence argument as in Section~\ref{sec:tilt}.

Finally, for a semistable $\Jac$-module restrict to $R$ and take its torsion submodule $U$ with quotient $V$. The differential of the relation map on upper right blocks has cokernel of dimension $\dim\Ext_R^2(V,U)$ by the arrow and relation complex~\eqref{eq:diff}. The cut maps annihilate its image under the trace pairing, since the trace of $W$ is linear in them. Surjectivity kills their lower left blocks. Thus $U$ is a $\Jac$-submodule and has to vanish. The resulting $R$-module $M$ comes from a semistable sheaf and $\Ext_R^2(M,M)=0$ by Lemma~\ref{local}. Now the full differential is surjective, hence locally split surjective in families. Its transpose kills only the zero cut maps, as required.
To check exactness, take a short exact sequence of semistables at the same value, allowing zero. The corresponding triangle has all three terms in the module heart, hence gives a short exact sequence there. In the other direction the inverse triangle has its terms in the coherent heart. On the Jacobian side restriction and extension by zero on the cut are exact on the identified subcategories. A weight-zero submodule of a semistable module and the corresponding quotient are both semistable of weight zero. Likewise a subsheaf of the same reduced polynomial in a semistable sheaf and its nonzero quotient are semistable of that polynomial. Thus the equivalence detects every proper subobject that prevents stability, in both directions.
\end{proof}

\section{Covering all positive-rank classes}\label{cover}
Choose an integral multiple of $J$ and continue to denote it by $J$. We prove that~\eqref{window} can be arranged for $p_0=p_J(v)$ using the collections of~Sections~\ref{sec:toric} and~\ref{sec:blocks}. In degrees one and two we first choose a blow-down adapted to $J$ as in~\eqref{standard}. A rotation moves the first term to the end with twist by $H$, or the last to the front with twist by $K$. Vertex labels are carried along under rotation. A common twist changes the equivalence and the coordinates $d$, leaving the sheaf being counted fixed.

\begin{lem}\label{interval}
Suppose the Picard rank $\rk\operatorname{NS}(S)$ is at least two. Put $h=J\cdot H$ and let $g>0$ generate $J\cdot\operatorname{Pic}(S)\subset\Z$. If $F_1,\ldots,F_l$ are the slope Harder--Narasimhan factors of $G$ in decreasing order, set $\mu_J^+(G)=\mu_J(F_1)$ and $\mu_J^-(G)=\mu_J(F_l)$. For a thread use the half-open interval
\[
 \left[\max_i\mu_J^+(T_i)-h,\ \min_i\mu_J^-(T_i)\right).
\]
If the union of these intervals for the chosen rotations contains a half-open interval of length $g$, common twists and these rotations give~\eqref{window} for every $p_0$.
\end{lem}
\begin{proof}
A twist translates slope intervals by any multiple of $g$. Only equality at the left endpoint needs attention. Choose a numerically nonzero integral class $M\perp J$, so $M^2<0$. Refine the slope filtrations of the lower endpoint bundles $T_i(K)$ by saturated slope-stable factors $G$. Twisting by $nM$ preserves slope stability and all slopes, and
\[
 \nu(G(nM))=\nu(G)+n\left(\frac{c_1(G)}{\rk G}+\frac H2\right)\cdot M+\frac{n^2M^2}{2}
 \longrightarrow-\infty .
\]
A subsheaf attaining the maximal slope intersects the filtration in pieces of slope at most that maximum. Their weighted average equals the maximum, hence every nonzero piece attains it. Each such piece has full rank in its stable factor and at most a zero-dimensional quotient. Its normalized Euler characteristic is bounded above by that of the factor. Thus all lower endpoint constants are strictly below $\nu_0$ for large $n$, while the upper slope bound stays strict.
\end{proof}

\paragraph{The anticanonical ray and the plane.}
For $J=\gamma H$ apply Proposition~\ref{prop:positive} at $(\mu_0/\gamma,\nu_0)$. The only classes missed by the specified threads are $v=r[\cO(a)]$ on $\PP^2$. The computation there gives $L_{S,J}=\ell_r(y)$ and $C_{S,J}=\mathbf1_{r=1}$. We now place these classes in a window as well.

Write $\PP^2=\PP V$ with $V=\C^3$, $U=T_{\PP^2}$ and $\Omega^1=U^\vee$ in this paragraph. Use the Euler sequence
\[
 0\longrightarrow\cO\longrightarrow V\otimes\cO(1)
 \longrightarrow U\longrightarrow0.
\]
It shows that $(\cO(1),U,\cO(2))$ generates the same category as the full Beilinson triple. The three backward Hom complexes vanish by the acyclicity of $\Omega^1(1)$, $\cO(-1)$ and $U(-2)$. To check exceptionality and the forward vanishings, extend the triple by $E_{i+3}=E_i(3)$. Besides line bundles $\cO(k)$ for $k\ge0$, the forward Hom bundles are
\[
 U(k)\ (k\ge-1),\qquad \Omega^1(k)\ (k\ge2),\qquad
 \mathcal{E}nd(U)(3n)\ (n\ge0).
\]
The Euler sequence and its dual give the positive-degree vanishings in the first two cases, using surjectivity of multiplication of homogeneous polynomials. For the last use
\[
 0\to\Omega^1(3n)\to V\otimes\Omega^1(3n+1)\to
 \mathcal{E}nd(U)(3n)\to0.
\]
For $n=0$, $\Omega^1(1)$ is acyclic and $H^1(\Omega^1)=\C$ is the only nonzero cohomology of $\Omega^1$, so $U$ is exceptional. For $n>0$ both terms on the left have no higher cohomology. Cyclically moving the first term to the end with twist by $3$ preserves full exceptionality by Serre duality. Indeed the new right orthogonal is zero, since an object right orthogonal to the last two old terms lies in the subcategory generated by the first, and $\Ext^2(E_1(3),E_1)=\C$ excludes any nonzero sum of its shifts. Thus we have a geometric helix.

The bundle $U$ is slope stable. A destabilizing rank-one subsheaf would give a section of $U(-k)$ for $k\ge2$ after taking double duals, contrary to the Euler sequence. In units of the line class, the slopes after twisting by $a$ are $a+1,a+3/2,a+2$. Subtracting three from the largest gives $a-1<a<a+1$, as required by~\eqref{window}. Only $H^1(\PP^2,\Omega^1_{\PP^2})\simeq\C$ contributes to $\Phi(\cO(a))$. Thus $\ddim\Phi(\cO(a))=\vct_2$ and $d_T(r[\cO(a)])=r\vct_2$. Section~\ref{model:tangent} gives the arrows and relations.

For the rest of this section assume $J$ is off the anticanonical ray.

\paragraph{Threads of line bundles.}
A smooth del Pezzo surface is the plane, the quadric~$\PP^1\times\PP^1$ or a blow-up of the plane at distinct points with~$H$ ample~\cite[\S3.5]{KN}. \phantomsection\label{par:marking}For ordered centers~$p^{\rm ctr}_1,\ldots,p^{\rm ctr}_m$, $1\le m\le8$, use the marking
\begin{equation*}
 \sigma:S_m=\operatorname{Bl}_{p^{\rm ctr}_1,\ldots,p^{\rm ctr}_m}\PP^2\longrightarrow\PP^2,\qquad
 l=\sigma^*[\text{line}],\quad L_i=\sigma^{-1}(p^{\rm ctr}_i)\simeq\PP^1\,.
\end{equation*}
Use~$l$ also for the plane line class. On~$S_m$,
\begin{equation*}
 K=-3l+\sum_{i=1}^m L_i,\qquad l^2=1,\qquad l\cdot L_i=0,\qquad
 L_i\cdot L_j=-\mathbf1_{i=j},\qquad d_S=9-m\,.
\end{equation*}
On the quadric use $\cO(a,b)=\pi_1^*\cO_{\PP^1}(a)\otimes\pi_2^*\cO_{\PP^1}(b)$ for the two projections $\pi_i$, with $H=(2,2)$ and $(a,b)\cdot(c,d)=ad+bc$. On $\PP^1\times\PP^1$ and $S_m$ for $m=1,2,3,5,6$, take the displayed line bundle threads $T_i=\cO(A_i)$ in~Sections~\ref{sec:toric} and~\ref{sec:blocks}. Their $H$-degrees have spread strictly smaller than $H^2$. For $D=H+A_i-A_j$ we have
\[
 H\cdot D>0,\qquad e(\cO(D))=e(\cO(A_i-A_j))+H\cdot D>0 .
\]
Indeed the first Euler characteristic on the right is nonnegative by strength. Also $H^2(S,\cO(D))=0$ by duality. Thus $D$ is nonzero effective, so $J\cdot D\ge g$. All summand degrees have spread at most $h-g$, as needed.

\paragraph{Degree five.}
In the $S_4$ thread of Section~\ref{sec:blocks} the rank-two term is an extension of $\cO(l)$ by $\cO(H-l)$. All line factors have class
\[
 0,\quad l,\quad H-l,\quad H-l+L_i \quad(1\le i\le4).
\]
For each such $C$, both $C$ and $H-C$ are effective and $H-C\ne0$, using conics through the four centers and lines through a center. The slope factors therefore lie in $[0,h-g]$.

\paragraph{A choice of marking in degrees two and one.}
For $m=7,8$ write $\sigma:S_m\to\PP^2$ for a blow-down and choose it so that
\begin{equation}\label{standard}
 J=a l-\sum_{i=1}^m b_i L_i,\qquad
 b_1\ge\cdots\ge b_m>0,\qquad a\ge b_1+b_2+b_3 .
\end{equation}
Indeed, order the centers and, if the last inequality fails, use the quadratic transformation at the first three. It replaces $l$ by $2l-L_1-L_2-L_3$ and the first three exceptional curves by the strict transforms of the three joining lines. These curves and the remaining exceptional curves are disjoint and contract to another plane marking. The new $a$ is a smaller positive integer, so the process stops. Set
\[
 h=3a-\sum_i b_i,\qquad x=a-h,\qquad V=\sigma^*T_{\PP^2}(-1).
\]
Here $T_{\PP^2}(-1)$ is twisted before pullback. The Euler sequence yields
\begin{equation}\label{V}
 0\longrightarrow\cO(L_1)\longrightarrow V\longrightarrow\cO(l-L_1)\longrightarrow0 .
\end{equation}
The vector representing the first center defines a section on the plane vanishing simply at that center alone. After pullback and division by its exceptional divisor the section is nowhere zero. The determinant gives the quotient in~\eqref{V}.

\paragraph{Degree two.}
Let $\cU_7$ be the middle term of the unique nonsplit extension of $\cO(l+K)$ by $\cO$ up to isomorphism (Section~\ref{model:2}). Move the initial rank-two term of the $S_7$ thread to the end. The result is
\[
 \big(V,\{\cO(l-L_i)\}_{i=1}^7,\cO(H),\cU_7(H)\big),
 \qquad 0\to\cO(H)\to \cU_7(H)\to\cO(l)\to0 .
\]
By~\eqref{standard}, $h\ge2b_1$, $a-b_1\ge2b_7$ and $x\le b_7$. The equality $x=b_1$ forces all $b_i$ equal and $a=3b_1$, excluded here. The degrees of all line factors thus lie between $\min(b_1,a-b_1,h)$ and $\max(a,h)$, with spread strictly less than $h$. These degrees are multiples of $g$, giving the desired gap.

\paragraph{Degree one.}
Write $\cU_8,\cV_8$ for the first two terms of the $S_8$ thread. Both have rank three. The first requires a separate slope estimate. From Section~\ref{sec:blocks} we have
\begin{align*}
 &\big(\cU_8,\cV_8,\cO(-H),\{\cO(-L_i)\}_{i=1}^8\big),\\
 &0\to\cO(H)^{\oplus2}\to \cU_8^\vee\to\cO(l)\to0,
 \qquad 0\to\cO(H)\to \cV_8^\vee\to V\to0 .
\end{align*}
Here $\vee$ denotes bundle duality. The second sequence uses $V^\vee(l)\simeq V$ since $V$ has rank two and determinant $\cO(l)$. Choose the two components of the first extension to be a basis of $\Ext^1(\cO(l),\cO(H))=H^1(S,\cO(H-l))\simeq\C^2$ as in Section~\ref{model:1}. A change of basis acts by an automorphism of $\cO(H)^{\oplus2}$. We have $h\ge b_1$ and $x\le b_7+b_8$ from~\eqref{standard}. If $b_7>b_8$, first move $\cO(-L_8)$ to the front as $\cO(-H-L_8)$. Otherwise keep the displayed order.

Apart from $\cU_8^\vee$, all dual bundles have line factors of degrees in
\begin{equation}\label{band}
 [b_7,h+b_7-g].
\end{equation}
For~\eqref{V} use $a-b_1\ge b_2+b_3$ and $a-b_1<h+b_7$. Equality in the latter bound would force $b_1=b_8$ and $a=3b_1$. The rotated line has dual degree $h+b_8\le h+b_7-g$ when the rotation is used.

\begin{lem}\label{rankthree}
For $U=\cU_8^\vee$ one has
\[
 \mu_J^-(U)\ge\min(h,a),\qquad
 \mu_J^+(U)\le\max\left(h,\ h+\frac{x-b_8}{2},\ h+\frac x3\right).
\]
Only the whole bundle is needed for the last term in the maximum.
\end{lem}
\begin{proof}
The extension gives the lower bound. Consider a saturated proper subsheaf of positive rank. If it lies in $\cO(H)^{\oplus2}$ its slope is at most $h$. Otherwise its image in $\cO(l)$ is $\mathcal I_Z(l-D)$ with $Z$ finite and $D$ effective, possibly zero. Recall that $N$ is nef if $N\cdot C\ge0$ for every integral curve $C$. We use the nef class
\begin{align*}
 N&=J-b_7H-(b_7-b_8)L_8\\
 &=(a-b_1-b_2-b_3)l+(b_1-b_2)(l-L_1)+(b_2-b_3)(2l-L_1-L_2)\\
 &\hspace{1.7em}+\sum_{j=3}^6(b_j-b_{j+1})\left(3l-\sum_{i=1}^j L_i\right).
\end{align*}
The summands are nonnegative combinations of pullbacks of lines, pencils and anticanonical classes on smaller blow-ups. For every irreducible curve $C\ne L_8$, $J\cdot C\ge b_7 H\cdot C$, while $J\cdot L_8=b_8$.

In rank two the kernel in $\cO(H)^{\oplus2}$ has first Chern class $H-D'$ for some effective $D'$. If $D=D'=0$, away from finitely many points this kernel is a constant copy of $\cO(H)$. Dividing by that copy splits the remaining extension there. The splitting extends across the omitted points by local freeness on the smooth surface, contradicting independence of the two classes. Hence $J\cdot(D+D')\ge b_8$, giving the second bound in the maximum.

In rank one, $H$-slope stability of the exceptional bundle $U$ from Section~\ref{sec:rotation} gives $3-H\cdot D<5/3$, hence $H\cdot D\ge2$. If $D$ has a component other than $L_8$, the preceding estimates give $J\cdot D\ge b_7+b_8\ge x$. This gives the bound $h$. For $D=mL_8$ a lift of $\mathcal I_Z(l-D)$ extends to $\cO(l-D)$ by local freeness of $U$. It would kill both extension classes under
\[
 H^1(S,\cO(H-l))\longrightarrow H^1(S,\cO(H-l+mL_8)).
\]
At the $j$th addition of $L_8$ the restriction has degree $1-j$ on $\PP^1$. The first kernel has dimension at most one and subsequent kernels vanish. This rules out a lift. Finally $\mu_J(U)=h+x/3$.
\end{proof}

For a bundle $G$ we have $\mu_J^\pm(G^\vee)=-\mu_J^\mp(G)$ by dualizing the slope filtration away from codimension two. If $\mu_J^+(U)\le h+b_7-g$, all dual slopes lie in~\eqref{band}, giving the interval $[-h-b_7,-h-b_7+g)$ for the original bundles. Otherwise
\begin{equation}\label{exceptions}
 (b_7,b_8,x)/g\in\{(1,1,1),(1,1,2),(2,2,4)\}.
\end{equation}
Indeed $(x-b_8)/2\le b_7/2$ and $x/3\le2b_7/3$ suffice for $b_7\ge3g$. For $b_7=2g$ only $x>3g$ can fail, and for $b_7=g$ failure requires $x>0$. In~\eqref{exceptions}, $c_*=x/3$ lies strictly between $b_7-g$ and $b_7$. The proper-subsheaf bounds in Lemma~\ref{rankthree} are strictly below $h+c_*$, so $U$ is slope stable. As $b_7=b_8$, the thread still begins with $\cU_8$. Before and after moving $\cU_8$ to the end the intervals contain, respectively,
\[
 [-h-b_7,-h-c_*),\qquad [-h-c_*,-h-b_7+g).
\]
Indeed the dual of the moved term has slope $c_*$. Their union has length $g$. Lemma~\ref{interval} completes the proof of coverage.

\section{A refinement with symmetric Euler form}\label{refinement}

\subsection{The abelian category and its moduli}
Work in positive rank. Let $\mathcal E_p$ consist of zero and the $J$-semistable sheaves with $p_J=p$. This is a finite-length abelian category. Indeed the image of any nonzero map has reduced polynomial at least $p$ as a quotient and at most $p$ as a subsheaf. A torsion defect in its saturation would raise that polynomial. The kernel and cokernel of positive rank have value $p$ and inherit semistability. Extensions stay in the category and a proper subobject has strictly smaller rank. Its simple objects are the $J$-stable sheaves. In $\mathcal E_p$ the secondary test is slope semistability for $-\mu_H$. Harder--Narasimhan filtrations exist by taking a maximal-slope subobject of maximal rank and iterating on the quotient. The finite class bound in Section~\ref{sub:ordered} ensures the maximum exists.

For $A,B\in\mathcal E_p$,
\begin{equation}\label{ext}
 \Ext^2_S(B,A)=\Hom_S(A,B(K_S))^*=0 .
\end{equation}
Indeed the two sheaves are $J$-slope semistable of the same slope, and tensoring by $K_S$ lowers slope by $J\cdot H>0$. Thus the semistable stacks are smooth of dimension $m_v$ in class $v$, by the deformation theory of sheaves. At a stable point the automorphism group is $\Gm=\GL_1$, so the stable moduli space is smooth of dimension $D_v$.

\begin{lem}\label{git}
The refined semistable locus is open in $\cM_{S,J}(v)$ and has a good moduli space projective over $M_J(v)$. Its closed points correspond to polystable objects for the refined test. The induced map $f_v$ is an isomorphism over $M_J^\st(v)$.
\end{lem}
\begin{proof}
For comparison with the projective construction of~\cite[\S8]{Zow}, we give the relative argument and fix its sign. Let $r=r_v$, $a=\mu_H(v)$ and fix a point $x\in S$. In $K_0(\dS)\otimes\Q$ the virtual class
\[
 A_a=[\cO(H)]-[\cO]-(H^2+a)[\cO_x]
\]
satisfies $e(F\otimes^{\mathbf L} A_a)=h(F)-a\rk F$ by Riemann--Roch. Clear denominators by a positive integer $N$. Use the determinant of cohomology line bundle $\mathcal L$ for the universal sheaf tensored with $NA_a$ on the stack. Scalars have weight zero on this line.

In the usual Quot presentation of the Gieseker stack~\cite[Ch.~4]{HL}, work over an affine open of $M_J(v)$. The presentation there is $[U/G]$ for an affine $U$ and a general linear group $G$, since the quotient map from the parameter space is affine. Choose the Quot twist large enough also for all possible equal-$p$ subquotients of rank at most $r$. This uses boundedness in finitely many classes. For relative GIT use the projective identity morphism of the affine scheme $U$ with the pullback of $\mathcal L$, which is ample there. The relative quotient is defined by
\[
 \mathcal R(\mathcal L)=\bigoplus_{d\ge0}(\rho_{J,v})_*(\mathcal L^{\otimes d}),\qquad
 M_\xi(v)=\operatorname{Proj}_{M_J(v)}\mathcal R(\mathcal L) .
\]
On each affine open the sections of $\mathcal R(\mathcal L)$ form the invariant section algebra. Finite generation and projectivity follow from reductive GIT~\cite[Prop.~2.6]{GHH}. The algebras glue by restriction, so one Veronese over a finite affine cover gives a projective map.

We specify the sign of the numerical criterion. For a one-parameter subgroup having a limit in $U$, write $t_0^w$ for its action on the fiber of $\mathcal L$ at that limit. The corresponding weight on the dual line, where we take a nonzero lift, is $-w$. Its negative is the numerical function in~\cite[Def.~3.1, Thm.~3.3 and Lemma~5.3]{GHH}. Hence semistability requires $w\ge0$ for every such subgroup. For $w<0$ the lift tends to the zero section~\cite[Prop.~4.2]{GHH}. The Rees construction identifies these degenerations with weighted filtrations, the subobjects having the higher weights~\cite[Prop.~3.8]{GFZ}. The limit lies in the Gieseker open precisely when the nonzero graded factors are in $\mathcal E_p$. Conversely, for a filtration by subobjects in $\mathcal E_p$, the filtration on sections at the chosen twist realizes its split limit in the Quot presentation.

For a filtration $0=F_0\subset\cdots\subset F_n=F$ with successive weights $w_1>\cdots>w_n$ the actual exponent is
\[
 w=N\sum_{i<n}(w_i-w_{i+1})\big(h(F_i)-a\rk F_i\big).
\]
This follows by additivity and the vanishing of the total weight functional on $F$. Two-step filtrations now give exactly~\eqref{weights}, and their inequalities imply all the others.

A refined Jordan--H\"older filtration degenerates to its graded object with weight zero. Such a direct sum of refined stable objects has closed orbit in the semistable locus. Indeed on an affine chart cut out by a nonvanishing invariant section, a degeneration to a different closed orbit would be detected by a one-parameter subgroup. Its weight must be zero since the section is nonzero at the limit. All the steps then have the same refined value and split in the polystable object. This contradicts the change of orbit.

Let $U^{\rm s}=M_J^\st(v)$. Every object over $U^{\rm s}$ is $J$-stable. It is also $\xi_J$-stable, since no proper nonzero subobject has the same $p_J$. Hence the two open substacks
\[
 \rho_{J,v}^{-1}(U^{\rm s})=\rho_{\xi,v}^{-1}\big(f_v^{-1}(U^{\rm s})\big)
\]
coincide. Both restrictions are good moduli maps, so uniqueness of the good moduli space identifies $f_v^{-1}(U^{\rm s})$ with $U^{\rm s}$.
\end{proof}

\subsection{The local meaning of the refined series}\label{refinedflags}
We identify the two logarithms in~\eqref{xidt} before using intersection cohomology. Fix $p=p_J(v)$, $a=\mu_H(v)$ and $r_v>0$. The fixed-value category is
\[
 \mathcal E_{p,a}=\{0\}\cup
 \{F\in\mathcal E_p\setminus\{0\}:\mu_H(F)=a,\
      \mu_H(G)\ge a\text{ for all }0\ne G\subset F\text{ in }\mathcal E_p\}.
\]
It is abelian and closed under extensions. For a map in this category its image has $\mu_H$ at most $a$ as a quotient and at least $a$ as a subobject. Additivity then gives the value $a$ on the nonzero kernel and cokernel, and testing subobjects or their inverse images proves their semistability. In an extension one intersects with the subobject and projects to the quotient to obtain the same test.

Let $\mathbf u=(u_1,\ldots,u_l)$ be a list of positive-rank classes of value $(p,-a)$ for $\xi_J$, with sum $v$. Denote by $F_{\mathbf u,\xi}$ the stack of flags on $X$ with refined semistable quotients of these classes, in subobject-first order. Let $A_\xi(\mathbf u)$ be~\eqref{eq:flags} for this stack, using $m_v$ in place of $M$ throughout. Every refined semistable object is $J$-semistable. Lemma~\ref{local} identifies these local objects in families with their pushforwards on $S$, since the canonical-direction field is zero. The same holds for their flags. The conditions on the quotients are open by Lemma~\ref{git}. In particular the one-factor vanishing-cycle calculation of Section~\ref{win} restricts to this open. By~\eqref{flags} and $b(u_i,u_j)=0$,
\begin{equation}\label{refinedflag}
 A_\xi(\mathbf u)=t^{-m_v}P(F_{\mathbf u,\xi})
       =\prod_{i=1}^l t^{-m_{u_i}}P(\cM_{S,\xi}(u_i)).
\end{equation}
Thus $I_{\xi,p,a}$ is the local one-factor series. Summing~\eqref{refinedflag} with the Hall logarithm coefficients $(-1)^{l-1}/l$ and multiplying by $s(y)$ gives $\bal_{X,\xi_J}$, and cover inversion gives $\Omega_{X,\xi_J}$. This also proves $\Omega_{X,\xi_H}=\Omega_{X,H}$ in positive rank, since imposing $\mu_H=a$ is then redundant.

\subsection{The contribution of each refined slope}
Fix $(p,a)$ and take the union $\mathfrak N$ of the refined stacks with these values, including the zero object. Write $\rho$ for the map to the disjoint union of their good moduli spaces. The category of objects with these values is abelian by the slope argument inside $\mathcal E_p$. Its Euler form is symmetric since $h_u=a r_u$. We now verify the remaining hypotheses of the smooth linear stack theorem of Bu, Davison, Ib\'a\~nez N\'u\~nez, Kinjo and P\u{a}durariu~\cite[Thm.~10.2.7]{Sym}.

We check hypotheses (i)--(iii) and (v) of~\cite[\S\S10.2.2--10.2.3]{Sym}. Let $\operatorname{Perf}(S)$ be the differential graded category of perfect complexes on $S$. We have an open substack of its stack of objects, since sheaves form an open and the conditions are open in each numerical class. It is closed under direct sums and summands, with affine diagonal, quasi-compact components and a good moduli space by Lemma~\ref{git}. The zero object is an open and closed component. The direct sum map is quasi-compact. In bounded total rank only finitely many classes occur, and decompositions of a family are described by idempotents in its relative endomorphisms. The Euler pairing comes from $S$. For closed objects the dimensions of Hom in the two directions agree by polystability. Together with~\eqref{ext} and symmetry of $\chi_S$, this gives equal dimensions of $\Ext^1$ in the two directions. Thus the tangent representations at closed points satisfy the required orthogonality condition by~\cite[\S10.2.3]{Sym}. No assertion about symmetry of Hom for arbitrary extensions is needed.

On each nonzero connected component the stack is smooth and irreducible, so its good moduli space is irreducible. The map after removing the scalar $\Gm$ is generically quasi-finite over the target exactly on components containing stable objects. Indeed on that dense open the stack is a gerbe banded by the scalar group. Rigidification, which quotients each automorphism group by these scalars, gives an isomorphism there. Without stable objects each closed polystable object retains a positive-dimensional stabilizer. Thus the rank-one BPS summands in~\cite[Thm.~10.2.7]{Sym} are precisely the intersection complexes of the stable closures, summed over these components. Here rank one refers to the scalar grading in that theorem, independently of the sheaf rank.

\begin{prop}\label{sym}
For the fixed refined value,
\begin{equation}\label{exp}
 I_{\xi,p,a}=\Exp\left(\sum_{p_J(u)=p,\ \mu_H(u)=a}
                \frac{\om_{S,\xi_J}(u;y)}{s(y)}z^u\right).
\end{equation}
In class $v$, with $\rho_{\xi,v}:\cM_{S,\xi}(v)\to M_\xi(v)$, one also has the direct summand
\begin{equation}\label{summand}
 \IC_{Y_\xi(v)}[1]\quad\text{in}\quad
 \mathbf R(\rho_{\xi,v})_!\Q_{\cM_{S,\xi}(v)}[m_v]
\end{equation}
after passage to rational constructible complexes.
\end{prop}
\begin{proof}
The cited theorem expresses the ordinary direct image of the normalized stack intersection complex as the symmetric algebra, for direct sum, on the normalized intersection complexes just described tensored with the virtual cohomology of $B\Gm$. The symmetrizer is the ordinary Koszul one~\cite[\S10.2.6]{Sym}. The Tate complex is $\mathbb L=\Q(-1)[-2]$. We use the half Tate convention of that theorem. Before dualizing, the virtual factor is $\mathbb L^{1/2}\otimes H^*(B\Gm)$, with underlying complex $\bigoplus_{k\ge0}\Q[-1-2k]$ after forgetting weights. Taking its $k=0$ term in symmetric degree one gives $\IC_{Y_\xi(v)}[-1]$ in $\mathbf R(\rho_{\xi,v})_*\Q[m_v]$. Verdier duality gives~\eqref{summand}. The perverse intersection complex is self-dual.

For the series, dualize and take compactly supported cohomology. A smooth stack of dimension $m_v$ contributes $t^{-m_v}P(\cM_{S,\xi}(v))$. The normalized intersection factor gives $t^{-D_v}\IP(Y_\xi(v);y)$ by projective purity. The dual virtual scalar factor contributes
\[
 t^{-1}\sum_{k\ge0}y^{-2k}=\frac{t}{q-1}=\frac1{s(y)} .
\]
These computations can be made with ordinary Tate powers after removing a common normalization in each total class. For $v=\sum_i u_i$ the difference $m_v-\sum_i m_{u_i}=-2\sum_{i<j}\chi_S(u_i,u_j)$ is even on this slice. The shifts retain their Koszul parity. A generator of weight $j$ and even parity gives $(1-y^j z^u)^{-1}$, and one of odd parity gives $1-y^j z^u$ in the alternating series. Thus the symmetric algebra gives precisely~\eqref{exp}, with substitution $y\mapsto y^k$ on the signed coefficients. All weight expansions are taken at infinity and agree with the stated rational functions.
\end{proof}

Taking $s(y)[z^v]\Log$ of~\eqref{exp} and using~\eqref{xidt} gives
\begin{equation}\label{symcount}
 \Omega_{X,\xi_J}(v;y)=\om_{S,\xi_J}(v;y).
\end{equation}
Only the refined moduli space enters this identity.

\subsection{The local vanishing cycles and the stable open}\label{sub:perv}
We spell out the Betti normalization because forgetting the order of the factors can change the answer even in a primitive class. For positive support dimension, identify the two classical stacks by Lemma~\ref{local}. Smoothness and the cotangent orientation give
\[
 \varphi_v=\mathbb L^{m_v/2}\otimes\mathbb D\Q
          =\mathbb L^{-m_v/2}\otimes\Q,\qquad
 \varphi_v^{\rm B}=\Q[m_v].
\]
Here the Betti complex forgets the Tate grading and monodromy, with $\mathbb L^{1/2}$ contributing the shift $[-1]$. Thus the direct image in~\eqref{perv} uses exactly the local DT complex on each indicated open. This is the Betti operation corresponding to perverse degree zero after tensoring by $\mathbb L^{-1/2}$ in~\cite[\S2.6, before (9)]{Dav}. The symmetric hypotheses there matter for the interpretation of the result.
Over the stable open the stack is a $\Gm$-gerbe, locally a product with $B\Gm$. Since its cohomology starts with the constant line in degree zero and $m_v=D_v-1$, we have
\[
 j_{\sigma,v}^*\mathcal P_\sigma(v)=\Q[D_v],\qquad
 (j_{\sigma,v})_{!*}j_{\sigma,v}^*\mathcal P_\sigma(v)=\IC_{Y_\sigma(v)}.
\]
The symbol $j_{!*}$ denotes the intermediate extension characterized in Section~\ref{setup}. For a refined slice the direct sum maps of good moduli spaces in fixed classes are finite. They are proper by projectivity and each fiber has only finitely many ways to allocate the stable factors of a fixed polystable object. Finite pushforward is perverse exact. In the ordinary direct image used in Proposition~\ref{sym}, symmetric degree $k$ therefore starts in perverse degree $k$, by the shifts $[-1-2i]$ of the scalar factor. For $v\ne0$ the unit contributes nothing. The only term contributing to $\mathcal P^1_\xi(v)$ in~\eqref{perv} has symmetric degree $k=1$ and scalar index $i=0$. Thus
\[
 \mathcal P_\xi(v)\simeq\IC_{Y_\xi(v)}.
\]
The same argument applies directly to an original slice on which the Euler form is symmetric. Section~\ref{sharp} exhibits an asymmetric slice where $\mathcal P_J(v)\not\simeq\IC_{Y_J(v)}$.

\section{The refinement map and its fibers}\label{transport}
\subsection{Strict support over the polystable strata}
We prove~\eqref{push} and~\eqref{geometriccount} of Theorem~\ref{icmap}. The key point is to bound compactly supported cohomology on the \emph{stack} fiber. The source of $f_v$ may be singular. In this proof write $m=m_v$, $D_v=m_v+1$ for the dimension parameter, $d$ for a stratum bound, and $g=f_v\circ\rho_{\xi,v}$.

Fix a closed point $x\in M_J(v)$ represented by $\bigoplus_{\ell=1}^k S_\ell^{n_\ell}$ for pairwise nonisomorphic $J$-stable sheaves $S_\ell$. Put
\[
 n=\sum_\ell n_\ell,\quad d_\ell=1-\chi_S(S_\ell,S_\ell),\quad d=\sum_\ell d_\ell .
\]
The locus of this numerical type has dimension at most $d$. It is covered by images of the products of the corresponding stable moduli spaces, with diagonals removed for repeated classes. Each $d_\ell$ is nonnegative by~\eqref{ext}. There are only finitely many types. We may refine them by a constructibility stratification.

List the stable factors with repetitions in an order $v_1,\ldots,v_n$, subobject first, where $v_i$ denotes the numerical class of the factor. The stack of flags with those fixed isomorphism classes has dimension
\begin{equation}\label{flagdim}
 -n-\sum_{i<j}\chi_S(v_j,v_i).
\end{equation}
Each factor contributes $B\Gm$, of dimension $-1$. Each successive extension contributes $\dim\Ext^1-\dim\Hom$ with the quotient in the first slot. Equation~\eqref{ext} identifies this difference with the negative Euler form. One can stratify by the ranks of the relative extension groups. Forgetting the flags is representable, since the flags in a fixed sheaf form a locus in an iterated Quot scheme. Restrict to flags whose total object is refined semistable. The resulting maps for the finitely many orders are jointly surjective on geometric points of $g^{-1}(x)$, since every such object admits a $J$-Jordan--H\"older filtration. Thus the maximum of~\eqref{flagdim} over the occurring orders bounds the fiber dimension from above.

Let $r_i=r_{v_i}$ and $P_j=\sum_{i\le j}(h_{v_i}-\mu_H(v)r_i)$. For $p=p_J(v)$ every prefix is a subobject in $\mathcal E_p$ of a $\xi$-semistable total object. Thus~\eqref{weights} gives $P_j\ge0$ for every occurring order. As $P_n=0$, summation by parts gives
\begin{equation}\label{skewsum}
 \sum_{i<j}b(v_i,v_j)=-\sum_{j<n}(r_j+r_{j+1})P_j\le0 .
\end{equation}
Indeed the coefficient of $P_i-P_{i-1}$ on the left is $\sum_{k<i}r_k-\sum_{k>i}r_k$, taking $P_0=0$. This is where the sign of the last coordinate of~\eqref{weights} enters. For a nonempty fiber choose an occurring order maximizing~\eqref{flagdim}. For $a_x=\dim g^{-1}(x)$ we obtain
\begin{align}
 2a_x+2-D_v
 &\le 1-2n+\sum_i\chi_S(v_i,v_i)+\sum_{i<j}b(v_i,v_j)\notag\\
 &\le 1-n-\sum_\ell n_\ell d_\ell\le 1-n-d. \label{gap}
\end{align}
The final bound is independent of the chosen order. An empty fiber contributes nothing.

For a finite type Artin stack $Z$ of dimension $a$ here, $H_c^i(Z,\Q)=0$ for $i>2a$, including negative $a$. To see this take a smooth atlas of relative dimension $k$ locally. Pullback of the dualizing complex followed by shift $[2k]$ and a Tate twist is the dualizing complex of the atlas, concentrated in degrees $\ge-2(a+k)$. Smooth pullback without shift detects the corresponding bound $\ge-2a$ downstairs. Duality proves the assertion.

Now let $\mathcal K=\mathbf R(f_v)_*\IC_{Y_\xi(v)}$. Applying $\mathbf R(f_v)_*$ to~\eqref{summand} exhibits $\mathcal K[1]$ as a summand of $\mathbf Rg_!\Q[m]$, since $f_v$ is proper. Take stalk cohomology in degree $j-1$ and apply base change for compact supports. This gives
\[
 H^j(\mathcal K_x)\ \text{is a direct summand of}\
 H_c^{j+m-1}(g^{-1}(x),\Q).
\]
Consequently $H^j(\mathcal K_x)=0$ for $j>2a_x+2-D_v$. At a strictly semistable point $n\ge2$, so~\eqref{gap} gives vanishing for $j\ge-d$. This is the strict support bound on each boundary stratum, whose dimension is at most $d$. The dual strict cosupport bound follows since $\mathcal K$ is self-dual by properness. Over the stable open $\mathcal K$ restricts to the constant sheaf shifted by $D_v$, by Lemma~\ref{git}. These are the defining conditions of the perverse intermediate extension~\cite[\S2.1]{BBD}. Hence $\mathcal K=\IC_{Y_J(v)}$, even if the open is empty. Taking hypercohomology and using the common dimension shift gives
\[
 \om_{S,J}(v;y)=t^{-D_v}\IP(Y_\xi(v);y)
          =\om_{S,\xi_J}(v;y)=\Omega_{X,\xi_J}(v;y),
\]
where the last step is~\eqref{symcount}. This proves~\eqref{geometriccount}. Equivalently, the first perverse sheaf of the refined stack satisfies
\[
 \mathbf R(f_v)_*\mathcal P_\xi(v)\simeq\IC_{Y_J(v)}.
\]
Here we take perverse cohomology on the refined side \emph{before} proper pushforward. Section~\ref{walldecomp} treats the different operation of taking perverse cohomology of the original stack over $M_J(v)$.

\subsection{A filtration over the good moduli space}\label{strata}
Fix $r_v>0$ and $p=p_J(v)$. Write $\tau=(v_1,\ldots,v_s)$ for the successive classes of a Harder--Narasimhan filtration in $\mathcal E_p$ for $-\mu_H$, with the subobject first. Thus $\sum_i v_i=v$ and $\mu_H(v_1)<\cdots<\mu_H(v_s)$. Let $\mathfrak F_\tau$ be the stack of these flags and let $g_\tau$ send a flag to its successive quotients in $\prod_i\cM_{S,\xi}(v_i)$. Put
\begin{equation}\label{shiftwall}
 e_\tau=-\sum_{i<j}\chi_S(v_j,v_i),\qquad
 \beta_\tau=\sum_{i<j}b(v_i,v_j),\qquad
 m_v=\sum_i m_{v_i}+2e_\tau-\beta_\tau.
\end{equation}
The last identity follows by expanding $-\chi_S(v,v)$. All terms of $\beta_\tau$ are positive when $s>1$.

\begin{lem}\label{filwall}
The stack $\cM_{S,J}(v)$ has a finite filtration by closed substacks whose differences, up to reduction, are disjoint unions of the $\mathfrak F_\tau$ via the maps forgetting the flags. Moreover
\begin{equation}\label{flagtrace}
 \mathbf R(g_\tau)_!\Q=\Q[-2e_\tau](-e_\tau).
\end{equation}
Here $(-e)$ is the Tate twist of weight $2e$.
\end{lem}
\begin{proof}
Use the polygon with vertices the partial sums of $(r_{v_i},-h_{v_i})$, including the origin. Only finitely many types occur by Section~\ref{sub:ordered}. Every subobject in $\mathcal E_p$ lies on or below the polygon. Intersecting it with the flag bounds the degree of each piece by its rank times the corresponding slope. For fixed total rank this bound is maximal when the earlier pieces are filled first. At a break equality forces the subobject to be the corresponding step.

Start with a maximal polygon in pointwise order. Over the semistable stack take the relative flag Quot schemes with the prescribed numerical classes at its breaks. They are proper, since fixing the numerical classes in a projective flag Quot scheme selects open and closed parts by flatness. A prefix has reduced polynomial $p$ and is semistable as a subsheaf of an object of $\mathcal E_p$. Torsion in its quotient would increase the polynomial of the saturation. Thus the prefixes and successive quotients lie in $\mathcal E_p$. A flag of the prescribed type forces the actual polygon to dominate the prescribed one by concavity. Maximality forces equality, and the break argument identifies the flag uniquely. The relative tangent space injects into the sum of the spaces $\Hom(F_i,F/F_i)$ for the proper steps $F_i\subset F$. These vanish by slope separation. The projection is therefore proper, universally injective and unramified, hence a closed immersion. Different choices of classes for the same polygon have disjoint images. Remove this closed union and repeat in the open complement.

To form a flag one extends each new quotient by the preceding prefix. Locally on the base the derived Hom from the quotient to the prefix is represented by a two-term complex of bundles $E^0\to E^1$ in degrees zero and one. Indeed relative derived Hom is perfect by smoothness and properness of $S$, and~\eqref{ext} gives the fiber amplitude. The extension stack with the two ends identified is $[E^1/E^0]$, with action by the differential. Cocycles represent extensions and changes of representative give the arrows of this groupoid. Its relative dimension is $\operatorname{rk}E^1-\operatorname{rk}E^0$, the negative Euler pairing. No constancy of the individual Hom dimensions is required.

The resulting map is smooth of relative dimension $e_\tau$. Each step has ordinary direct image of the constant complex equal to the constant complex, by simultaneous scalar contraction on the two bundles, or by the simplicial presentation by vector bundles. Duality gives~\eqref{flagtrace}, also for negative relative dimension. Equivalently the smooth trace is an isomorphism on each geometric fiber, a succession of quotients of vector spaces by additive groups.
\end{proof}

\subsection{The order of the refined factors}
\begin{prop}\label{factorsJ}
For $p$ of positive rank the stack series satisfies
\begin{equation}\label{hnproduct}
 I_{J,p}=\mathop{\prod\nolimits^{\circ}}_{a\in\Q}^{\nearrow} I_{\xi,p,a}.
\end{equation}
The order places smaller $a$ on the left.
\end{prop}
\begin{proof}
Use the filtration of Lemma~\ref{filwall}, in order of increasing $\mu_H$. For a type $\tau=(v_1,\ldots,v_s)$ its unnormalized contribution is $q^{e_\tau}\prod_i P(\cM_{S,\xi}(v_i))$. Formula~\eqref{shiftwall} gives
\[
 t^{-m_v}q^{e_\tau}
    =t^{\beta_\tau}\prod_i t^{-m_{v_i}},\qquad
 z^{v_1}\circ\cdots\circ z^{v_s}=t^{\beta_\tau}z^v.
\]
Every object has exactly one such filtration. Conversely each list of refined semistable quotients with these strict slopes contributes the entire extension stack. Summing over all types gives~\eqref{hnproduct}. Only finitely many terms occur at bounded rank by Section~\ref{sub:ordered}.
\end{proof}

\section{Chamber comparison and change of polarization}\label{change}
\subsection{The two comparisons in the window}
\begin{proof}[Completion of the proof of Theorem~\ref{compare}]
The projectivity and the assertion over the stable locus follow from Lemma~\ref{git}. The first two identities were proved in Section~\ref{transport}. For the window use Proposition~\ref{basewindow} and Section~\ref{cover}. The zero class is excluded by injectivity of $d$. At a plane endpoint Proposition~\ref{prop:positive} identifies the semistables with direct sums of $\cO(a)$. Thus the stable locus is nonempty only for $r=1$, when it is a point. The same holds for the refinement since $J$ is proportional to $H$. This gives the stated endpoint value.

\emph{Equivalence at the lexicographic weight.}
Assume now $D>0$ in the window and put $p=p_J(v)$. A $\beta_v$-semistable module is $\eta$-semistable, since the first two entries of $\beta_v$ are $\eta$. In an $\eta$-semistable module the only remaining tests are on submodules of $\eta$-weight zero. Each such submodule and its quotient is $\eta$-semistable by testing submodules and inverse images. By exactness in Proposition~\ref{basewindow}, these are precisely the sequences in $\mathcal E_p$. For a nonzero proper subobject of class $u$ in that category the remaining test reads
\[
 \beta_{v,3}(d(u))=r_u(\mu_H(v)-\mu_H(u))\le0
    \ \Longleftrightarrow\ \mu_H(u)\ge\mu_H(v).
\]
Strict inequalities give the stable test. All these conditions are fiberwise. Together with Lemma~\ref{local}, this proves~\eqref{refstack} in families. Under these identifications the map~\eqref{refmap} is induced by forgetting the third test and taking the $\eta$-polystable representative.

\emph{Equality of counts at a generic weight.}
The integral lattice isomorphism $d$ identifies the products $z^u\circ z^w$ and $x^{d(u)}\circ x^{d(w)}$, the latter with twist $t^{-B(d(u),d(w))}$ for $B(d(u),d(w))=-b(u,w)$. Work in the finite box $0\le a\le D$ of coordinatewise bounds, dropping products outside it. A weight cuts a unit series into three ordered factors with positive, zero and negative nonconstant weights. Existence and uniqueness follow by increasing the sum of the coordinates. Only one factor can supply the as yet unknown term at each degree.

By~\eqref{middle}, $\pr_\eta(\cA)$ is the image of $I_{J,p}$ under $z^u\mapsto x^{d(u)}$. Refining by the third entry keeps the strict signs of the outer factors. On a factor of~\eqref{hnproduct} at $\mu_H=a$ the third entry is $r_u(\mu_H(v)-a)$. The factors with $a<\mu_H(v)$ therefore come first and the negative ones last. Uniqueness of the three factors gives, in the box,
\begin{equation}\label{threefactor}
 \pr_{\beta_v}(\cA)
  =\left.I_{\xi,p,\mu_H(v)}\right|_{z^u=x^{d(u)}} .
\end{equation}
All nonconstant terms before truncation have positive charges. Thus no discarded term can enter a product contributing to $D$.

For $a=d(u)\in\ker\beta_v$ one has $h_u=\mu_H(v)r_u$. Hence $B$ vanishes on this kernel. A generic refinement $\theta$ satisfies $\ker\theta\cap[0,D/k]\subseteq(\Q D\cap\Lambda_Q)\subseteq\ker\beta_v$ for each $k\mid D$. Both zero-weight subalgebras in that box therefore have ordinary multiplication, so $\log_\circ=\log$ on them. Lemma~\ref{lem:trace} now gives
\[
 [x^{D/k}]\log\pr_{\beta_v}(\cA)
      =[x^{D/k}]\log\pr_\theta(\cA)\qquad(k\mid D)
\]
in the box. The integral isomorphism $d$ preserves divisibility. Taking the weighted sum for the plethystic logarithm and using~\eqref{xidt}, \eqref{threefactor} and~\eqref{eq:qdt} gives $\Omega_{X,\xi_J}(v;y)=\Omega_\theta(D;y)$. Combining this with~\eqref{geometriccount} proves~\eqref{chamber}.
\end{proof}

\subsection{Reconstructing the Hall count from a family of chambers}

For the rational Hall invariant one may also work entirely in the quiver lattice. The following construction avoids a separate search for sheaf classes.
Take $D=d(v)>0$ in the window and use the weight $\eta$ of~\eqref{weight}. Truncate to $[0,D]$, setting every monomial outside that box to zero. This is an algebra quotient. Write $I=\pr_\eta(\cA)$ there. The set
\[
 \mathcal Z=\{0<u\le D:\eta(u)=0\}
\]
contains all nonconstant degrees of $I$. Choose an additive rational functional $\lambda$ so the ratios $\rho(u)=\lambda(u)/|u|$ separate distinct rays in $\mathcal Z$. This excludes finitely many proper hyperplanes. For $m\in\rho(\mathcal Z)$ put
\[
 \lambda_m(u)=\lambda(u)-m|u|,\qquad
 \theta_m=\eta_1+\epsilon\eta_2+\epsilon^2\lambda_m ,
\]
where $\eta=(\eta_1,\eta_2)$ and $|u|$ is extended linearly as the sum of coordinates. Choose $\epsilon>0$ so the signs on the whole box agree with the first nonzero entry of $(\eta_1,\eta_2,\lambda_m)$, with sign zero when all vanish. For each $u\in\mathcal Z$ of ratio $m$, $\theta_m$ is generic for $u$, meaning its zeros in $[0,u]$ lie on $\Q u$ and include $u$. Write
\[
 \overline\Omega_{\theta_m}(u;y)=s(y)[x^u]\log_\circ\pr_{\theta_m}(\cA)
\]
for the generic rational quiver count.

\begin{prop}\label{rays}
In the truncated algebra one has
\begin{equation}\label{raysprod}
 I=\mathop{\prod\nolimits^{\circ}}_{m\in\rho(\mathcal Z)}^{\searrow}
 \exp\left(\sum_{\substack{u\in\mathcal Z\\\rho(u)=m}}
 \frac{\overline\Omega_{\theta_m}(u;y)}{s(y)}\,x^u\right).
\end{equation}
Larger ratios occur on the left. Each exponential uses ordinary multiplication on one ray. Each input is computed by the generic flow tree formula of Theorem~\ref{thm:quiver}.
\end{prop}
\begin{proof}
First factor $I$ into factors $F_m$ supported at ratio $m$ and the unit, ordered as in~\eqref{raysprod}. Increasing height constructs the factors uniquely. At a given degree the already assigned lower terms contribute a known sum and only the factor for its ratio can supply the difference. All degrees stay in the kernel of $\eta$.

For fixed $m$ the earlier factors have strictly positive $\lambda_m$ on nonconstant terms and the later ones strictly negative. Thus $\pr_{\lambda_m}(I)=F_m$. Take the factorization of $\cA$ at $\eta$ and replace its middle factor by this ordered product. The old outer factors retain their signs at $\theta_m$. Grouping positive, zero and negative terms therefore gives $\pr_{\theta_m}(\cA)=F_m$. Taking the logarithm along this ray proves~\eqref{raysprod}. In particular, the result is independent of $\lambda$.
\end{proof}

Only the rays of the zero-weight part enter this construction. No other degrees of the total series need to be reconstructed. By~\eqref{middle} and $B(d(u),d(w))=-b(u,w)$,
\begin{equation}\label{eval}
 L_{S,J}(v;y)=s(y)[x^D]\log_\circ I,\qquad
 C_{S,J}(v;y)=s(y)[x^D]\Log I .
\end{equation}
The first formula uses the twisted product throughout. In the second we first construct $I$ with that product and then take the plethystic logarithm using $x^a x^b=x^{a+b}$ in the same box, as in~\eqref{LC}. The form $B$ need not vanish on $\ker\eta$.

\subsection{Changing the curve stack and keeping its count}\label{sub:Jcurve}
There is a direct quiver test for the curve stack at $J$. This is stronger than identifying the value of its invariant. Write $h_J(u)=J\cdot c_u$ for any $u\in\K$ and $\tau_J(u)=e_u/h_J(u)$ for a curve class. Take $J$ integral as before. Section~\ref{cover} supplies a thread with a line summand and a strict slope gap. Indeed, the intervals there have positive length for the indicated threads, including both intervals following~\eqref{exceptions}. On the anticanonical ray use the models of Proposition~\ref{prop:curve}. Twist the line summand to $\cO_S$, which translates both endpoints by the same amount. Put $a=J\cdot H$ and $d_J=J^2$. In this subsection $b$ denotes a rational number in the following open interval,
\[
 \alpha_J<b<\beta_J,\qquad
 \alpha_J=\max_i\mu_J^+(T_i)-a,\qquad \beta_J=\min_i\mu_J^-(T_i).
\] Let $c$ be irrational with $c>A_0=1+(b+a/2)^2/d_J$.

\begin{prop}\label{prop:Jcurve}
Let $v$ be a curve class with $h_0=h_J(v)>0$. Set
\begin{align*}
 N_{J,n}&=n-\tau_J(v),\qquad D_{J,n}=d(v(-nJ)),\qquad w(u)=h_J(u)-br_u,\\
 \omega^{\rm cur}_{J,n}(d(u))&=e_u-cr_u+N_{J,n}w(u).
\end{align*}
For $n\gg0$, Proposition~\ref{prop:curve} holds with $J$-semistability, twist $-nJ$, charge $D_{J,n}$ and weight $\omega^{\rm cur}_{J,n}$. In particular
\[
 \cM_{X,J}(v)\simeq\cM_{S,J}(v)\simeq
 \cM_R^{\omega^{\rm cur}_{J,n},\ssm}(D_{J,n})\simeq
 \cM_{\Jac}^{\omega^{\rm cur}_{J,n},\ssm}(D_{J,n}),\qquad
 \bal_{X,J}(v/k;y)=C_{\cA}(D_{J,n}/k,\omega^{\rm cur}_{J,n})
\]
for each $k\mid v$.
\end{prop}
\begin{proof}
We give the changes to Section~\ref{sec:curves}. Keep $K=-H$ in Serre duality. Use the slope torsion pair at $b$ for $\mu_J$, and write $\lambda(u)=\omega^{\rm cur}_{J,n}(d(u))$. The two Hom vanishings for the change of hearts follow from the strict gap as in Section~\ref{win}. In particular $\cU_0=0$. For $V\in\cV$ with $w(V)=0$, the bound below forces $r(H^1V)=0$. If $r(V)=0$ as well, then $H^0V=0$ by torsion-freeness and $J\cdot c_1(H^1V)=0$, so $H^1V$ has finite length.

Choose $k_0$ by Serre generation for the bundles $T_i(k_0J)$ and choose $L_0,C$ as just before~\eqref{eq:large} with the present $c,h_0$. We have $(D_{J,n})_i=c_1(T_i)\cdot c_v+N_{J,n}h_0\rk T_i$. Thus for $N_{J,n}$ large the box estimate~\eqref{eq:box} holds. In the first part of Lemma~\ref{lem:curvebounds}, $H^1V$ is a quotient of a sum of the $T_i$, so $-w(V)\ge(\beta_J-b)r(H^1V)$. The trivial summand still gives $e(V)\le0$. These bounds prove the first sign as soon as $N_{J,n}>c/(\beta_J-b)$.

For a divisor class $x$ put $x_\perp=x-(x\cdot J)J/d_J$ and $\|x_\perp\|^2=-x_\perp^2$. For a slope-stable torsion-free factor $G$ of rank $r$ put $z=\mu_J(G)-b$ and $x_G=(c_1(G)/r+H/2)_\perp$. As in Lemma~\ref{lem:curvebounds} we have $\chi_S(G,G)\le1$. Completing the square gives
\[
 \frac{e(G)}r\le\frac{1+r^{-2}}2-\frac{H^2}8+
 \frac{(b+a/2+z)^2}{2d_J}-\frac{\|x_G\|^2}2
 \le A_0+\frac{z^2}{d_J}-\frac{\|x_G\|^2}2 .
\]
For the factors of a sheaf $G'\in\cF$ with $-w(G')\le C$ we have $z\le0$ and $\sum r|z|\le C$. Thus $\lambda(G')\le(A_0-c)r(G')+(N_{J,n}-C/d_J)w(G')<0$ for $G'\ne0$ and $N_{J,n}>C/d_J$. For the third part use
\[
 \tau_J(\cO_B)=\frac{H\cdot B-B^2}{2J\cdot B}\ge-\frac{h_0}{2d_J}>k_0-N_{J,n}
 \qquad(0<J\cdot B\le h_0)
\]
for effective divisors $B$. The generation argument now puts the required twisted curve sheaves in $\cU$.

The first two parts of Lemma~\ref{lem:curvehearts} use the sign estimates and the two truncation sequences alone. For the third, suppose that $L$ is the nonzero image in~\eqref{eq:Qbound}. Since twisting by $H$ increases $\mu_J$ by $a>0$, the same argument gives $0\le w(L)\le w(L(H))\le C$ and $\lambda(L(H))\le0$. The kernel argument following~\eqref{eq:Qbound} still gives $\lambda(L)>0$. If $r(L)=0$, then $\lambda(L(H))-\lambda(L)=H\cdot c_1(L)\ge0$, a contradiction.

For $r=r(L)>0$ put $W=L/L_{\rm tor}$, where $L_{\rm tor}$ is the maximal torsion subsheaf. Then $0\le w(W)\le w(L)$ since $w(L_{\rm tor})\ge0$, and the same kernel argument applied to $H^0P\twoheadrightarrow W$ gives $\lambda(W)>0$. Its slope-stable factors $G$ have $z>0$ and $\sum_G r_G z=w(W)\le C$. Since $0<z\le C$ for each factor, summing the square bound gives
\[
 0<\lambda(W)\le (A_0-c)r+(N_{J,n}+C/d_J)w(W)-\tfrac12\sum_G r_G\|x_G\|^2 .
\]
Using $A_0<c$ and $w(W)\le C$, we obtain
\[
 \sum_G r_G\|x_G\|^2<2C(N_{J,n}+C/d_J).
\]
Use $H\cdot c_1(L_{\rm tor})\ge0$ and Cauchy--Schwarz on $J^\perp$ to obtain
\begin{align*}
 \lambda(L(H))-\lambda(L)
 &= H\cdot c_1(L)+(H^2+N_{J,n}a)r\\
 &\ge r\left(N_{J,n}a+\frac{H^2}{2}+\frac{(b+a/2)a}{d_J}\right)
       -\|H_\perp\|\sqrt{2rC(N_{J,n}+C/d_J)} .
\end{align*}
The right side is positive for all $r\ge1$ once $N_{J,n}$ is large, since $\sqrt r\le r$. This contradiction proves the second extension vanishing.

Finally, $\lambda(u)=0$ forces $r_u=0$ by irrationality of $c$. For a sheaf of positive curve degree the sign of $\lambda$ compares $\tau_J$ after twisting by $nJ$ with $\tau_J(v)$. Let $T_{i_0}=\cO_S$. For a charge $a'=d(u)\in[0,D_{J,n}]$ of weight zero, the vanishing of the rank gives
\[
 0\le N_{J,n}h_J(u)=-e_u=a'_{i_0}\le (D_{J,n})_{i_0}=N_{J,n}h_0 .
\]
In particular $h_J(u)\le h_0$ for the factors of weight zero. Thus the subobject and family arguments of Proposition~\ref{prop:curve} apply with these constants. Lemma~\ref{local} supplies the self-extension vanishing in degree two for the cut. On the kernel the skew form vanishes by rank zero, so the box factorization and the divisor comparison of that proposition give the stated coefficients.
\end{proof}

\paragraph{An explicit choice of twist.}
With the constants just used, take $n$ so that $N_{J,n}=n-\tau_J(v)$ satisfies
\begin{equation}\label{Jlarge}
 \begin{gathered}
 (D_{J,n})_i>0\quad(i\in Q_0),\qquad L_0|D_{J,n}|\le CN_{J,n},\\
 N_{J,n}>\max\left\{0,\ k_0+\frac{h_0}{2d_J},\
          \frac{c}{\beta_J-b},\ \frac{C}{d_J}\right\},\\
 N_{J,n}a+\frac{H^2}{2}+\frac{(b+a/2)a}{d_J}>
       \|H_\perp\|\sqrt{2C(N_{J,n}+C/d_J)} .
 \end{gathered}
\end{equation}
These tests suffice by the preceding proof. They terminate on increasing $n$, since the coordinates have positive leading terms, $C>L_0h_0\sum_i\rk T_i$ and $a>0$. One can take the first integer satisfying all three lines. This gives a sufficient twist without asserting minimality for the comparison.

\subsection{Polarization independence in lower dimensions}
For length $n\ge1$ define $\bal_{X,J}(n;y)$ and $\Omega_{X,J}(n;y)$ by~\eqref{eq:ptlog} with $J$ in place of $H$ and $\Gamma=\Gamma_0$.
\begin{prop}\label{lowercounts}
Let $J$ be rational ample. For a pure curve class $v$ one has
\[
 \bal_{X,J}(v;y)=\bal_{X,H}(v;y),\qquad
 \om_{S,J}(v;y)=\ov_{X,J}(v;y)=C_{S,J}(v;y)=\Omega_{X,H}(v;y).
\]
For $n\ge1$ the point counts satisfy
\[
 \bal_{X,J}(n;y)=\bal_{X,H}(n;y),\qquad
 \Omega_{X,J}(n;y)=\Omega_{X,H}(n;y)=-P(S;y)/y.
\]
\end{prop}
\begin{proof}
We give a direct argument for curves. It is the commutative case of the change of stability for Hall logarithms in~\cite[(119)--(121), Theorem~6.24]{JoyceIV}. Write $c=c_v$ and $e=e_v$. If $c$ is not effective, every possible contribution is zero. Otherwise call $a$ a subcycle class if $a$ is effective and nonzero and $c-a$ is effective or zero. The list of numerical subcycle classes is finite, by the degree bound $H\cdot a\le H\cdot c$ and Lemma~\ref{lem:bounded}. Keep the unit and the monomials of nonzero subcycle class, with no restriction on the Euler characteristic. The augmentation ideal in this truncated algebra is nilpotent since every factor has positive integral $H$-degree. Products are well defined because adding an effective cycle cannot restore a discarded class. We only multiply series with finite support in this truncation.

For $0\le t'\le1$ put $P_{t'}=(1-t')H+t'J$. At a polarization $P$ on this segment write $\tau_P(u)=e_u/(P\cdot c_u)$. A class with the value $\tau_P(v)$ and subcycle class $a$ has Euler characteristic in the finite interval
\[
 \min(0,e)\le e_u=e\frac{P\cdot a}{P\cdot c}\le\max(0,e).
\]
For a subobject of such a class, an integer outside this interval has a fixed strict comparison with its parent throughout the segment. The same holds when the parent has Euler characteristic anywhere in the interval, because the degree ratio of a subobject to its parent lies in $(0,1]$. For the remaining classes the signs to consider are those of
\[
 e_u(P_{t'}\cdot c_w)-e_w(P_{t'}\cdot c_u)
\]
for finitely many pairs $u,w$ of these cycles and integers. Each expression is affine in $t'$ with rational coefficients. Its nonidentically zero roots therefore form a finite set of rational walls.

Let $P$ be rational on this segment and take $P'$ sufficiently close and rational so that all strict signs at $P$ persist. Put $p=\tau_P(v)$. In the abelian category of $P$-semistables of value $p$, consider objects with cycle class bounded by $c$. The bound passes to every nonzero subquotient in that category. After clearing denominators, $P$-degree decreases strictly on proper subobjects, and only finitely many secondary slopes occur. Filter by decreasing $\tau_{P'}$. Both $u\mapsto e_u$ and $u\mapsto P'\cdot c_u$ are additive, and the latter is positive on nonzero objects. Thus the maximal-slope construction of Section~\ref{refinement} applies, using $P$-degree for length. The semistable factors are precisely the $P'$-semistables of old value $p$. Indeed a strict inequality at $P$ persists, and the subobjects tied at $P$ are exactly the ones in this category. Conversely a destabilizing subobject at $P$ would still destabilize at $P'$.

Let $a$ run over the values of $\tau_{P'}$ on nonzero objects of old value $p$ in the truncation. Let $I_{p,a}'$ be the part of $I_{P',a}$ with old value $p$, including constant term one. The flag argument of Proposition~\ref{factorsJ} now gives
\[
 I_{P,p}=\prod_a I_{p,a}',\qquad
 [z^v]\log I_{P,p}=[z^v]\log I_{p,\tau_{P'}(v)}'.
\]
Indeed there are only finitely many types. As in Lemma~\ref{filwall}, use the polygon with coordinates $(P'\cdot c_u,e_u)$, the old equal-value flag Quot schemes and the vanishing of~$\Ext^2$ in Lemma~\ref{local}. The twist is trivial since all ranks are zero. For the second equality use additivity of the logarithm and the fact that a sum of terms of value $a$ has value $a$. Every term of $I_{P',\tau_{P'}(v)}$ in this truncation has old value $p$, since a strict sign against $v$ would persist. This proves $L_{S,P}(v;y)=L_{S,P'}(v;y)$. Any two rational polarizations in one open chamber have the same strict signs. At a wall take $P$ to be the wall itself and $P'$ in either adjacent chamber. Composing the equalities along the segment gives $L_{S,J}=L_{S,H}$.

For fixed $\tau_J$ the curve category is abelian of finite length by the argument of Section~\ref{refinement}, replacing rank by $J$-degree. Its Euler form is symmetric and Lemma~\ref{local} gives the same obstruction vanishing. All the hypotheses checked for Proposition~\ref{sym} now hold directly, using the projective Gieseker spaces. Hence $\om_{S,J}=C_{S,J}=\ov_{X,J}$, and applying~\eqref{inverse} to all divisors gives the claimed independence. The semistable substacks themselves can change.

In dimension zero all the flag stacks and their weights are independent of $J$. The formulas follow from~\eqref{eq:pointresult} and~\eqref{eq:qpoint}.
\end{proof}

\section{Perverse cohomology on a nonsymmetric wall}\label{walldecomp}

We prove Theorem~\ref{allwall} by retaining the filtration of Lemma~\ref{filwall} that gave~\eqref{hnproduct}. There are two distinct operations. First separate the slopes in the refined test. Then expand each fixed slope by the symmetric stack theorem. The first operation changes the perverse degree, while the second determines the permutation signs. The argument parallels the cohomological Harder--Narasimhan identity for quivers in~\cite[Theorem~4.12]{DM}. Here the maps from the refined moduli spaces back to the original wall enter through~\eqref{push}.

\subsection{Purity and the degree shift}
Use the filtration types $\tau$, graded maps $g_\tau$ and shifts~\eqref{shiftwall} of Section~\ref{strata}.
For $\sigma=J,\xi$ and a positive-rank class $u$ let
\[
 K_{\sigma,u}=\mathbf R(\rho_{\sigma,u})_!\Q[m_u].
\]
We work first with mixed Hodge modules, using the six operations on stacks of~\cite{Tub}. A complex pure of weight $w$ has perverse cohomology in degree $a$ pure of weight $w+a$. The source stacks are smooth of dimension $m_u$, of finite type and with affine diagonal. Their good moduli maps preserve weights by~\cite[Theorem~1.1]{Kgood}, using duality for $!$. In particular $K_{\sigma,u}$ is pure of weight $m_u$. We only need the assertion for $\xi$.

Let $A_\tau:\prod_i M_J(v_i)\to M_J(v)$ be direct sum, finite by the argument of Section~\ref{wallstatement}, and put $F_\tau=A_\tau\circ\prod_i f_{v_i}$. The map from $\mathfrak F_\tau$ to $M_J(v)$ agrees on reductions with the composite through $g_\tau$, the refined good moduli maps and $F_\tau$. Indeed passing to the graded object leaves the stable factors unchanged. Equality on geometric points suffices after taking reduced atlases since the target is separated. Thus the contribution with proper supports of this stratum to $K_{J,v}$ is
\begin{equation}\label{stratpiece}
 \mathbf R(F_\tau)_*\left(\boxtimes_i K_{\xi,v_i}\right)[-\beta_\tau](-e_\tau).
\end{equation}
This follows from~\eqref{flagtrace}, the K\"unneth formula and~\eqref{shiftwall}. Proper pushforward preserves purity, so~\eqref{stratpiece} has weight $\sum_i m_{v_i}-\beta_\tau+2e_\tau=m_v$.

Apply the open-closed triangles of Lemma~\ref{filwall} successively. By induction the connecting morphism in degree $a$ is between pure Hodge modules of weights $m_v+a$ and $m_v+a+1$, hence zero. The resulting short exact sequences split by semisimplicity of polarizable pure Hodge modules on $M_J(v)$, as in~\cite[Corollary~3.24]{Tub}. This proves a direct sum description in each perverse degree. It does not choose splittings of an unbounded complex. All the complexes with proper supports are bounded above in perverse degrees. The external products and the proper pushforwards here involve only finitely many degrees for each output degree, since the maps of varieties have bounded cohomological amplitude.

Now pass to rational complexes and dualize. Smoothness gives $\mathbb D(\Q[m_u])\simeq\Q[m_u]$ on the stacks in this realization. Properness permits duality through $F_\tau$. Verdier duality exchanges $\,{}^pH^{-i}$ with $\,{}^pH^i$ and replaces $[-\beta_\tau]$ in~\eqref{stratpiece} by $[\beta_\tau]$. Consequently $\mathcal P^i_J(v)$ is the sum over $\tau$ of
\begin{equation}\label{dualpiece}
 {}^pH^{i+\beta_\tau}
 \mathbf R(F_\tau)_*\left(\boxtimes_d
 \mathbf R(\rho_{\xi,v_d})_*\Q[m_{v_d}]\right).
\end{equation}

\begin{proof}[Proof of Theorem~\ref{allwall}]
Expand the factors of~\eqref{dualpiece} by the symmetric algebra in the proof of Proposition~\ref{sym}. Its generators in class $u$ are $\IC_{Y_\xi(u)}[-1-2k]$ for $k\ge0$. For a block of equal slope with $w=\sum_d u_d$, denote the direct sum maps by $\oplus_\xi,\oplus_J$. Taking associated graded objects commutes with direct sums, so
\[
 f_w\circ{\oplus_\xi}={\oplus_J}\circ\left(\prod_d f_{u_d}\right)
       :\prod_d M_\xi(u_d)\longrightarrow M_J(w).
\] Hence pushing a product of generators to the original wall amounts to applying $\mathbf R(f_u)_*$ to each generator and then taking direct sum on the wall. Invariants commute with these operations since averaging is an idempotent. Use the same isomorphism~\eqref{push} on all copies of a fixed class. This replaces each refined intersection complex by the original one, with exactly the derived permutations in~\eqref{dn}.

Grouping the resulting slots by their common $\mu_H$ recovers the unique sequence of classes $\tau$, on omitting zero terms. Indeed each nonempty stable open supplies refined stable points. Direct sums of these at equal slope are refined semistable, and the split sum of the successive blocks realizes the indicated filtration. Within a group the pairing vanishes. Across groups $\mu_H(u)<\mu_H(w)$ implies $b(u,w)=r_ur_w(\mu_H(w)-\mu_H(u))>0$. Thus $\beta_\tau=\beta(\mathbf n)$ by bilinearity. The total shift of the generators is $-\ell-2j$, and the final direct sum map is finite. Equation~\eqref{dualpiece} selects $i+\beta(\mathbf n)=\ell+2j$, proving~\eqref{wallparts}. The class lists are finite in number by the rank bound and Section~\ref{sub:ordered}, and $j$ is fixed for each such list and $i$.

It remains to tell when the invariant part survives. If $D_u=0$, two distinct stable objects of class $u$ would have zero Hom and zero $\Ext^2$, contrary to $\chi_S(u,u)=1$. Thus $Y_J(u)$ is a point. Its shifted generator has odd degree, so two such copies at the same $k$ give zero. For $N_u$ copies the least sum of their distinct indices is $\binom{N_u}{2}$. If $D_u>0$ choose pairwise distinct stable points for all the copies of $u$. Once the point factors obey the distinct-index condition, this tuple has trivial stabilizer in $G_{\mathbf n}$. The orbit in the finite fiber contributes a nonzero invariant stalk, since the summands over a free orbit are permuted regularly. This proves sufficiency. Every $j\ge j_{\min}$ is possible by starting with minimal indices and increasing a largest index of one class. Setting $i=1$ gives~\eqref{walltest}.
\end{proof}

\paragraph{A check with a rigid sheaf.}
If $E$ is stable of class $u$ with $D_u=0$, every $F\in\mathcal E_p$ of class $nu$ is $E^{\oplus n}$. Indeed $\chi_S(E,F)=n$ gives a nonzero map, necessarily injective in $\mathcal E_p$, and induction applies since $\Ext^1(E,E)=0$. For a family $F$ over a base $B$ with projection $p:S\times B\to B$, the complex $\mathbf Rp_*\mathbf R\mathcal Hom(E,F)$, with $E$ pulled back from $S$, has only degree zero in every fiber and gives a rank-$n$ bundle $V$. Base change in~\eqref{eq:relativehom} and fiberwise evaluation give $p^*V\otimes E\simeq F$. Thus the stack is $B\GL_n$. Its cohomology shifted by $[-n^2]$ starts in degree $n^2$. The formula gives exactly $n+2\binom n2=n^2$. More precisely, subtracting $0,1,\ldots,n-1$ from the increasing indices gives a weakly increasing list. Its generating series in the degree variable $T$ yields $T^{n^2}\prod_{d=1}^n(1-T^{2d})^{-1}$, in agreement with the Chern classes of $B\GL_n$.

\subsection{Computing the Betti count}\label{betticompute}
Define $b_{u,a}=\dim\mathbb H^a(Y_J(u),\IC_{Y_J(u)})$. Thus $\sum_a b_{u,a}t^a=\om_{S,J}(u;y)$, with $t=-y$. For each pair $(u,k)$ introduce a commuting variable $T_{u,k}$ and put $T^{\mathbf n}=\prod_{u,k}T_{u,k}^{n_{u,k}}$. For each fixed list use only its distinct pairs in the following product.
\begin{prop}\label{piformula}
The contribution of $\mathbf n$ to $\Pi_{S,J}(v;y)$ when $\ell+2j-\beta(\mathbf n)=1$ is
\begin{equation}\label{bettiweight}
 [T^{\mathbf n}]\prod_{u,k}
 \left(\prod_{a\ {\rm even}}(1+T_{u,k}t^a)^{b_{u,a}}
       \prod_{a\ {\rm odd}}(1-T_{u,k}t^a)^{-b_{u,a}}\right).
\end{equation}
All other lists contribute zero.
\end{prop}
\begin{proof}
Proper direct image and the K\"unneth formula reduce the calculation to graded vector spaces. A vector in degree $a$ is permuted in degree $a+1+2k$ and returns to degree $a$ after the final shift in~\eqref{dn}. Thus even $a$ gives exterior powers and odd $a$ gives symmetric powers. Counting a homogeneous basis gives~\eqref{bettiweight}.
\end{proof}

\paragraph{When a summand has nonzero cohomology.}\label{globaltest}
The test~\eqref{walltest} concerns a perverse sheaf. Its global cohomology can still vanish. Define
\[
 g_u=\begin{cases}
 \infty & b_{u,a}>0\text{ for some odd }a,\\
 \sum_a b_{u,a} & \text{otherwise},
 \end{cases}
 \qquad
 j_{\rm glob}=\sum_{u:N_u>0}\sum_{d=0}^{N_u-1}\left\lfloor d/g_u\right\rfloor ,
 \qquad d/\infty=0.
\]
For a fixed multiset the exact test for a nonzero contribution to $\Pi_{S,J}$ is~\eqref{walltest} with $j_{\rm glob}$ in place of $j_{\min}$. Indeed~\eqref{bettiweight} allows at most $g_u$ copies at each index $k$. Filling the lowest indices first gives $j_{\rm glob}$, and increasing one maximal index realizes every larger sum. The coefficients in the variable $t$ are nonnegative, so different terms cannot cancel. For each class under consideration $g_u\ge1$, since $b_{u,-D_u}=\dim IH^0(Y_J(u),\Q)>0$.

For rank two the only extra lists are pairs of distinct classes $u,w$ of rank one with $b(u,w)=h_w-h_u>0$ odd, ordered by increasing $h$. The two indices add to $(b(u,w)-1)/2$. Hence
\begin{equation}\label{ranktwoP}
 \Pi_{S,J}(v;y)=\om_{S,J}(v;y)+
 \sum_{\substack{u+w=v,\ r_u=r_w=1\\p_J(u)=p_J(w)=p\\
                 h_w-h_u>0\ \mathrm{odd}}}
 \frac{h_w-h_u+1}{2}\,\om_{S,J}(u;y)\om_{S,J}(w;y).
\end{equation}
Only nonempty stable loci are included. In particular the correction vanishes if $h_v$ is even, as in Section~\ref{worked}. In Section~\ref{active} the parity is odd and the locus supporting the correction has dimension four.

\subsection{Hodge types on the surface}\label{tate}
Say that a graded mixed Hodge structure is even Tate if its odd groups vanish and each degree $2a$ is a sum of copies of $\Q(-a)$. For a projective variety we use intersection cohomology with the grading of Section~\ref{setup}. Compare the plane case of~\cite[Theorem~0.2]{BP}.

\begin{prop}\label{allTate}
For any rational ample $J$ and positive support dimension, $H^*(\cM_{S,J}(v),\Q)$ and $IH^*(Y_J(v),\Q)$ are even Tate. The same holds for the intersection cohomology of every irreducible component of $M_J(v)$.
\end{prop}
\begin{proof}
For a variety $Z$ introduce an independent variable $w$ and use the compactly supported Hodge polynomial
\[
 E(Z;y,w)=\sum_{a,p,q'}(-1)^a y^{p+q'}w^{p-q'}
 h^{p,q'}(H_c^a(Z,\Q)).
\]
Here $h^{p,q'}$ is the dimension in bidegree $(p,q')$ of the weight-$(p+q')$ graded piece. This polynomial specializes to $P$ at $w=1$ and takes $\mathbb A^1$ to $y^2=q$. It is additive and multiplicative by the exact sequences and the K\"unneth formula. On frame quotients use division by the group polynomial, equivalently the expansion for compact supports by the frame calculation in Section~\ref{frames}. Each step removes a vector subbundle, so the same argument applies to $E$. Adams operations substitute $(y^k,w^k)$ for $(y,w)$.

Form $\cA^E$ by replacing $P$ in~\eqref{eq:total} by $E$. We claim that $\cA^E$ is independent of $w$. First perform the self-stability calculation of Section~\ref{sec:attractors} with this realization. Rotation uses only additivity and the affine fibers in~\eqref{eq:potential}. The middle factor calculation counts extensions by powers of $q$ and quotients by general linear groups. The point calculation in Section~\ref{sub:mot} holds before realization and $S$ is even Tate by the blow-up formula or the cohomology of the quadric. The remaining factors for vertex simples involve only general linear groups. Thus for each $D>0$ the self-stability logarithmic coefficient is independent of $w$. No assertion about a two-variable realization of a half Tate object is needed here.

This determines the entire series by induction on height. Indeed, for the self-stability $\theta_D=B(D,-)$ the coefficient
\[
 [x^D]\log_\circ\pr_{\theta_D}(\cA^E)
\]
equals $[x^D]\cA^E$ plus a polynomial in lower-height coefficients with scalars in $\Q(y)$. In the three-factor decomposition only the middle factor can supply the single term of degree $D$, and terms of order at least two in the logarithm have smaller input heights. This proves the claim. The same triangular argument applies to every middle factor. In positive rank~\eqref{middle} and the window coverage therefore give $w$-independence for the surface stack, with $B\GL_r$ at the plane endpoints. For curves the box factorization in the proof of Proposition~\ref{prop:Jcurve} gives the same conclusion for the twisted class and hence for the original stack.

The stack is smooth of dimension $m_v$ and its good moduli space is projective. The weight theorem~\cite[Theorem~1.1]{Kgood} and proper pushforward give purity of its ordinary and compactly supported cohomology in each degree. Consequently only degree $a$ contributes to $y^a$ in $E$, with a single sign. Independence of $w$ forces all off-diagonal Hodge numbers to vanish. Duality gives the ordinary even Tate assertion.

For the ordinary direct image of $\Q[m_v]$ the perverse spectral sequence has terms
\[
 H^a(M_J(v),\mathcal P_J^i(v))\ \Longrightarrow\
 H^{a+i+m_v}(\cM_{S,J}(v),\Q).
\]
Each term is pure of weight $a+i+m_v$, so the differentials vanish. Convergence in each degree follows from boundedness below and finite cohomological dimension on the base. In degree $i=1$ the intermediate extension of the constant variation on the stable open is a summand by purity and semisimplicity. The variation is constant also as a Hodge structure, coming from $H^0(B\Gm)$. Its cohomology in degree $a$ is $IH^{a+D_v}(Y_J(v),\Q)$, a subquotient of $H^{a+D_v}(\cM_{S,J}(v),\Q)$ via the abutment filtration. Subquotients of an even Tate structure in that degree are again even Tate. This proves the assertion for the stable closure.

Finally the moduli space is covered by finitely many images of products of components of stable closures under direct sum. This follows from polystability and the bounds of Section~\ref{sub:ordered}. An irreducible component is the image of one such product. The finite surjection is finite \'etale over a dense smooth open after reduction. There the constant variation splits off by the unit and normalized trace. Intermediate extension and the decomposition theorem for the finite map give the corresponding summand on the component, with no dimension shift. The result follows by K\"unneth.
\end{proof}

Thus the intersection polynomial in~\eqref{ic} determines the Hodge numbers. For a nonempty stable closure the coefficients of $\IP(Y_J(v);y)$ in $q$ are nonnegative, symmetric and unimodal by intersection cohomology duality and hard Lefschetz.

\section{The Hall logarithm and the commutative series}\label{denom}
The ordered product and the ordinary product give different denominators on a wall. To compare them, truncate every series at a fixed rank, so each logarithm, exponential and bracket involves only finitely many terms. Fix $p$ and a class $v$ of rank $r>0$ with $p_J(v)=p$. We use the bracket $[F,G]_\circ=F\circ G-G\circ F$.

\subsection{Factorization and arithmetic bounds}
\begin{prop}\label{ordered}
In positive rank, for every $p$ one has the ordered factorization
\begin{equation}\label{order}
 I_{J,p}=\mathop{\prod\nolimits^{\circ}}_{a\in\Q}^{\nearrow} I_{\xi,p,a},
 \qquad
 I_{\xi,p,a}=\Exp\left(\sum_{\substack{p_J(u)=p\\\mu_H(u)=a}}
             \frac{\om_{S,J}(u;y)}{s(y)}z^u\right).
\end{equation}
Smaller $a$ occur on the left. In particular $\om_{S,J}$, $\ov_{X,J}$ and $C_{S,J}$ agree when $b$ vanishes on the represented classes in the slice, including $J=H$. For $r=r_v>0$, write $\lcm(1,\ldots,r)$ for the least common multiple of the indicated integers. Then
\[
 \lcm(1,\ldots,r)\,\ov_{X,J}(v;y)\in\Z[y,y^{-1}],\qquad
 (y-1)^{r-1}C_{S,J}(v;y)\text{ is regular at }y=1 .
\]
For each $r\ge2$ the first bound is sharp on a primitive class on $\PP^1\times\PP^1$. The second bound is sharp on a primitive class on the blow-up of $\PP^2$ at one point.
\end{prop}

For the product in~\eqref{order} use Proposition~\ref{factorsJ}. Within each factor the exponential is commutative. Indeed~\eqref{xidt} and~\eqref{geometriccount} give
\[
 s(y)[z^u]\Log I_{\xi,p,a}=\Omega_{X,\xi_J}(u;y)=\om_{S,J}(u;y)
 \qquad(p_J(u)=p,\ \mu_H(u)=a).
\]
If $b$ vanishes on all represented classes, their $\mu_H$ values agree. There is just one nontrivial factor and ordinary cover inversion gives the asserted agreement. We next prove the two bounds. Section~\ref{sharp} proves their optimality.

\begin{lem}\label{root}
Put $G=\log_\circ I_{J,p}$. Its coefficients have at most simple poles on $\C^\times$, all at roots of unity. For a root of unity $\zeta$ let $l$ be the order of $\zeta^2$. If $l>1$, the coefficients of
\[
 G-\frac1l\psi_l G
\]
are regular at $y=\zeta$. We use $\psi_l$ only as a linear substitution on monomials.
\end{lem}
\begin{proof}
The ordinary logarithm of each individual factor in~\eqref{order} is a sum over $u$ of the series
\begin{equation}\label{atom}
 \sum_{k\ge1}\frac{\om_{S,J}(u;y^k)}{k\,s(y^k)}z^{ku}.
\end{equation}
These satisfy both assertions. Subtracting $l^{-1}\psi_l$ of the series removes precisely the terms with $l\mid k$. We show the assertions are closed under the commutator for $\circ$, so they hold for the finite Baker--Campbell--Hausdorff expansion in every rank truncation.

For exponents $u,w$ put $j=b(u,w)$. The commutator multiplier is $t^j-t^{-j}$. At $y=\pm1$ this vanishes, so even a pair of simple poles gives at most a simple pole. At $\zeta$ with $l>1$ write each series $F$ as $l^{-1}\psi_l F$ plus a regular remainder. A mixed bracket is regular because one exponent is divisible by $l$ and $t^{lj}-t^{-lj}$ vanishes there. For two substituted terms compare the bracket with $l^{-1}\psi_l$ of the original bracket. After removing the common scalar $l^{-2}$ and the substituted coefficients, the difference of multipliers is
\[
 (T^{lj}-T^{-lj})-l(T^j-T^{-j}),\qquad T=-y^l ,
\]
since $t^{l^2 j}=T^{lj}$. At $\zeta$, $T^2=T^{l-1}=1$. For even $l$ this uses $\zeta^l=-1$. The displayed difference and its first derivative vanish, cancelling any double pole. The substituted bracket itself has at most a simple pole by the case $y=\pm1$ already proved for a bracket of the two original series. This verifies both assertions.
\end{proof}

By~\eqref{inverse} the coefficient of interest is
\begin{equation}\label{mob}
 \ov_{X,J}(v;y)=s(y)\sum_{k\mid v}\frac{\mu_{\rm ar}(k)}{k}\,[z^{v/k}]G(y^k).
\end{equation}
Here $G(y^k)$ substitutes the coefficient variable alone. At $y=\pm1$ the outer factor removes a possible simple pole. At any other root of unity $\zeta$ as in Lemma~\ref{root}, the order of $(\zeta^k)^2$ is $l/\gcd(k,l)$. Put $d=\lcm(k,l)$. The principal part of the $k$th summand before multiplication by $s$ is that of
\[
 \frac{\mu_{\rm ar}(k)}d\,[z^{v/d}]G(y^d)
\]
if $d\mid v$, and zero otherwise. When $l\mid k$ this is the original summand. Fix a prime dividing $l$. Among the square-free $k$ for which $d\mid v$, adjoining or removing that prime preserves $d$ and reverses $\mu_{\rm ar}(k)$. Thus the poles cancel. A rational function over $\Q$ with no poles in $\C^\times$ is a Laurent polynomial.

For the denominator, each coefficient of $I_{J,p}$ has an integral Laurent expansion at infinity. This follows from the Quot presentation, since $P(\GL_N)=\prod_{i=0}^{N-1}(q^N-q^i)$ is monic. The quantum twists are Laurent units. In~\eqref{mob} a term of logarithmic length $n$ has possible denominator $nk$ and $nk\le r$ because all input ranks are positive. The expansion at infinity therefore has denominator dividing $\lcm(1,\ldots,r)$, as does the Laurent polynomial itself.

For $C_{S,J}$ use~\eqref{order} and~\eqref{atom}. Each term of~\eqref{atom} has at most a simple pole at $1$ and consumes at least one unit of rank. In every contribution of total rank $r$ there are at most $r$ such terms, including after expansion of the ordinary logarithm and Adams substitutions. Twists are regular at $1$. Multiplication by $s$ reduces the possible pole order to $r-1$.

\section{Two families attaining the bounds}\label{sharp}
We use two pairs of stable line bundles $U,V$ with equal $p_J$. On the quadric the intersection product is $(a,b)\cdot(c,d)=ad+bc$. On the blow-up $S_1$ of the plane at one point let $l$ be the pullback of a line and $E=L_1$ the exceptional curve. Here $d=\dim\Ext^1_S(V,U)$ denotes an arrow multiplicity. The charge map is always written with an argument, as in $d([U])$.
\begin{center}
\refstepcounter{table}\label{tab:sharp}\small\noindent Table~\thetable.\enspace Stable line bundles at two walls.\par\smallskip
\begin{tabular}{@{}llllcc@{}}
\toprule
$S$ & $J$ & $U$ & $V$ & $p_J$ & $d$\\
\midrule
$\PP^1\times\PP^1$ & $(1,2)$ & $\cO(0,-1)$ & $\cO(-1,1)$ & $(-1,0)$ & $2$\\
$S_1$ & $2l-E$ & $\cO(l)$ & $\cO(2l-2E)$ & $(2,3)$ & $1$\\
\bottomrule
\end{tabular}
\end{center}
In both cases $\Ext^j_S(U,V)=0$ for all $j$ and $\Ext^j(V,U)=0$ for $j\ne1$. Indeed there are no morphisms between distinct stable factors, $\Ext^2$ vanishes by~\eqref{ext}, and Riemann--Roch gives $\chi_S(U,V)=0$, $\chi_S(V,U)=-d$. Also $\Ext^1(U,U)=\Ext^1(V,V)=0$. For pairwise nonisomorphic stable factors $F_i$ the extension quiver has one vertex for each $F_i$ and one arrow $i\to j$ for each element of a chosen basis of $\Ext^1_S(F_i,F_j)$. In our two examples the extension quivers have vertices $Q_0=\{2,3\}$ with $2$ representing $U$ and $3$ representing $V$, using the active vertices of the two surface models in Sections~\ref{model:8a} and~\ref{model:8b}.

On the quadric interchange the rulings and take $T=(\cO,\cO(0,1),\cO(1,1),\cO(1,2))$. Its $J$-degrees are $0,1,3,4$ and $J\cdot H=6$. On $S_1$ twist the thread of Section~\ref{model:8b} by $\cO(2l-E)$. The degrees are $3,4,5,6$ with $J\cdot H=5$. Thus both pairs lie in the respective windows. In each case~\eqref{eq:charge} gives $d([U])=\vct_2$, $d([V])=\vct_3$. The only active arrows go from $3$ to $2$ and there is no active relation.
\begin{center}\begin{minipage}{\linewidth}\centering
\begin{tikzpicture}
\foreach \x/\name in {0/{\PP^1\times\PP^1},7/{S_1}}{
 \node[vtx] (a\x) at (\x,0) {$3$};
 \node[vtx] (b\x) at (\x+3,0) {$2$};
 \node at (\x+1.5,-.78) {$\name$};
}
\draw[arr] (a0) -- node[mult] {$2$} (b0);
\draw[arr] (a7) -- node[mult] {$1$} (b7);
\end{tikzpicture}
\DiagramCaption{sharp}{The active subquivers. A label $d$ denotes the arrows $\aaQ{3}{2}{j}$ for $1\le j\le d$.}
\end{minipage}\end{center}

Fix $n\ge1$ and $v=n[U]+[V]$ of rank $r=n+1$. The class is primitive. On the quadric the first coordinate of $c_1$ is $-1$. On $S_1$ the coefficient of $l$ is $n+2$, coprime to $n+1$. Every semistable $F$ of class $v$ is an extension
\[
 0\longrightarrow U^{\oplus n}\longrightarrow F\longrightarrow V\longrightarrow0 .
\]
Indeed $\chi_S(U,F)=n$ and~\eqref{ext} give at least $n$ independent maps. Since $U$ is simple in $\mathcal E_p$ these give an injection from $U^{\oplus n}$. The quotient $G$ is torsion-free of rank one with $G^{**}\simeq V$ by its determinant. Thus $\operatorname{length}(V/G)=e(V)-e(G)=0$, so $G\simeq V$. Conversely every such extension is semistable, since its two factors have the same reduced polynomial. Thus $Y_J(v)$ is empty. Any collection of semistable objects contributing to $v$ has direct sum of this form, so all its Jordan--H\"older factors are $U,V$.

Write $z_U=z^{[U]}$, $z_V=z^{[V]}$ and use $z_U^iz_V^j$ for the ordinary basis monomial. On these factors the stack series through $z_V$-degree one is $F(z_U)\circ F(z_V)$, where
\[
 F(Z)=\sum_{k\ge0}\frac{t^{k^2}}{P(\GL_k)} Z^k,\qquad
 \log F(Z)=\sum_{k\ge1}\frac{Z^k}{k\,s(y^k)} .
\]
For $i[U]+[V]$ the extension stack is $[\mathbb A^{di}/(\GL_i\times\Gm)]$. Indeed, for a family $\mathcal F$ over $B$ the relative derived Hom from $U$ is a rank-$i$ bundle in degree zero by base change. Its evaluation is fiberwise injective and has flat cokernel. Applying the same argument with $V$ identifies the cokernel with $V$ tensored by a line bundle from $B$. After choosing both frames locally on $B$, the extension class is a section of the trivial bundle with fiber $\Ext^1_S(V,U)\otimes\C^i$. Since $\Hom_S(V,U)=0$, no nontrivial automorphism fixes the frames, and the local extensions glue uniquely under changes of frame. The stack weight therefore equals the twisted product in the stated order, with $b(U,V)=d$. For pure multiples of $U$ the same evaluation proves the stack is $B\GL_i$. The logarithm follows by comparing coefficients in $F(qZ)=(1+tZ)F(Z)$.

\paragraph{The first perverse cohomology on the wall.}
Take $n=1$ on $S_1$. Here $\chi_S(v,v)=1$ and $m_v=-1$. The stack is $[\mathbb A^1/\Gm^2]$, the two scalars acting by the ratio of their characters. Its good moduli space is a point and $Y_J(v)$ is empty. Equivariant contraction to the origin gives
\[
 \mathcal P_J(v)=H^1\big(\mathbf R\Gamma(B\Gm^2,\Q)[-1]\big)
 =H^0(B\Gm^2,\Q)=\Q,\qquad \IC_{Y_J(v)}=0.
\]
Thus on a nonsymmetric wall the intermediate extension from the stable open in Section~\ref{sub:perv} is essential.

\subsection{The denominator in every rank}
On the quadric take $d=2$. Write $A=\log F(z_U)$, $B_V=\log F(z_V)$ and $\ad_A(C)=A\circ C-C\circ A$. With $A^{\circ 0}=1$, use $\exp_\circ(A)=\sum_{j\ge0}A^{\circ j}/j!$. Modulo terms of $z_V$-degree at least two, the Baker--Campbell--Hausdorff identity gives
\[
 \log_\circ(F(z_U)\circ F(z_V))=A+\frac{\ad_A}{1-\exp(-\ad_A)}B_V.
\]
The quotient of operators denotes the power series $((1-\exp(-x))/x)^{-1}\in1+x\Q[[x]]$ evaluated at $x=\ad_A$. It is defined in each finite truncation since $\ad_A$ raises the degree. The linear term follows by differentiating $\exp_\circ(A+\epsilon C)$ at zero and multiplying on the left by $\exp_\circ(-A)$, which gives $(1-\exp(-\ad_A))C/\ad_A$. On the space spanned by $z_U^jz_V$, let $Z$ act by raising $j$ by one. Then $\ad_A$ acts by
\[
 \sum_{k\ge1}\frac{t^{2k}-t^{-2k}}{k\,s(y^k)}Z^k
   =\log P_{\rm ad}(Z),\qquad P_{\rm ad}(Z)=(1-yZ)(1-y^{-1}Z)=1+cZ+Z^2 ,
\]
where $c=-(y+y^{-1})$. As $[z_V]B_V=1/s$ and $v$ is primitive,
\begin{align}
 \ov_{X,J}(v;y)=L_{S,J}(v;y)
 &=[Z^n]\frac{P_{\rm ad}(Z)\log P_{\rm ad}(Z)}{P_{\rm ad}(Z)-1}\notag\\
 &=\sum_{m=\lceil n/2\rceil}^{n}
  \frac{(-1)^{m+1}}{m(m+1)}\binom m{n-m} c^{2m-n}.\label{sharpden}
\end{align}
The first two values are $-(y+y^{-1})/2$ and $(1-y^2-y^{-2})/6$.

For a prime $p$ and a positive integer $N$ set $v_p(N)=\max\{i\ge0:p^i\mid N\}$. For any prime $p\le n+1$ let $p^e$ be its largest power at most $n+1$. Choose $m=\lfloor(n+1)/p^e\rfloor p^e-1$. Then $0\le n-m<p^e$ and $n-m\le m$. The integer $m+1$ has $p$-adic valuation $e$. In the product for $\binom{m}{n-m}$ each ratio $(m+1-j)/j$ for $1\le j\le n-m$ is a $p$-adic unit, since $v_p(j)<e$ gives $v_p(m+1-j)=v_p(j)$. Thus this coefficient has denominator divisible by $p^e$ in lowest terms. The powers of $c$ in~\eqref{sharpden} are distinct, and the change to Laurent coefficients is triangular with leading entries $\pm1$. Descending in the exponent recovers every coefficient in $c$ by integral operations. Hence the least common denominator is exactly $\lcm(1,\ldots,n+1)$.

\subsection{An unbounded pole order}
On $S_1$ take $d=1$. The coefficient of $z_V$ in $F(z_U)\circ F(z_V)$ is $F(tz_U)/s$. The ordinary logarithm divides this by the constant term in $z_V$, namely $F(z_U)$. Higher Adams substitutions cannot contribute to the primitive class, so
\[
 C_{S,J}(v;y)=[Z^n]\frac{F(tZ)}{F(Z)}
   =[Z^n]\exp\left(\sum_{k\ge1}
       \frac{t^k-1}{k\,s(y^k)}Z^k\right).
\]
Only $n$ copies of the linear term can contribute to order $n$ at $y=1$. Its coefficient is $(t-1)/s=y/(y-1)$, whence
\[
 \lim_{y\to1}(y-1)^n C_{S,J}(v;y)=\frac1{n!}.
\]
This proves sharpness of the second bound and completes the proof of Proposition~\ref{ordered}. In particular for $n=1$ one obtains $\om_{S,J}=0$, $\ov_{X,J}=L_{S,J}=1/2$ and $C_{S,J}=y/(y-1)$. Neither the half-integer nor the pole can be explained by divisibility of the total class.

\section{A wall with a nonempty stable locus}\label{worked}
On $S=\PP^1\times\PP^1$ put $J_z=(1,z)$ for $z>0$ rational. For the numerical class $v$ write $c=c_v$ and $c_2=c_v^2/2-\ch_2(v)$ for the second Chern number. Take
\[
 r=2,\qquad c=(0,1),\qquad c_2=3,\qquad e=0,\qquad
 \chi_S(v,v)=-8,\qquad D_v=9 .
\]
We compute the intersection polynomial for $J=(2,3)$, equivalent to $z=3/2$. This example separates the three counts even though the wall has stable objects.

\paragraph{Enumerating the walls.}
A saturated rank-one subsheaf and its quotient are ideal sheaves of finite subschemes tensored with line bundles. At a possible slope equality label the two classes so that
\[
 U=\mathcal I_Z(a,b),\qquad V=\mathcal I_W(-a,1-b),\qquad
 a>0,\qquad za+b=1/2 .
\]
The case $a=0$ is impossible because $b$ is integral. Since $c_2=\operatorname{length}(Z)+\operatorname{length}(W)+(a,b)\cdot(-a,1-b)$, the sum $N$ of the lengths satisfies
\[
 N=3-a(1-2b)\ge0.
\]
Thus $b\le0$ and there are only four candidates. Before the first wall the moduli space is empty. Indeed on the generic fiber of class $(1,0)$ a rank-two sheaf restricts to a bundle of degree one. After twisting the restriction by degree $-1$ its Euler characteristic is one, so it has a section. A resulting line of degree at least one extends by saturation to a subsheaf of first Chern class $(a',b')$ with $b'\ge1$. Semistability forces $a'<0$ and $z\ge(b'-1/2)/(-a')$. The second Chern number gives $(-a')(2b'-1)\le3$, hence $z\ge1/6$.

Write $P_j=P(\PP^j;y)=1+q+\cdots+q^j$ for $j\ge0$ and $S_q=P(S;y)=(1+q)^2$. The subscript in $S_{q^2}$ denotes substitution of $q^2$ for $q$. For the Hilbert scheme $S^{[i]}$ of length-$i$ subschemes set $H_i=P(S^{[i]};y)$. Then
\[
 H_0=1,\qquad H_1=S_q,\qquad
 H_2=\tfrac12\big(S_q^2+S_{q^2}\big)+qS_q .
\]
Indeed the symmetric square has the invariant cohomology of $S^2$, and Hilbert--Chow replaces the diagonal by a $\PP^1$-bundle.

\paragraph{Crossing one slope wall.}
Outside the four walls every semistable sheaf in class $v$ is slope stable. At a wall take the common stack of slope-semistable sheaves there, allowing either order of constant terms. Both adjacent stable loci lie in this stack, since a violating saturated subsheaf would have crossed another candidate equality. Objects of the common stack unstable on the right are precisely extensions with $U$ below $V$. Those unstable on the left have the reverse order. In each direction the saturated destabilizing subsheaf is unique. Two distinct saturated sublines would be generically independent, and the inequality for their determinant would contradict the sum of their slopes on the unstable side.

At the wall the two rank-one factors have no Hom in either direction since they have different first Chern classes of the same degree. Their second extension groups vanish by slope. Thus the extension stack contributions in the two directions are powers of $q$ over the product of the rank-one stacks. The forgetful maps to the unstable loci are representable and bijective on geometric points, which suffices for $P$ by stratification in characteristic zero. This counts split extensions on both sides of the subtraction. No claim about stability of every nonsplit extension with punctual defects is needed. The stable stack is a neutral $\Gm$-gerbe over the coarse space, since the difference of determinant lines for twists $(1,0)$ and $(0,1)$ has scalar weight $3-2=1$. Equivalently a weight-one line removes scalar action from the universal sheaf, which then descends.

The change of the coarse polynomial, right minus left, is therefore
\[
 \frac{q^{-\chi_S(U,V)}-q^{-\chi_S(V,U)}}{q-1}\sum_{i+j=N}H_iH_j,\qquad
 \begin{aligned}
 \chi_S(U,V)&=(1-2a)(2-2b)-N,\\
 \chi_S(V,U)&=(1+2a)2b-N .
 \end{aligned}
\]
Substitution gives the complete calculation.
\begin{center}
\refstepcounter{table}\label{tab:wall}\small\noindent Table~\thetable.\enspace Changes in the virtual Poincar\'e polynomial from left to right.\par\smallskip
\begin{tabular}{@{}cccc@{}}
\toprule
$z$ & $(a,b,N)$ & $(-\chi_S(U,V),-\chi_S(V,U))$ & Change of $P$\\
\midrule
$1/6$ & $(3,0,0)$ & $(10,0)$ & $P_9$\\
$1/4$ & $(2,0,1)$ & $(7,1)$ & $2qP_5S_q$\\
$1/2$ & $(1,0,2)$ & $(4,2)$ & $q^2(1+q)(2H_2+S_q^2)$\\
$3/2$ & $(1,-1,0)$ & $(4,6)$ & $-q^4(1+q)$\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{The last wall.}
The only strictly semistable point is represented by $U\oplus V$ with $U=\cO(1,-1)$ and $V=\cO(-1,2)$. Both constants are zero. Their $H$-slopes are $0,2$, respectively. The refined test permits $V$ as a subobject and excludes $U$. Since $N=0$, every saturated subobject of equal slope is one of these line bundles, with no further comparison of constants. Increasing $z$ raises the slope of $U$ and lowers that of $V$. Thus the refined test selects the right chamber. The universal projective extension families give bijections on closed points from $\PP\Ext^1(U,V)=\PP^3$ and $\PP\Ext^1(V,U)=\PP^5$ to the right and left exceptional fibers, respectively. Indeed a second equal-slope subline in the opposite direction would split the extension since $N=0$. Over $\C$ these bijective morphisms are piecewise isomorphisms on the reductions, by generic separability and Noetherian induction. Thus they determine dimensions and virtual polynomials. Both neighboring moduli spaces are smooth of dimension nine and the open common to both is dense by the fiber dimensions. The right contraction is small, meaning that the codimension of the locus of fibers of dimension at least $j$ exceeds $2j$ for every $j>0$, since $2\cdot3<9$.

\begin{center}
\begin{tikzpicture}[arrowblue,>=Stealth,thick,align=center]
\node (a) at (0,0) {Left chamber\\$\PP^5$};
\node (b) at (5,-1.1) {Wall\\$[U\oplus V]$};
\node (c) at (10,0) {Right chamber\\$\PP^3$};
\draw[->] (a) -- node[midway,above,sloped,font=\small] {$z<3/2$} (b);
\draw[->] (c) -- node[midway,above,sloped,font=\small] {$z>3/2$} (b);
\end{tikzpicture}
\DiagramCaption{lastwall}{Contractions at the fourth wall. The two exceptional fibers have different dimensions.}
\end{center}
The labels below the chamber names give the fibers over the strictly semistable point. Write $P_R$ for the polynomial on the right and $P_L$ for the one on the left. Adding the rows gives
\begin{align*}
 P_R&=1+3q+10q^2+22q^3+36q^4+36q^5+22q^6+10q^7+3q^8+q^9,\\
 P_L&=P_R+q^4+q^5 .
\end{align*}
The common open has polynomial $P_R-P_3$. Its stable stack contributes $(P_R-P_3)/(q-1)$, by the weight-one determinant line above. Over the polystable point the two extension spaces of dimensions $4$ and $6$, each modulo $\Gm^2$, meet in the split orbit. Their combined stack polynomial is $(q^4+q^6-1)/(q-1)^2$, with the split object counted once. The two ordered flags have normalized weights $t^{-8}q^4/(q-1)^2$ and $t^{-8}q^6/(q-1)^2$. The ordinary product of the two line weights is $t^{-8}q^5/(q-1)^2$. Since $v$ is primitive, Theorem~\ref{icmap} and~\eqref{LC}--\eqref{inverse} give
\begin{equation}\label{answer}
 \om_{S,J}=t^{-9}P_R,\qquad
 L_{S,J}=\ov_{X,J}=t^{-9}\left(P_R+\frac{q^4+q^5}{2}\right),\qquad
 C_{S,J}=t^{-9}(P_R+q^5).
\end{equation}
In particular the three specializations at $y=1$ are $-144,-145,-145$, respectively. Among the three expressions in~\eqref{answer}, only the intersection count uses the smaller fiber. The degree-one Betti count also equals $t^{-9}P_R$ by~\eqref{ranktwoP}, since $h_v=2$.

\section{Four counts on the first Hirzebruch surface}\label{active}
Let $S=\mathbb F_1=S_1$ with $l,E$ as in Section~\ref{sharp}. Put $f=l-E$, the class of a ruling fiber. Then $E^2=-1$, $E\cdot f=1$, $f^2=0$ and $H=2E+3f$. Take
\begin{equation}\label{Fclass}
 J=2l-E,\qquad r_v=2,\qquad c_v=3l-2E=E+3f,\qquad
 c_2=4,\qquad e_v=4.
\end{equation}
Thus $p_J(v)=(2,2)$, $h_v=7$, $m_v=7$ and $D_v=8$. We compute the same class by varying the polarization and by varying the weight in the four-vertex model.

\subsection{The strictly semistable stratum}
A rank-one factor of this reduced polynomial is an ideal of points twisted by a divisor $A$ with $J\cdot A=2$. Write $A=a l-(2a-2)E$. Riemann--Roch gives
\[
 e(\cO(A))=3a(3-a)/2\ge2.
\]
The only possibilities are $a=1,2$, both with punctual length one. For $x\in S$ put $\mathcal I_x=\ker(\cO_S\to\cO_x)$. The strictly polystable sheaves are
\[
 U_x\oplus V_z,\qquad
 U_x=\mathcal I_x(l),\qquad V_z=\mathcal I_z(2f),\qquad (x,z)\in S\times S.
\]
Use $u=[U_x]$, $w=[V_z]$ and write $\iota:S\times S\to M_J(v)$ for the finite direct sum map. Its factors are distinguished by their determinants even when $x=z$. Their anticanonical degrees are $3,4$. By~\eqref{ext} and stability, Riemann--Roch determines all the arrow spaces in the extension quiver, in which an arrow $i\to j$ represents a basis vector of $\Ext^1$ from the object at $i$ to the object at $j$.
\begin{center}
\begin{tikzpicture}
\node[vtx] (u) at (0,0) {$1$};
\node[vtx] (v) at (5,0) {$2$};
\draw[arr] (u) to[bend left=16] node[mult] {$2$} (v);
\draw[arr] (v) to[bend left=16] node[mult] {$3$} (u);
\draw[arr] (u) to[out=145,in=215,looseness=9] node[mult,left] {$2$} (u);
\draw[arr] (v) to[out=35,in=-35,looseness=9] node[mult,right] {$2$} (v);
\node at (0,-.72) {$U_x$};
\node at (5,-.72) {$V_z$};
\end{tikzpicture}
\DiagramCaption{Fext}{The extension quiver at $U_x\oplus V_z$. A label $d$ on $i\to j$ stands for $\aaQ{i}{j}{a}$, $1\le a\le d$. The surface quiver appears in Figure~\ref{fig:t8b}.}
\end{center}
In particular $\dim\Ext^1(U_x,V_z)=2$ and $\dim\Ext^1(V_z,U_x)=3$. The refined test permits $V_z$ as a subobject and excludes $U_x$. Over the split class the universal projective family of nonsplit extensions with subobject $V_z$ gives a bijection from $\PP\Ext^1(U_x,V_z)=\PP^1$ to the closed points of the fiber. Indeed the subobject is unique and the two scalars act on the extension by their ratio. In particular the fiber has dimension one. All refined semistables are stable since the two factors have different $H$-slopes. Theorem~\ref{allwall} with $\ell=2$, $\beta(\mathbf n)=1$ gives
\begin{equation}\label{Fperv}
 \mathcal P_J(v)\simeq\IC_{Y_J(v)}\oplus\iota_*\Q_{S\times S}[4].
\end{equation}
For comparison, take the multiset with five copies of $u$ and one of $w$, of total class $5u+w$. Here $\ell=6$ and $\beta(\mathbf n)=5$. Since $D_u=D_w=2$, we have $j_{\min}=0$ while $j_{\rm glob}=1$. At $j=0$ its perverse summand is nonzero, but $g_u=4$ and the fifth exterior power of the cohomology of $S$ vanishes. This concerns just this multiset.

Returning to~\eqref{Fclass}, the two loops at each vertex record the motion of the points. The extra summand thus has four-dimensional support.

\subsection{Varying the ruling polarization}
Put $J_\lambda=E+(1+\lambda)f$ for rational $\lambda\ge1$, so $J_1=J$. For a slope tie write the two rank-one determinants as $A=iE+jf$ and $B=c_v-A$, with $i\ge1$ by interchanging them. If $N$ is the sum of the two punctual lengths, then
\begin{align*}
 J_\lambda\cdot(A-c_v/2)&=(i-\tfrac12)\lambda+j-\tfrac32,\\
 N=4-A\cdot B&=4-i^2-2i+(2i-1)j\ge0.
\end{align*}
A tie requires $j\le2-i$. For $i\ge2$ the second line forces $j>0$, leaving only $i=1$ and $j=-1,0,1$. The corresponding values of $\lambda$ are $5,3,1$.

The chamber $\lambda>5$ is empty. Indeed the restriction to the generic ruling fiber has rank two and degree one, so twisting by degree $-1$ gives Euler characteristic one. A nonzero section produces a saturated subline of degree at least one. Extending and saturating on the surface yields $i\ge1$ and the same bound $N\ge0$, forcing a positive slope difference for $\lambda>5$.

At each wall write $A_a=\mathcal I_Z(A)$, $B_b=\mathcal I_W(B)$ with lengths $a,b$ and $a+b=N=1+j$. Direct substitution into Riemann--Roch gives
\[
 -\chi_S(B_b,A_a)=6-3j,\qquad -\chi_S(A_a,B_b)=1+j .
\]
Both Hom groups vanish by the distinct determinants of equal degree, and both second extension groups vanish by slope. In the stack of slope-semistables at the wall the chamber above excludes the extensions with subobject $A_a$, while the chamber below excludes those with subobject $B_b$. As in Section~\ref{worked}, two saturated subobjects in the same direction coincide. Indeed the map from one to the quotient of the other vanishes, and saturation forces equality. The common scalar gerbe on each stable locus is neutral. For a fixed point $o\in S$ the determinant lines of $\mathbf R\Gamma(F(f))$, $\mathbf R\Gamma(F)$ and the derived fiber $F|_o^{\mathbf L}$, with exponents $1,-1,-1$, give scalar weight $7-4-2=1$.

Keep $P_d=1+\cdots+q^d$ and $S_q,H_a$ from Section~\ref{worked}, now for $S_1$, which also has polynomial $(1+q)^2$. In particular $H_2=1+3q+6q^2+3q^3+q^4$. On decreasing $\lambda$ across $5$ and $3$ the successive changes are
\[
 \frac{q^{6-3j}-q^{1+j}}{q-1}\sum_{a+b=1+j}H_aH_b
   \ =\ \begin{cases}
        P_8& j=-1,\\
        2qP_4S_q& j=0.
       \end{cases}
\]
Division by $q-1$ accounts for the two rank-one scalars and the single scalar of the stable total sheaf.

\paragraph{The constant terms at the last wall.}
Here $A=l$, $B=2f$ and $a+b=2$. Both line bundles have Euler characteristic three. Within the common slope-semistable stack the forbidden saturated subobjects are
\[
 \begin{array}{c|ccc}
 \text{test}&\multicolumn{3}{c}{\text{excluded subobjects}}\\ \hline
 \lambda>1\text{ close to }1&A_0&A_1&A_2\\
 \xi_J&A_0&A_1&B_0\\
 (\mu_J,\nu,+\mu_H)&A_0&B_1&B_0 .
 \end{array}
\]
The last test reverses only the final comparison. It is also the refinement using $3J-H=E+3f$ in place of $H$. Each row consists of disjoint exclusions. For opposite types $A_a,B_b$ to occur together, $A_a$ must map nontrivially to the quotient of determinant $A$ and length $2-b$, so $a+b\ge2$. The determinant comparison rules out a map into $B_b$ itself. This proves disjointness for the indicated pairs.

The refined test removes the exclusion of $A_2$ and adds that of $B_0$. Their intersection cancels. The net change is $(q^3-q^2)H_2/(q-1)=q^2H_2$. Thus the refined test differs from a perturbation of the polarization alone. Its moduli space is smooth projective of dimension eight. The locus over the strictly semistable stratum has dimension $4+1=5$, so the original stable open is dense. By Theorem~\ref{icmap} we obtain
\begin{align}
 P_v&:=\IP(Y_J(v);y)=P_8+2qP_4S_q+q^2H_2\notag\\
  &=1+3q+8q^2+12q^3+15q^4+12q^5+8q^6+3q^7+q^8.\label{Fpoly}
\end{align}
The third row adds $(q^3-q^2)S_q^2/(q-1)=q^2S_q^2$ to $P_v$.

\subsection{Comparing the four answers}
Put $R_v=q^2S_q^2$. The product of the two rank-one intersection counts is $t^{-4}S_q^2=t^{-8}R_v$. In the ordered factorization the coefficient of the split pair has multiplier $t$ since $b(u,w)=1$. Each rank-one stack coefficient is its intersection count divided by $s(y)$. The quadratic terms of the two logarithms therefore give the respective multipliers
\[
 \frac{t-(t+t^{-1})/2}{s(y)}=\frac12,\qquad
 \frac{t-1}{s(y)}=\frac{y}{y-1}.
\]
No higher power contributes since each factor has positive rank. As $v$ is primitive,~\eqref{Fperv} and~\eqref{Fpoly} give
\begin{equation}\label{fouranswers}
 \begin{aligned}
  t^8\om_{S,J}(v;y)&=P_v, & t^8\Pi_{S,J}(v;y)&=P_v+R_v,\\
  t^8 L_{S,J}(v;y)=t^8\ov_{X,J}(v;y)&=P_v+\tfrac12R_v, &
  t^8 C_{S,J}(v;y)&=P_v+\frac{y}{y-1}R_v .
 \end{aligned}
\end{equation}
The three expressions regular at $y=1$ give
\[
 \om_{S,J}(v;1)=63,\qquad
 \ov_{X,J}(v;1)=71,\qquad
 \Pi_{S,J}(v;1)=79 .
\]
The commutative coefficient $C_{S,J}(v;y)$ has a simple pole at $y=1$ with residue $16$.

\paragraph{The two chambers of the four-vertex quiver.}
Use the twist of the thread in Section~\ref{sharp}. Removing one point from each line bundle adds $\delta=(1,1,1,1)$ to each charge. Thus
\[
 d(u)=\delta+\vct_2,\qquad d(w)=\delta+\vct_3,\qquad D=d(v)=(2,3,3,2).
\]
The window holds by the same strict slope inequalities. In the vertex order of Figure~\ref{fig:t8b}, rank and anticanonical degree have rows $(-1,1,1,-1)$ and $(-5,3,4,-2)$. Use the following rows as successive lexicographic tests, scaling the last coordinate of $\beta_v$ by two.
\[
 \begin{pmatrix}
 -1&0&0&1\\
 -3&1&1&0\\
 3&1&-1&-3
 \end{pmatrix}.
\]
Write $R_1,R_2,R_3$ for the displayed rows and take
\[
 \theta_\pm=R_1+\epsilon_{\rm ch} R_2\pm\epsilon_{\rm ch}^2R_3,\qquad 0<\epsilon_{\rm ch}\ll1 .
\]
On the finite box $[0,D]$ these weights preserve the lexicographic signs with third row $\pm R_3$. If $a\in\Lambda_Q$ is killed by all three rows, then $a_1=a_4$, $a_2=a_3$ and $2a_2=3a_1$. Thus $a\in\Z D$ and both weights are generic for $D$. Theorem~\ref{compare} gives $t^8\Omega_{\theta_+}(D;y)=P_v$. To evaluate the opposite chamber, use the middle factor for the first two rows. The only nontrivial splitting of $v$ in this factor is $u+w$. The last row is positive on $d(u)$ and negative on $d(w)$. Thus the positive factor precedes the negative one in the order $(u,w)$ for $\theta_+$ and $(w,u)$ for $\theta_-$. To obtain the middle coefficient we subtract their product. Since $D$ is primitive and $b(u,w)=1$,
\[
 \Omega_{\theta_\pm}(D;y)
    =s(y)\bigl(a_J(v)-t^{\pm1}a_J(u)a_J(w)\bigr).
\]
Subtracting the two identities yields
\[
 \Omega_{\theta_-}(D;y)-\Omega_{\theta_+}(D;y)
  =s(y)(t-t^{-1})a_J(u)a_J(w)=t^{-8}R_v .
\]
In this example the second chamber therefore computes $\Pi_{S,J}$. The equality uses the unit pairing and the single splitting.

For a direct check of~\eqref{eq:qvertex}, the four vertices give $2\cdot3\cdot3\cdot2=36$ choices of partitions. The chamber parameter $\epsilon_{\rm ch}$ is chosen before the infinitesimal $\epsilon$ of~\eqref{eq:epsilon}. For any fixed history of splits, the updates are linear in the initial weights. There are finitely many such histories, so we may choose $\epsilon_{\rm ch}$ small enough that the first nonzero chamber coefficient decides each comparison unless all three vanish. The label perturbation then resolves the remaining ties.

Write $C_i^\pm$ for column $i$ of the displayed matrix with the chosen last-row sign. For a list of length $a$, initialize leaf $j$ of size $k$ at vertex $i$ by the lexicographically ordered integer vector
\[
 (ak C_i^\pm,\ a e_j-\mathbf1),\qquad
 e_j=(\delta_{jh})_{h=1}^a,\qquad \mathbf1=(1,\ldots,1)\in\Z^a .
\]
Here $\delta_{jh}$ is one for $j=h$ and zero otherwise. The factor $a$ clears the mean in~\eqref{eq:epsilon}. At a split $P=U\sqcup V$ with $m\lambda(U)>0$ the signs of $m$ and $\lambda(U)$ agree. Multiplying the update in~\eqref{eq:update} by $|m|$ gives the integral vector
\[
 |m|\lambda_j+|\lambda(U)|B(a_P,\gamma_j),\qquad j\in P,
\]
where $|\lambda(U)|$ means the vector with its lexicographic sign made positive. The scale factor is common to all labels at the node, so it preserves the subsequent tests. To sum the resulting Laurent polynomials with the cover weights, use the common denominator $144[2]_y^4[3]_y^2$. Indeed, for each vertex the integer
\[
 \frac{D_i!}{\prod_{k\ge1}k^{n_{ik}}n_{ik}!}
\]
counts permutations of the indicated cycle type. Thus $2!3!3!2!=144$ clears the numerical factors. Across the four vertices there can be at most four parts of size two and two parts of size three. Dividing the sum by the common denominator gives the following coefficients.
\[
 \begin{array}{c|rrrrrrrrr}
  [q^a]\ \backslash\ a&0&1&2&3&4&5&6&7&8\\\hline
  t^8\Omega_{\theta_+}(D;y)&1&3&8&12&15&12&8&3&1\\
  t^8\Omega_{\theta_-}(D;y)&1&3&9&16&21&16&9&3&1
 \end{array}
\]

\section{Models in degrees nine to six}\label{sec:toric}

We give a reference model for each surface type, starting with the toric cases. The plane also has a useful second model for the line bundle classes. For~$m\le3$ choose coordinates making the centers coordinate points. Section~\ref{sec:blocks} treats~$4\le m\le8$.

\subsection{Boundary divisors and coordinates}
For the five toric line bundle models, number the components~$C_1,\ldots,C_N$ of~$S\setminus(\C^\times)^2$ cyclically. In torus coordinates~$u,v$ the form~$(du/u)\wedge(dv/v)$ has divisor~$-\sum_i C_i$, so~$H=\sum_i C_i$. Take
\begin{equation}\label{eq:boundary}
 B_i=\sum_{k=2}^i C_k,\qquad T_i=\cO_S(B_i)\quad(1\le i\le N),\qquad
 \delta=(1,\ldots,1).
\end{equation}
Thus~$B_1=0$ and~$T_1=\cO_S$. Proposition~\ref{prop:toric} verifies these threads and their presentations.

Let~$z_i$ be the canonical section of~$\cO_S(C_i)$ with divisor~$C_i$. A monomial~$\prod_k z_k^{b_k}$, $b_k\ge0$, beside a solid arrow~$i\to j$ represents a map~$T_j\to T_i$. Its divisor~$A=\sum_k b_k C_k$ satisfies~$A\sim B_i-B_j$, where~$\sim$ denotes linear equivalence. In~$\cO_S(B_i-B_j)$ the section is the character~$u^a v^b$ with~$\operatorname{div}(u^a v^b)=A-B_i+B_j$ and~$a,b\in\Z$. It takes value one at~$(1,1)$. Pair lists in order and multiply as in~\eqref{eq:path}. Crossings carry no vertices. For the first cut shown,
\begin{equation}\label{eq:toricW}
 W=\sum_{i,j}\sum_{s=1}^{m^c_{ij}}
 \ccQ{i}{j}{s}\rrQ{j}{i}{s},\qquad
 \rrQ{j}{i}{s}=\partial_{\ccQ{i}{j}{s}} W .
\end{equation}

\paragraph{Two sheaves in the same coordinates.}
Fix~$x\in S$ closed and put~$\mathcal I_x=\ker(\cO_S\to\cO_x)$. Let~$C$ be a general line or its pullback on~$S_m$. On the quadric with projections~$\pi_1,\pi_2$ write~$\cO(a,b)=\pi_1^*\cO_{\PP^1}(a)\otimes\pi_2^*\cO_{\PP^1}(b)$, with~$(a,b)\cdot(c,d)=ad+bc$. There take~$C$ a fiber of~$\pi_1$, of class~$(1,0)$. For the ideal and the twisted structure sheaf we obtain
\begin{equation}\label{eq:toricvec}
\begin{aligned}
 D_x&=d_T([\mathcal I_x])=(0,1,\ldots,1),\\
 D_C&=d_T([\cO_C(-H)])=\big((B_i+H)\cdot C-1\big)_{i=1}^N .
\end{aligned}
\end{equation}
Indeed~$0\to\mathcal I_x\to\cO_S\to\cO_x\to0$ gives~$\Ext^1(T_i,\mathcal I_x)\simeq T_i(x)^\vee$ for~$i>1$ by exceptionality and~$\HH_S(T_1,\mathcal I_x)=0$. Here~$\alpha=-H\cdot C_1<0$ and~$p(\mathcal I_x)=(0,0)<p(T_1)=(0,1)$. As~$C\simeq\PP^1$ and~$B_i\cdot C\ge0$, the restriction~$T_i^\vee(-H)|_C$ has negative degree. Only~$H^1$ contributes, of dimension~$(B_i+H)\cdot C-1$. This twist for a single curve can be smaller than the uniform bound in Proposition~\ref{prop:curve}.

The maps also have a common description in the five models. For a solid arrow $a:i\to j$ represented by a section $s_a$ of $\cO_S(B_i-B_j)$, the ideal representation uses the dual of $s_a(x):T_j(x)\to T_i(x)$ if $j>1$, and the zero map if $j=1$. For the curve representation the arrow acts by
\[
 H^1(C,\cO_C(-H-B_i))\xrightarrow{\ \cdot s_a|_C\ }
 H^1(C,\cO_C(-H-B_j)).
\]
These formulas follow by naturality of the connecting maps and by restriction, respectively. All cut arrows act by zero for the sheaves pushed forward along the zero section.
\ifdim\pagetotal>.45\textheight\newpage\fi
\subsubsection{An auxiliary plane model for the line bundle classes}\label{model:tangent}
Write $\PP^2=\PP V$, $V=\C^3$, and fix a basis $u_1,u_2,u_3$ with volume form $\Delta_V$ taking value one on that basis. In the thread of Section~\ref{cover} we have
\[
 (T_1,T_2,T_3)=(\cO(1),T_{\PP^2},\cO(2)),\qquad
 \delta=(1,2,1).
\]
We compute the quiver and the potential for this thread. By the Euler sequence, $\Hom(T_1,T_2)=V$ and $\Hom(T_2,T_3)=\bigwedge^2 V^\vee$. Identify the latter with $V$ by $w\mapsto\Delta_V(w,-,-)$. The composite associated to $u,w\in V$ has value $\Delta_V(w,x,u)$ at $x\in V\setminus\{0\}$. Indeed the first map gives $u$ modulo $\C x$ and the second evaluates the alternating form on $x$ and that class. Thus composition surjects onto $\Hom(T_1,T_3)=V^\vee$ with kernel $\operatorname{Sym}^2 V$.
\begin{center}
\begin{tikzpicture}
\node[vtx] (v1) at (-2.3,0) {$1$};
\node[vtx] (v2) at (2.3,0) {$2$};
\node[vtx] (v3) at (0,2.5) {$3$};
\draw[cut] (v1) -- node[mult] {$6$} (v3);
\draw[arr] (v2) -- node[mult] {$3$} (v1);
\draw[arr] (v3) -- node[mult] {$3$} (v2);
\end{tikzpicture}
\DiagramCaption{tangent}{The tangent bundle thread on the plane. After twisting by $\cO(a)$, the bundle $\cO(a)$ corresponds to the simple at vertex $2$.}
\end{center}
Use $\aaQ{2}{1}{i}$ and $\aaQ{3}{2}{i}$ for the arrows attached to $u_i$. Index the pairs $1\le i\le j\le3$ in lexicographic order by $s=1,\ldots,6$. The minimal relations and potential are
\[
 \rrQ{3}{1}{s}=
 \begin{cases}
 \aaQ{2}{1}{i}\aaQ{3}{2}{i}&i=j,\\
 \aaQ{2}{1}{i}\aaQ{3}{2}{j}+\aaQ{2}{1}{j}\aaQ{3}{2}{i}&i<j,
 \end{cases}
 \qquad
 W=\sum_{s=1}^6\ccQ{1}{3}{s}\rrQ{3}{1}{s}.
\]
There are no longer paths in the surface quiver.

\paragraph{A point and a line bundle.}
Fix $x\in V\setminus\{0\}$ and let $p=[x]\in\PP V$. Using $x$ to trivialize the tautological line at $p$ identifies $T_{\PP^2}(p)$ with $V/\C x$. The representation $\Psi\cO_p$ has spaces $\C,(V/\C x)^*,\C$ in vertex order. On the solid arrows its maps are
\[
 \aaQ{3}{2}{j}(1)=\Delta_V(u_j,x,-),\qquad
 \aaQ{2}{1}{i}(\lambda)=\lambda(u_i\bmod\C x).
\]
The composite is $\Delta_V(u_j,x,u_i)$, alternating in $i,j$, which verifies the six relations. The cut arrows vanish. This realizes the point vector $(1,2,1)$ on the same surface where the consecutive line bundle model gives $(1,1,1)$.

Now twist the entire thread by $\cO(a)$. The three complexes computing $\Psi\cO(a)$ are the derived global sections of $\cO(-1)$, $\Omega^1_{\PP^2}$ and $\cO(-2)$, respectively. Only $H^1(\PP^2,\Omega^1_{\PP^2})=\C$ survives, so $\Phi\cO(a)$ is the simple at vertex $2$. At $D=r\vct_2$ all arrow maps vanish and the semistable stack is $B\GL_r$. The chamber count is $\mathbf1_{r=1}$, agreeing with the calculation on the third axis of the consecutive line bundle model in Section~\ref{sub:coverage}.

\clearpage
\modelhead{9}{Degree nine, the plane}
For the coordinate lines of~$\PP^2$ the Beilinson helix~\cite[Example~3.3(a)]{BS} gives
\begin{equation*}
 (C_1,C_2,C_3)=(l,l,l),\qquad T=\cO\oplus\cO(1)\oplus\cO(2).
\end{equation*}
For~$V_{\rm lin}=H^0(\PP^2,\cO(1))$, multiplication~$V_{\rm lin}\otimes V_{\rm lin}\to H^0(\PP^2,\cO(2))$ is surjective with kernel~$\bigwedge^2 V_{\rm lin}$. This gives the three quadratic relations and explains the absence of a solid arrow~$3\to1$.

\begin{center}
\begin{tikzpicture}[bridge/.style={preaction={draw=white,line width=3pt,-}}]
\begin{scope}[xshift=0.0cm]
\node[vtx] (v1) at (-2.295,-1.075) {$1$};
\node[vtx] (v2) at (2.295,-1.075) {$2$};
\node[vtx] (v3) at (0.000,2.150) {$3$};
\draw[cut] (v1) -- node[mult] {$3$} (v3);
\draw[arr] (v2) -- node[mult] {$3$} (v1);
\draw[arr] (v3) -- node[mult] {$3$} (v2);
\end{scope}
\begin{scope}[xshift=6.5cm]
\node[vtx] (v1) at (-2.295,-1.075) {$1$};
\node[vtx] (v2) at (2.295,-1.075) {$2$};
\node[vtx] (v3) at (0.000,2.150) {$3$};
\draw[arr] (v1) -- node[mult] {$3$} (v3);
\draw[cut] (v2) -- node[mult] {$3$} (v1);
\draw[arr] (v3) -- node[mult] {$3$} (v2);
\end{scope}
\end{tikzpicture}
\DiagramCaption{t9}{Plane quiver before and after rotation. Each line represents three arrows. The dashed arrows change from~$1\to3$ to~$2\to1$.}
\end{center}

\paragraph{Solid arrows and their sections.}
\begin{equation*}
\begin{aligned}
 (\aaQ{3}{2}{1}, \aaQ{3}{2}{2}, \aaQ{3}{2}{3})&\longleftrightarrow (z_3, z_2, z_1),\\
 (\aaQ{2}{1}{1}, \aaQ{2}{1}{2}, \aaQ{2}{1}{3})&\longleftrightarrow (z_3, z_2, z_1) .
\end{aligned}
\end{equation*}
\paragraph{Cut arrows and relations.}
\begin{equation*}
\begin{aligned}
 \ccQ{1}{3}{1}&\longleftrightarrow \rrQ{3}{1}{1}=\aaQ{2}{1}{3}\aaQ{3}{2}{2}-\aaQ{2}{1}{2}\aaQ{3}{2}{3},\\
 \ccQ{1}{3}{2}&\longleftrightarrow \rrQ{3}{1}{2}=\aaQ{2}{1}{1}\aaQ{3}{2}{3}-\aaQ{2}{1}{3}\aaQ{3}{2}{1},\\
 \ccQ{1}{3}{3}&\longleftrightarrow \rrQ{3}{1}{3}=\aaQ{2}{1}{2}\aaQ{3}{2}{1}-\aaQ{2}{1}{1}\aaQ{3}{2}{2} .
\end{aligned}
\end{equation*}
\paragraph{Representations.}
For a point~$x$ and a line~$C$, the three representations have dimensions
\begin{equation*}
 \ddim\Psi(\cO_x)=(1,1,1),\quad
 D_x=\ddim\Phi(\mathcal I_x)=(0,1,1),\quad
 D_C=\ddim\Phi(\cO_C(-H))=(2,3,4).
\end{equation*}
The shift for~$\mathcal I_x$ can be read off from~$0\to\mathcal I_x\to\cO\to\cO_x\to0$. At vertex~$1$ the map on global sections is an isomorphism. At vertices~$2,3$ all cohomology of~$\cO(-1),\cO(-2)$ vanishes, so the boundary maps give
\begin{equation*}
 \Hom_S(T_i,\cO_x)\xrightarrow{\ \sim\ }\Ext^1_S(T_i,\mathcal I_x)
 \qquad(i=2,3).
\end{equation*}
Only the arrows~$\aaQ{3}{2}{s}$ can act nontrivially on the point ideal. Their scalars are the values of the three linear forms at~$x$, up to a common factor from the choices of bases. This recovers the homogeneous coordinates of~$x$. For the curve the last coordinate is~$h^1(\PP^1,\cO(-5))=4$.

Rotation gives $(\cO(1),\cO(2),\cO(3))$ in vertex order $(2,3,1)$. In the transported bases $\ccQ{1}{3}{s}$ becomes $\aaQ{1}{3}{s}$ and $\aaQ{2}{1}{s}$ becomes $\ccQ{2}{1}{s}$ for $1\le s\le3$.

\subsubsection{Two chambers of the plane quiver}\label{sub:twochambers}
On the face $a_1=0$ in Figure~\ref{fig:t9} only the three arrows $\aaQ{3}{2}{j}$ remain. This is the Kronecker quiver with three arrows and zero potential. Set
\begin{equation*}
 u=\vct_2,\qquad w=\vct_3,\qquad B(w,u)=3,\qquad
 D=u+w,\qquad \theta=(0,-1,1).
\end{equation*}
Thus~$\theta(a)=a_3-a_2$ and~$\pm\theta$ are generic for every~$nD$, $n\ge1$. Write~$[j]=[j]_t$ as in~\eqref{eq:update}.

\paragraph{The primitive vector.}
For~$\theta$ both orders of~$(u,w)$ give~$[3]$ in~\eqref{eq:alltrees}, cancelling~$1/2!$. A nonzero triple of scalars is stable, since its only nonzero proper submodule has charge~$u$. The zero triple admits a submodule of charge~$w$. Quotienting nonzero triples by~$\GL_1^2$ gives~$\PP^2\times B\GL_1$ since the diagonal acts trivially. With zero potential and no proper positive subcharge of weight zero,
\begin{equation*}
 \Omega_\theta(D;y)=\bal_\theta(D;y)
 =s\,t^{1+1-3}\frac{P(\PP^2;y)}{q-1}=[3]=y^2+1+y^{-2}.
\end{equation*}
For~$-\theta$ the vertex~$2$ gives a destabilizing submodule of charge~$u$ at every~$nD$. Also~$-\theta=B(nD,-)/(3n)$ on this face, so every root split fails the sign test. Both invariants vanish at all~$nD$.

\paragraph{The double.}
For~$\theta$ set~$L=\ell_2(y)=-1/(2[2])$. The four partitions of~$2D$ in~\eqref{eq:vertexsum} give
\begin{equation*}
\begin{array}{c|cccc}
\text{leaves} & 2u,2w & 2u,w,w & u,u,2w & u,u,w,w\\ \hline
\mathsf T_\theta & [12] & [6]^2 & [6]^2 & [6][3]^2\\
\text{cover and symmetry factors} & L^2 & L/2 & L/2 & 1/4
\end{array}
\end{equation*}
Label repeated leaves by~$u_i=u$ and~$w_i=w$ for~$i=1,2$. For~$(2u,w_1,w_2)$ write~$b_j$ for the perturbed weight of~$w_j$ in~\eqref{eq:epsilon}. A contributing split removes~$w_j$, leaving weight~$b_k-b_j$ on~$w_k$ for~$k\ne j$ by~\eqref{eq:update}. Only the smaller~$b_j$ works. For~$(u_1,u_2,2w)$ the same test removes the~$u_j$ of smaller absolute weight.

For~$(u_1,u_2,w_1,w_2)$ write the weights as~$-a_1,-a_2,b_1,b_2$. The magnitudes are positive and distinct by~\eqref{eq:epsilon}, with~$a_1+a_2=b_1+b_2$. A split into pairs has proportional child charges or a child with zero pairing. Removing~$u_i$ gives weights~$b_j-a_i$ on the two~$w_j$. Removing~$w_j$ next leaves weight~$b_k-b_j$ on~$w_k$, so we need~$a_i<b_j<b_k$. Starting with~$w_i$ exchanges~$a,b$. Equality of the sums forces the first magnitude to be the smallest of all four. This gives one tree with absolute pairings~$6,3,3$.

Summing and removing the double cover by~\eqref{eq:qinv} gives
\begin{align*}
 \bal_\theta(2D;y)&=[12]L^2+[6]^2L+[6][3]^2/4,\\
 \Omega_\theta(2D;y)&=\bal_\theta(2D;y)-L[3]_{-y^2}=[6].
\end{align*}
For~$c=t^3+t^{-3}$ use~$[3]_{-y^2}=[6]/[2]$, $[12]=[6](c^2-2)$ and~$[6]=c[3]$. The second line reduces to~$[6](c-[3][2])^2/(4[2]^2)=[6]$ since~$c-[3][2]=-2[2]$. At~$y=1$ the two values are~$-21/4$ and~$-6$.

\paragraph{A direct check at~$2D$.}
Let $U$ be the $\theta$-semistable locus of triples $(A_j:\C^2\to\C^2)_{j=1}^3$. A submodule with larger source than target either contains a nonzero common kernel vector at the source or has full source and image in a line. Hence
\[
 (A_j)_j\in U\ \Longleftrightarrow\
 \bigcap_j\ker A_j=0,\qquad \sum_j\operatorname{im} A_j=\C^2.
\]
Off zero, a common kernel line gives weight $(q+1)(q^6-1)$, as does a common image line. For a triple with both lines fixed, each map is a scalar from the quotient by the kernel to the image. Inclusion--exclusion therefore gives
\begin{align*}
 P(U)&=q^{12}-1-2(q+1)(q^6-1)+(q+1)^2(q^3-1)\\
     &=q^{12}-2(q+1)q^6+(q+1)^2q^3-q^2.
\end{align*}
The quadratic term of the logarithm in~\eqref{eq:qdt} removes the contribution of a pair of charge-$D$ objects. We recover
\[
 \bal_\theta(2D;y)=s\left(\frac{t^{-4}P(U)}{P(\GL_2)^2}-\frac12\left(\frac{[3]}s\right)^2\right).
\]

\newpage
\subsubsection{Three counts on the plane}\label{sub:planeexamples}
Use the original cut in Figure~\ref{fig:t9}. For a bundle~$U$ put~$\Psi_U=\HH_S(U,-)$ and~$\Phi_U=\Psi_U[1]$. We use~$T$ for a point~$x$ and its ideal, and~$T(l)$ for a line~$C$. The common twist gives degrees~$1,2,3$ at vertices~$1,2,3$. Rotation instead assigns these degrees to vertices~$2,3,1$, giving vector~$(2,0,1)$ for~$\cO_C$. The earlier~$D_C$ uses~$\cO_C(-3l)$ with~$T$.

\begin{center}
\begin{tikzpicture}
\foreach \origin/\obj/\spaceatthree in {0/{\cO_x}/{\C},5.95/{\mathcal I_x}/{\C},10.55/{\cO_C}/{\C^2}}{
 \begin{scope}[xshift=\origin cm]
 \node[vtx] (v3) at (0,0) {$3$};
 \node[vtx] (v2) at (1.85,0) {$2$};
 \node[font=\small] at (0,-.68) {$\spaceatthree$};
 \node[font=\small] at (1.85,-.68) {$\C$};
 \draw[arr] (v3) -- node[mult] {$3$} (v2);
 \ifdim\origin pt=0pt
  \node[vtx] (v1) at (3.7,0) {$1$};
  \node[font=\small] at (3.7,-.68) {$\C$};
  \draw[arr] (v2) -- node[mult] {$3$} (v1);
  \node at (1.85,.74) {$\obj$};
 \else
  \node at (.925,.74) {$\obj$};
 \fi
 \end{scope}
}
\end{tikzpicture}
\DiagramCaption{plane}{Solid arrows on the nonzero vertices, with spaces shown up to isomorphism. The modules are~$\Psi_T(\cO_x)$, $\Phi_T(\mathcal I_x)$ and~$\Phi_{T(l)}(\cO_C)\simeq\Phi_T(\cO_C(-l))$. Cut arrows act by zero.}
\end{center}

On the face~$\{D\ge0:D_1=0\}$ only the three arrows~$3\to2$ remain. There are no relations. Set~$u=\vct_2$ and~$w=\vct_3$, so~$B(w,u)=3$.

\paragraph{The point and its ideal.}
For the skyscraper sheaf the unshifted functor gives~$\delta=(1,1,1)$, so the entire contribution is~$\Omega_*(\delta;y)=-y^3-y-y^{-1}$. For the ideal, the pair~$p(\mathcal I_x)=(0,0)$ is strictly between~$p(\cO(-1))$ and~$p(\cO)$. The charge is~$D=u+w$. On this face~$-B(D,-)=3\theta$ for the weight~$\theta$ of Section~\ref{sub:twochambers}, and every subcharge lies on the face. Thus~\eqref{eq:root} identifies the ideal count with~$\bal_\theta(D;y)=[3]_t=y^2+1+y^{-2}$.

\paragraph{The line.}
For~$v=[\cO_C]$ we verify the coefficient directly with a smaller charge than in Section~\ref{sub:largeplane}. The restrictions of the dual summands of~$T(l)$ to~$C$ have degrees~$-1,-2,-3$. Taking~$H^1$ gives
\begin{equation*}
 D=u+2w=(0,1,2),\qquad \omega=-B(D,-)/3,\qquad
 (\omega(u),\omega(w))=(-2,1)\,.
\end{equation*}
The zero coordinate removes vertex~$1$, the sink of the solid quiver, which obstructs this test at large twists. Skew symmetry gives~\eqref{eq:admissible}.

Since~$c_1(v)=l$, every pure sheaf of this class on~$S$ has generic length one on a line. The image of multiplication by the line equation has finite support and vanishes by purity. The original sheaf is therefore torsion-free of rank one on the line. It is a line bundle of degree~$e(v)-1=0$. A proper nonzero subsheaf has finite nonzero quotient, proving stability. For a flat family~$\mathcal E$ over a scheme~$Y$ let~$p:S\times Y\to Y$ be the projection. By base change~$p_*\mathcal E$ is a line bundle. Put~$\mathcal E'=\mathcal E\otimes p^*(p_*\mathcal E)^\vee$. Evaluation gives a quotient~$\cO_{S\times Y}\twoheadrightarrow\mathcal E'$ whose kernel~$\mathcal K$ is flat with fibers~$\cO(-1)$. Hence~$p^*p_*(\mathcal K(1))\simeq\mathcal K(1)$. The subline~$p_*(\mathcal K(1))\subset V_{\rm lin}\otimes\cO_Y$ determines a map to the dual plane~$(\PP^2)^\vee=\PP(V_{\rm lin})$ of lines in~$V_{\rm lin}$. The universal line and~$p_*\mathcal E$ recover the family. Thus~$\cM_{S,H}(v)\simeq(\PP^2)^\vee\times B\GL_1$.

In bases the three arrows~$A_j:\C^2\to\C$ give~$A=(A_1,A_2,A_3):\C^2\to\C^3$. Stability is equivalent to injectivity. A nonzero kernel has positive weight and every proper subrepresentation with nonzero target has weight at most~$-1$. By Serre duality on~$C$ the map for~$\cO_C$ is, up to a common one-dimensional factor, dual to the restriction of linear forms to~$C$. Its image plane recovers~$C$. The source group quotient is the Grassmannian~$\operatorname{Gr}(2,3)=\{U\subset\C^3:\dim U=2\}$ of image planes. Residual scalars act trivially. For a family $\mathcal E$ let $N=p_*(\mathcal K(1))$ be the line of equations and let $L=R^1p_*\mathcal E(-2)$ be the target line bundle. Multiplication by linear forms gives the three arrows
\[
 R^1p_*\mathcal E(-3)
    \ \simeq\ \big((V_{\rm lin}\otimes\cO_Y)/N\big)^\vee\otimes L
    \ \hookrightarrow\ V_{\rm lin}^\vee\otimes L .
\]
Indeed $N$ annihilates the family. The induced map to the middle term is an isomorphism of vector bundles by the fiberwise calculation. Twisting the equation sequence of the universal line by $-2$ and pushing forward gives $L\simeq p_*\mathcal E\otimes N\otimes H^2(\PP^2,\cO(-3))$. Thus the module data $(N,L)$ also recover $p_*\mathcal E$ on the base.

\paragraph{Two computations of the line invariant.}
We first compute the middle factor on this face. For~$i,j\ge0$ the free arrow spaces and Euler form give
\begin{equation*}
 U_{ij}=[x^{iu+jw}]\cA=\frac{t^{i^2+j^2-3ij}q^{3ij}}{P(\GL_i)P(\GL_j)}\,.
\end{equation*}
In the box~$[0,D]$ the positive terms have~$i=0$ and~$j>0$, the negative terms have~$i=1$ and~$j<2$, and~$D$ is the only nonzero weight-zero charge. In the factorization~$\cA=\cA_+\circ\cA_0\circ\cA_-$ of Definition~\ref{def:factor} for~$\omega$, the term at $u+w$ comes from the negative factor or from $x^w\circ x^u=t^{-3}x^{u+w}$. Thus
\[
 N_{11}=[x^{u+w}]\cA_-=U_{11}-t^{-3}U_{01}U_{10}.
\]
At $D$ the two decompositions involving both outer factors are $(2w,u)$ and $(w,u+w)$. The middle factor has no proper positive subcharge in the box, so taking its logarithm leaves its coefficient at $D$ unchanged. We obtain
\begin{align*}
 [x^D]\log_\circ\pr_\omega(\cA)
 &=U_{12}-t^{-6}U_{02}U_{10}-t^{-3}U_{01}N_{11}\\
 &=\frac{t^{-1}(q^3-1)(q^3-q)}{(q-1)P(\GL_2)}
 =t^{-1}\frac{1+q+q^2}{q-1}\,.
\end{align*}
In the plane every nonzero effective curve has anticanonical degree at least three. Thus~$h(v)=3$ excludes a splitting into two such classes. Since~$\chi_S(v,v)=-1$, we find~$[z^v]\log I^{(1)}_{1/3}=t^{-1}P(\PP^2;y)/(q-1)$ from the stack computed above. This proves~\eqref{eq:root} here with~$\theta=\omega$. Proposition~\ref{prop:ordered} now gives a second calculation.

The list~$(u,2w)$ contributes~$[6]_t\ell_2(y)$ after accounting for both orders. For~$(u,w,w)$ either copy of~$w$ can split off at the root. The weight of the remaining copy after the update is its incoming weight minus that of the removed copy. Exactly one choice leaves this difference positive. The split separating~$u$ leaves two charges with pairing zero. Thus the three orders of this list give~$3[3]_t^2/3!$. Since~$\ell_2(y)=-1/(2(t+t^{-1}))$, we obtain
\begin{equation*}
 \bal_{X,H}(v;y)=[6]_t\ell_2(y)+\frac{[3]_t^2}{2}
 =[3]_t=y^2+1+y^{-2}\,.
\end{equation*}
This agrees with the direct coefficient after multiplying by~$s$. All three plane classes are primitive, so their two normalizations agree.

\paragraph{A check on the point sign.}
At~$\delta$ the three relations below Figure~\ref{fig:t9} say that the two rows of the~$2\times3$ arrow matrix span at most a line. Each line in~$\C^3$ contributes a pair of vectors on it, not both zero. Including the zero matrix gives weight~$1+(q^2-1)P(\PP^2;y)$. The Euler exponent is zero.

The coefficient in~$\cA$ is~$t/(q-1)$ for a single vertex and~$t^5/(q-1)^2$ for two vertices of dimension one. Adjacent vertices in~$Q'$ give three scalars and Euler exponent~$-1$, while the remaining pair gives no scalars and Euler exponent five from the three relations. Put $F=\cA-1$. Since $|\delta|=3$ we only need
\[
 [x^\delta]\log_\circ\cA=[x^\delta]\left(F-\tfrac12 F^{\circ2}+\tfrac13 F^{\circ3}\right).
\]
All six ordered two-block splittings have zero skew pairing since $\delta$ is in the radical. For three blocks the two cyclic orders give twists $t^3$ and $t^{-3}$, each three times. It follows that
\begin{align*}
 (q-1)^3[x^\delta]\log_\circ\cA
 &=1+(q^2-1)P(\PP^2;y)-3t^6+t^3(t^3+t^{-3})\\
 &=(q-1)^2P(\PP^2;y)\,.
\end{align*}
By~\eqref{eq:centralcoef} the normalized coefficient is~$sP(\PP^2;y)/(q-1)=-P(\PP^2;y)/y$, as required. This calculation also shows why taking the logarithm before discarding noncentral degrees matters.

\clearpage
\modelhead{8a}{Degree eight, the quadric}
On~$\mathbb F_0=\PP^1\times\PP^1$ the boundary classes are
\begin{equation*}
 (C_1,\ldots,C_4)=((0,1),(1,0),(0,1),(1,0)).
\end{equation*}
Our thread is~$(\cO,\cO(1,0),\cO(1,1),\cO(2,1))$. The first and last increments both have class~$(1,0)$. Interchanging the corresponding factors in a product of three sections gives a relation for each middle arrow.

\begin{center}
\begin{tikzpicture}[bridge/.style={preaction={draw=white,line width=3pt,-}}]
\begin{scope}[xshift=0.0cm]
\node[vtx] (v1) at (-2.227,-1.817) {$1$};
\node[vtx] (v2) at (2.227,-1.817) {$2$};
\node[vtx] (v3) at (2.227,1.817) {$3$};
\node[vtx] (v4) at (-2.227,1.817) {$4$};
\draw[cut] (v1) -- node[mult] {$2$} (v4);
\draw[arr] (v2) -- node[mult] {$2$} (v1);
\draw[arr] (v3) -- node[mult] {$2$} (v2);
\draw[arr] (v4) -- node[mult] {$2$} (v3);
\end{scope}
\end{tikzpicture}
\DiagramCaption{t8a}{The quiver of~$\mathbb F_0$. Solid lines give~$Q^\prime$ and dashed lines give the cut. Numbers on lines are multiplicities.}
\end{center}

\paragraph{Solid arrows and their sections.}
\begin{equation*}
\begin{aligned}
 (\aaQ{4}{3}{1}, \aaQ{4}{3}{2})&\longleftrightarrow (z_4, z_2),\\
 (\aaQ{3}{2}{1}, \aaQ{3}{2}{2})&\longleftrightarrow (z_3, z_1),\\
 (\aaQ{2}{1}{1}, \aaQ{2}{1}{2})&\longleftrightarrow (z_4, z_2) .
\end{aligned}
\end{equation*}
\paragraph{Cut arrows and relations.}
\begin{equation*}
\begin{aligned}
 \ccQ{1}{4}{1}&\longleftrightarrow \rrQ{4}{1}{1}=\aaQ{2}{1}{1}\aaQ{3}{2}{2}\aaQ{4}{3}{2}-\aaQ{2}{1}{2}\aaQ{3}{2}{2}\aaQ{4}{3}{1},\\
 \ccQ{1}{4}{2}&\longleftrightarrow \rrQ{4}{1}{2}=\aaQ{2}{1}{2}\aaQ{3}{2}{1}\aaQ{4}{3}{1}-\aaQ{2}{1}{1}\aaQ{3}{2}{1}\aaQ{4}{3}{2} .
\end{aligned}
\end{equation*}
\paragraph{Representations.}
For~$C$ a ruling of class~$(1,0)$, formula~\eqref{eq:toricvec} gives
\begin{equation*}
 D_x=(0,1,1,1),\qquad D_C=(1,1,2,2).
\end{equation*}
For instance, the two paths in~$\rrQ{4}{1}{1}$ both give~$z_1z_2z_4$. Since~$H=(2,2)$, the first two summands of~$T(H)|_C$ have degree two and the last two have degree three. This accounts for the jump between the second and third entries of~$D_C$.

Our thread is the collection in~\cite[(3.7)]{LPR}. For the point ideal, $p(\mathcal I_x)=(0,0)$ lies between the window endpoints~$(-2,0)$ and~$(0,1)$. Put~$D=D_x$. On vertices~$2,3,4$ the weight~$-B(D,-)$ is~$(-2,0,2)$, so~$\theta=(0,-3,1,2)$ is a generic refinement. If either arrow pair~$4\to3$ or~$3\to2$ is zero, its source gives a destabilizing simple submodule. If both pairs are nonzero, the only nonempty proper submodule supports are~$\{2\}$ and~$\{2,3\}$, both of negative weight. The potential vanishes on this face and~$\chi_Q(D,D)=-1$. By primitivity and genericity, only the linear term of the logarithm contributes. Thus~\eqref{eq:qdt} and~\eqref{eq:invert} give
\begin{equation*}
 \Omega_{X,H}([\mathcal I_x];y)=\Omega_\theta(D;y)=s\,t^{-1}\frac{(q^2-1)^2}{(q-1)^3}=y^2+2+y^{-2}.
\end{equation*}
This recovers the first row of the table in~\cite[\S3.2, p.~27]{LPR}.

\clearpage
\modelhead{8b}{Degree eight, one blow-up}
On~$\mathbb F_1=S_1$ the boundary classes are
\begin{equation*}
 (C_1,\ldots,C_4)=(l,l-L_1,L_1,l-L_1).
\end{equation*}
The terms are~$(\cO,\cO(l-L_1),\cO(l),\cO(2l-L_1))$ in thread order. The negative section~$C_3=L_1$ satisfies~$h^0(S_1,\cO(C_3))=1$ since~$C_3^2=-1$, so there is only one arrow~$3\to2$. Composites through this arrow vanish on~$C_3$. For each of~$4\to2$ and~$3\to1$ a further generator is needed. In both cases a section cutting out~$C_1$ supplies the missing direction.

\begin{center}
\medskip
\begin{tikzpicture}[scale=1.32,bridge/.style={preaction={draw=white,line width=3pt,-}}]
\begin{scope}[xshift=0.0cm]
\node[vtx] (v1) at (-2.227,-1.817) {$1$};
\node[vtx] (v2) at (2.227,-1.817) {$2$};
\node[vtx] (v3) at (2.227,1.817) {$3$};
\node[vtx] (v4) at (-2.227,1.817) {$4$};
\draw[cut] (v1) -- node[mult] {$3$} (v4);
\draw[arr] (v2) -- node[mult] {$2$} (v1);
\draw[arr] (v3) -- (v2);
\draw[arr] (v4) -- node[mult] {$2$} (v3);
\draw[arr,bridge] (v3) -- (v1);
\draw[arr,bridge] (v4) -- (v2);
\end{scope}
\end{tikzpicture}
\DiagramCaption{t8b}{The quiver of~$\mathbb F_1$. Solid lines give~$Q^\prime$ and dashed lines give the cut. Numbers on lines are multiplicities.}
\medskip
\end{center}

\paragraph{Solid arrows and their sections.}
\begin{equation*}
\begin{aligned}
 (\aaQ{4}{3}{1}, \aaQ{4}{3}{2}, a_{4,2})&\longleftrightarrow (z_2, z_4, z_1),\\
 (a_{3,2}, a_{3,1}, \aaQ{2}{1}{1}, \aaQ{2}{1}{2})&\longleftrightarrow (z_3, z_1, z_2, z_4) .
\end{aligned}
\end{equation*}
\paragraph{Cut arrows and relations.}
\begin{equation*}
\begin{aligned}
 \ccQ{1}{4}{1}&\longleftrightarrow \rrQ{4}{1}{1}=a_{3,1}\aaQ{4}{3}{2}-\aaQ{2}{1}{2}a_{4,2},\\
 \ccQ{1}{4}{2}&\longleftrightarrow \rrQ{4}{1}{2}=\aaQ{2}{1}{2}a_{3,2}\aaQ{4}{3}{1}-\aaQ{2}{1}{1}a_{3,2}\aaQ{4}{3}{2},\\
 \ccQ{1}{4}{3}&\longleftrightarrow \rrQ{4}{1}{3}=\aaQ{2}{1}{1}a_{4,2}-a_{3,1}\aaQ{4}{3}{1} .
\end{aligned}
\end{equation*}
\paragraph{Representations.}
For~$C$ a general pullback line, formula~\eqref{eq:toricvec} gives
\begin{equation*}
 D_x=(0,1,1,1),\qquad D_C=(2,3,3,4).
\end{equation*}
For the point ideal the two paths from~$4$ to~$2$ through~$3$ both vanish if~$x\in C_3$. The arrow~$a_{4,2}$ remains nonzero there since~$C_1\cdot C_3=0$ and these two boundary curves are disjoint.

\clearpage
\modelhead{7}{Degree seven, two blow-ups}
On~$S_2$ the boundary classes are
\begin{equation*}
 (C_1,\ldots,C_5)=(l-L_1,l-L_2,L_2,l-L_1-L_2,L_1).
\end{equation*}
The three consecutive components~$C_5,C_4,C_3$ have square~$-1$. They give one arrow at each step of~$5\to4\to3\to2$. The two sections for~$2\to1$ cut out~$C_2$ and~$C_5+C_4$. Both have class~$l-L_2$ and they span the pencil of lines through the second center. The remaining generators skip one vertex of the chain. The relations consist of two from~$5$ to~$1$ and one from~$4$ to~$1$.

\begin{center}
\medskip
\begin{tikzpicture}[scale=1.16,bridge/.style={preaction={draw=white,line width=3pt,-}}]
\begin{scope}[xshift=0.0cm]
\node[vtx] (v1) at (-2.901,0.803) {$1$};
\node[vtx] (v2) at (-1.793,-2.103) {$2$};
\node[vtx] (v3) at (1.793,-2.103) {$3$};
\node[vtx] (v4) at (2.901,0.803) {$4$};
\node[vtx] (v5) at (0.000,2.600) {$5$};
\draw[cut] (v1) -- node[mult] {$2$} (v5);
\draw[arr] (v2) -- node[mult] {$2$} (v1);
\draw[arr] (v3) -- (v2);
\draw[arr] (v4) -- (v3);
\draw[arr] (v5) -- (v4);
\draw[cut,bridge] (v1) -- (v4);
\draw[arr,bridge] (v3) -- (v1);
\draw[arr,bridge] (v4) -- (v2);
\draw[arr,bridge] (v5) -- (v3);
\end{scope}
\end{tikzpicture}
\DiagramCaption{t7}{The quiver of~$S_2$. Solid lines give~$Q^\prime$ and dashed lines give the cut. Numbers on lines are multiplicities.}
\medskip
\end{center}

\paragraph{Solid arrows and their sections.}
\begin{equation*}
\begin{aligned}
 (a_{5,4}, a_{5,3}, a_{4,3})&\longleftrightarrow (z_5, z_2, z_4),\\
 (a_{4,2}, a_{3,2}, a_{3,1})&\longleftrightarrow (z_1, z_3, z_1z_5),\\
 (\aaQ{2}{1}{1}, \aaQ{2}{1}{2})&\longleftrightarrow (z_2, z_4z_5) .
\end{aligned}
\end{equation*}
\paragraph{Cut arrows and relations.}
\begin{equation*}
\begin{aligned}
 \ccQ{1}{5}{1}&\longleftrightarrow \rrQ{5}{1}{1}=\aaQ{2}{1}{2}a_{3,2}a_{5,3}-\aaQ{2}{1}{1}a_{3,2}a_{4,3}a_{5,4},\\
 \ccQ{1}{5}{2}&\longleftrightarrow \rrQ{5}{1}{2}=\aaQ{2}{1}{1}a_{4,2}a_{5,4}-a_{3,1}a_{5,3},\\
 c_{1,4}&\longleftrightarrow \rho_{4,1}=a_{3,1}a_{4,3}-\aaQ{2}{1}{2}a_{4,2} .
\end{aligned}
\end{equation*}
\paragraph{Representations.}
For~$C$ a general pullback line, formula~\eqref{eq:toricvec} gives
\begin{equation*}
 D_x=(0,1,1,1,1),\qquad D_C=(2,3,3,4,4).
\end{equation*}
The shorter relation from~$4$ to~$1$ also yields a relation from~$5$ to~$1$ by right multiplication by~$a_{5,4}$. This consequence contributes no new cut arrow. It is the first extra pair counted in the proof of Proposition~\ref{prop:toric}.

\clearpage
\modelhead{6}{Degree six, three blow-ups}
On~$S_3$ the boundary classes are
\begin{equation*}
 (C_1,\ldots,C_6)=(l-L_3-L_1,L_3,l-L_2-L_3,L_2,l-L_1-L_2,L_1).
\end{equation*}
Each component has square~$-1$. Each interval consisting of two consecutive components has two independent sections. One is the product of their canonical sections. The other gives the extra arrow skipping the middle vertex. The full quiver has arrows~$i\to\operatorname{lab}(i-1)$ and~$i\to\operatorname{lab}(i-2)$ for~$1\le i\le6$, with~$N=6$ in~\eqref{eq:numbering}. The relation from~$6$ to~$1$ compares paths of lengths five and three.

\begin{center}
\medskip
\begin{tikzpicture}[scale=1.18,bridge/.style={preaction={draw=white,line width=3pt,-}}]
\begin{scope}[xshift=0.0cm]
\node[vtx] (v1) at (-3.300,-0.000) {$1$};
\node[vtx] (v2) at (-1.650,-2.338) {$2$};
\node[vtx] (v3) at (1.650,-2.338) {$3$};
\node[vtx] (v4) at (3.300,0.000) {$4$};
\node[vtx] (v5) at (1.650,2.338) {$5$};
\node[vtx] (v6) at (-1.650,2.338) {$6$};
\draw[cut] (v1) -- (v6);
\draw[arr] (v2) -- (v1);
\draw[arr] (v3) -- (v2);
\draw[arr] (v4) -- (v3);
\draw[arr] (v5) -- (v4);
\draw[arr] (v6) -- (v5);
\draw[cut,bridge] (v1) -- (v5);
\draw[cut,bridge] (v2) -- (v6);
\draw[arr,bridge] (v3) -- (v1);
\draw[arr,bridge] (v4) -- (v2);
\draw[arr,bridge] (v5) -- (v3);
\draw[arr,bridge] (v6) -- (v4);
\end{scope}
\end{tikzpicture}
\DiagramCaption{t6}{The quiver of~$S_3$. Solid lines give~$Q^\prime$ and dashed lines give the cut. All multiplicities are one.}
\medskip
\end{center}

\paragraph{Solid arrows and their sections.}
\begin{equation*}
\begin{aligned}
 (a_{6,5}, a_{6,4}, a_{5,4})&\longleftrightarrow (z_6, z_2z_3, z_5),\\
 (a_{5,3}, a_{4,3}, a_{4,2})&\longleftrightarrow (z_1z_2, z_4, z_1z_6),\\
 (a_{3,2}, a_{3,1}, a_{2,1})&\longleftrightarrow (z_3, z_5z_6, z_2) .
\end{aligned}
\end{equation*}
\paragraph{Cut arrows and relations.}
\begin{equation*}
\begin{aligned}
 c_{1,6}&\longleftrightarrow \rho_{6,1}=a_{2,1}a_{3,2}a_{4,3}a_{5,4}a_{6,5}-a_{3,1}a_{4,3}a_{6,4},\\
 c_{2,6}&\longleftrightarrow \rho_{6,2}=a_{4,2}a_{6,4}-a_{3,2}a_{5,3}a_{6,5},\\
 c_{1,5}&\longleftrightarrow \rho_{5,1}=a_{3,1}a_{5,3}-a_{2,1}a_{4,2}a_{5,4} .
\end{aligned}
\end{equation*}
\paragraph{Representations.}
For~$C$ a general pullback line, formula~\eqref{eq:toricvec} gives
\begin{equation*}
 D_x=(0,1,1,1,1,1),\qquad D_C=(2,2,3,3,4,4).
\end{equation*}
For~$x$ off the boundary all solid arrows with target different from~$1$ act by nonzero scalars on the point ideal. At a boundary point, the monomials above describe precisely which of these maps vanish.

\clearpage

\subsection{Verification of the five presentations}
\begin{prop}\label{prop:toric}
The bundles~\eqref{eq:boundary} in order~$1,\ldots,N$ form a thread of a geometric helix. The solid arrows and relations in Sections~\ref{model:9}--\ref{model:6} give minimal presentations of~$R$. The resulting potentials agree with the toric potentials of~\cite{XA} after relabelling.
\end{prop}
\begin{proof}
We give the path calculation of~\cite[\S\S4.1--4.2]{XS} in the present conventions. For~$1\le a\le b\le N$ with~$b-a+1<N$, the divisor~$C=\sum_{k=a}^b C_k$ is a chain of projective lines. Its structure sheaf has one section and no higher cohomology, by successively adjoining a component at a single point. Thus~$0\to\cO(-C)\to\cO\to\cO_C\to0$ and rationality of~$S$ give~$H^j(S,\cO(-C))=0$ for all~$j$. For~$\cO(C)$ the first component contributes a restriction of degree~$C_i^2$ and each subsequent component a restriction of degree~$C_i^2+1$. All are at least~$-1$. Induction, starting with~$\cO$, gives
\begin{equation*}
 H^{>0}(S,\cO(C))=0,\qquad
 h^0(S,\cO(C))=\sum_{C_i\subset C}(2+C_i^2)=H\cdot C\,.
\end{equation*}
These vanishings give strong exceptionality. Riemann--Roch bounds the numerical rank by~$2+b_2=N$. The~$N$ terms have a unitriangular pairing matrix with integral inverse, so they span the numerical lattice. Fullness follows from~\cite[Corollary 3.2]{EL}. Since~$\sum_i C_i=H$, the slope span is~$H\cdot B_N=d_S-H\cdot C_1<d_S$. Thus~\cite[Proposition 4.7]{Bou} gives a geometric helix.

For each solid arrow~$i\to j$ the indicated divisor is equivalent to~$B_i-B_j$ by substitution of the boundary classes. Distinct section monomials at fixed endpoints are independent since their ratios to a fixed monomial are distinct torus characters. Let~$A_{ij}$ be the sum of the indicated monomials on~$i\to j$, treating the~$z_i$ as formal commuting variables. For a solid arrow~$a$ let~$z(a)$ be its monomial. Group paths by last arrow, counting the empty path once, to obtain
\begin{equation*}
 F_{ij}=\sum_{p:i\to j}\prod_{a\in p} z(a)=\mathbf1_{i=j}+\sum_{k>j}F_{ik}A_{kj}\,.
\end{equation*}
Table~\ref{tab:paths} counts the terms before and after collecting like monomials, excluding the constant paths and keeping endpoints distinct.
\begin{center}
\refstepcounter{table}\label{tab:paths}
{\small Table~\thetable.\enspace Paths in the solid quivers.}\par\smallskip
\renewcommand{\arraystretch}{1.30}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Surface & Vertices & Solid arrows & Cut arrows & Paths & Distinct products\\
\midrule
$\PP^2$&3&6&3&15&12\\
$\mathbb F_0$&4&6&2&22&20\\
$\mathbb F_1$&4&7&3&19&16\\
$S_2$&5&8&3&28&24\\
$S_3$&6&9&3&40&35\\
\bottomrule
\end{tabular}
\end{center}

The last column equals~$\sum_{j<i}\sum_{k=j+1}^i(2+C_k^2)$ in every row. At each pair of endpoints the independent products span a subspace of~$\Hom_S(T_j,T_i)$. The displayed equality makes the sum of their codimensions zero, so every subspace is the full Hom space. All coefficients of~$F_{ij}$ are at most two. The pairs giving coefficient two are precisely the displayed relations and the following products of those relations with one arrow, written as equalities in~$R$.
\begin{equation*}
\begin{aligned}
 S_2&\qquad a_{3,1}a_{4,3}a_{5,4}=\aaQ{2}{1}{2}a_{4,2}a_{5,4},\\
 S_3&\qquad a_{3,1}a_{5,3}a_{6,5}=a_{2,1}a_{4,2}a_{5,4}a_{6,5},\\
 S_3&\qquad a_{2,1}a_{4,2}a_{6,4}=a_{2,1}a_{3,2}a_{5,3}a_{6,5} .
\end{aligned}
\end{equation*}
For instance, on~$S_3$ there are five paths from~$6$ to~$1$ ending in~$a_{2,1}$ and three ending in~$a_{3,1}$. The two extra pairs above and~$\rho_{6,1}$ leave five independent products. Each displayed generator has a pair absent from all extensions of the others. This proves minimality of the relations and also of the arrows, since there is no linear term.

To compare with~\cite[(3), (5), (6), (11), (15)]{XA}, read the vertices of that reference in the respective orders
\begin{equation*}
 (3,2,1),\quad(4,3,2,1),\quad(3,2,1,4),\quad(2,1,5,4,3),\quad(6,5,4,3,2,1).
\end{equation*}
Assign them labels~$1,\ldots,N$ in that order and index parallel arrows alphabetically in their original names. Expanding~\eqref{eq:toricW} then gives the same cycles with the same signs up to cyclic permutation.
\end{proof}

\section{Models in degrees five to one}\label{sec:blocks}
For~$4\le m\le8$ we construct~$T$ on~$S_m$ from three blocks of exceptional bundles. Table~\ref{tab:blocks} records the ranks of its summands and the arrow multiplicities. These numbers are independent of the positions of the centers. Composition of bundle maps on the marked surface determines the coefficients of the potential.

\subsection{Construction of the threads}
We follow~\cite[\S\S3.5, 4.1--4.2]{KN}. In a thread~$(T_1,\ldots,T_N)$ a block is a consecutive list of mutually orthogonal terms, so~$\HH_S(T_i,T_j)=0$ for distinct indices in that block. Bars separate blocks and indices in braces increase from left to right. For a divisor~$A$ and the plane tangent bundle~$T_{\PP^2}$ set
\begin{equation*}
 \mathcal L(A)=\cO(A),\quad
 P_0=2l-L_1-L_2-L_3,\quad P_i=P_0+L_i\ (1\le i\le3),\quad
 V=\sigma^*T_{\PP^2}(-1).
\end{equation*}
The Euler sequence gives
$0\to\mathcal L(-l)\to\cO^3\to V\to0$.

\paragraph{Blow-ups and rotations.} For~$\iota:L_i\simeq\PP^1\hookrightarrow S_m$ write~$\cO_{L_i}(a)=\iota_*\cO_{\PP^1}(a)$ on~$S_m$. Pulling back a full exceptional list of bundles under a blow-up, we can append the structure sheaves of the new exceptional curves or prepend their degree~$-1$ line bundles~\cite[\S4.1]{KN}.

Here is a verification independent of the position of a center. For a blow-up~$\rho:S'\to S$ at~$p$ with exceptional curve~$E$ use~$\cO_E(a)$ also for the pushforward to~$S'$. The pullback is fully faithful by~$\mathbf R\rho_*\cO_{S'}=\cO_S$ and the projection formula. For a line bundle~$M$ on~$S'$ the divisor sequence and~$\cO_E(E)=\cO_E(-1)$ give
\begin{equation*}
 \HH_{S'}(\cO_E(a),M)
 \simeq\mathbf R\Gamma(E,M|_E\otimes\cO_E(-a-1))[-1].
\end{equation*}
Indeed, resolve~$\cO_E(a)$ by~$\cO_{S'}(-(a+1)E)\to\cO_{S'}(-aE)$ and dualize into~$M$. In particular, for~$a=\deg(M|_E)-1$ only~$\Ext^1$ survives, with dimension one. Its nonzero classes have middle term~$M(E)$, since the divisor sequence with this middle term cannot split.

The same resolution gives exceptionality of~$\cO_E(a)$, since~$H^*(E,\cO_E(-1))=0$. For a bundle~$U$ on~$S$ the restriction of~$\rho^*U$ to~$E$ is constant. Thus
\begin{equation*}
 \HH_{S'}(\cO_E,\rho^*U)=0,\qquad \HH_{S'}(\rho^*U,\cO_E(-1))=0.
\end{equation*}
For generation we use the cohomology sheaves of the derived pullback of~$\cO_p$,
\begin{equation*}
 H^j_{\Coh S'}(\mathbf L\rho^*\cO_p)=
 \begin{cases}
  \cO_E(-1)& j=-1,\\
  \cO_E& j=0,\\
  0&\text{otherwise}.
 \end{cases}
\end{equation*}
In local parameters~$x,y$, the degree~$-1$ cohomology of the pulled-back Koszul complex is generated over~$\cO_E$ by the class of~$(-v,1)$ on~$y=xv$ and by that of~$(-1,w)$ on~$x=yw$. On the overlap~$(-v,1)=v(-1,w)$, giving~$\cO_E(-1)$. The truncation triangle therefore supplies either exceptional sheaf from the other and the pullbacks. Their cones give all skyscrapers on~$E$ by the sequences cutting out one point. Those off~$E$ are pullbacks. Skyscrapers detect the right orthogonal by Serre duality and derived restriction to points. The evaluation cones of Section~\ref{sec:rotation} now give fullness.

Moving the first term to the end twists it by~$H$, and moving the last to the front twists it by~$K$. Indeed, Serre duality gives the required vanishings. For instance, if~$(A,B_1,\ldots,B_s)$ is full, the right orthogonal to the~$B_i$ is generated by~$A$ by the same cone argument. In this subcategory right orthogonality also to~$A(H)$ forces zero by duality with maps to~$A$. This proves fullness after the first move. The inverse move follows by the dual argument using the left orthogonal. These operations on full exceptional lists need not preserve strength.

\paragraph{Mutations.} For an exceptional pair~$(A,B)$ define the cone~$M$ by the evaluation triangle
\begin{equation*}
 \HH_S(A,B)\otimes A\longrightarrow B\longrightarrow M
 \longrightarrow \big(\HH_S(A,B)\otimes A\big)[1].
\end{equation*}
Left mutation gives~$(M,A)$. Applying~$\HH_S(A,-)$ gives zero on the cone. Applying Hom to the triangle, first from~$B$ and then into the cone, identifies its derived endomorphisms with those of~$B$. The triangle recovers~$B$, so generation is unchanged. The right mutation places~$\operatorname{Cone}(A\to\HH_S(A,B)^\vee\otimes B)[-1]$ after~$B$. Shifts of individual terms do not affect exceptionality or generation. With a block one sums the evaluation maps over the orthogonal terms. In particular we use kernels of surjective evaluations, cokernels of injective coevaluations and universal extensions, as in~\cite[\S1.7 and Propositions 2.2--2.3]{KN}.

For an exceptional pair of bundles with~$\mu(A)>\mu(B)$ the only possible group from~$A$ to~$B$ is~$\Ext^1_S(A,B)$ by~\cite[\S1.7]{KN}. Its dimension is~$r(A)r(B)(\mu(A)-\mu(B))$ by Riemann--Roch. Put~$U=\Ext^1_S(A,B)$ and~$U^*=\Hom_\C(U,\C)$. The left operation replaces the pair by~$(M,A)$ with extension
\begin{equation}\label{eq:leftmutation}
 0\longrightarrow B\longrightarrow M\longrightarrow A\otimes U\longrightarrow0
\end{equation}
of class~$\mathrm{id}_U\in U^*\otimes U=\End(U)$. The right operation gives~$(B,M')$ with the extension
\begin{equation*}
 0\longrightarrow B\otimes U^*\longrightarrow M'\longrightarrow A\longrightarrow0,
\end{equation*}
again of identity class. In the following lists we give the three slopes in thread order. Equal-slope exceptional pairs of bundles are orthogonal~\cite[\S1.7]{KN}. The resulting full three-block collections are strong and give geometric helices by~\cite[Corollary 4.6, Proposition 5.4 and Example 8.6(c)]{BS}.

\subsection{Arrows and relations of a three-block thread}\label{sub:threerel}
For~$b=1,2,3$ let~$I_b$ index the terms of block~$b$. Put~$n_b=|I_b|$, $f_b=\rk T_i$ and~$\sigma_b=\mu(T_i)$ for~$i\in I_b$. Ranks agree within each block in our lists, and slopes agree by orthogonality and Riemann--Roch. Thus~$N=\sum_b n_b$ and
\begin{equation*}
 I_1=\{1,\ldots,n_1\},\quad
 I_2=\{n_1+1,\ldots,n_1+n_2\},\quad I_3=\{n_1+n_2+1,\ldots,N\}.
\end{equation*}
For~$i\in I_1$, $j\in I_2$, $k\in I_3$ choose bases once for each adjacent pair of vertices. Write~$(f_{i,j}^{(s)})_s$ and~$(f_{j,k}^{(u)})_u$ for the chosen bases of $\Hom_S(T_i,T_j)$ and $\Hom_S(T_j,T_k)$, respectively. Indices run from one to the respective dimensions. The corresponding arrows are~$\aaQ{j}{i}{s}$ and~$\aaQ{k}{j}{u}$. Suppress singleton indices on both maps and arrows. The matrix~$R_{ik}$ of
\begin{equation}\label{eq:kernel}
 \bigoplus_{j\in I_2}\Hom_S(T_i,T_j)\otimes\Hom_S(T_j,T_k)
 \xrightarrow{\ \kappa_{ik}\ }\Hom_S(T_i,T_k),\qquad f\otimes g\longmapsto g\circ f
\end{equation}
has columns~$f_{j,k}^{(u)} f_{i,j}^{(s)}$ in a chosen target basis, ordered lexicographically by~$(j,s,u)$. For each~$(i,k)$ choose a basis~$(r^{(v)})_{v=1}^{\dim\ker R_{ik}}$ of~$\ker R_{ik}$. Write~$r^{(v)}_{j,s,u}$ for its coordinates in this column order. Summing over the columns gives
\begin{equation}\label{eq:blockW}
\begin{aligned}
 \rrQ{k}{i}{v}&=\sum_{j,s,u} r^{(v)}_{j,s,u}\,\aaQ{j}{i}{s}\aaQ{k}{j}{u},\\
 W&=\sum_{i\in I_1,\,k\in I_3}\sum_{v=1}^{\dim\ker R_{ik}}
           \ccQ{i}{k}{v}\rrQ{k}{i}{v}.
\end{aligned}
\end{equation}
The reversed order in the path product comes from~$R=\End_S(T)^{\op}$. Changing the relation basis makes the dual change on the cut arrows. For an~$h\times(h+1)$ matrix~$L$ put
\begin{equation*}
 \Delta_s(L)=(-1)^{s-1}\det(L\text{ with column }s\text{ deleted})\quad(1\le s\le h+1).
\end{equation*}
At full row rank, $\Delta(L)=(\Delta_s(L))_s$ spans the kernel by expansion along a repeated row.

\begin{prop}\label{prop:block}
For the threads below, all minimal relations and all arrows of the cut are given by~\eqref{eq:blockW}. For~$b,b'\in\{1,2,3\}$, $i\in I_b$ and~$j\in I_{b'}$ the arrow count~$M_{bb'}=m^a_{ij}+m^c_{ij}$ from~$i$ to~$j$ depends only on the blocks. The only nonzero multiplicities are
\begin{equation}\label{eq:blocks}
 (M_{21},M_{32},M_{13})
 =\frac{d_S f_1 f_2 f_3}{n_1 f_1^2+n_2 f_2^2+n_3 f_3^2}
 (n_3f_3,n_1f_1,n_2f_2).
\end{equation}
\end{prop}
\begin{proof}
For adjacent blocks the maps between summands cannot factor through an intermediate term. The two arrow counts in~$Q'$ are therefore the forward Hom dimensions
\begin{equation*}
 M_{21}=f_1 f_2(\sigma_2-\sigma_1),\qquad
 M_{32}=f_2 f_3(\sigma_3-\sigma_2)
\end{equation*}
by exceptionality and Riemann--Roch. There is no direct arrow from the third block to the first. Indeed, for vertices~$k$ in the third and~$i$ in the first, the simple modules~$\mathsf S_k,\mathsf S_i$ satisfy
\begin{equation*}
 \Ext^1_R(\mathsf S_k,\mathsf S_i)\simeq
 \Hom_{\dS}(T_k(K)[1],T_i)=0
\end{equation*}
by the endpoint identifications following~\eqref{eq:ends}. The right side is a negative Ext group of bundles. The first radical layer of~$R\iota_k$ identifies the dimension on the left with the number of arrows~$k\to i$. Hence all maps~$T_i\to T_k$ factor through sums of middle terms, proving surjectivity of~\eqref{eq:kernel}. All paths of length at least two in~$Q'$ therefore have length two and run from block three to block one. The kernels give exactly the minimal relations in~\eqref{eq:blockW}. For the reverse arrows~\eqref{eq:B} gives
\begin{equation*}
 M_{13}=B(\vct_i,\vct_k)=f_1 f_3(d_S+\sigma_1-\sigma_3).
\end{equation*}
Indeed the rank and degree pairs for~$\mathsf S_i$ and~$\mathsf S_k$ are~$(-f_1,-f_1\sigma_1)$ and~$(-f_3,f_3(d_S-\sigma_3))$, respectively.

The identity~$B(-,\delta)=0$ makes~$(M_{21},M_{32},M_{13})$ proportional to~$(n_3f_3,n_1f_1,n_2f_2)$. Indeed, at a vertex of the first block one has~$n_3f_3M_{13}=n_2f_2M_{21}$, and similarly at the other blocks. Dividing the three multiplicities by the respective products of the two ranks and summing gives~$d_S$. This fixes the proportionality constant in~\eqref{eq:blocks}.
\end{proof}

\newpage
\begin{table}[!ht]
\centering
\caption{Three-block threads on~$S_m$ from~\cite[\S3.5 and Proposition 4.2]{KN}. Repeat~$f_j$ exactly~$n_j$ times for each~$j$ to form~$\delta$. The multiplicities are per pair of vertices. The last column uses Theorem~\ref{thm:A} for~$n\ge1$.}\label{tab:blocks}
\renewcommand{\arraystretch}{1.30}
\smallskip\begin{tabular}{cccccc}
\toprule
$d_S$ & $m$ & $(n_1,n_2,n_3)$ & $(f_1,f_2,f_3)$ & $(M_{21},M_{32},M_{13})$ & $\Omega_*(n\delta;1)$\\
\midrule
5&4&$(1,1,5)$&$(1,2,1)$&$(5,1,2)$&$-7$\\
4&5&$(2,2,4)$&$(1,1,1)$&$(2,1,1)$&$-8$\\
3&6&$(3,3,3)$&$(1,1,1)$&$(1,1,1)$&$-9$\\
2&7&$(1,1,8)$&$(2,2,1)$&$(4,1,1)$&$-10$\\
1&8&$(1,1,9)$&$(3,3,1)$&$(3,1,1)$&$-11$\\
\bottomrule
\end{tabular}
\end{table}

For fixed outer vertices, subtract the rank~$f_1f_3(\sigma_3-\sigma_1)$ in~\eqref{eq:kernel} from the number~$n_2 M_{32}M_{21}$ of paths. In descending degree the cut multiplicities are
\begin{equation*}
 5-3=2,\qquad 4-3=1,\qquad 3-2=1,\qquad 4-3=1,\qquad 3-2=1.
\end{equation*}
Up to order within each block, the collections on~$S_4,S_5,S_6$ are those of Wijnholt~\cite[(3.12), (3.24), (3.31)]{Wij}. For a pair of outer vertices the corresponding Hom spaces have dimensions~$3,3,2$, respectively. The cut arrows in Figures~\ref{fig:b5}--\ref{fig:b3} count the relations among the paths, so their multiplicities are~$2,1,1$.

In degrees four and three the rank vector is the all-ones vector on these non-toric surfaces. In degree five the second vertex has rank two. On~$S_8$, Theorem~\ref{thm:A} gives zero at the all-ones vector and~$-y^3-9y-y^{-1}$ at every positive multiple of~$(3,3,1,\ldots,1)$. In degrees one and two no geometric helix consists entirely of line bundles~\cite[Proposition 4.8(ii)]{Bou}.

\subsection{Coordinates for the two sheaves}
Set~$S=S_m$. Fix~$x\in S$ closed and put~$\mathcal I_x=\ker(\cO_S\to\cO_x)$. Let~$\beta_f=l-L_1$ and~$C\in|\beta_f|$, the pencil of lines through the first center. It defines~$f:S_m\to\PP^1$ with fibers~$C\in|\beta_f|$. A reducible fiber is~$A\cup L_j$ with~$[A]=l-L_1-L_j$ for~$j\ge2$, as proved in Section~\ref{sub:pairproof}. For~$T(A)=\bigoplus_iT_i(A)$ choose the twists
\begin{equation}\label{eq:twistmodel}
 A_0=L_1-L_2+L_4-L_5\quad(m\ge5),\qquad
 A_x=\begin{cases}
 0&m=4,\\
 A_0&5\le m\le7,\\
 A_0+2H&m=8.
 \end{cases}
\end{equation}
The twist $A_x$ is independent of $x$. In this section $D_x$ and $D_C$ refer to the twists specified here. Writing~$d_{T(A)}(v)=(-\chi_S(T_i(A),v))_{i\in Q_0}$, set
\begin{equation*}
 D_x=(p_i)_{i\in Q_0}=d_{T(A_x)}([\mathcal I_x]),\qquad
 D_C=(q_i)_{i\in Q_0}=d_{T(H+l)}([\cO_C]).
\end{equation*}
Section~\ref{sub:pairproof} proves the formulas below and gives the maps. For~$m=4$ one has~$p_i=0$ at~$\cO$ and~$p_i=\rk T_i$ otherwise. For~$m\ge5$ put~$U_i=T_i$ except that~$U_i=T_i(2H)$ on~$S_8$. Then
\begin{equation}\label{eq:pairdim}
 p_i=3\rk T_i-\mathbf1_{U_i=\mathcal L(H)}-c_1(T_i)\cdot A_0\quad(m\ge5),\qquad
 q_i=2\rk T_i+c_1(T_i)\cdot(l-L_1)\quad(m\ge4).
\end{equation}
The point~$i(x)=(x,0)$ gives~$\delta$. All three modules have zero cut maps. A common twist preserves Hom spaces, composition and~$W$. Here~$D_C$ is the dimension vector of~$\Phi_{T(H+l)}(\cO_C)=\HH_S(T(H+l),\cO_C)[1]$. We do not require this small twist to satisfy the sufficient bound~\eqref{eq:large}.

\clearpage
\modelhead{5}{Degree five}
Start with~$(\mathcal L(-l),\cO,\mathcal L(l),\{\cO_{L_i}\}_{i=1}^4)$. Moving the first term to the end gives~$\mathcal L(H-l)$. Move the exceptional-curve sheaves through that bundle by right mutation. For~$1\le i\le4$ the extensions are
\begin{equation*}
 0\longrightarrow\mathcal L(H-l)\longrightarrow\mathcal L(H-l+L_i)
 \longrightarrow\cO_{L_i}\longrightarrow0.
\end{equation*}
Indeed~$(H-l+L_i)\cdot L_i=0$ and the middle term is torsion-free, so the extensions are nonsplit. The divisor sequence identifies each extension space with~$H^0(L_i,\cO_{L_i})=\C$. The slopes of~$\mathcal L(l)$ and~$\mathcal L(H-l)$ are three and two, so their extension space has dimension one. Nonzero classes give isomorphic middle terms. Left mutation produces the nonsplit sequence
\begin{equation*}
 0\longrightarrow\mathcal L(H-l)\longrightarrow F\longrightarrow\mathcal L(l)\longrightarrow0.
\end{equation*}
Set~$T_{i+2}=\mathcal L(H-l+L_i)$ for~$1\le i\le4$. These four terms and~$\mathcal L(l)$ all have slope three, so they are mutually orthogonal. We may therefore move~$\mathcal L(l)$ to the last position~$T_7$ without twisting it. The list and slopes are
\begin{equation*}
 \big(\cO\ \big|\ F\ \big|\ T_3,\ldots,T_7\big),\qquad (0,5/2,3).
\end{equation*}
The five arrows from~$2$ to~$1$ give five paths from each~$k\ge3$ to~$1$. The corresponding sections span three dimensions, leaving two relations.

\begin{center}
\begin{tikzpicture}[scale=1.1,
 links/.style={arr,line width=.65pt},
 redlinks/.style={cut,line width=.65pt},
 shade/.style={preaction={draw=white,line width=2.6pt,-}}]
\node[vtx,minimum size=10mm] (e) at (-5.25,0) {$1$};
\node[vtx,minimum size=10mm] (f) at (5.25,0) {$2$};
\node[vtx,minimum size=6.7mm] (g0) at (0,1.6) {$3$};
\draw[cut] (e) -- node[mult,pos=.71] {$2$} (g0.west);
\draw[arr] (g0.east) -- (f.154);
\node[vtx,minimum size=6.7mm] (g1) at (0,0.8) {$4$};
\draw[cut] (e) -- node[mult,pos=.71] {$2$} (g1.west);
\draw[arr] (g1.east) -- (f.167);
\node[vtx,minimum size=6.7mm] (g2) at (0,0.0) {$5$};
\draw[cut] (e) -- node[mult,pos=.71] {$2$} (g2.west);
\draw[arr] (g2.east) -- (f.180);
\node[vtx,minimum size=6.7mm] (g3) at (0,-0.8) {$6$};
\draw[cut] (e) -- node[mult,pos=.71] {$2$} (g3.west);
\draw[arr] (g3.east) -- (f.193);
\node[vtx,minimum size=6.7mm] (g4) at (0,-1.6) {$7$};
\draw[cut] (e) -- node[mult,pos=.71] {$2$} (g4.west);
\draw[arr] (g4.east) -- (f.206);
\draw[arr] (f) .. controls (5.25,3.466666666666667) and (-5.25,3.466666666666667) .. node[mult] {$5$} (e);
\end{tikzpicture}
\DiagramCaption{b5}{The quiver on~$S_4$. Each~$k=3,\ldots,7$ gives one solid arrow~$k\to2$ and two dashed arrows~$1\to k$.}
\end{center}

\noindent For~$\mathcal I_x$ with~$T(0)$ and~$\cO_C$ with~$T(H+l)$, respectively, we obtain
\begin{equation*}
 D_x=(0\,\mid\,2\,\mid\,1,1,1,1,1),\qquad D_C=(2\,\mid\,6\,\mid\,4,3,3,3,3).
\end{equation*}
\paragraph{The potential.} For~$k=3,\ldots,7$ the matrix~$R_{1k}$ has five columns~$f_{2,k} f_{1,2}^{(s)}$ in~$H^0(T_k)$ and rank three. Choose a basis~$r^{(1)},r^{(2)}$ of its kernel. With~$r_s^{(v)}$ the entry of column index~$s$, the contribution of this arm to~$W$ is
\begin{equation*}
 \sum_{v=1}^{2}\sum_{s=1}^5 r_s^{(v)}
 \ccQ{1}{k}{v}\aaQ{2}{1}{s}a_{k,2}.
\end{equation*}

\clearpage
\modelhead{4}{Degree four}
On~$S_3$ one has~$H-l=P_0$. The right mutations used in degree five now give
\begin{equation*}
 (\cO,\mathcal L(l),\mathcal L(P_0),\{\mathcal L(P_i)\}_{i=1}^3).
\end{equation*}
Pull back to~$S_m$ for~$m=5,6$, prepend~$\cO_{L_j}(-1)$ for~$4\le j\le m$ and move these sheaves past~$\cO$ by~$0\to\cO\to\mathcal L(L_j)\to\cO_{L_j}(-1)\to0$. For~$m=5$ move~$\cO$ to the end. We obtain
\begin{equation*}
 \big(\mathcal L(L_4),\mathcal L(L_5)\ \big|\
 \mathcal L(l),\mathcal L(P_0)\ \big|\
 \{\mathcal L(P_i)\}_{i=1}^3,\mathcal L(H)\big),\qquad (1,3,4).
\end{equation*}
Each middle vertex sends two arrows to each first vertex. Each last vertex sends one to each middle vertex. There are four paths per pair of outer vertices and one relation.

For example, from~$8$ to~$1$ the two intermediate vertices give products of plane forms. Let~$u$ cut out the line through centers~$4,5$ and~$v$ the conic through all five. Via~$\mathcal L(l)$ take~$u$ as a line through~$4$ and~$v$ as a conic through the five. Via~$\mathcal L(P_0)$ take~$v$ as a conic through~$1,2,3,4$ and~$u$ as the line through~$4,5$. The resulting sections of~$\mathcal L(H-L_4)$ both represent the cubic~$uv$. Their difference in the two path summands spans the kernel.

\begin{center}
\begin{tikzpicture}[scale=1.14,
 links/.style={arr,line width=.68pt,-{Stealth[length=1.80mm,width=1.30mm]}},
 redlinks/.style={cut,line width=.68pt,-{Stealth[length=1.80mm,width=1.30mm]}},
 shade/.style={preaction={draw=white,line width=2.6pt,-}}]
\node[vtx,minimum size=9mm] (e0) at (-5.35,-0.0) {$1$};
\node[vtx,minimum size=9mm] (f0) at (5.35,-0.0) {$3$};
\node[vtx,minimum size=9mm] (e1) at (-4.42,-1.47) {$2$};
\node[vtx,minimum size=9mm] (f1) at (4.42,-1.47) {$4$};
\node[vtx,minimum size=9mm] (g0) at (-2.75,4.0) {$5$};
\node[vtx,minimum size=9mm] (g1) at (-0.92,4.0) {$6$};
\node[vtx,minimum size=9mm] (g2) at (0.92,4.0) {$7$};
\node[vtx,minimum size=9mm] (g3) at (2.75,4.0) {$8$};
\draw[redlinks] (e0) -- (g0.215.5);
\draw[redlinks] (e0) -- (g1.215.5);
\draw[redlinks] (e0) -- (g2.215.5);
\draw[redlinks] (e0) -- (g3.215.5);
\draw[redlinks] (e1) -- (g0.236.5);
\draw[redlinks] (e1) -- (g1.236.5);
\draw[redlinks] (e1) -- (g2.236.5);
\draw[redlinks] (e1) -- (g3.236.5);
\draw[links,shade] (g0) -- (f0.168);
\draw[links,shade] (g1) -- (f0.146);
\draw[links,shade] (g2) -- (f0.124);
\draw[links,shade] (g3) -- (f0.102);
\draw[links,shade] (g0) -- (f1.168);
\draw[links,shade] (g1) -- (f1.146);
\draw[links,shade] (g2) -- (f1.124);
\draw[links,shade] (g3) -- (f1.102);
\draw[links] (f0) -- node[mult,pos=.50] {$2$} (e0.11);
\draw[links] (f0) -- node[mult,pos=.28] {$2$} (e1.11);
\draw[links] (f1) -- node[mult,pos=.25] {$2$} (e0.-11);
\draw[links] (f1) -- node[mult,pos=.50] {$2$} (e1.-11);
\end{tikzpicture}
\DiagramCaption{b4}{The quiver on~$S_5$. Each pair~$j\in\{3,4\}$, $i\in\{1,2\}$ supports two solid arrows~$j\to i$. The other lines are single.}
\end{center}

\noindent For~$\mathcal I_x$ with~$T(A_0)$ and~$\cO_C$ with~$T(H+l)$, respectively, we obtain
\begin{equation*}
 D_x=(4,2\,\mid\,3,3\,\mid\,4,2,3,2),\qquad D_C=(2,2\,\mid\,3,3\,\mid\,4,3,3,4).
\end{equation*}
\paragraph{The potential.} For~$i=1,2$ and~$5\le k\le8$, the matrix~$R_{ik}$ has size~$3\times4$. Use the two columns through~$3$ first and the two through~$4$ second. The term at~$(i,k)$ is
\begin{equation*}
 c_{i,k}\sum_{j=3}^4\sum_{s=1}^2\Delta_{2(j-3)+s}(R_{ik})\aaQ{j}{i}{s}a_{k,j}.
\end{equation*}

\clearpage
\modelhead{3}{Degree three}
For~$m=6$, before rotating~$\cO$, left mutate~$\mathcal L(P_i)$ for~$1\le i\le3$ through the pair~$\mathcal L(l),\mathcal L(P_0)$. The sequence is
\begin{equation*}
 0\longrightarrow\mathcal L(l-L_i)\longrightarrow
 \mathcal L(l)\oplus\mathcal L(P_0)\longrightarrow\mathcal L(P_i)\longrightarrow0.
\end{equation*}
The two sections vanish on the strict transform of the line joining the other two of the first three centers and on~$L_i$, respectively. These curves are disjoint because no three centers are collinear. The evaluation is therefore onto, and the determinant gives the kernel. Moving~$\cO$ to the end yields
\begin{equation*}
 \big(\{\mathcal L(L_j)\}_{j=4}^6\ \big|\
 \{\mathcal L(l-L_i)\}_{i=1}^3\ \big|\
 \mathcal L(l),\mathcal L(P_0),\mathcal L(H)\big),\qquad (1,2,3).
\end{equation*}
Between any two vertices of different blocks there is exactly one arrow. For~$4\le j\le6$ the divisor~$L_j$ labels vertex~$j-3$. For~$i=1,2,3$ the path~$7\to i+3\to j-3$ represents the line through centers~$i,j$. Let~$u_i$ be its linear form, scaling arrows accordingly. In a basis of the two-dimensional space of linear forms vanishing at~$j$ the relation reads
\begin{equation*}
 \det(u_2,u_3)u_1+\det(u_3,u_1)u_2+\det(u_1,u_2)u_3=0.
\end{equation*}
The determinants express the coefficients in terms of the marked points.

\begin{center}
\begin{tikzpicture}[scale=1.08,
 links/.style={arr,line width=.68pt,-{Stealth[length=1.80mm,width=1.30mm]}},
 redlinks/.style={cut,line width=.68pt,-{Stealth[length=1.80mm,width=1.30mm]}},
 shade/.style={preaction={draw=white,line width=2.6pt,-}}]
\node[vtx,minimum size=9mm] (e0) at (-5.35,-0.0) {$1$};
\node[vtx,minimum size=9mm] (f0) at (5.35,-0.0) {$4$};
\node[vtx,minimum size=9mm] (e1) at (-4.42,-0.88) {$2$};
\node[vtx,minimum size=9mm] (f1) at (4.42,-0.88) {$5$};
\node[vtx,minimum size=9mm] (e2) at (-3.49,-1.76) {$3$};
\node[vtx,minimum size=9mm] (f2) at (3.49,-1.76) {$6$};
\node[vtx,minimum size=9mm] (g0) at (-1.83,4.0) {$7$};
\node[vtx,minimum size=9mm] (g1) at (0.0,4.0) {$8$};
\node[vtx,minimum size=9mm] (g2) at (1.83,4.0) {$9$};
\draw[redlinks] (e0) -- (g0.205);
\draw[redlinks] (e0) -- (g1.205);
\draw[redlinks] (e0) -- (g2.205);
\draw[redlinks] (e1) -- (g0.226);
\draw[redlinks] (e1) -- (g1.226);
\draw[redlinks] (e1) -- (g2.226);
\draw[redlinks] (e2) -- (g0.247);
\draw[redlinks] (e2) -- (g1.247);
\draw[redlinks] (e2) -- (g2.247);
\draw[links,shade] (g0) -- (f0.157);
\draw[links,shade] (g1) -- (f0.135);
\draw[links,shade] (g2) -- (f0.113);
\draw[links,shade] (g0) -- (f1.157);
\draw[links,shade] (g1) -- (f1.135);
\draw[links,shade] (g2) -- (f1.113);
\draw[links,shade] (g0) -- (f2.157);
\draw[links,shade] (g1) -- (f2.135);
\draw[links,shade] (g2) -- (f2.113);
\draw[links] (f0) -- (e0.22);
\draw[links] (f0) -- (e1.22);
\draw[links] (f0) -- (e2.22);
\draw[links] (f1) -- (e0.0);
\draw[links] (f1) -- (e1.0);
\draw[links] (f1) -- (e2.0);
\draw[links] (f2) -- (e0.-22);
\draw[links] (f2) -- (e1.-22);
\draw[links] (f2) -- (e2.-22);
\end{tikzpicture}
\DiagramCaption{b3}{The quiver on~$S_6$. The three blocks are~$\{1,2,3\}$, $\{4,5,6\}$ and~$\{7,8,9\}$. All 27 arrows are single.}
\end{center}

\noindent For~$\mathcal I_x$ with~$T(A_0)$ and~$\cO_C$ with~$T(H+l)$, respectively, we obtain
\begin{equation*}
 D_x=(4,2,3\,\mid\,2,4,3\,\mid\,3,3,2),\qquad D_C=(2,2,2\,\mid\,2,3,3\,\mid\,3,3,4).
\end{equation*}
\paragraph{The potential.} For~$1\le i\le3$ and~$7\le k\le9$ the three columns of~$R_{ik}$ lie in a two-dimensional space. Their determinants give
\begin{equation*}
 W=\sum_{i=1}^3\sum_{k=7}^9 c_{i,k}\sum_{j=4}^6\Delta_{j-3}(R_{ik})a_{j,i}a_{k,j}.
\end{equation*}

\clearpage
\modelhead{2}{Degree two}
On~$S_7$ start as in degree five with seven exceptional curves. Right mutate~$\mathcal L(-l)$ through~$\cO$ by the Euler sequence for~$V$. For~$1\le i\le7$ left mutate~$\cO_{L_i}$ through~$\mathcal L(l)$ by restricting the latter to~$L_i$. The restriction kernel is~$\mathcal L(l-L_i)$ by the divisor sequence. Move the last term~$\mathcal L(l)$ to the front, twisting it by~$K$. This gives~$(\mathcal L(l+K),\cO,V,\{\mathcal L(l-L_i)\}_{i=1}^7)$. Right mutation of the first pair gives the nonsplit extension
\begin{equation*}
 0\longrightarrow\cO\longrightarrow \cU_7\longrightarrow\mathcal L(l+K)\longrightarrow0.
\end{equation*}
Move~$\cO$ to the end to get
\begin{equation*}
 \big(\cU_7\ \big|\ V\ \big|\
 \{\mathcal L(l-L_i)\}_{i=1}^7,\mathcal L(H)\big),\qquad (1/2,3/2,2).
\end{equation*}
Indeed~$\mu(\mathcal L(l+K))=3-2=1$ and~$\mu(\cO)=0$, so the first pair has a one-dimensional extension space. The first two terms of the resulting thread, $\cU_7$ and $V$, both have rank two. For each vertex~$k=3,\ldots,10$ there is one relation among the four paths from~$k$ to~$1$.

\begin{center}
\begin{tikzpicture}[scale=1.08,
 links/.style={arr,line width=.65pt},
 redlinks/.style={cut,line width=.65pt},
 shade/.style={preaction={draw=white,line width=2.6pt,-}}]
\node[vtx,minimum size=10mm] (e) at (-5.25,0) {$1$};
\node[vtx,minimum size=10mm] (f) at (5.25,0) {$2$};
\node[vtx,minimum size=6.7mm] (g0) at (0,2.8) {$3$};
\draw[cut] (e) -- (g0.west);
\draw[arr] (g0.east) -- (f.134.5);
\node[vtx,minimum size=6.7mm] (g1) at (0,2.0) {$4$};
\draw[cut] (e) -- (g1.west);
\draw[arr] (g1.east) -- (f.147.5);
\node[vtx,minimum size=6.7mm] (g2) at (0,1.2) {$5$};
\draw[cut] (e) -- (g2.west);
\draw[arr] (g2.east) -- (f.160.5);
\node[vtx,minimum size=6.7mm] (g3) at (0,0.4) {$6$};
\draw[cut] (e) -- (g3.west);
\draw[arr] (g3.east) -- (f.173.5);
\node[vtx,minimum size=6.7mm] (g4) at (0,-0.4) {$7$};
\draw[cut] (e) -- (g4.west);
\draw[arr] (g4.east) -- (f.186.5);
\node[vtx,minimum size=6.7mm] (g5) at (0,-1.2) {$8$};
\draw[cut] (e) -- (g5.west);
\draw[arr] (g5.east) -- (f.199.5);
\node[vtx,minimum size=6.7mm] (g6) at (0,-2.0) {$9$};
\draw[cut] (e) -- (g6.west);
\draw[arr] (g6.east) -- (f.212.5);
\node[vtx,minimum size=6.7mm] (g7) at (0,-2.8) {$10$};
\draw[cut] (e) -- (g7.west);
\draw[arr] (g7.east) -- (f.225.5);
\draw[arr] (f) .. controls (5.25,5.066666666666666) and (-5.25,5.066666666666666) .. node[mult] {$4$} (e);
\end{tikzpicture}
\DiagramCaption{b2}{The quiver on~$S_7$. Four arrows go from~$2$ to~$1$. Each~$k=3,\ldots,10$ gives one arrow~$k\to2$ and one cut arrow~$1\to k$.}
\end{center}

\noindent For~$\mathcal I_x$ with~$T(A_0)$ and~$\cO_C$ with~$T(H+l)$, respectively, we obtain
\begin{equation*}
 D_x=(6\,\mid\,6\,\mid\,2,4,3,2,4,3,3,2),\qquad D_C=(3\,\mid\,5\,\mid\,2,3,3,3,3,3,3,4).
\end{equation*}
\paragraph{The potential.} For~$3\le k\le10$, the matrix~$R_{1k}$ has the four columns~$f_{2,k}f_{1,2}^{(s)}$ in the three-dimensional space~$\Hom_S(T_1,T_k)$. Thus
\begin{equation*}
 W=\sum_{k=3}^{10} c_{1,k}\sum_{s=1}^4 \Delta_s(R_{1k})\aaQ{2}{1}{s}a_{k,2}.
\end{equation*}

\clearpage
\modelhead{1}{Degree one}
On~$S_8$ begin with~$(\mathcal L(-2l),\mathcal L(-l),\cO,\{\cO_{L_i}\}_{i=1}^8)$. Apply the same Euler and restriction steps, now twisted on the plane by~$-l$. Put~$A=\mathcal L(K)$, $B_1=\mathcal L(-l)$ and~$B_2=V(-l)$. Moving the last~$\cO$ to the front gives
\begin{equation*}
 (A,B_1,B_2,\{\mathcal L(-L_i)\}_{i=1}^8).
\end{equation*}
Left mutate~$B_1$ through~$A$, then~$B_2$ through~$A$ in its new second position. The dimensions of~$\Ext^1_S(A,B_1)$ and~$\Ext^1_S(A,B_2)$ are~$2,1$ since the slopes of~$A,B_1,B_2$ are~$-1,-3,-3/2$. Take~$\cU_8,\cV_8$ to be the middle terms of~\eqref{eq:leftmutation} for~$B_1,B_2$, respectively. This gives
\begin{equation*}
 \big(\cU_8\ \big|\ \cV_8\ \big|\ \mathcal L(K),\{\mathcal L(-L_i)\}_{i=1}^8\big),
 \qquad (-5/3,-4/3,-1).
\end{equation*}
In particular~$c_1(\cU_8)=2K-l$ and~$c_1(\cV_8)=K-l$. In~\cite[p.~24, case (8.1)]{KN} the displayed~$-K$ would have slope~$1$ in a block of slope~$-1$. Rotation gives~$K$, and the two mutations take place at positions one and two. Both new bundles have rank three. The three paths from each~$k=3,\ldots,11$ to~$1$ satisfy one relation.

\begin{center}
\begin{tikzpicture}[
 links/.style={arr,line width=.65pt},
 redlinks/.style={cut,line width=.65pt},
 shade/.style={preaction={draw=white,line width=2.6pt,-}}]
\node[vtx,minimum size=10mm] (e) at (-5.25,0) {$1$};
\node[vtx,minimum size=10mm] (f) at (5.25,0) {$2$};
\node[vtx,minimum size=6.7mm] (g0) at (0,3.2) {$3$};
\draw[cut] (e) -- (g0.west);
\draw[arr] (g0.east) -- (f.128);
\node[vtx,minimum size=6.7mm] (g1) at (0,2.4) {$4$};
\draw[cut] (e) -- (g1.west);
\draw[arr] (g1.east) -- (f.141);
\node[vtx,minimum size=6.7mm] (g2) at (0,1.6) {$5$};
\draw[cut] (e) -- (g2.west);
\draw[arr] (g2.east) -- (f.154);
\node[vtx,minimum size=6.7mm] (g3) at (0,0.8) {$6$};
\draw[cut] (e) -- (g3.west);
\draw[arr] (g3.east) -- (f.167);
\node[vtx,minimum size=6.7mm] (g4) at (0,0.0) {$7$};
\draw[cut] (e) -- (g4.west);
\draw[arr] (g4.east) -- (f.180);
\node[vtx,minimum size=6.7mm] (g5) at (0,-0.8) {$8$};
\draw[cut] (e) -- (g5.west);
\draw[arr] (g5.east) -- (f.193);
\node[vtx,minimum size=6.7mm] (g6) at (0,-1.6) {$9$};
\draw[cut] (e) -- (g6.west);
\draw[arr] (g6.east) -- (f.206);
\node[vtx,minimum size=6.7mm] (g7) at (0,-2.4) {$10$};
\draw[cut] (e) -- (g7.west);
\draw[arr] (g7.east) -- (f.219);
\node[vtx,minimum size=6.7mm] (g8) at (0,-3.2) {$11$};
\draw[cut] (e) -- (g8.west);
\draw[arr] (g8.east) -- (f.232);
\draw[arr] (f) .. controls (5.25,5.6000000000000005) and (-5.25,5.6000000000000005) .. node[mult] {$3$} (e);
\end{tikzpicture}
\DiagramCaption{b1}{The quiver on~$S_8$. Three arrows go from~$2$ to~$1$. Each~$k=3,\ldots,11$ gives one arrow~$k\to2$ and one cut arrow~$1\to k$.}
\end{center}

\noindent For~$\mathcal I_x$ with~$T(A_0+2H)$ and~$\cO_C$ with~$T(H+l)$, respectively, we obtain
\begin{equation*}
 D_x=(9\,\mid\,9\,\mid\,2,2,4,3,2,4,3,3,3),\qquad D_C=(1\,\mid\,3\,\mid\,0,1,2,2,2,2,2,2,2).
\end{equation*}
\paragraph{The potential.} For~$3\le k\le11$ and~$1\le s\le3$, write~$u_s=f_{2,k}f_{1,2}^{(s)}$ for the columns of~$R_{1k}$. The term at~$k$ is
\begin{equation*}
 c_{1,k}\Big(\det(u_2,u_3)\aaQ{2}{1}{1}+\det(u_3,u_1)\aaQ{2}{1}{2}
             +\det(u_1,u_2)\aaQ{2}{1}{3}\Big)a_{k,2}.
\end{equation*}
At vertex~$3$ we have~$T_3(H+l)=\mathcal L(l)$. Its dual has degree~$-1$ on a smooth fiber and degrees~$(-1,0)$ on the strict transform and exceptional component of a reducible fiber. A constant on the latter must vanish at the node. In either case both cohomology groups vanish, giving~$q_3=0$.

\subsection{The spaces and maps in the five models}\label{sub:pairproof}
\paragraph{The point ideal.}
For~$m=4$ the first term is~$\cO$. By exceptionality~$\chi_S(T_i,\cO)=\mathbf1_{i=1}$. Thus~$p_i=\rk T_i-\mathbf1_{i=1}$. The endpoint slopes of the window are~$-2$ and~$0$, and at the upper endpoint~$p(\cO)=(0,1)>(0,0)=p(\mathcal I_x)$.

In degrees four to one the list of~$U_i$ defined before~\eqref{eq:pairdim} has~$\mathcal L(H)$ in its last block. The minimal slopes are~$1,1,1/2,1/3$, respectively, and the maximal slope is~$d_S$. By exceptionality and orthogonality,
\begin{equation*}
 e(U_i(K))=\chi_S(\mathcal L(H),U_i)=\mathbf1_{U_i=\mathcal L(H)}.
\end{equation*}
Since~$A_0^2=-4$ and~$H\cdot A_0=0$, we have~$c_1(U_i)\cdot A_0=c_1(T_i)\cdot A_0$ and
\begin{equation*}
 e(U_i(K+A_0))=\mathbf1_{U_i=\mathcal L(H)}-2\rk U_i+c_1(T_i)\cdot A_0.
\end{equation*}
The last block consists of line bundles. The intersection term is zero at~$\mathcal L(H)$ after the indicated normalization, and at most one at every other last vertex. Indeed~$l,P_0,H$ are orthogonal to~$A_0$ and~$L_i\cdot A_0$ is minus the coefficient of~$L_i$ in~$A_0$. Thus every term at the lower slope endpoint zero has negative reduced constant. The pair~$(0,0)$ of~$\mathcal I_x$ is strictly in the polynomial window. Serre duality gives~$\chi_S(T_i(A_x),\cO)=e(U_i(K+A_0))$. Subtracting this from~$\chi_S(T_i(A_x),\cO_x)=\rk T_i$ gives the first formula in~\eqref{eq:pairdim}. The spaces are~$\Ext^1_S(T_i(A_x),\mathcal I_x)$.

\paragraph{The pencil.}
After the first blow-up the pencil is a ruling. No two further centers lie on one fiber, since the line through three centers would have nonpositive anticanonical degree. A fiber~$C$ is therefore a smooth rational curve or the union of a curve~$A$ of class~$l-L_1-L_j$ with~$L_j$ for~$2\le j\le m$. The two components meet transversely at a single point~$p$. In the second case
\begin{equation*}
 0\longrightarrow\cO_C\longrightarrow\cO_A\oplus\cO_{L_j}
 \longrightarrow\cO_p\longrightarrow0
\end{equation*}
gives~$e(\cO_C)=1$, as in the smooth case.

For the curve coordinates take~$T_i(H+l)$. On a smooth fiber the restrictions of~$T_i$ have filtrations by lines of degree at least~$-2$. Indeed~$l,L_j,H$ have degrees~$1,\mathbf1_{j=1},2$, respectively, and the Euler sequence restricts to give~$V|_C=\cO(1)\oplus\cO$ by choosing one linear form to vanish on the line. Restrict the defining extensions of~$F,\cU_7,\cU_8,\cV_8$ in Section~\ref{sec:blocks}. Their quotients are bundles, so these sequences remain exact. The twist has degree three, hence there is no map to~$\cO_C$.

On a reducible fiber~$A\cup L_j$ with~$A$ of class~$l-L_1-L_j$ and~$j\ge2$, the degree pairs of~$l,L_i,H$ are~$(1,0)$, $(\mathbf1_{i=1}+\mathbf1_{i=j},-\mathbf1_{i=j})$ and~$(1,1)$. On~$A$ the same splitting of~$V$ holds, while~$V|_{L_j}$ is trivial. All line factors now have degree at least~$-1$ on each branch before twisting. The twist has degrees~$(2,1)$. A map to~$\cO_C$ vanishes on~$A$, so on~$L_j$ it factors through the ideal of the node, of degree~$-1$. Thus the entire map vanishes.

Thus only~$H^1$ can contribute on either type of fiber. Since~$e(\cO_C)=1$ and~$(H+l)\cdot\beta_f=3$, formula~\eqref{eq:RRgeneral} gives
\begin{equation*}
 -\chi_S(T_i(H+l),\cO_C)=
 -\rk T_i+\big(c_1(T_i)+(\rk T_i)(H+l)\big)\cdot\beta_f.
\end{equation*}
The spaces and their dimensions are therefore
\begin{equation*}
 H^1(C,T_i^\vee(-H-l)|_C),\qquad
 q_i=2\rk T_i+c_1(T_i)\cdot\beta_f
\end{equation*}
by~\eqref{eq:conc}. A solid arrow~$i\to j$ acts on both examples by pullback along the correspondingly twisted map~$T_j\to T_i$. Cut arrows act by zero. The curve twist here gives small modules. The uniform stability comparison uses the bound~\eqref{eq:large} instead.

For example, on~$S_8$ the first vertex has rank three and~$c_1(\cU_8)=2K-l$. Its two coordinates are~$9$ and~$6-4-1=1$. Vertex~$3$, with~$T_3=\mathcal L(K)$, contributes~$(2,0)$. The point, point ideal and pencil sheaf therefore give three distinct dimension vectors on the same graph, with the twists specified above.

\section{Point ideals, a pencil and the ample hypothesis}\label{sec:examples}

\subsection{A five-arm quiver on the degree-five surface}
On~$S=S_4$ take the degree-five thread~$(\cO,F,T_3,\ldots,T_7)$ of Section~\ref{model:5}, with slopes~$0,5/2,3$. For a closed point~$x$, the ideal~$\mathcal I_x$ has~$p(\mathcal I_x)=(0,0)$, strictly below~$p(\cO)=(0,1)$ and above the lower endpoint of slope~$-2$. By exceptionality~$\chi_S(T_i,\cO)=0$ for~$2\le i\le7$. Subtracting the point in~\eqref{eq:rr} gives
\begin{equation*}
 d([\mathcal I_x])=(0,2,1,1,1,1,1).
\end{equation*}
Vertex~$1$ carries the zero space. Every relation involves this vertex, so the remaining maps satisfy no relations. For~$3\le i\le7$ we have~$B(\vct_i,\vct_2)=1$. The remaining arrows~$a_{i,2}$ form the star in Figure~\ref{fig:star}.

There is a second way to get this star. For a smooth~$C\in|l-L_1|$ take~$T(l)$ with~$d_{T(l),i}(v)=-\chi_S(T_i(l),v)$. On~$C\simeq\PP^1$ the restriction of~$F$ is an extension of~$\cO(1)$ by~$\cO(1)$ and hence splits. The degrees of~$T_3,\ldots,T_7$ on~$C$ are~$2,1,1,1,1$. Twisting by~$l$ adds one to each degree. Every restricted summand now has positive degree. Since~$h^1(\PP^1,\cO(-a))=a-1$ for~$a\ge1$, the restricted dual has cohomology only in degree one and
\begin{equation*}
 d_{T(l)}([\cO_C])=(0,2,2,1,1,1,1),
\end{equation*}
with zero again at vertex~$1$. Section~\ref{sub:pairproof} uses the twist $H+l$ for both smooth and reducible fibers on all five surfaces.

\begin{center}
\begin{tikzpicture}
\node[vtx] (v2) at (0,0) {$2$};
\foreach \i/\angle in {3/162,4/90,5/18,6/-54,7/-126}{
 \node[vtx] (v\i) at (\angle:2.15) {$\i$};
 \draw[arr] (v\i) -- (v2);
}
\end{tikzpicture}
\DiagramCaption{star}{The common support on~$S_4$ after deleting vertex~$1$. The arrows act by pullback of extensions. The two vectors above differ only at vertex~$3$. The tree calculation below uses the vector of the point ideal.}
\end{center}

\paragraph{The two partitions at the center.}
For the point ideal put~$D=(0,2,1,1,1,1,1)$ and~$\omega=-B(D,-)$. Order the leaves of~\eqref{eq:epsilon} with the labels at the center~$2$ first, then the arms~$\vct_3,\ldots,\vct_7$. Here~$O(\epsilon^d)$ denotes an element of~$\epsilon^d\R[\epsilon]$. For~$3\le i\le7$, $\omega(\vct_i)=2$ gives initial weight~$2+O(\epsilon)$. Put~$[j]=[j]_t$ for~$j\ge1$.

For~$j=1,2$ consider a subtree with a single central leaf~$j\vct_2$. In a contributing tree, a child without that leaf must be a single arm, since all groups of arms pair trivially. An arm can split off only at positive weight, as its pairing with the rest is~$j$. By~\eqref{eq:update} the split subtracts its weight from all remaining arm weights. By~\eqref{eq:epsilon} the arm weights are distinct, and updates preserve their differences. Removing any arm except the lightest would leave a negative weight, which can only decrease. The only possible order is therefore by increasing weight. Conversely this order works whenever all arms enter the subtree with positive weights. Each split contributes~$[j]$. Thus for~$n_{2,2}=1$ the contribution to~\eqref{eq:trees} is~$[2]^5\ell_2(y)=-[2]^4/2$, using~$s(y^2)=-[2]s(y)$.

For~$n_{2,1}=2$ the center weights differ by~$\Delta=\lambda_1-\lambda_2=\epsilon-\epsilon^2$ until the centers separate. The arm weights differ by~$O(\epsilon^3)$. At separation write~$P=U\sqcup V$ with~$1\in U$, $2\in V$. Then~$c=|P|-2$ counts arms at~$P$ and~$k=|U|-1$ those at~$U$. We need~$m=B(a_U,a_V)=2k-c\ne0$, so~$c\ge1$. With~$L=c^{-1}\sum_{i\in P\setminus\{1,2\}}\lambda_i$, the heavier center has weight~$(-cL+\Delta)/2$ because~$\lambda(P)=0$. For every arm label~$i$ at this node, $B(a_P,\gamma_i)=-2$. Therefore
\begin{equation*}
 \lambda(U)=\frac{mL+\Delta}{2}+O(\epsilon^3),\qquad
 \lambda'_i=\lambda_i-\frac{2\lambda(U)}{m}
            =-\frac{\Delta}{m}+O(\epsilon^3).
\end{equation*}
By the single-center calculation, the two children can both contribute exactly when~$m<0$. If an arm had already split off, its weight would have been subtracted from all other arm weights, giving~$L=O(\epsilon^3)$. Then~$\lambda(U)>0$, which contradicts~$m\lambda(U)>0$ for~$m<0$.

The centers must therefore separate at the root. Here~$c=5$ and~$\lambda(U)=m+O(\epsilon)$, so every split with~$m\ne0$ passes the root test. The children contribute for~$k=0,1,2$. Specifying the child with the heavier center counts each unordered split once. There are~$\binom5k$ choices of its arms, and all later factors are~$[1]=1$. Dividing by~$n_{2,1}!=2!$ and adding the grouped contribution gives
\begin{equation*}
 \bal_{X,H}([\mathcal I_x];y)
 =\frac{[5]+5[3]+10-[2]^4}{2}=y^2+5+y^{-2}.
\end{equation*}

A torsion-free sheaf $E$ of this class has rank one and $c_1(E)=0$. Its double dual is a line bundle. Since $\operatorname{Pic}(S_4)$ is freely generated by $l,L_1,\ldots,L_4$ with nondegenerate intersection matrix, $E^{**}\simeq\cO$. The quotient has length $e(\cO)-e(E)=1$, so $E\simeq\mathcal I_x$ for a unique $x$. Rank one gives stability. Put~$\mathbb G_m=\GL_1$ and~$B\mathbb G_m=[\Spec\C/\mathbb G_m]$. The universal ideal gives
\begin{equation*}
 \cM_{S,H}([\mathcal I_x])\simeq S_4\times B\mathbb G_m,\qquad
 P(B\mathbb G_m)=1/(q-1).
\end{equation*}
To check this by descent, let~$Y$ be a smooth atlas of the sheaf stack or its double overlap. Both are smooth by~\eqref{eq:surfaceext}. Write~$p:S\times Y\to Y$ for the projection and~$\mathcal E$ for the family on~$S\times Y$. The relative Hom~$L=H^0(\mathbf R p_*\mathbf R\mathcal{H}om(\mathcal E,\cO))$ is a line bundle by cohomology and base change. Indeed the base is reduced, negative Ext groups vanish, and every map~$\mathcal I_x\to\cO$ extends uniquely to the double dual. Evaluation~$\mathcal E\otimes p^*L\to\cO$ is injective on each fiber with length-one quotient. By the local flatness criterion it is injective with flat quotient. This quotient defines a section of the surface over the base since a finite flat algebra of rank one is the base ring. Both the section and~$L$ descend by functoriality. Conversely their data give the graph ideal tensored by~$L^\vee$. Rank one precludes any splitting into two positive ranks. Since~$\chi_S(\mathcal I_x,\mathcal I_x)=-1$, formula~\eqref{eq:sheaf} gives~$s t^{-1}P(S_4)/(q-1)=P(S_4)/y^2$. The value at one is seven, opposite in sign to the point-ray value in Table~\ref{tab:blocks}.

This argument works on every surface in Table~\ref{tab:blocks}. For~$S_m$ we have~$b_2=m+1$ and~$\chi_S(\mathcal I_x,\mathcal I_x)=-1$. Since the class is primitive, we obtain
\begin{equation*}
 \Omega_{X,H}([\mathcal I_x];y)=s(y)t^{-1}\frac{P(S_m;y)}{q-1}=y^2+(m+1)+y^{-2}.
\end{equation*}

\subsection{A pencil of curves}
Fix~$S=S_m$ in Table~\ref{tab:blocks} and put~$\beta_f=l-L_1$. For a pure one-dimensional sheaf~$F$ on~$S$ use the support cycle~$\operatorname{cyc}(F)$ of Section~\ref{sub:window}. Its numerical class and reduced constant satisfy
\begin{equation*}
 c_1(F)=[\operatorname{cyc}(F)],\qquad \tau(F)=\frac{e(F)}{H\cdot\operatorname{cyc}(F)}.
\end{equation*}
For a sheaf~$E$ on~$X$ with proper support take~$F=\pi_*E$. Consider semistable pure one-dimensional sheaves with cycle class~$\beta_f$ and~$e(F)=1$. Since~$\beta_f^2=0$ and~$H\cdot\beta_f=2$, adjunction gives arithmetic genus zero. For this conic class Choi, van Garrel, Katz and Takahashi identify the coarse moduli space on~$S$ with the pencil~$|\beta_f|\simeq\PP^1$ and compute the local BPS invariant~$-2$~\cite[Proposition~4.1 and Corollary~4.2]{CVKT}. We give the comparison in families on~$X$ to determine the stack and check the refined invariant, following~\cite[Proposition~9.2]{XS}.

Numerical and linear equivalence agree on this rational surface. The description in Section~\ref{sub:pairproof} therefore applies to every effective divisor of class~$\beta_f$. By Lemma~\ref{lem:local}, pushforward identifies the families on~$X$ with those on~$S$.

Let~$E$ be a semistable surface sheaf of this class with cycle~$C$. Since~$H^2(S,E)=0$ and~$e(E)=1$, there is a nonzero map~$\cO_S\to E$. Its image is the structure sheaf of a subcurve of~$C$. Indeed, the image is pure, so the defining ideal has no embedded points, and every component has multiplicity one. For a reducible fiber write~$C=A\cup B$ with~$B=L_j$ for~$2\le j\le m$ and~$\{z\}=A\cap B$. Then both components have anticanonical degree one. The structure sheaf of either component has reduced constant~$1>1/2$, contrary to semistability. Hence the image is~$\cO_C$. The sequence
\begin{equation*}
 0\longrightarrow\cO_A(-z)\longrightarrow\cO_C
 \longrightarrow\cO_B\longrightarrow0
\end{equation*}
gives~$e(\cO_C)=1$ in the reducible case as well. Thus the zero-dimensional cokernel has length zero. Conversely, a proper subsheaf of full cycle has smaller Euler characteristic. A subsheaf supported on~$A$ lies in~$\cO_A(-z)$ by the same sequence, so has Euler characteristic at most zero. Interchanging the components proves stability.

To recover the pencil in families, let~$\mathcal E$ be a surface family over~$Y$ and put~$p:S\times Y\to Y$. Each fiber~$\cO_C$ has one section and no higher cohomology, by the sequence above in the reducible case. Thus~$M=p_*\mathcal E$ is a line bundle and formation of~$M$ commutes with base change. Evaluation is surjective on fibers, hence gives an exact sequence
\begin{equation*}
 0\longrightarrow\mathcal J\longrightarrow\cO_{S\times Y}
 \longrightarrow\mathcal E\otimes p^*M^\vee\longrightarrow0.
\end{equation*}
The kernel is flat over~$Y$ with fibers~$\cO_S(-\beta_f)$. On each fiber the twist~$\mathcal J(\beta_f)$ is trivial. Since~$S$ is rational, its structure sheaf has one section up to scalars and no higher cohomology. Cohomology and base change therefore give
\begin{equation*}
 N=p_*(\mathcal J(\beta_f)),\qquad \rk N=1,\qquad
 p^*N\xrightarrow{\ \sim\ }\mathcal J(\beta_f).
\end{equation*}
The inclusion of ideals induces
\begin{equation*}
 N\lhook\joinrel\longrightarrow H^0(S,\cO_S(\beta_f))\otimes\cO_Y.
\end{equation*}
It is nonzero on every fiber, so it defines a subbundle and hence a map~$Y\to|\beta_f|$. Pulling back the structure sheaf of the universal divisor recovers the normalized quotient. Tensoring by~$p^*M$ recovers the family, functorially also over nonreduced bases. Conversely these operations recover the given map and line bundle from the universal construction. For~$v=[\cO_C]$ the resulting stack and its coarse space are
\begin{equation*}
 \cM_{X,H}(v)\simeq |\beta_f|\times B\mathbb G_m,\qquad
 |\beta_f|\simeq\PP^1 .
\end{equation*}
 The Behrend function of this smooth curve is constant~$-1$ by~\cite[Proposition 1.8(i)]{Beh}, giving weighted Euler characteristic~$-2$.

At reduced constant~$1/2$ each nonzero factor has positive integral Euler characteristic. Thus~$e=1$ rules out a nontrivial splitting and makes the class primitive. Since~$\chi_S(\cO_C,\cO_C)=-\beta_f^2=0$, \eqref{eq:sheaf} and~\eqref{eq:invert} give
\begin{equation*}
 \Omega_{X,H}([\cO_C];y)=\bal_{X,H}([\cO_C];y)
 =s\,\frac{1+q}{q-1}=-(y+y^{-1}).
\end{equation*}
This direct calculation gives a check on the sign without evaluating the large trees.

\clearpage

\subsection{Where the toric hypothesis enters}
The toric boundary serves two purposes in Section~\ref{sec:toric}. Its partial sums give line bundles, and its characters give bases in which products of arrows are monomials. The second property explains why the five lists of relations can be written as differences of two paths. In the three-block models one instead computes a kernel of composition. For example, on a cubic surface the coefficients of the three paths from~$7$ to~$1$ are the three signed minors in Section~\ref{model:3}. They are determined by the marked surface and the chosen bases. Knowing only the number of arrows does not specify those coefficients.

In both constructions the sum of the thread is a tilting bundle. The distinction between the two hypotheses is visible in~\eqref{eq:localtilt}. Tilting on~$S$ handles~$m=0$. The helix controls every~$m>0$ and supplies the rotations used in Theorem~\ref{thm:A}. Neither step requires a torus action.

Theorem~\ref{thm:quiver} applies even to chambers for which we have no sheaf interpretation. The only geometric inputs to the recursion are the skew pairing and the attractor values. For $u,v\in\Lambda_Q$, $i\in Q_0$, a closed point $x\in S$ and $n\ge1$, these satisfy
\begin{equation*}
 B(u,v)=h_u r_v-r_u h_v,\qquad
 \delta_i=\dim\Hom_S(T_i,\cO_x)=\rk T_i,\qquad
 \Omega_*(n\delta;y)=-P(S;y)/y .
\end{equation*}
The first identity follows from the surface Euler form by~\eqref{eq:B}. The other two explain the change from the all-ones vector of the toric line bundle models to the rank vector. The distinction between degrees four and two in Table~\ref{tab:blocks} already occurs among non-toric surfaces.

The passage from sheaves to these data depends on the support dimension. In positive rank a polynomial window identifies the stack. The tangent bundle thread in Section~\ref{model:tangent} covers even the plane line bundle classes. At $J=H$ we may discard the second coordinate of the weight when extracting the logarithmic coefficient. For curves the same prescription fails. At the twists of Proposition~\ref{prop:curve}, the weight $-B(D_n,-)$ excludes every $R$-module of dimension $D_n$. The weight $\omega^{\rm cur}_{H,n}$ retains the Euler characteristic and works under~\eqref{eq:large}. For points the cut arrows record the action in the canonical direction, which disappears only after the integration in Lemma~\ref{lem:ptflag}.

Theorem~\ref{thm:B} combines the three cases. With the cotangent normalization, integrating a flag gives a product of surface weights by~\eqref{eq:flagweight}. The logarithmic coefficient in~\eqref{eq:root} is then a quiver invariant, computed by~\eqref{eq:alltrees}. A point charge admits no initial split. The ideal and the line in Section~\ref{sub:planeexamples} give different nontrivial trees even though their charges have the same two-vertex support.

For a general rational ample $J$, the two geometric operations in Theorems~\ref{compare} and~\ref{allwall} explain the different answers at a wall. Refining stability and pushing forward the intersection complex recovers the stable closure. Keeping the entire stack also detects extensions between factors of different anticanonical slopes. Their order enters~\eqref{order} through the skew Euler pairing, and~\eqref{bettiweight} computes their contribution to $\Pi_{S,J}$. For curves the stack may change with $J$, but the count is constant by Proposition~\ref{lowercounts}. Equation~\eqref{Jlarge} gives a sufficient twist for a direct calculation. Proposition~\ref{realprop} also allows a real ample class for a fixed finite calculation.

\subsection{What changes without ampleness}
Suppose now that~$H=-K_S$ is nef and big, so~$H\cdot C\ge0$ for every curve~$C$ and~$H^2>0$. If some curve has degree zero, a torsion sheaf of degree zero need no longer have finite length, as required in~\eqref{eq:zero}. For a smooth rational curve~$C$ with~$C^2=-2$, adjunction gives~$H\cdot C=0$ and~$K|_C\simeq\cO_C$. For~$k\in\Z$ take~$\cO_C(k)$ of degree~$k$ on~$C\simeq\PP^1$. Its surface degree is~$h(\cO_C(k))=0$. A trivialization of~$K|_C$ lets us move it in~$X$ along graphs~$C\times\{a\}$ for~$a\in\C$. A torus action therefore cannot replace ampleness in this step. For extra attractor families in a weak toric example see~\cite[Theorem 1.2]{XA}.

\appendix
\section{A finite change of polarization from the anticanonical counts}\label{app:joyce}
The ordered product of Proposition~\ref{ordered} starts from refined slopes at the target polarization. There is another route to the entire stack series, starting from Theorem~\ref{thm:B}. We give an explicit bound for the numerical classes required by this second procedure.

For a positive-rank class $u$ put $\Delta(u)=c_u^2/(2r_u)-\ch_2(u)$. Given $v=\sum_i v_i$ in positive ranks, write $r_i=r_{v_i}$, $c_i=c_{v_i}$, $e_i=e_{v_i}$ and $r=r_v$, $c=c_v$. Put $\lambda_i=c_i/r_i$ and $\lambda_0=c/r$. Expanding the square gives
\begin{equation}\label{discr}
 \Delta(v)=\sum_i\Delta(v_i)-\tfrac12\sum_i r_i(\lambda_i-\lambda_0)^2 .
\end{equation}
For equal $J$-slopes the differences lie in $J^\perp$. In particular each term on the right is nonnegative for slope-semistable inputs of equal slope.

To compute directly from $H$, take ordered positive-rank lists $\mathbf v=(v_1,\ldots,v_n)$ with sum $v$. Set $v_{\le i}=\sum_{j\le i}v_j$ and $v_{>i}=v-v_{\le i}$. At each $i<n$ test the alternatives
\begin{align*}
 \mathrm{(a)}\quad &p_H(v_i)\le p_H(v_{i+1}),& p_J(v_{\le i})&>p_J(v_{>i}),\\
 \mathrm{(b)}\quad &p_H(v_i)>p_H(v_{i+1}),& p_J(v_{\le i})&\le p_J(v_{>i}).
\end{align*}
Set $\sigma(\mathbf v)=(-1)^{\#\mathrm{(a)}}$, or zero if a test fails. Joyce's formula~\cite[(118)]{JoyceIV} becomes
\begin{equation}\label{joyce}
 a_J(v)=\sum_{\mathbf v}\sigma(\mathbf v)\,
 t^{\sum_{i<j}b(v_i,v_j)}\prod_i a_H(v_i).
\end{equation}
Here $H$ is ample and both polarizations can be taken integral. In the full sign test~\cite[Def.~4.2, Thm.~6.21]{JoyceIV}, lower-dimensional terms have higher priority. An initial or final block of such terms contradicts (b) or (a), respectively, at its boundary. For an internal block, (a) at entry requires prefix greater than suffix and (b) at exit requires the opposite weak inequality. Moving the block to the prefix raises its reduced polynomial and lowers that of the suffix, a contradiction. The twist in~\eqref{joyce} follows by multiplying the factor $q^{-\sum_{i<j}\chi_S(v_j,v_i)}$ of that theorem by the Euler powers, as in~\eqref{flags}. The one-term input can be recovered for every $u$ from
\[
 a_H(u)=[z^u]\exp\left(\sum_{p_H(w)=p_H(u)}
         \frac{\overline\Omega_{X,H}(w;y)}{s(y)}\,z^w\right)
 \qquad(r_u>0,\ r_w>0).
\]
All other terms in~\eqref{joyce} have smaller individual ranks. At the target use~\eqref{LC}, including every actual equal-polynomial decomposition. The main comparison above is independent of~\eqref{joyce}.

\begin{prop}\label{finite}
Put $d_i'=\lambda_i-\lambda_0$ for such a list, and use $\Delta$ from~\eqref{discr}. The quadratic form
\[
 Q_{H,J}(d)=\frac{2(H\cdot d)(J\cdot d)}{H\cdot J}-d^2
\]
is positive definite. Every list with $\sigma(\mathbf v)\ne0$ satisfies
\[
 \sum_i\Delta(v_i)+\tfrac12\sum_i r_i Q_{H,J}(d_i')\le\Delta(v).
\]
\end{prop}
\begin{proof}
In real coordinates for the intersection form with diagonal $(1,-1,\ldots,-1)$ one can write $H=(u,0,\ldots)$ and $J=(a,b,0,\ldots)$ with $u>0$ and $a>|b|$. The form is then $\sum_j d_j^2-2(b/a)d_0d_1$ in these coordinates. In Picard rank one omit the cross term.

Put $Y_i=\sum_{j\le i}r_j J\cdot d_j'$. The sign tests imply
$Y_i\,H\cdot(\lambda_{i+1}-\lambda_i)\ge0$. Indeed the first comparison in (a) gives a weak increase of $H$-slope and the second gives $Y_i\ge0$ by weighted averaging. In (b) both inequalities reverse weakly. Since $Y_n=0$, summation by parts gives
\[
 \sum_i r_i (H\cdot d_i')(J\cdot d_i')
 =-\sum_{i<n} Y_i\,H\cdot(\lambda_{i+1}-\lambda_i)\le0.
\]
The expansion in~\eqref{discr} is an algebraic identity even without equal slopes. Substitution proves the bound.
\end{proof}

For each rank composition, Bogomolov gives $\Delta(v_i)\ge0$ for semistable inputs. The bound restricts $c_i$ to a finite lattice search and then bounds $e_i$. Use~\eqref{discr} at the target.

\paragraph{Why slope crossings cause no omission.}
Slopes can cross without equality of the full polynomial. For instance on the quadric at $J=(1,2)$ the bundles $\cO(1,-2)$ and $\cO$ have equal slope and Euler characteristics $-2$ and $1$. We verify~\eqref{joyce} in short steps using the stack identity~\cite[(45), Thm.~5.2, Cor.~5.8 and Thm.~5.9]{JoyceIV}.

In this proof $P,R$ denote polarizations. Take two rational classes $P,R$ on the segment from $H$ to $J$. Use the sign tests with $P,R$ in place of $H,J$ and write $Q_{P,R}$ for the corresponding quadratic form. The proof of Proposition~\ref{finite} applies to $P,R$ without change. It uses only ampleness and the sign tests. Fix a Euclidean norm $\|\cdot\|$ on the real divisor space and use the intersection pairing to define the dual norm. By compactness and positive definiteness we may take
\[
 \|A\|_*=\sup_{d\ne0}\frac{|A\cdot d|}{\|d\|},\qquad
 \kappa=\min_{\substack{P,R\in[H,J]\\\|d\|=1}} Q_{P,R}(d)>0.
\]
Put $M=\Delta(v)$. At any step a target of negative discriminant has no semistable objects by Bogomolov. Its expansion also vanishes, since Proposition~\ref{finite} bounds the sum of the nonnegative input discriminants by the target discriminant. We may therefore assume $M\ge0$.

Consider any target $w$ with $0\le\Delta(w)\le M$ and a nonzero sign coefficient with $P$-semistable inputs. Write $d_i'=c_i/r_i-c_w/r_w$, $\alpha_i=P\cdot d_i'$ and $A=\sum_i r_i\alpha_i^2$. The summation by parts in Proposition~\ref{finite} gives
\begin{align*}
 A &\le\sum_i r_i\alpha_i\big((P-R)\cdot d_i'\big)\\
 &\le \sqrt{A}\,\|P-R\|_*\left(\sum_i r_i\|d_i'\|^2\right)^{1/2}
 \le\sqrt{A}\,\|P-R\|_*\sqrt{2M/\kappa}.
\end{align*}
Thus every input slope differs from the target slope by at most $\|P-R\|_*\sqrt{2M/\kappa}$. Choose the step so that twice this bound is strictly below $\min_{P\in[H,J]}P\cdot H$. For any two input sheaves $F_i,F_j$ we now have
\[
 \mu_P(F_j(K))<\mu_P(F_i),\qquad
 \Ext^2_S(F_j,F_i)=\Hom_S(F_i,F_j(K))^*=0.
\]
Here Gieseker semistability implies slope semistability, which is preserved by a line bundle twist. The vanishing persists for successive extensions by the long exact sequence. In the stack identity the terms count filtered sheaves with the indicated semistable factors. The extension computation in~\eqref{flags} now applies to all those terms even though the polynomials need not agree. This proves the weighted formula for the short step.

Subdivide the segment into finitely many such rational steps. In the expanded product every internal class has nonnegative discriminant, by applying Proposition~\ref{finite} upwards from the semistable inputs. Each also has discriminant at most $M$, by the same inequality applied downwards from the root. The finite lattice bounds thus apply even to intermediate terms that cancel. Bilinearity combines the twists into $t^{\sum_{i<j}b(v_i,v_j)}$ on the final ordered list. Summing the products of signs over consecutive block decompositions gives the direct sign by~\cite[Thm.~4.5, (33)]{JoyceIV}. This proves~\eqref{joyce} for the endpoints.

\subsection{Real polarizations in a fixed class}\label{real}
A real ample class $J$ defines $p_J$ and $\xi_J$ by the same formulas as in Section~\ref{par:J}, now comparing real numbers. For a prescribed finite set of numerical classes we can replace $J$ by a single rational polarization.

\begin{prop}\label{realprop}
For any finite list of target classes, a rational ample $J'$ arbitrarily close to $J$ gives the same stable and semistable loci for both tests in the indicated classes, including all the equality tests in their semistable filtrations. For curves use only $p_J$. The resulting calculations on the wall can therefore be made at $J'$.
\end{prop}
\begin{proof}
Choose a compact convex neighborhood $\mathcal K\subset\operatorname{NS}(S)\otimes_\Z\R$ of $J$ inside the ample cone. First consider a single torsion-free sheaf $F$ of rank $r$. Choose $m$ so that $F^*(mH)$ is globally generated. Dualizing $\cO(-mH)^{\oplus b}\twoheadrightarrow F^*$ gives $F\hookrightarrow F^{**}\hookrightarrow\cO(mH)^{\oplus b}$. For a subsheaf $A$ of rank $s$ the class $smH-c_A$ is effective or zero by taking determinants. If $\mu_P(A)\ge\mu_P(F)$ somewhere on $\mathcal K$, the $P$-degree of this effective class is bounded uniformly on that set. Since $P-\epsilon H$ stays ample for some common $\epsilon>0$, its $H$-degree is bounded as well. Thus only finitely many numerical first Chern classes can matter for this $F$. Preserving the signs, including zero, of their rational linear forms is possible by rational approximation inside the intersection of the vanishing hyperplanes. In particular slope semistability at a real polarization implies the Bogomolov inequality, by reduction for this individual sheaf.

We now make the bound independent of $F$. For $P\in \mathcal K$ choose $\kappa>0$ uniformly with $Q_{P,P}(d)\ge\kappa\|d\|^2$. Suppose $F$ has class $v$ and is slope semistable at $P$. At equality for a saturated $A$ with $0<s<r$, both factors are slope semistable. For $d=c_A/s-c_v/r\in(sr)^{-1}\operatorname{NS}(S)$ we have $P\cdot d=0$. Applying~\eqref{discr} to the two factors gives
\begin{equation}\label{realbound}
 \kappa\|d\|^2\le-d^2\le\frac{2(r-s)\Delta(v)}{rs}.
\end{equation}
This gives a finite list of possible $d$ in the indicated rational lattices. Preserve all signs of $J\cdot d$ on this list at $J'$. For example impose the zero equalities and take $\|J'-J\|_*<|J\cdot d|/\|d\|$ for each remaining $d$. The segment then preserves these signs.

First consider slope semistability. For a fixed sheaf its locus on the segment is a closed interval, possibly empty, cut out by the finitely many weak slope inequalities above. If it held at one endpoint and failed at the other, a saturated subsheaf of smaller positive rank would reach equality at the last slope-semistable parameter and destabilize immediately after it. Such an equality contradicts~\eqref{realbound} and the preserved signs. The same bound keeps all equal-slope saturated subobjects at equality between the endpoints. Saturation suffices for both polynomial tests, since a torsion defect strictly increases the reduced polynomial. The secondary comparisons $e_A/s$ and $-h_A/s$ are independent of $P$. Thus the tests and their equality subobjects agree. A flag in the fixed slice is characterized by its equal-value prefixes in a semistable total object, so the same argument applies to flags.

For pure curves the possible subcycles $a$ satisfy that $a$ and $c_v-a$ are effective or zero. They form a finite numerical list. The slope comparison has sign that of $P\cdot(e_A c_v-e_v a)$. Only integers $e_A$ between $\min(0,e_v)$ and $\max(0,e_v)$ can give a tie or change of sign, since $0<P\cdot a/P\cdot c_v\le1$ for nonzero subobjects. Points require no test. Taking the union of the finite lists proves the assertion. Equality on geometric fibers gives the same open substacks in families.
\end{proof}

For the local comparison one may first apply the individual-sheaf argument to invariant subsheaves of the pushforward to $S$. Purity ensures the same support dimension, since the maximal lower-dimensional subsheaf is invariant. A rational approximation for this object preserves the semistability test. Lemma~\ref{local} then forces the canonical-direction action to vanish in positive support dimension. For the resulting surface sheaves the uniform bound applies. All twists in an actual quiver calculation are made after choosing the rational representative and scaling it to be integral.

\clearpage
\bookmarksetup{startatroot}
\phantomsection\addcontentsline{toc}{section}{Index of notation}

\section*{Index of notation}
\noindent The page numbers link to the definitions. All dimension vectors use the vertex order of~\eqref{eq:numbering}, even after the thread rotates.
\begin{center}\small
\renewcommand{\arraystretch}{1.26}
\begin{tabular}{@{}p{.212\linewidth}p{.630\linewidth}r@{}}
\toprule
Symbol & Geometry and representations & Page\\
\midrule
\multicolumn{3}{@{}l}{\textbf{Surfaces, complexes and stability}}\\
$K_S,\ H,\ d_S$ & Canonical class, $H=-K_S$ and degree~$H^2$ & \pageref{par:surface}\\
$\db,\ [k],\ \HH$ & Bounded derived category, shift and derived Hom & \pageref{par:complex}\\
$X,\ i,\ \pi,\ b_2$ & $X=\tot_S(K_S)$, zero section, projection and second Betti number & \pageref{par:surface}\\
$\K,\ \chi_S$ & Numerical group and Euler form of~$S$ & \pageref{eq:RRgeneral}\\
$r,\ h,\ e,\ P_u$ & Rank, $H\cdot c_1$, Euler characteristic and Hilbert polynomial & \pageref{eq:hilbert}\\
$v(E),\ \widehat P_u$ & $[E]$ on~$S$, $[\pi_*E]$ on~$X$ and reduced Hilbert polynomial & \pageref{def:purity}\\
$p,\ \mu,\ \nu,\ \tau$ & $p=(h/r,e/r)$ for~$r>0$, $\tau=e/h$ on curves & \pageref{par:slopes}\\
$\operatorname{cyc}(F)$ & Support cycle with generic lengths as multiplicities & \pageref{par:cycle}\\
$E^{**},\ E^\vee$ & Ordinary double dual and derived dual on~$S$ & \pageref{par:dual}\\
$\cM_{Y,H}(v),\ \Coh_nY$ & Semistable sheaves of class~$v$ and sheaves of length~$n$ & \pageref{par:sheafstacks}\\
$\Gamma_2,\ \Gamma_1,\ \Gamma_0$ & Classes at fixed reduced polynomial, by dimension & \pageref{par:gamma}\\
\midrule
\multicolumn{3}{@{}l}{\textbf{Helices and dimension vectors}}\\
$T,\ E_j$ & Tilting bundle and the terms of a geometric helix & \IndexPages{def:tilting}{def:helix}\\
$Q_0,\ Q_1,\ \mathrm s,\ \mathrm t$ & Vertices, arrows, source and target & \pageref{par:vertices}\\
$T_i,\ i_-,\ i_+$ & Twisted summands and endpoint labels in thread order & \pageref{eq:numbering}\\
$\alpha,\ \beta$ & Slope bounds~$\max_i\mu(T_i(K))$ and~$\min_i\mu(T_i)$ & \IndexPages{par:boundsfirst}{eq:bounds}\\
$R,\ d_T$ & $\End_S(T)^{\op}$ and~$d_T(v)_i=-\chi_S(T_i,v)$ & \pageref{eq:charge}\\
$\Psi,\ \Phi$ & $\Psi=\HH_S(T,-)$ and~$\Phi=\Psi[1]$ & \pageref{eq:conc}\\
$\Lambda_Q,\ a>0$ & Lattice~$\Z^{Q_0}$ and nonzero nonnegative charge & \pageref{par:charges}\\
$\vct_i,\ \delta,\ |a|$ & Standard basis, point vector~$(\rk T_i)_i$ and height & \pageref{par:basis}\\
$r_a,\ c_a,\ h_a,\ e_a$ & Numerical data of the class~$d_T^{-1}a$ & \pageref{par:basis}\\
\midrule
\multicolumn{3}{@{}l}{\textbf{Quivers, cuts and the two hearts}}\\
$Q',\ \mathcal R,\ Q$ & Surface quiver, minimal relations and enlarged quiver & \pageref{def:twoquivers}\\
$\aaQ{i}{j}{s},\ \ccQ{i}{j}{s}$ & Solid and cut arrows~$i\to j$, indexed separately & \pageref{eq:arrows}\\
$\partial_a,\ W,\ \Jac$ & Cyclic derivative, potential~$\sum_\rho c_\rho\rho$ and Jacobian algebra & \pageref{eq:potentialdef}\\
$\ddim M,\ \mathsf S_i$ & Dimension vector and simple at vertex~$i$ & \pageref{sub:series}\\
$\Rep_A(u),\ \cM_A(u)$ & Representation scheme and its quotient by~$G_u$ & \pageref{par:quotient}\\
$\chi_R,\ \chi_Q$ & Module Euler form and quiver Euler form & \pageref{eq:skew}\\
$B(u,v)$ & $\chi_Q(v,u)-\chi_Q(u,v)=h_u r_v-r_u h_v$ & \IndexPages{eq:skew}{eq:B}\\
$\Jac_m,\ \widetilde T,\ \Psi_X$ & Cut grading, pullback bundle and local equivalence & \IndexPages{sub:cuts}{eq:localfunctor}\\
$\cT,\ \cF$ & Torsion pair for the slope or polynomial test & \pageref{par:torsion}\\
$\mathcal H,\ \tau^{\le k}_{\mathcal H}$ & Heart and truncation through degree~$k$ & \IndexPages{par:hearts}{par:twohearts}\\
$H^j_{\mathcal H},\ \cD,\ \cB$ & Cohomology in a heart, tilted heart and module heart & \pageref{par:twohearts}\\
\midrule
\multicolumn{3}{@{}l}{\textbf{Coordinates in the models}}\\
$S_m,\ l,\ L_i$ & Plane blow-up, pullback of a line and exceptional curves & \pageref{par:marking}\\
$I_b,\ n_b,\ f_b,\ \sigma_b$ & Block indices, size, common rank and slope & \pageref{sub:threerel}\\
$R_{ik},\ M_{bb'}$ & Composition matrix and arrow multiplicity between blocks & \IndexPages{eq:kernel}{prop:block}\\
\bottomrule
\end{tabular}
\end{center}
\clearpage

\section*{Index of notation \textnormal{(continued)}}
\begin{center}\small
\renewcommand{\arraystretch}{1.17}
\begin{tabular}{@{}p{.212\linewidth}p{.630\linewidth}r@{}}
\toprule
Symbol & Weights and counting series & Page\\
\midrule
\multicolumn{3}{@{}l}{\textbf{The coefficient of a fixed charge}}\\
$P(Y;y),\ W^{\rm wt}$ & Virtual Poincar\'e polynomial and weight filtration & \pageref{par:virtual}\\
$t,\ q,\ s(y)$ & $t=-y$, $q=y^2$ and~$s(y)=t-t^{-1}$ & \IndexPages{par:virtual}{eq:scalar}\\
$x^u\circ x^v$ & $t^{-B(u,v)}x^{u+v}$ in the completed quantum torus & \pageref{par:torusproduct}\\
$[x^D]G$ & Coefficient of~$x^D$, multiplied by~$s(y)$ for the count & \pageref{eq:extract}\\
$\cA$ & Unframed quiver series computed using the cut & \pageref{eq:total}\\
$\Delta(Y,f),\ F_{\theta,\sigma}$ & Trace fiber difference and series at slope~$\sigma$ & \pageref{par:deltaf}\\
$\lambda,\ \pr_\lambda(F)$ & Additive weight and the middle factor of~$F$ & \IndexPages{def:factor}{par:middlefactor}\\
$\log_\circ,\ \log,\ \Log$ & Quantum torus, ordinary and plethystic logarithms & \pageref{par:logs}\\
$D>0,\ [0,D]$ & Target dimension vector and the box~$0\le u_i\le D_i$ & \pageref{par:target}\\
$\theta_D,\ \bal_*,\ \Omega_*$ & Self-stability~$B(D,-)$ and the two attractor counts & \pageref{eq:self}\\
$C_F(D,\omega)$ & $s(y)\,[x^D]\log_\circ\pr_\omega(F)$ & \pageref{eq:coef}\\
$D^\perp,\ \theta$ & Real weights killing~$D$ and a weight generic for~$D$ & \pageref{eq:generic}\\
$\omega$ & Scalar weight~$\Lambda_Q\to\R$ and admissibility at~$D$ & \IndexPages{eq:coef}{eq:admissible}\\
$\bal_\theta,\ \Omega_\theta$ & Rational and integer normalizations in a chamber & \pageref{eq:qdt}\\
\midrule
\multicolumn{3}{@{}l}{\textbf{Divisors, trees and finite algebras}}\\
$k\mid v,\ k\mid D$ & Positive divisor of a class or of every coordinate of~$D$ & \IndexPages{sub:covers}{par:vectorcover}\\
$\ell_k(y)$ & Multiple-cover factor~$s(y)/(k\,s(y^k))$ & \pageref{eq:ell}\\
$\mu_{\rm ar}(k)$ & Arithmetic M\"obius function, $\sum_{j\mid k}\mu_{\rm ar}(j)=\mathbf1_{k=1}$ & \pageref{eq:moebius}\\
$\gamma,\ a_U,\ \lambda_j$ & List of charges, subset sum and initial label weights & \pageref{eq:epsilon}\\
$\mathsf T_\omega,\ [j]_t$ & Tree sum and quantum integer & \pageref{def:tree}\\
$\mathsf{Part}(D),\ \gamma(\mathbf n)$ & Partitions of the vertex dimensions and the leaf list & \pageref{eq:vertexsum}\\
$\mathsf A_D,\ \operatorname{tr}_D$ & Algebra on the box and trace at its top degree & \pageref{lem:trace}\\
$\mathsf R(P),\ \mathsf H(P)$ & Subset algebra and weights with zero sum on~$P$ & \IndexPages{sub:subset}{par:subsetweights}\\
\midrule
\multicolumn{3}{@{}l}{\textbf{Sheaf invariants and reconstruction}}\\
$\operatorname{size},\ I(\Gamma)$ & Size of a class and surface series & \pageref{eq:size}\\
$T^*[-1],\ L$ & Shifted cotangent stack and its orientation line & \IndexPages{sub:hall}{eq:orientation}\\
$\mathbb L^{1/2},\ \varphi_v$ & Half Tate object and normalized vanishing cycles & \IndexPages{par:cycles}{par:hall}\\
$\chi_w,\ E_u(U)$ & Weight series and dual critical cohomology & \IndexPages{critical}{critweight}\\
$\sigma_n,\ \Delta_n$ & Cycle of a point sheaf and small diagonal & \pageref{pointdiagonal}\\
$\mathbb L_{\rm mot},\ \zeta$ & Class of the affine line and the variable recording length & \pageref{sub:mot}\\
$F_{\mathbf v},\ A(\mathbf v)$ & Stack of flags of ordered type~$\mathbf v$ and its integrated weight & \pageref{par:hall}\\
$a_v,\ Z_{X,H}(\Gamma)$ & One-factor weight and integrated series on~$X$ & \pageref{eq:ptlog}\\
$\bal_{X,H},\ \Omega_{X,H}$ & Local Gieseker counts for $H=-K_S$ & \IndexPages{eq:Hcompute}{eq:ptlog}\\
$\mathcal W_T,\ \eta_{p_0}$ & Polynomial window and weight with two coordinates & \pageref{eq:window}\\
$\omega^{\rm cur}_{H,n},\ D_n,\ N_n$ & Scalar curve weight, twisted charge and~$n-\tau(v)$ & \pageref{eq:curveweight}\\
$k_0,\ n$ & Generation bound for bundles and twist for a sheaf & \pageref{par:genk}\\
$\radR B,\ \lambda_b$ & Radical of the skew form and point weight~$h_a-br_a$ & \IndexPages{par:radical}{par:sheafweights}\\
$D,\ \omega(a),\ e_a$ & Charge, weight evaluated on~$a$ and~$e(d_T^{-1}a)$ & \pageref{par:sheafweights}\\
\bottomrule
\end{tabular}
\end{center}

\clearpage
\section*{Index of notation \textnormal{(continued)}}
\begin{center}\small
\renewcommand{\arraystretch}{1.32}
\begin{tabular}{@{}p{.245\linewidth}p{.592\linewidth}r@{}}
\toprule
Symbol & Varying the polarization & Page\\
\midrule
$J,\ p_J,\ \xi_J$ & Polarization, Gieseker value and refined order & \pageref{par:J}\\
$\mu_J,\ \nu,\ \mu_H$ & Primary slope, normalized Euler characteristic and last slope & \pageref{weights}\\
$\cM_{S,J},\ \cM_{X,J}$ & Surface and local stacks for $J$ & \pageref{setup}\\
$M_J,\ M_J^\st,\ Y_J$ & Good moduli space, stable open and its closure & \pageref{goodsigma}\\
$\IC,\ \IP,\ D_v$ & Perverse intersection complex, polynomial and dimension & \IndexPages{par:ICdef}{ic}\\
$\om_{S,\sigma},\ f_v$ & Intersection count and refinement map & \IndexPages{ic}{refmap}\\
$\bal_{X,\xi_J},\ \Omega_{X,\xi_J}$ & Local counts for the refined stability & \pageref{xidt}\\
$b(u,w),\ a_J,\ I_{J,p}$ & Skew surface pairing, stack coefficient and series & \pageref{sub:ordered}\\
$\bal_{X,J},\ \ov_{X,J}$ & Local Hall count and its cover inversion & \pageref{inverse}\\
$L_{S,J},\ C_{S,J}$ & Twisted and commutative surface coefficients & \pageref{LC}\\
$\eta,\ \beta_v$ & Polynomial weight and three-coordinate weight & \IndexPages{weight}{betaweight}\\
$\mathcal E_p,\ \rho_{\xi,v}$ & Fixed-polynomial category and refined good moduli map & \IndexPages{refinement}{goodsigma}\\
$\mathcal P^i_\sigma,\ \Pi_{S,J}$ & Perverse direct images and degree-one count & \pageref{perv}\\
$\ell,\ j,\ \beta(\mathbf n),\ j_{\min}$ & Slots, indices, sum of absolute pairings and bound & \pageref{selection}\\
$\mathcal D_J(\mathbf n)$ & Invariants of shifted intersection complexes & \pageref{dn}\\
$g_u,\ j_{\rm glob}$ & Multiplicity bound and least index for global cohomology & \pageref{globaltest}\\
$D_{J,n}, N_{J,n}, \omega^{\rm cur}_{J,n}$ & Curve charge, $n-\tau_J(v)$ and scalar test & \IndexPages{prop:Jcurve}{Jlarge}\\
$\Delta,\ Q_{H,J}$ & Discriminant and form bounding the numerical search & \IndexPages{app:joyce}{finite}\\
$\mathcal K,\ \kappa$ & Neighborhood and uniform bound for a real polarization & \pageref{realbound}\\
\bottomrule
\end{tabular}
\end{center}
\pdfbookmark[1]{Acknowledgements}{ack}

\section*{Acknowledgements}
\noindent\textbf{Statement on the use of AI.}
The author used OpenAI Codex (GPT-6) to review the literature, develop and check proofs, verify calculations, prepare the figures, and draft and revise the manuscript. The author takes full responsibility for the content of this paper.

\begingroup\normalsize\raggedright
\phantomsection
\endgroup
\bigskip
\noindent\begin{minipage}{\linewidth}
\small\raggedright
\textbf{Yexu Xing}\\[3pt]
Fudan University, Shanghai, China\\
Shanghai Institute for Mathematics and Interdisciplinary Sciences (SIMIS), Shanghai, China\\[2pt]
\href{mailto:25114020022@m.fudan.edu.cn}{\nolinkurl{25114020022@m.fudan.edu.cn}}
\end{minipage}\par

\addcontentsline{toc}{section}{References}
\begin{thebibliography}{99}\setlength{\itemsep}{3.6pt plus .5pt minus .5pt}\setlength{\parskip}{0pt}
\bibitem{AP} S. Alexandrov and B. Pioline, Attractor flow trees, BPS indices and quivers, \href{https://doi.org/10.4310/ATMP.2019.v23.n3.a2}{Adv. Theor. Math. Phys. \textbf{23} (2019), 627--699}. \arx{1804.06928v2}.

\bibitem{AB} H. Arg\"uz and P. Bousseau, The flow tree formula for Donaldson--Thomas invariants of quivers with potentials, \href{https://doi.org/10.1112/S0010437X22007801}{Compos. Math. \textbf{158} (2022), 2206--2249}. \arx{2102.11200v2}.

\bibitem{BBD} A. A. Beilinson, J. Bernstein and P. Deligne, Faisceaux pervers, Ast\'erisque \textbf{100} (1982), 5--171.

\bibitem{BMP} G. Beaujard, J. Manschot and B. Pioline, Vafa--Witten invariants from exceptional collections, \href{https://doi.org/10.1007/s00220-021-04074-2}{Comm. Math. Phys. \textbf{385} (2021), 101--226}. \arx{2004.14466v5}.

\bibitem{Beh} K. Behrend, Donaldson--Thomas type invariants via microlocal geometry, \href{https://doi.org/10.4007/annals.2009.170.1307}{Ann. of Math. \textbf{170} (2009), 1307--1338}. \arx{math/0507523v2}.

\bibitem{BP} P. Bousseau, Scattering diagrams, stability conditions, and coherent sheaves on~$\PP^2$, \href{https://doi.org/10.1090/jag/795}{J. Algebraic Geom. \textbf{31} (2022), 593--686}. \arx{1909.02985v3}.

\bibitem{Bou} P. Bousseau, Geometric helices on del Pezzo surfaces from tilting, preprint (2026). \arx{2603.22065v2}.

\bibitem{BDLP} P. Bousseau, P. Descombes, B. Le Floch and B. Pioline, BPS Dendroscopy on Local~$\PP^2$, \href{https://doi.org/10.1007/s00220-024-04938-3}{Comm. Math. Phys. \textbf{405} (2024), no.~4, article~108}. \arx{2210.10712v3}.

\bibitem{Br} T. Bridgeland, Scattering diagrams, Hall algebras and stability conditions, \href{https://doi.org/10.14231/AG-2017-027}{Algebr. Geom. \textbf{4} (2017), 523--561}. \arx{1603.00416v4}.

\bibitem{BS} T. Bridgeland and D. Stern, Helices on del Pezzo surfaces and tilting Calabi--Yau algebras, \href{https://doi.org/10.1016/j.aim.2010.01.018}{Adv. Math. \textbf{224} (2010), 1672--1716}. \arx{0909.1732v1}.

\bibitem{BM} J. Bryan and A. Morrison, Motivic classes of commuting varieties via power structures, \href{https://doi.org/10.1090/S1056-3911-2014-00657-3}{J. Algebraic Geom. \textbf{24} (2015), 183--199}. \arx{1206.5864v1}.

\bibitem{Bu} C. Bu, Orthosymplectic Donaldson--Thomas theory, preprint (2025). \arx{2503.20667v1}.

\bibitem{Sym} C. Bu, B. Davison, A. Ib\'a\~nez N\'u\~nez, T. Kinjo and T. P\u{a}durariu, Cohomology of symmetric stacks, preprint (2025). \arx{2502.04253v2}.

\bibitem{CVKT} J. Choi, M. van Garrel, S. Katz and N. Takahashi, Local BPS invariants: enumerative aspects and wall-crossing, \href{https://doi.org/10.1093/imrn/rny171}{Int. Math. Res. Not. IMRN (2020), no.~17, 5450--5475}. \arx{1804.00679v2}.

\bibitem{Dcut} B. Davison, The critical CoHA of a quiver with potential, \href{https://doi.org/10.1093/qmath/haw053}{Quart. J. Math. \textbf{68} (2017), 635--703}. \arx{1311.7172v5}.

\bibitem{Dpoint} B. Davison, The integrality conjecture and the cohomology of preprojective stacks, \href{https://doi.org/10.1515/crelle-2023-0065}{J. Reine Angew. Math. \textbf{804} (2023), 105--154}. \arx{1602.02110v4}.

\bibitem{Dav} B. Davison, BPS cohomology in geometry and representation theory, preprint (2026). \arx{2601.08004v1}.

\bibitem{DM} B. Davison and S. Meinhardt, Cohomological Donaldson--Thomas theory of a quiver with potential and quantum enveloping algebras, \href{https://doi.org/10.1007/s00222-020-00961-y}{Invent. Math. \textbf{221} (2020), 777--871}. \arx{1601.02479v5}.

\bibitem{TV} L. de Thanhoffer de V\"olcsey and M. Van den Bergh, Some new examples of nondegenerate quiver potentials, \href{https://doi.org/10.1093/imrn/rns182}{Int. Math. Res. Not. IMRN (2013), no.~20, 4672--4686}. \arx{1005.0808v3}.

\bibitem{EL} A. Elagin and V. Lunts, On full exceptional collections of line bundles on del Pezzo surfaces, Mosc. Math. J. \textbf{16} (2016), 691--709. \arx{1505.06477v3}.

\bibitem{FR} B. Fantechi and A. T. Ricolfi, On the stack of 0-dimensional coherent sheaves: motivic aspects, \href{https://doi.org/10.1112/blms.70096}{Bull. Lond. Math. Soc. \textbf{57} (2025), 1607--1649}. \arx{2403.07859v2}.

\bibitem{GFZ} T. L. G\'omez, A. Fernandez Herrero and A. Zamora, The moduli stack of principal $\rho$-sheaves and Gieseker--Harder--Narasimhan filtrations. \arx{2107.03918v5}.

\bibitem{GHH} M. G. Gulbrandsen, L. H. Halle and K. Hulek, A relative Hilbert--Mumford criterion. \arx{1404.7267v4}.

\bibitem{HL} D. Huybrechts and M. Lehn, \emph{The Geometry of Moduli Spaces of Sheaves}, second edition, Cambridge University Press, 2010.

\bibitem{JoyceIV} D. Joyce, Configurations in abelian categories. IV. Invariants and changing stability conditions, \href{https://doi.org/10.1016/j.aim.2007.06.011}{Adv. Math. \textbf{217} (2008), 125--204}. \arx{math/0410268v5}.

\bibitem{JS} D. Joyce and Y. Song, A theory of generalized Donaldson--Thomas invariants, \href{https://doi.org/10.1090/S0065-9266-2011-00630-1}{Mem. Amer. Math. Soc. \textbf{217} (2012), no.~1020}. \arx{0810.5645v6}.

\bibitem{KN} B. V. Karpov and D. Yu. Nogin, Three-block exceptional collections over del Pezzo surfaces, \href{https://doi.org/10.1070/IM1998v062n03ABEH000205}{Izv. Math. \textbf{62} (1998), 429--463}. \arx{alg-geom/9703027v1}.

\bibitem{Kel} B. Keller, Deformed Calabi--Yau completions, with an appendix by M. Van den Bergh, \href{https://doi.org/10.1515/crelle.2011.031}{J. Reine Angew. Math. \textbf{654} (2011), 125--180}. \arx{0908.3499v5}. \href{https://webusers.imj-prg.fr/~bernhard.keller/publ/KellerCorrCYCompletion.pdf}{Correction to Theorem 6.10}.

\bibitem{Kin} T. Kinjo, Dimensional reduction in cohomological Donaldson--Thomas theory, Compos. Math. \textbf{158} (2022), 123--167. \arx{2102.01568v2}.

\bibitem{Kgood} T. Kinjo, Decomposition theorem for good moduli morphisms, preprint (2024). \arx{2407.06160v2}.

\bibitem{KPS} T. Kinjo, H. Park and P. Safronov, Cohomological Hall algebras for 3-Calabi--Yau categories, preprint (2026). \arx{2406.12838v2}.

\bibitem{Lan} A. Langer, Semistable sheaves in positive characteristic, \href{https://doi.org/10.4007/annals.2004.159.251}{Ann. of Math. \textbf{159} (2004), 251--276}.

\bibitem{LPR} B. Le Floch, B. Pioline and R. Raj, BPS Dendroscopy on Local~$\PP^1\times\PP^1$, \href{https://doi.org/10.1007/s00023-026-01666-3}{Ann. Henri Poincar\'e (2026)}. \arx{2412.07680v2}.

\bibitem{Mai} A. Maiorana, Moduli of semistable sheaves as quiver moduli, preprint (2018). \arx{1709.05555v3}.

\bibitem{MM} J. Manschot and S. Mozgovoy, Intersection cohomology of moduli spaces of sheaves on surfaces, \href{https://doi.org/10.1007/s00029-018-0431-1}{Selecta Math. (N.S.) \textbf{24} (2018), 3889--3926}. \arx{1612.07620v1}.

\bibitem{MO} S. Mozgovoy, Operadic approach to wall-crossing, \href{https://doi.org/10.1016/j.jalgebra.2021.12.032}{J. Algebra \textbf{596} (2022), 53--88}. \arx{2101.07636v1}.

\bibitem{Moz} S. Mozgovoy, Wall-crossing structures on surfaces, preprint (2022). \arx{2201.08797v1}.

\bibitem{MP} S. Mozgovoy and B. Pioline, Attractor invariants, brane tilings and crystals, \href{https://doi.org/10.5802/aif.3682}{Ann. Inst. Fourier \textbf{75} (2025), 1331--1414}. \arx{2012.14358v2}.

\bibitem{Rei} M. Reineke, Quiver moduli and small desingularizations of some GIT quotients, in \href{https://doi.org/10.4171/171-1/21}{\emph{Representation Theory---Current Trends and Perspectives}}, EMS, 2017, 613--635. \arx{1511.08316v1}.

\bibitem{Stacks} The Stacks Project Authors, \href{https://stacks.math.columbia.edu/tag/00MI}{Criteria for flatness, Tag 00MI}, and \href{https://stacks.math.columbia.edu/tag/0GN6}{Coherent sheaves on Noetherian schemes, Tag 0GN6} (2026).

\bibitem{Toda} Y. Toda, Generalized Donaldson--Thomas invariants on the local projective plane, J. Differential Geom. \textbf{106} (2017), 341--369. \arx{1405.3366v2}.

\bibitem{Tub} S. Tubach, Mixed Hodge modules on stacks, \href{https://doi.org/10.1017/fms.2025.10122}{Forum Math. Sigma \textbf{13} (2025), e175}. \arx{2407.02256v3}.

\bibitem{Wij} M. Wijnholt, Large volume perspective on branes at singularities, \href{https://doi.org/10.4310/ATMP.2003.v7.n6.a6}{Adv. Theor. Math. Phys. \textbf{7} (2004), 1117--1153}. \arx{hep-th/0212021v3}.

\bibitem{XA} Y. Xing, Refined attractor Donaldson--Thomas invariants of quiver models for local toric del Pezzo surfaces and local~$\mathrm{PdP}_2$, preprint (2026). \arx{2612.05298v2}.

\bibitem{XS} Y. Xing, From quiver attractors to sheaf DT invariants on local toric del Pezzo surfaces, preprint (2026). \href{https://hexagonmath.org/2612.04781v1}{Hexagon 2612.04781v1}.

\bibitem{XC} Y. Xing, The structure of critical cohomological Hall algebras of local del Pezzo surfaces, preprint (2026). \href{https://hexagonmath.org/2612.05460v1}{Hexagon 2612.05460v1}.

\bibitem{Zow} M. Zowislok, On moduli spaces of sheaves on K3 or abelian surfaces, \href{https://doi.org/10.1007/s00209-012-0983-2}{Math. Z. \textbf{272} (2012), 1195--1217}. \arx{1104.5629v1}.
\end{thebibliography}
\end{document}